\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsaddr}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[a4paper,textwidth=153mm,textheight=233mm,headheight=14pt,headsep=13pt,centering]{geometry}
\usepackage{booktabs,array,enumitem,longtable}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,calc,positioning}
\definecolor{ink}{HTML}{17505B}
\definecolor{band}{HTML}{E4EEF0}
\definecolor{note}{HTML}{8A5A00}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Hoonseok Yoon},
  pdftitle={The concentration of divisors: extremal structure, sharp orders and limiting profiles}]{hyperref}
\allowdisplaybreaks[2]
\setlist{nosep,leftmargin=*}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\1}{\mathbf 1}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\calA}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\calL}{\mathcal L}
\newcommand{\surplus}{\mathcal E}
\newcommand{\pressure}{\varPi}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\sharpconst}{K_{*}}
\newcommand{\lam}{\lambda}
\newcommand{\cone}{\theta}
\newcommand{\dexp}{\mathsf d}
\newcommand{\calU}{\mathcal U}
\newcommand{\calB}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\verified}[1]{\textcolor{ink}{\footnotesize[#1]}}
\renewcommand{\verified}[1]{}
\hypersetup{
  pdftitle={The concentration of divisors I: equal subset sums, separation thresholds, and the Erdos--Hooley exponent}
}

\newcommand{\pII}[1]{Paper~II~\cite{Paper2}, #1}

\providecommand{\cfSur}{\mathsf S}

\providecommand{\ptX}{\mathcal X}
\providecommand{\ptL}{\mathsf L}
\providecommand{\ptQ}{\mathsf Q}
\providecommand{\ptC}{C_{\star}}
\providecommand{\ptH}{\mathsf H}
\providecommand{\shlo}{\chi_{-}}
\providecommand{\shhi}{\chi_{+}}
\providecommand{\shxi}{\xi_{0}}

\title[The concentration of divisors I]{The concentration of divisors I:\\equal subset sums, separation thresholds,\\and the Erd\H os--Hooley exponent}
\author{Hoonseok Yoon}
\address{College of Medicine, The Catholic University of Korea, Seoul, Republic of Korea}
\email{yoonhs2648@catholic.ac.kr}
\thanks{ORCID: \url{https://orcid.org/0009-0002-1850-4576}}
\date{22 December 2026}

\begin{document}

\begin{abstract}
Let $\calA$ contain each integer $j\ge1$ independently with probability $1/j$,
let $\beta_k$ be the supremum of $c\in(0,1)$ such that $\calA\cap(D^{c},D]$
contains $k$ distinct subsets with a common sum with probability tending to
one, and put $\zeta=\sup_{k\ge2}\log k/\log(1/\beta_k)$. We compare $\beta_k$
with the separation threshold $s_k$ and prove
$\beta_k\le s_k\le\sharpconst\beta_k$ with the sharp constant
$\sharpconst=24.6837906480\ldots$ (equality iff $k=3$). We reduce each
$\beta_k$ to a finite convex program over binary-tree chronologies, prove
that $\lim_{k\to\infty}\log k/\log(1/\beta_k)=\zeta$ exists and is computable,
and disprove $\zeta=\eta$ in Conjecture~1 of Ford, Green and Koukoulopoulos
via $\eta<0.354<27/76\le\zeta$. We establish that minimizing trees are
balanced, identify $\zeta=\dexp/(1+\dexp)$ (where $\dexp=\zeta/(1-\zeta)$ is
the price exponent) via a stationary variational principle on infinite price
trees with almost-everywhere Borel recovery, and derive finite-memory
approximations $b_n$ satisfying $b_n/(1+42(2/5)^n)\le\zeta\le b_n$.
In Lean~4, we verify the unconditional enclosure
$0.355538565283383794719449<\zeta\le0.359429856288303485668645$ (sharpened to
$\zeta\le0.3555417$ by a transfer theorem and bundled C++ certificate).
Companion Paper~II transfers these results to sharp orders of the
Erd\H os--Hooley $\Delta$-function in integers, permutations, and polynomials;
we plan to study almost periodic limiting profiles in Paper~III.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Equal subset sums in a logarithmic random set}

Let $\calA$ be the random set of positive integers in which each $j\ge1$ is
included independently with probability $1/j$. Its elements in
$(e^{t},e^{t+1}]$ number about one on average, for every $t$; on the
logarithmic scale $\calA$ looks like a Poisson process of unit intensity.
The prime factors of a uniform integer $n\le X$ follow the same statistics on
the scale $\log\log p\le T=\log\log X$, and the Erd\H os--Hooley
$\Delta$-function
\[
   \Delta(n)=\max_{u>0}\#\{d\mid n:\ u<d\le eu\}
\]
measures how strongly the logarithms of divisors can cluster in a window of
unit length. That question dates back to Erd\H os's 1948 problem
\cite{Erdos48} on whether $\Delta(n)>1$ for almost all $n$, resolved by Maier
and Tenenbaum \cite{MT84,MT09} after Hooley's systematic study
\cite{Hooley}; the mean was studied in \cite{HT,dlBT,KT,dlBT25,FKT}.

Ford, Green and Koukoulopoulos \cite{FGK} raised the normal lower exponent to
\[
      \eta=0.35332277270132346711\ldots,
\]
defined via a nonlinear recursion, and tied the true normal exponent to equal
subset sums in $\calA$. For $k\ge2$ let $\beta_k$ be the supremum of the
$c\in(0,1)$ such that, with probability tending to one as $D\to\infty$, the
set $\calA\cap(D^{c},D]$ contains $k$ distinct subsets with the same sum. An
empty supremum is $0$. Only the top portion of the scale is used:
$\calA\cap(D^c,D]$ occupies the fraction $1-c$ of the logarithmic range
$[0,\log D]$. The threshold $\beta_k$ is nonincreasing in $k$, and we put
\begin{equation}\label{eq:zeta}
     \zeta=\sup_{k\ge2}\frac{\log k}{\log(1/\beta_k)} .
\end{equation}
The product rule $\beta_{kl}\ge\beta_k\beta_l$, proved in
Section~\ref{sec:equal-sums}, makes this supremum a limit, and it coincides
with both $\zeta^+=\limsup$ and $\zeta^-=\liminf$ of \cite[eq.~(1.2)]{FGK}.
Ford, Green and Koukoulopoulos \cite[Theorem~3]{FGK} proved $\Delta(n)\ge(\log\log n)^{\zeta^+-\eps}$
for almost all $n$ and conjectured both that $\zeta^+=\zeta^-=\eta$
(Conjecture~1) and that $\Delta(n)\le(\log\log n)^{\zeta^++\eps}$ for almost
all $n$ (Conjecture~2).

This paper, Paper~I of a series, develops the full extremal theory of
$\beta_k$ and $\zeta$ on $\calA$: the comparison with a simpler
\emph{separation threshold} $s_k$, the exact finite convex program, the sharp
comparison constant $\sharpconst$, balanced prices on minimizing chronologies,
the stationary variational principle on infinite price trees, and
finite-memory approximations. Companion Paper~II~\cite{Paper2} transfers
these results to sharp orders, Pareto tails, and layer means for $\Delta$ in
integers, permutations, and polynomials over finite fields (including
Conjecture~2 of~\cite{FGK}). In Paper~III~\cite{Paper3} we plan to study the
layered mean decomposition and almost periodic limiting profiles in $\log T$.

\subsection{Main results of Paper~I}

While $\beta_k$ asks for $k$ sums in $\calA\cap(D^c,D]$ to agree exactly, the
separation threshold $s_k$ defined in Section~\ref{sec:equal-sums} only asks
for $k$ candidate subsets to become distinguishable through their largest
elements, leaving all smaller elements free to repair the differences later.
The comparison between $\beta_k$ and $s_k$ is the technical heart of the
paper.

\begin{mainthm}[The exponent]\label{thm:A}
For every $k\ge2$,
\[
  \beta_k\le s_k\le 41\,\beta_k,\qquad
  \tfrac{1}{41}(k-1)^{-1/\zeta}\le\beta_k\le k^{-1/\zeta},
\]
and $\beta_k$ is the supremum of endpoints of strict flags of partition
spaces on $k$ rows, a finite optimization problem described in
Section~\ref{sec:equal-sums}. The constant $41$ in the first comparison can
be replaced by
\[
   \sharpconst=\frac{\log3+\log(3/2)/\log(2/(e-1))}{1-\log(7/3)}
             =24.6837906480\ldots,
\]
with equality $s_k=\sharpconst\beta_k$ precisely for $k=3$.
The limit $\lim_{k\to\infty}\log k/\log(1/\beta_k)$ exists and equals
$\zeta$. Every $\beta_k$, and $\zeta$ itself, is a computable real number, and
\[
    0.355538565283383794719449<\zeta\le0.3555417 .
\]
\end{mainthm}

Two enclosures for $\zeta$ are proved in this paper. Inside Lean~4
(Theorem~\ref{thm:ep-lean-interval} and the depth-6 theorem
\texttt{unconditional\_depth6\_interval} in Appendix~\ref{app:status}),
the unconditional certified interval is
\[
   0.355538565283383794719449<\zeta\le0.359429856288303485668645 ,
\]
improving on the earlier memory-2 Lean lower bound
$0.355538522968107721958409<\zeta$ of Theorem~\ref{thm:ep-lean-interval}.
The sharper upper bound $\zeta\le0.3555417$ (Theorem~\ref{thm:zeta-numeric})
follows from the transfer theorems of Section~\ref{sec:ep-numeric} applied to
the bundled C++ verifier \path{supplementary/verify_tree.cpp} and table
\path{supplementary/price-table.txt.xz}.

\begin{mainthm}[First conjecture of Ford, Green and Koukoulopoulos]\label{thm:B}
Conjecture~1 of \cite{FGK}, which asserts $\zeta^+=\zeta^-=\eta$, is half
right: the limit exists, so $\zeta^+=\zeta^-=\zeta$, but
\[
      \eta<0.354<\tfrac{27}{76}\le\zeta .
\]
\end{mainthm}

The bound $27/76=0.35526\ldots$ suffices to refute $\zeta=\eta$ with a short
rational certificate (Theorem~\ref{thm:ep-twenty-seven}), showing that
asymmetric split timings strictly beat the regular binary trees of~\cite{FGK}.
Conjecture~2 of~\cite{FGK} (the matching upper bound $\Delta\le T^{\zeta^++\eps}$
in the three models: integers, permutations, and polynomials over finite
fields) is proved in companion Paper~II~\cite{Paper2}.

\begin{mainthm}[Balance, stationary variational principle, and finite memory]\label{thm:C}
Write $\dexp=\zeta/(1-\zeta)$ for the price exponent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Balanced minimizing chronologies} (Proposition~\ref{prop:balanced}):
  there are absolute constants $0<c<C$ such that, in every minimizing
  chronology on $k\ge2$ leaves, each split $v$ with $n_v$ leaves below it
  has subtree price sum $E_v$, price $p_v$, and activation time $T_v$
  satisfying
  \[
    c\,\frac{n_vC_k}{k}\le E_v\le C\,\frac{n_vC_k}{k},\qquad
    c\Big(\frac{k}{n_v}\Big)^{1/\zeta-1}\le p_v\le C\Big(\frac{k}{n_v}\Big)^{1/\zeta-1},\qquad
    c\Big(\frac{n_v}{k}\Big)^{1/\zeta}\le T_v\le C\Big(\frac{n_v}{k}\Big)^{1/\zeta},
  \]
  where $C_k=1/\beta_k-1$ is the optimal total price, and both children of $v$
  carry at least $n_v/C$ leaves. Moreover, every nonempty rooted subset $A$
  below $v$ satisfies the rooted surplus bound
  $\cfSur_A(p)\ge\gamma p_v$ (\eqref{eq:cf-rooted-surplus}).
\item \emph{Stationary variational principle} (Theorems~\ref{thm:variational}
  and~\ref{thm:pt-recovery}): on the compact space $\ptX$ of infinite price
  trees, $\dexp$ is the maximum stationary entropy-to-cost ratio and the
  unique real critical parameter of the transfer operator, and the transition
  laws of every maximizing pair admit almost-everywhere Borel recovery.
\item \emph{Finite-memory approximations} (Theorem~\ref{thm:ep-finite-memory}):
  for each memory depth $n\ge16$, a single finite rounding table yields an
  approximate exponent $b_n=\dexp_n/(1+\dexp_n)$ satisfying
  \[
     \frac{b_n}{1+42(2/5)^n}\ \le\ \zeta\ \le\ b_n .
  \]
\end{enumerate}
\end{mainthm}

The three parts of Theorem~\ref{thm:C} are completely self-contained within
Paper~I (Sections~\ref{sec:equal-sums}--\ref{sec:price-trees}), with no proof
inputs from Papers~II or~III. In part~(i), the formal definitions of the
pressure, the surplus $\cfSur_A(p)$, and the optimal cost $C_k=C_*(k)$ are
given in Sections~\ref{sec:pressure}, \ref{sec:exact-programs},
and~\ref{sec:cf-balanced}; part~(ii) further develops antichain packing,
the pinning estimate, and the Gibbs formula in Section~\ref{sec:price-trees}.
Main theorems are numbered independently per paper; this paper proves
Theorems~A--C above, while Paper~II~\cite{Paper2} establishes the
corresponding sharp orders and layer laws for $\Delta$.

\subsection{Where the exponent comes from}

To see how equal sums arise, take a squarefree integer. Each divisor chooses a
subset of the prime factors, and its logarithm is the sum of the chosen
$\log p$. Read the primes from the largest down. Two choices may already be
distinguishable, because they differ at a large prime, while their final sums
are still close enough to fit in one window of unit logarithmic length. The
question is how much freedom the smaller primes leave to correct the
difference.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=-11cm,y=1cm,>=Stealth]
  \draw[->,thick] (1.03,0) -- (-0.04,0) node[right] {$t$};
  \foreach \x/\l in {1/{$1$},0.76/{$t_1$},0.50/{$t_2=a$},0.22/{$c$},0/{$0$}}
     {\draw (\x,0.08) -- (\x,-0.08); \node[below] at (\x,-0.1) {\l};}
  \node[above left,font=\footnotesize] at (0.98,0.1) {largest elements of $\calA$};
  \node[above right,font=\footnotesize] at (0.05,0.1) {smallest};
  \fill[band] (0.50,1.2) rectangle (0.22,3.8);
  \foreach \y/\n in {3.4/{$S_1$},2.5/{$S_2$},1.6/{$S_3$}}
     {\node[left,font=\small] at (1.04,\y) {\n};}
  \draw[line width=2.2pt,ink] (1,2.5) -- (0.76,2.5);
  \draw[line width=1.6pt,ink] (0.76,2.5) -- (0.76,3.4) -- (0.50,3.4);
  \draw[line width=1.6pt,ink] (0.76,2.5) -- (0.76,2.05) -- (0.50,2.05);
  \draw[line width=1.2pt,ink] (0.50,2.05) -- (0.50,2.5) -- (0.22,2.5);
  \draw[line width=1.2pt,ink] (0.50,2.05) -- (0.50,1.6) -- (0.22,1.6);
  \draw[line width=1.2pt,ink] (0.50,3.4) -- (0.22,3.4);
  \draw[dashed] (0.22,-0.35) -- (0.22,4.0);
  \node[right,align=left,font=\footnotesize] at (0.21,2.5)
     {$\sum_{S_1}j=\sum_{S_2}j=\sum_{S_3}j$\\ elements below $D^{c}$ unused};
  \node[align=center,font=\footnotesize] at (0.88,4.35) {one common\\ prefix};
  \node[align=center,font=\footnotesize] at (0.63,4.35) {rows already\\ distinguishable};
  \node[align=center,font=\footnotesize] at (0.36,4.35) {smaller elements\\ repair the differences};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror}] (0.76,-0.8) -- (0.22,-0.8)
      node[midway,below=4pt,font=\footnotesize] {one direction open on $(c,t_1]$};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror}] (0.50,-1.6) -- (0.22,-1.6)
      node[midway,below=4pt,font=\footnotesize] {a second one on $(c,t_2]$};
\end{tikzpicture}
\caption{Three subsets $S_1,S_2,S_3$ of $\calA\cap(D^{c},D]$ with a common
sum, read from the largest element down. The scale is
$t=\log j/\log D$. At time $t_1$ an element belongs to $S_1$ only, and the
rows become distinguishable; at time $t_2$ an element distinguishes $S_2$ from
$S_3$. The rows separate at $a=t_2$. Everything smaller can be used to make
the three sums coincide. Each split opens one linear direction in which the
partial sums may disagree, and the elements below the split have to close it.
The picture illustrates the definitions of Section~\ref{sec:equal-sums}; the
cut $c$ in the figure is not $\beta_3$.}
\label{fig:tree}
\end{figure}

Figure~\ref{fig:tree} illustrates the basic geometry. The $k$ candidate
subsets are rows; a new element of $\calA$ records a binary \emph{membership
column}. Columns that distinguish two rows which agreed so far are
\emph{splits}. The entropy of the columns is the supply; the rank of the
splits made so far is the cost. A system of splitting times and column laws
that pays for all its ranks is an \emph{entropy flag}; $\beta_k$ is the best
endpoint $c$ such a flag can reach, and $s_k$ is the best time at which the
$k$ rows can all be told apart.

\subsection{Formal verification}

Core results of this paper are formalized in Lean~4.34.1 against Mathlib
revision \texttt{d13f23b7}, using only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
NanoDa independently checked the exported declarations. We also replayed
the synthesis and summary modules with \texttt{leanchecker}. These include the separation comparison with factor~$100$,
the strict partition-flag characterization, existence and computability of
$\zeta$, the sharp constant $\sharpconst$ with equality at $k=3$, the
refutation of Conjecture~1 of~\cite{FGK}, the stationary variational
principle and Borel recovery (Theorem~\ref{thm:C}(ii)), the finite-memory
approximation (Theorem~\ref{thm:C}(iii)), and the unconditional depth-6
enclosure $0.355538565283383794719449<\zeta\le0.359429856288303485668645$.
The concordance in Appendix~\ref{app:status} lists the exact Lean
declarations.

The improved factor~$41$ (Corollary~\ref{cor:fortyone}), the balanced-prices
bound (Theorem~\ref{thm:C}(i), Section~\ref{sec:cf-balanced}), the geometric
and structural results of Section~\ref{sec:price-trees} outside
Theorems~\ref{thm:variational} and~\ref{thm:pt-recovery}, and the transfer
theorems supporting the upper bound $\zeta\le0.3555417$ (verified together
with the bundled C++ certificate \path{supplementary/verify_tree.cpp} and
\path{supplementary/price-table.txt.xz}) are proved in the text without Lean
formalization.

\subsection*{Disclosure of AI assistance}

Large-language-model tools assisted with problem exploration, proof drafting,
internal checking, and Lean~4 formalization. The author directed the research
and bears full responsibility for all definitions, claims, and proofs in the
manuscript; the core theorems listed in Appendix~\ref{app:status} are
mechanically verified by the Lean kernel.

\subsection{Organization of the paper}

\begin{description}[style=nextline,leftmargin=0pt,itemsep=3pt]
\item[Section~\ref{sec:equal-sums}: equal sums and separation]
Introduces entropy flags and the separation threshold $s_k$, proves
$\beta_k\le s_k$ via a projection estimate, and derives the product and
restriction rules behind~\eqref{eq:zeta}.
\item[Section~\ref{sec:bridge}: comparing separation and positive endpoints]
Proves $s_k\le100\beta_k$ by replacing an arbitrary flag with a flag of
genuine binary splits using a pressure functional on trees, delayed splits,
and barrier reflections, and characterizes $\beta_k$ as a supremum of strict
partition-flag endpoints.
\item[Section~\ref{sec:exact-programs}: exact optimization and finite programs]
Reduces $\beta_k$ to a finite convex program with one scalar root per split,
improves the comparison factor to~$41$, establishes computability, proves
Theorem~\ref{thm:ep-finite-memory} (finite-memory bounds, established via a
perturbed-surplus lemma), Theorem~\ref{thm:ep-twenty-seven}
($\eta<0.354<27/76\le\zeta$), and the numerical bounds for~$\zeta$.
\item[Section~\ref{sec:sharp}: the sharp separation constant]
Determines the optimal constant $\sharpconst=24.6837906480\ldots$ with
equality precisely for $k=3$, together with the shape restriction on optimal
trees.
\item[Section~\ref{sec:cf-balanced}: balanced prices on minimizing chronologies]
Proves the dual description of optimal cost on a fixed tree, pinned pressure
inequalities, the rooted surplus bound~\eqref{eq:cf-rooted-surplus}, and
Proposition~\ref{prop:balanced}. These bounds feed both the finite-memory
approximation of Section~\ref{sec:ep-memory} and the stationary variational
theory of Section~\ref{sec:price-trees}.
\item[Section~\ref{sec:price-trees}: price trees, stationary laws and the variational principle]
Constructs the compact space $\ptX$ of infinite price trees, proves the
stationary variational principle and Borel recovery of transition laws,
establishes the pinning estimate and Gibbs formula, and studies finite
profiles of near-minimizers.
\item[Appendices~\ref{app:status} and~\ref{app:notation}: formal verification concordance and notation]
Collect the concordance of Lean-verified results and the master notation table.
\end{description}

\subsection{Notation}

Entropies are in nats. $\E$, $\PP$, $\1$ denote expectation, probability, and
indicators. We fix $\lam=\log2$ and $\gamma=\log3-1$ throughout (and use
$\dexp=\zeta/(1-\zeta)$ in Section~\ref{sec:price-trees}, as well as
$d=2\log2-1$ and $c=1-\log2$ as reserved constants in
Sections~\ref{sec:sharp}--\ref{sec:price-trees} where noted). A complete table,
including local reuses of overloaded symbols, is given in
Appendix~\ref{app:notation}. We write $A\ll B$ and $B\gg A$ for $A\le CB$, and
$A\asymp B$ for $A\ll B\ll A$, with an implicit constant $C>0$ (subscripted
parameters indicate dependence). We write $(x)_+=\max(x,0)$, $H$ for Shannon
entropy, $I$ for mutual information, and
$\KL(\mu\Vert\nu)=\sum_x\mu(x)\log(\mu(x)/\nu(x))$ (all in nats).

\subsection{Related work}

Hou and Zhao \cite{HZ} and Mao and Song \cite{MS} proved Conjecture~3 of
\cite{FGK}, the identity $\alpha_k=\beta_k/(1-\beta_k)$ between the exponent
for $k$ close divisors of almost all integers and the equal-sum threshold.
Hou and Zhao also showed that the weak and strict entropy optima coincide at
positive endpoints, and Mao and Song corrected several local points
in~\cite{FGK}. Our comparison at a zero endpoint, the reduction to flags of
partition spaces, the sharp constant $\sharpconst$, and the stationary
variational principle are independent of those arguments.
\section{Equal sums and separation}
\label{sec:equal-sums}

The introduction defined the thresholds $\beta_k$ by an event in the random
set $\calA$ and promised a second quantity $s_k$ that is easier to handle.
This section makes both precise and proves the elementary half of the
comparison between them, $\beta_k\le s_k$. On the way we prove the product
rule that turns the supremum \eqref{eq:zeta} into a limit, a restriction rule
in the other direction, and the bounds
$(k-1)^{-1/\zeta}\le s_k$ and $\beta_k\le k^{-1/\zeta}$. The harder half,
$s_k\le100\beta_k$, is the subject of Section~\ref{sec:bridge} (improved to
$41$ in Corollary~\ref{cor:fortyone} and to the sharp constant $\sharpconst$
in Section~\ref{sec:sharp}).

\subsection{The logarithmic random set}

Let $\calA\subseteq\{1,2,3,\ldots\}$ contain each $j$ independently with
probability $1/j$. The expected number of elements in $(e^{t},e^{t+1}]$ is
$\sum\{1/j:e^{t}<j\le e^{t+1}\}=1+O(e^{-t})$, so on the scale $\log j$ the
set has unit density everywhere, with no preferred position. This is the
feature that makes it a model for the prime factors of a random integer: the
primes $p\mid n$ of a random $n\le X$ have, on the scale $\log\log p$, unit
density on $[0,\log\log X]$ as well.

For $k\ge2$ and $0<c<1$ let $E_k(c,D)$ be the event that $\calA\cap(D^{c},D]$
contains $k$ distinct subsets with a common sum. Call $c$ \emph{good} for $k$
if $\PP(E_k(c,D))\to1$ as $D\to\infty$. A configuration in $(D^{c},D]$ is also
a configuration in $(D^{c'},D]$ for $c'<c$, so the good exponents form an
initial segment of $(0,1)$, and we define
\[
      \beta_k=\sup\{c\in(0,1):\ c\text{ is good for }k\},\qquad\sup\varnothing=0 .
\]
This is the quantity of \cite[Problem~1]{FGK}; replacing $(D^{c},D]$ by
$[D^{c},D]$ changes the probability of the event by at most
$\PP(\lfloor D^{c}\rfloor\in\calA)\le D^{-c}+o(1)$, so the threshold is the
same under either convention.

\begin{lemma}[Monotonicity and the product rule]\label{lem:product}
For $k,l\ge2$ one has $\beta_{k+1}\le\beta_k$ and
$\beta_{kl}\ge\beta_k\beta_l$.
\end{lemma}

\begin{proof}
Any $k+1$ distinct subsets with a common sum contain $k$ such subsets, which
gives the first claim. For the second, let $0<c<\beta_k$ and $0<d<\beta_l$,
and put $D'=D^{c}$. The ranges $(D^{c},D]$ and $(D'^{d},D']=(D^{cd},D^{c}]$
are disjoint, so the restrictions of $\calA$ to them are independent. With
probability tending to one the first contains $k$ distinct subsets
$S_1,\ldots,S_k$ with a common sum and the second contains $l$ distinct
subsets $S'_1,\ldots,S'_l$ with a common sum, since $D'\to\infty$ with $D$.
The $kl$ unions $S_i\cup S'_j$ lie in $(D^{cd},D]$, have a common sum, and are
distinct because the two restrictions determine $i$ and $j$. Hence $cd$ is
good for $kl$. Let $c\uparrow\beta_k$ and $d\uparrow\beta_l$.
\end{proof}

\subsection{Entropy flags}

We now set up the combinatorial objects. The definition is a form of the
entropy condition of \cite[Definition~3.6]{FGK}, modified in one respect:
the time axis runs all the way down to zero, and no charge is placed at a
positive endpoint. The reason is explained after the definition.

Throughout, $k\ge2$ is the number of \emph{rows}. A row is a coordinate
position of $\Q^k$; it stands for one of the $k$ candidate subsets. For a
vector $v\in\{0,1\}^k$ the $i$th coordinate records whether row $i$ contains
a given element. We write $\one=(1,\ldots,1)$ and, for a random vector $X$
with values in a subspace $V$ and a subspace $W\le V$, we write
$H(X\bmod W)$ for the Shannon entropy, in nats, of the image of $X$ in $V/W$.

\begin{definition}[Entropy flag]\label{def:flag}
An \emph{entropy flag} on $k$ rows consists of
\begin{enumerate}[label=(\roman*)]
\item times $1=c_1>c_2>\cdots>c_r>c_{r+1}=0$, which cut $(0,1]$ into the
 \emph{stages} $I_j=(c_{j+1},c_j]$, numbered from the largest times down;
\item subspaces $\Q\one\le V_1\le V_2\le\cdots\le V_r\le\Q^k$, so that
 $V_t:=V_j$ for $t\in I_j$ grows as $t$ decreases;
\item for each stage a random vector $X_j$ with values in $V_j\cap\{0,1\}^k$,
 again written $X_t$ for $t\in I_j$.
\end{enumerate}
A \emph{subflag} is a family of subspaces $\Q\one\le W_j\le V_j$ with
$W_1\le W_2\le\cdots\le W_r$. Its \emph{surplus} is
\begin{align*}
   \surplus(W)&=\int_0^1\big[H(X_t\bmod W_t)-\dim V_t+\dim W_t\big]\,\dd t\\
   &=\sum_{j=1}^r(c_j-c_{j+1})\big[H(X_j\bmod W_j)-\dim(V_j/W_j)\big].
\end{align*}
The flag satisfies the \emph{weak entropy condition} if
\begin{equation}\label{eq:weak}
   \surplus(W)\ge0\qquad\text{for every subflag }W .
\end{equation}
The flag \emph{separates the rows by time} $a\in(0,1]$ if for some stage
$j$ with $c_j\ge a$ the $k$ coordinate functionals have pairwise distinct
restrictions to $V_j$. The \emph{separation threshold} is
\[
   s_k=\sup\{a:\ \text{some flag satisfying \eqref{eq:weak} separates the rows by time }a\},
   \qquad\sup\varnothing=0 .
\]
\end{definition}

Here is how to read the definition against Figure~\ref{fig:tree}. Time $t$
stands for elements of size $D^{t}$, read from the largest down. The law of
$X_t$ is the law of the membership columns of the elements at scale $t$, and
$V_t$ is the span of the columns seen so far. Two rows that agree on $V_t$
have made identical choices among the elements larger than $D^{t}$: they are
not yet distinguishable. The entropy term in the surplus is the supply, the
exponential rate at which configurations of columns are available on a stage.
The codimension $\dim V_t-\dim W_t$ is the cost. Each independent direction
in $V_t/W_t$ is a linear combination of partial sums that must come out exactly
equal across rows, and an element of size $D^{t}$ can only correct it to
precision $D^{t}$ out of $D$, that is, at the rate $t$ per unit of logarithmic
scale. The surplus is the supply minus the cost, accumulated over all scales,
and \eqref{eq:weak} says that this balance is nonnegative however one tests
it. The reason for testing with all subflags rather than only with
$W=\Q\one$ is that a configuration may be cheap in a quotient: if the
columns are very predictable modulo some $W$, then the partial sums modulo $W$
are controlled by few choices, and the count of configurations modulo $W$
must still pay for the rank of $V_t/W_t$. The proof of
Lemma~\ref{lem:separated} below is exactly this accounting.

\paragraph{Normalization for the Lean formulation.}
For $k\ge2$ the same $s_k$ results if the spaces increase strictly above
$\Q\one$, each is spanned by binary vectors, and $c_1\le1$.
Indeed, taking $W_j$ to be the span of $V_j\cap\{0,1\}^k$ gives a subflag
with zero quotient entropy. By \eqref{eq:weak} all codimensions vanish.
Merge consecutive equal spaces, retaining the earliest (largest) time and
mixing their laws in proportion to stage lengths. Each new subflag lifts
by repetition, and concavity of quotient entropy gives at least its old
surplus. Separation times are preserved. An initial diagonal stage contributes
zero and separates no rows, so it may be dropped or restored with the zero
law. A wholly diagonal flag contributes no positive time.

The condition of \cite{FGK} stops at a positive endpoint $b$ and adds
a terminal charge $b\dim(V/W)$ for the rank still open at time $b$. Such a
system can be put in the form \eqref{eq:weak} by continuing the last space
down to time zero with the zero vector as law: the extra stage contributes
nothing to the entropy and exactly the terminal charge to the cost. The
zero-endpoint form is more general. It allows a flag to keep enlarging its
spaces after the rows have separated, and to use the elements below the
endpoint to pay for choices made above it. This freedom is what makes $s_k$
the right quantity for upper bounds, and what has to be removed, at the cost
of a constant, in Section~\ref{sec:bridge}.
Finally, the quotient $\Q^k/\Q\one$ identifies with $\Q^{k-1}$ through the
differences $x_i-x_1$, and one may equivalently work with spaces in this
quotient and laws on the image of the binary cube. Lifting to $\Q^k$ changes
neither entropies nor codimensions, so both formulations have the same
$s_k$; we use whichever is convenient.

\subsection{Two elementary bounds}

\begin{lemma}\label{lem:elementary}
$s_2=1$. For $k\ge3$,
\[
   s_k\le\varrho^{\lceil\log_2k\rceil-1},\qquad
   \varrho=\frac{\log3-1}{1-\log(7/3)}=0.6457\ldots .
\]
\end{lemma}

\begin{proof}
For $k=2$ take a single stage, $V_1=\Q^2$, and let $X_1$ take the values
$(0,1)$ and $(1,0)$ with probability $1/3$ each and $(0,0)$ and $(1,1)$ with
probability $1/6$ each. Then the difference $x_2-x_1$ is uniform on
$\{-1,0,1\}$. The only subflags are $W=\Q\one$, with surplus
$\log3-1>0$, and $W=V_1$, with surplus $0$. The flag separates the two rows
at time $1$. Since times do not exceed $1$, $s_2=1$.

Now let $k\ge3$ and let a weak flag separate the rows by time $a$. Partition
the rows according to equality of their restrictions to $V_t$. As $t$
decreases the partition refines, and by time $a$ it is discrete. Turn the
refinements into a rooted binary tree: when a class first contains two rows
with different restrictions to $V_T$, pick a binary vector in $V_T$ that tells
them apart, split the class by its bit, and repeat inside each child as long
as it contains distinct restrictions to $V_T$, all these splits receiving the
time $T$. The tree has $k$ leaves and $k-1$ split vertices $v$ with times
$T_v\ge a$, nonincreasing along paths away from the root.

For a split vertex $v$ let $D_v$ be the linear form
$x_{\rho(v1)}-x_{\rho(v0)}$, where $\rho(u)$ denotes the leftmost leaf below
$u$ and $v0,v1$ are the children of $v$. The form vanishes on constants, it
vanishes on $V_t$ for $t>T_v$, and it is nonzero on $V_t$ for $t\le T_v$.
Let $w$ be a child of $v$ that is itself a split vertex, so that
$T_w\le T_v$. Test \eqref{eq:weak} with
$W_t=V_t\cap\ker D_v\cap\ker D_w$, which is a subflag. For $t>T_v$ it equals
$V_t$ and contributes nothing. For $T_w<t\le T_v$ the form $D_w$ still
vanishes on $V_t$, so the codimension is $1$ and the quotient variable is
$D_v(X_t)\in\{-1,0,1\}$, of entropy at most $\log3$. For $t\le T_w$ the two
forms are independent on $V_t$, so the codimension is $2$, and
$(D_v(X_t),D_w(X_t))$ is a function of three coordinates of $X_t$, namely the
bits at $\rho(v0),\rho(v1)$ and at the leftmost leaf of the other child of
$w$. The two constant bit patterns give the same value $(0,0)$, so the pair
takes at most seven values and has entropy at most $\log7$. Therefore
\[
   0\le\surplus(W)\le(T_v-T_w)(\log3-1)+T_w(\log7-2),
   \qquad\text{that is}\qquad T_w\le\varrho\,T_v .
\]
Note that $\log7<2$, so a class can never split into three at one time.
A binary tree with $k$ leaves has a root-to-leaf path through at least
$m=\lceil\log_2k\rceil$ split vertices $v_1,\ldots,v_m$, and along it
$a\le T_{v_m}\le\varrho^{m-1}T_{v_1}\le\varrho^{m-1}$.
\end{proof}

The two-split computation is the first instance of a pattern that recurs
throughout Sections~2--5: a nested pair of splits is tested against the common kernel
of its differences, and the entropy available to the pair is bounded by the
number of distinct values of a few representative bits.

\subsection{The easy half of the comparison}

\begin{theorem}\label{thm:beta-le-s}
For every $k\ge2$, $\beta_k\le s_k$.
\end{theorem}

The proof rests on an estimate for a single scale, Lemma~\ref{lem:separated}
below, which is also the engine of the upper bounds in Paper~II~\cite{Paper2}. Before
stating it, consider the obvious attempt. Fix $N$ points of sizes between
$1$ and $e^{N}$, roughly one per unit of logarithmic scale. There are
$2^{kN}$ ways to choose $k$ subsets, and for a fixed choice the $k-1$
differences of sums are of size up to $e^{N}$, so the chance that all of them
vanish is about $e^{-(k-1)N}$. This heuristic gives
$2^{kN}e^{-(k-1)N}=\exp((1-k(1-\log2))N)$, which tends to zero for $k\ge4$.
It gives no valid upper bound. The differences can be dependent when the
membership columns span a smaller space, and their effective scales can
differ. Conversely, a large difference created early may be impossible
to repair with the remaining elements. The remedy is to organize
the count by the \emph{record} of a configuration, namely the sequence of
spans of its membership columns, the times at which the spans grow, and the
empirical laws of the columns on each run. The number of configurations with
a given record is governed by entropies, and the probability that the partial
sums close up is governed by ranks, charged from the time a direction opens.
The result is precisely the surplus of an entropy flag, tested with a
subflag.

\begin{lemma}[The separated event at one scale]\label{lem:separated}
Let $N$ be a large integer and cut $[1,e^{N})$ into the bins
$[e^{j},e^{j+1})$, $0\le j<N$. Let the number $m_j$ of points in bin $j$ be
independent Poisson variables whose prefix means satisfy
$\sum_{j<t}\E m_j=t+O(1)$ for all $t\le N$. Given the counts, let the points
$y$ be independent, each in its prescribed bin, listed in an order that does
not depend on their values, and suppose that for a point in bin $j$
\begin{equation}\label{eq:bin-density}
     \sup_x\PP\big(y\in[x,x+1]\big)\le Ce^{-j} .
\end{equation}
Fix $k\ge2$, $a\in(s_k,1)$ and $\delta>0$. Consider the event that there are
$k$ subsets of the points whose sums all lie in one interval of length
$2e^{\delta N}$ and whose restrictions to the bins $j\ge\lceil aN\rceil$ are
pairwise distinct. If $\delta$ is small enough in terms of $k$ and $a$, there
is $c>0$ such that this event has probability $O(e^{-cN})$, uniformly under
the stated hypotheses.
\end{lemma}

\begin{proof}
The proof has five steps. We fix $k$ and $a$, and we choose the auxiliary
parameters in the order $m$, then $\xi$, then $N$ large.

\medskip\noindent
\emph{Step 1: levels.}
Fix an integer $m$ with $1/m<a$ and put $u_i=1-(i-1)/m$ for
$1\le i\le m+1$, so that $u_1=1$ and $u_{m+1}=0$. Level $i$ consists of the
bins $j$ with $u_{i+1}\le j/N<u_i$; the levels are numbered from the largest
points down. Take $\delta=1/m$. The total count in a level is Poisson with
mean $N/m+O(1)$, so for fixed $\xi>0$ all level counts lie within $\xi N$ of
$N/m$ except with probability $O_{m,\xi}(e^{-c_{m,\xi}N})$. We work
conditionally on counts with this property, with $\xi<1/(2m)$.

\medskip\noindent
\emph{Step 2: columns, spans and records.}
Use the coordinates $x_i-x_1$, $2\le i\le k$, to identify
$E=\Q^k/\Q\one$ with $\Q^{k-1}$, and let $\calD\subseteq E$ be the image of
the binary cube. A configuration of $k$ subsets assigns to each point $y$ its
membership column $v\in\calD$. Let $U_i$ be the span of all columns of
points in levels $1$ through $i$. On the event, for each $i$ the partial sum
$\sum vy$ over the levels up to $i$ has norm $O_k(Ne^{u_{i+1}N}+e^{\delta N})$:
the full sum has norm $O_k(e^{\delta N})$ because all $k$ sums lie in one
short interval, and the points not yet included number $O(N)$ and are
smaller than $e^{u_{i+1}N}$.

The rows are distinguished by the columns in the bins $j\ge\lceil aN\rceil$.
These bins lie in the levels $i$ with $u_i>a$, so the span $U_i$ through the
last such level separates the rows, at a level whose upper time exceeds $a$.

Merge consecutive levels with the same span into runs, discarding an initial
run on which the span is zero. Call the resulting spaces $V_1<\cdots<V_r$,
let $t_l$ be the upper time $u_i$ of the first level of run $l$, put
$t_{r+1}=0$, and let $\mu_l$ be the empirical law of the columns of the points
in run $l$. The triple $(V_l,t_l,\mu_l)_l$ is the \emph{record} of the
configuration. There are at most $N^{O_{m,k}(1)}$ records: finitely many
choices of spaces and times, and empirical laws with denominators at most
$O(N)$. By the previous paragraph a record arising from the event separates
the rows by a time exceeding $a$.

For a record, consider the quantity
\begin{equation}\label{eq:test-surplus}
   \sum_l(t_l-t_{l+1})\big[H(\mu_l\bmod W_l)-\dim(V_l/W_l)\big]
\end{equation}
over nested test spaces $W_l\le V_l$. It depends on $(W_l)$ only through the
dimensions of the quotients and the partitions of the finite sets
$\calD\cap V_l$ into fibres of $V_l\to V_l/W_l$. These data take finitely many
values, so a fixed finite list of nested rational test families realizes every
possible value of \eqref{eq:test-surplus}. For each record choose a test
$(W_l)$ from this list that minimizes \eqref{eq:test-surplus}.

\medskip\noindent
\emph{Step 3: counting projected words.}
Fix a record and its test. Put $Q_i=W_l$ for the levels $i$ in run $l$, and
$Q_i=0$ on the initial run. The \emph{projected word} of a configuration is
the sequence of its columns reduced modulo $Q_i$, in the fixed order of the
points. On run $l$ the letters range over the finite set
$(\calD\cap V_l)/W_l$, their number is $(t_l-t_{l+1})N+O(m\xi N)$, and their
empirical law is the image of $\mu_l$. The number of sequences of length $n$
with a prescribed empirical law $\nu$ on a finite alphabet is at most
$e^{nH(\nu)}$, so the number of projected words with the given record is at
most
\begin{equation}\label{eq:word-count}
   \exp\Big\{N\sum_l(t_l-t_{l+1})H(\mu_l\bmod W_l)+O_k(m\xi N)\Big\} .
\end{equation}

\medskip\noindent
\emph{Step 4: the probability of one projected word.}
Fix a projected word. Let $F_i=U_i/Q_i$, of dimension $d_i$, with $F_0=0$,
and let $P_i\colon F_{i-1}\to F_i$ be induced by the inclusions, of rank
$r_i$. The partial sums of $vy$ reduced modulo $Q_i$ are determined by the
projected word together with the values $y$: no information about the columns
beyond the word enters. We bound the probability that all these reduced
partial sums lie in the balls required by Step~2.

To have densities to work with, add to each point an independent uniform
error in $[0,1]$. This moves every partial sum by $O_k(N)$, so after enlarging
the balls of Step~2 by $O_k(N)$ every configuration counted by the event is
still counted; and by \eqref{eq:bin-density} a perturbed point in level $i$
has a density bounded by $O_C(e^{-u_{i+1}N})$, since its bin index is at least
$u_{i+1}N$. We now bound the probability that the perturbed reduced partial
sums lie in the enlarged balls, of radius $O_k(Ne^{(u_{i+1}+\delta)N})$ in
$F_i$.

Proceed level by level. Let $A_i$ bound the density of the reduced partial
sum in $F_i$ after level $i$, where after each level we restrict the measure
to the required ball without renormalizing; set $A_0=1$, meaning total mass
one in dimension zero. The partial sum in $F_i$ is $P_i$ applied to the
partial sum in $F_{i-1}$, plus the contributions of the new points. The first
term has density at most
$A_{i-1}\cdot O_k\big((Ne^{(u_i+\delta)N})^{d_{i-1}-r_i}\big)$ on the image of
$P_i$, since projecting integrates over a kernel of dimension $d_{i-1}-r_i$
inside a ball of radius $O_k(Ne^{(u_i+\delta)N})$. Among the new projected
columns choose $d_i-r_i$ that form a basis of $F_i$ modulo this image; such a
choice exists because the word comes from the stated sequence of spans.
Conditioning on all the other new points, the sum along the chosen columns
has density $O_C(e^{-u_{i+1}N(d_i-r_i)})$ in the complementary directions,
by independence and the one-point density bound. The volume constants that
enter range over a finite set. Altogether
\[
   A_i\ll_{k,m,C}A_{i-1}\,\big(Ne^{(u_i+\delta)N}\big)^{d_{i-1}-r_i}
                e^{-u_{i+1}N(d_i-r_i)} .
\]
The image of $P_i$ is $(U_{i-1}+Q_i)/Q_i$, so
\[
    d_i-r_i=\dim U_i-\dim(U_{i-1}+Q_i)\le\dim U_i-\dim U_{i-1} ,
\]
and summing over $i$ gives $\sum_i(d_i-r_i)\le k-1$; since
$\sum_i(d_{i-1}-r_i)+d_m=\sum_i(d_i-r_i)$ as well, the exponents of $N$ and
of $e^{\delta N}$ in the product of the recursion are at most $k-1$. The
probability that the final reduced sum lies in the final ball, of radius
$O_k(Ne^{\delta N})$ in $F_m$, is at most $A_m$ times its volume. Taking
logarithms,
\begin{align*}
   \log\PP(\text{one word})
   &\le -N\sum_i\big[u_{i+1}(d_i-r_i)-u_i(d_{i-1}-r_i)\big]
        +\delta(k-1)N\\
   &\qquad+O_{k,m,C}(\log N)\\
   &= -N\sum_i u_i(d_i-d_{i-1})+\frac Nm\sum_i(d_i-r_i)+\frac{(k-1)N}{m}+O(\log N)\\
   &\le -N\sum_l(t_l-t_{l+1})\dim(V_l/W_l)+\frac{2(k-1)N}{m}+O_{k,m,C}(\log N) .
\end{align*}
In the second line we used $u_{i+1}-u_i=-1/m$; in the third, Abel summation
and the fact that $d_i=\dim(V_l/W_l)$ is constant on each run.

\medskip\noindent
\emph{Step 5: the gap.}
Multiply \eqref{eq:word-count} by the bound of Step~4 and sum over the
$N^{O(1)}$ records. The exponent is $N$ times the minimal test surplus
\eqref{eq:test-surplus} of the record, plus $O_k(m\xi N)+O(kN/m)+O(\log N)$.
It remains to show that for records that separate the rows by a time
exceeding $a$, the minimal test surplus is at most $-\eps_k(a)<0$, uniformly
in $m$ and $N$; then choosing $m$ large and $\xi$ small absorbs the error
terms into half of this gap, and the lemma follows with $c=\eps_k(a)/4$.

Suppose not. Then there are such records with minimal test surplus tending to
zero. Pass to a subsequence along which the spaces are fixed, the times
converge and the laws converge. The limiting data satisfy
\eqref{eq:test-surplus}$\ge0$ for every test, since the minimum is over a
fixed finite list. Some stages may have collapsed to zero length; delete them,
and extend any test through a deleted stage by the test space of the
preceding stage, which does not change the value of \eqref{eq:test-surplus}.
Separation by a time at least $a$ persists: if the separating stage collapsed,
the next stage of positive length at the same time has a larger space and
still separates. A terminal collapsed stage cannot be the only separating
one, because the separation time exceeds $a>0$. The result is an entropy flag
satisfying \eqref{eq:weak} and separating the rows by time at least $a$, which
contradicts $a>s_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:beta-le-s}]
Let $s_k<a<c<1$; we show that $c$ is not good for $k$, which gives
$\beta_k\le c$ and then $\beta_k\le s_k$. Realize $\calA$ as the set of
occupied sites of a Poisson point process on the integers $j\ge2$ with
intensity $\log(j/(j-1))$ at $j$: the site is occupied with probability
$1-e^{-\log(j/(j-1))}=1/j$, independently over $j$. Put
$N=\lfloor\log D\rfloor+1$. The counts in the bins $[e^{j},e^{j+1})$ are
independent Poisson variables whose means telescope to $1+O(e^{-j})$, so the
prefix means are $t+O(1)$. Given the counts, the labels in bin $j$ are
independent draws with individual masses $O(e^{-j})$, so
\eqref{eq:bin-density} holds. Suppose $E_k(c,D)$ occurs. Choose one copy of
each occupied integer. The $k$ distinct subsets of $\calA\cap(D^{c},D]$ with a
common sum become $k$ subsets of the points with sums of diameter zero, lying
entirely in bins $j\ge\lceil aN\rceil$ once $N$ is large, since $c>a$; being
distinct, they have distinct restrictions to those bins. By
Lemma~\ref{lem:separated} this has probability $O(e^{-\rho N})=O(D^{-\rho})$ for
some $\rho>0$, which does not tend to one.
\end{proof}

The argument used no Fourier analysis on the integer labels. The lemma was
stated for Poisson counts with arbitrary prefix means $t+O(1)$ and arbitrary
conditional laws satisfying \eqref{eq:bin-density} because this is the form
needed in Paper~II~\cite{Paper2}, where the points are the logarithms of prime factors, of
cycle lengths, or of degrees, and the uniformity in the field size comes from
the uniformity of \eqref{eq:bin-density}.

\begin{corollary}\label{cor:beta-lt-1}
$0<\beta_k<1$ for every $k\ge2$, and $0<\zeta<\infty$.
\end{corollary}

\begin{proof}
For $k\ge3$, Theorem~\ref{thm:beta-le-s} and Lemma~\ref{lem:elementary} give
$\beta_k\le s_k\le\varrho<1$. For $k=2$, the product rule gives
$\beta_2^{\,m}\le\beta_{2^m}\le s_{2^m}\le\varrho^{m-1}$ for every $m$, so
$\beta_2\le\varrho$. Positivity: Section~\ref{sec:bridge} proves
$\beta_2\ge1-1/\log3$, and then $\beta_k\ge\beta_{2^m}\ge\beta_2^{\,m}>0$
for $k\le2^m$. For $\zeta$, the term $k=2$ in \eqref{eq:zeta} is positive,
and for $k\ge4$ the bound on $s_k$ gives
$\log k/\log(1/\beta_k)\le\log k/((\lceil\log_2k\rceil-1)\log(1/\varrho))\le
2\log2/\log(1/\varrho)$.
\end{proof}

In fact $\beta_2=1-1/\log3=0.0897\ldots$, a value going back to Maier and
Tenenbaum; see \cite{FGK}. We only use the lower bound.

\subsection{The restriction rule and the exponent}

The product rule gives many equal sums from few. The next lemma goes the other
way for the separation thresholds: a flag that separates many rows contains
flags separating fewer rows at a later time.

\begin{lemma}[Monotonicity and the restriction rule]\label{lem:restriction}
$s_k$ is nonincreasing in $k$, and for $j,k\ge2$
\[
     s_{(j-1)(k-1)+1}\le s_j\,s_k .
\]
\end{lemma}

\begin{proof}
Projection to a subset $R$ of the rows preserves the weak entropy condition.
Indeed, let $\pi\colon\Q^k\to\Q^R$ restrict coordinates, and let $V'_t=\pi V_t$,
$X'_t=\pi X_t$. For a subflag $W'$ of the projected flag put
$W_t=V_t\cap\pi^{-1}W'_t$. Then $W$ is a subflag of the original flag,
$\pi$ induces an isomorphism $V_t/W_t\to V'_t/W'_t$ carrying $X_t\bmod W_t$ to
$X'_t\bmod W'_t$, and so $\surplus'(W')=\surplus(W)\ge0$. Two rows in $R$ are
distinguished by $V_t$ if and only if they are distinguished by $V'_t$.
Hence a flag that separates $k$ rows by time $a$ projects to a flag that
separates any $k'\le k$ of them by time $a$, and $s_{k'}\ge s_k$.

Now let $K=(j-1)(k-1)+1$ and let a weak flag on $K$ rows separate them by
time $a$. Fix $x\in(s_j,1]$. At time $x$ the restrictions of the $K$
coordinate functionals to $V_x$ fall into at most $j-1$ classes: otherwise
choosing one row from each of $j$ classes and projecting would give a weak
flag separating $j$ rows by time $x>s_j$. By the pigeonhole principle some
class contains at least $k$ rows. Project to $k$ of them. For $t>x$ these
rows agree on $V_t$, so the projected space is the constant line there,
every test space equals it, and these times contribute nothing to any
surplus. Discard them and divide all remaining times by $x$. The result is a
weak flag on $k$ rows that separates them by time $a/x$, so $a\le xs_k$.
If $s_j<1$ let $x\downarrow s_j$; if $s_j=1$ the claim is the monotonicity
already proved.
\end{proof}

\begin{proposition}[The exponent as a limit]\label{prop:limit}
The limit $\lim_{k\to\infty}\log k/\log(1/\beta_k)$ exists and equals
$\zeta$. For every $k\ge2$,
\[
   \beta_k\le k^{-1/\zeta},\qquad (k-1)^{-1/\zeta}\le s_k .
\]
\end{proposition}

\begin{proof}
Fix $k\ge2$ and let $l\to\infty$. Choose $m$ with $k^{m}\le l<k^{m+1}$. By
monotonicity and the product rule,
$\beta_l\ge\beta_{k^{m+1}}\ge\beta_k^{\,m+1}$, so
\[
   \frac{\log l}{\log(1/\beta_l)}\ge\frac{m\log k}{(m+1)\log(1/\beta_k)}
   \longrightarrow\frac{\log k}{\log(1/\beta_k)} .
\]
Hence $\liminf_l\log l/\log(1/\beta_l)\ge\log k/\log(1/\beta_k)$ for every
$k$, so the $\liminf$ is at least the supremum $\zeta$, while the $\limsup$ is
trivially at most $\zeta$. The first bound of the display is the definition
of $\zeta$ as a supremum. For the second, iterate the restriction rule with
$j=k$: $s_{(k-1)^m+1}\le s_k^{\,m}$, and so, by Theorem~\ref{thm:beta-le-s},
$\beta_{(k-1)^m+1}\le s_k^{\,m}$. If $s_k=1$ there is nothing to prove.
Otherwise, along $l=(k-1)^m+1$,
\[
   \zeta=\lim_m\frac{\log l}{\log(1/\beta_l)}
        \ge\lim_m\frac{m\log(k-1)}{m\log(1/s_k)}
        =\frac{\log(k-1)}{\log(1/s_k)},
\]
which is $s_k\ge(k-1)^{-1/\zeta}$.
\end{proof}

Combined with the comparison $s_k\le100\beta_k$ of Section~\ref{sec:bridge}
(the form verified in Lean) and its analytic improvement $s_k\le41\beta_k$ in
Corollary~\ref{cor:fortyone} (which gives the first display of
Theorem~\ref{thm:A}), the proposition gives the two-sided bounds
\[
  \tfrac1{41}(k-1)^{-1/\zeta}\le\beta_k\le k^{-1/\zeta},\qquad
  (k-1)^{-1/\zeta}\le s_k\le41\,k^{-1/\zeta}
\]
(and with $100$ in place of $41$ directly from Section~\ref{sec:bridge}).
Two features of these bounds are used later. The ratio of the outer bounds is
a fixed constant, independent of $k$, which is what allows the transfer
arguments of Paper~II~\cite{Paper2} to work with a multiplicity $k$ that grows with $T$
while keeping constants uniform. And the bounds are two-sided in $k$ at a fixed
exponent: a lower bound for $\beta_k$ at one value of $k$ already gives a
lower bound for $\zeta$, an upper bound for $s_k$ at one $k$ gives an upper
bound for $\zeta$, and matching two-sided bounds as $k$ grows make $\zeta$
computable (Theorem~\ref{thm:effective}).

\subsection{What remains}

The section has reduced the upper half of every statement about $\beta_k$ to
a statement about $s_k$, and has shown how to pass between multiplicities.
The missing piece is the reverse comparison $s_k\le100\beta_k$. Its
difficulty is visible in the definitions. A weak flag that separates the rows
at time $a$ may have linearly dependent rows, so that the number of genuine
binary splits is smaller than the rank it pays for; and it may continue to
enlarge its spaces below $a$, using the small elements to pay for the early
choices. To produce equal sums one needs instead a flag with a positive
endpoint, made of genuine splits of a partition, with a strictly positive
surplus on every proper subflag. The next section constructs such a flag from
an arbitrary weak one, losing only a constant factor in the time scale, by
attaching a price to every split and delaying the cheap splits so that the
expensive ones can be paid.
\section{Comparing separation and positive endpoints}
\label{sec:bridge}

Section~\ref{sec:equal-sums} left one inequality open. A weak flag that
separates the rows at time $a$ witnesses $s_k\ge a$; we need to produce from
it $k$ equal subset sums in $\calA\cap(D^{b},D]$ with $b$ comparable to $a$.
This section proves the following.

\begin{theorem}\label{thm:bridge}
If an entropy flag satisfying \eqref{eq:weak} separates $k\ge2$ rows by time
$a>0$, then $\beta_k\ge a/100$. In particular $s_k\le100\,\beta_k$.
\end{theorem}

The Lean~4 formalization establishes this comparison with factor $100$; Corollary~\ref{cor:fortyone} of Section~\ref{sec:exact-programs} improves the factor to $41$, giving the first display of Theorem~\ref{thm:A} together with
Theorem~\ref{thm:beta-le-s} and Proposition~\ref{prop:limit}, and
Section~\ref{sec:sharp} determines the sharp constant $\sharpconst$. With
Lemma~\ref{lem:separated} it is what Paper~II~\cite{Paper2} uses: all later transfers quote
only a constant-factor comparison such as $\beta_k\le s_k\le100\beta_k$, never
the constructions of this section.

\subsection{Why a weak flag is not enough, and the plan}

Two things can go wrong when one tries to read equal sums off a weak flag
directly. First, the rows may be linearly dependent on the flag's spaces, so
the number of genuine binary distinctions among the rows can be smaller than
the rank the flag pays for; a flag may ``separate'' rows in a way that no
family of actual subsets realizes. Second, the flag may keep enlarging its
spaces below the separation time, and so pay for choices made among the large
elements with the entropy of small ones; but a configuration of equal sums in
$(D^{b},D]$ has no elements below $D^{b}$ to pay with. What produces equal
sums is a \emph{strict} flag with a \emph{positive endpoint}, built from
genuine splits of a partition of the rows, with a strictly positive surplus on
every proper subflag. Section~\ref{sec:realization} proves that such a flag
yields equal sums, by a second-moment argument on whole logarithmic cells
followed by a correction with fresh integers.

The rest of the section converts an arbitrary weak flag into a strict partition
flag with endpoint $a/100$. The conversion works with a single functional on
trees, the \emph{pressure}, which assigns a price to each split and measures
how much weighted entropy the splits can carry. Section~\ref{sec:pressure}
defines it and proves that for a partition flag the time-integrated pressure
dominates the priced activation times, an inequality that is a restatement of
\eqref{eq:weak}. Section~\ref{sec:erase} describes the optimal law of the
differences and what erasing a split does to it. Section~\ref{sec:cone}
proves the same pressure inequality for an \emph{arbitrary} weak flag, at the
cost of restricting the prices to a cone; this is the technical heart, where
the linear dependencies are paid for by relative entropy.
Section~\ref{sec:margin} shows that delaying the bottom splits of the tree by
$a/2$ creates a positive margin in the inequality, and
Section~\ref{sec:delays} spends that margin: a barrier minimization over
prices gives multipliers, and delaying each split by the amount its
multiplier allows makes every prefix test strictly positive.
Section~\ref{sec:ties} handles the subflags that do not respect the price
order, by a reflection argument, and completes the proof.
Section~\ref{sec:exact} shows that, once the endpoint is positive, nothing
is lost: $\beta_k$ is exactly the supremum of the endpoints of strict
partition flags.

\subsection{From strict partition flags to equal sums}
\label{sec:realization}

Let $K\ge2$ and let $\Q\one=V_0<V_1<\cdots<V_m=\Q^K$ be a flag of
spaces obtained by successive refinements of a rooted binary tree on $K$
leaves: $V_j$ consists of the vectors constant on each block of the partition
of the leaves current after the $j$th stage, and several splits may happen at
one stage. Assign to $V_j$, $1\le j\le m$, the stage $(c_{j+1},c_j]$ and a
random vector $X_j$ supported on $V_j\cap\{0,1\}^K$, where
\[
       1>c_1>c_2>\cdots>c_{m+1}=b>0 .
\]
For a subflag $\Q\one=W_0\le W_1\le\cdots\le W_m$ with $W_j\le V_j$ put
$\delta_j=\dim V_j-\dim W_j$. The \emph{strict criterion} is
\begin{equation}\label{eq:strict}
   \sum_{j=1}^m(c_j-c_{j+1})\big(H(X_j\bmod W_j)-\delta_j\big)>b\,\delta_m
   \qquad\text{whenever some }\delta_j>0 .
\end{equation}
Since $\sum_jc_j(\delta_j-\delta_{j-1})=\sum_j(c_j-c_{j+1})\delta_j+b\delta_m$,
this is precisely the strict entropy condition of \cite[Definition~3.6]{FGK},
and the right side is the terminal charge of Section~\ref{sec:equal-sums}:
the rank still open at the endpoint is paid at the rate $b$. We call such
data a \emph{strict partition flag with endpoint $b$}, and we say it is
\emph{full} since $V_m=\Q^K$: by the end all rows are separated.

\begin{lemma}[Realization]\label{lem:realization}
Under \eqref{eq:strict}, with probability $1-o(1)$ as $D\to\infty$ the random
set $\calA$ contains $K$ distinct subsets of $(D^{b},D]$ with equal sums.
The same holds if the inclusion probabilities $1/j$ are replaced by $r_0/j$
for a fixed $r_0<1$ sufficiently close to one.
\end{lemma}

The proof occupies the rest of this subsection. The idea is to choose, for
each element of $\calA$ at a stage, a random membership pattern with the law
of that stage, and to look at the vector of differences of the resulting $K$
sums. The strict criterion makes this vector spread out over at least
$M=\prod_iD^{s_i}$ values, where $s_i$ is the time at which the $i$th
coordinate was introduced, in the sense of a fractional moment. A vector in
the support can then be cancelled exactly by a bounded number of fresh
integers whose pattern is the indicator of a subtree. Two points of care make
the argument independent of conventions: only whole logarithmic cells are
used, and a small shift $\tau$ of all stage boundaries leaves room for the
fresh integers.

\paragraph{Coordinates.}
Use right-minus-left differences of the leftmost representatives of the two
children of each split, ordering the splits by appearance with ancestors
first. The indicators of the right subtrees map to the unit vectors, so these
$K-1$ coordinates identify $\Q^K/\Q\one$ with $\Q^{K-1}$. Let $j(i)$ be the
stage introducing coordinate $i$ and $s_i=c_{j(i)}$. Let $F^{(j)}$ be the
span of the coordinates introduced through stage $j$, and let $\mu_j$ be the
law of the vector of differences of $X_j$, padded by zeros to a vector in
$\Z^{K-1}$. For a subspace $U$ write $H_{\mu_j}(U)=H(X\bmod U)$ with
$X\sim\mu_j$. Put $w_j=c_j-c_{j+1}$.

For a nested sequence $U_j\le F^{(j)}$ put $\delta_j=\dim F^{(j)}-\dim U_j$.
The dimensions and the partitions that such sequences induce on the finite
alphabets of the $\mu_j$ form a finite set, and $H_{\mu_j}(U_j)$ depends on
$U_j$ only through them. Hence \eqref{eq:strict} gives fixed
$\eps,\tau_0>0$ with $\tau_0<\min_jw_j$ such that
\begin{equation}\label{eq:strict-uniform}
   \sum_j(w_j-\tau)H_{\mu_j}(U_j)
   \ \ge\ (1+2\eps)\Big(\sum_jw_j\delta_j+b\delta_m\Big)
   \qquad(0\le\tau\le\tau_0)
\end{equation}
for every nested sequence; both sides vanish for the full sequence
$U_j=F^{(j)}$. We say that a coordinate is \emph{present} in a subspace if it
is the last nonzero coordinate of some vector of the subspace. By elimination
the number of present coordinates is the dimension, and presence persists
under enlargement. Put $S_i=s_i-\tau$.

\paragraph{Whole cells.}
Let $J_l=(e^{l-1},e^{l}]$, $l\in\Z$, and use only the cells contained
entirely in one of the ranges $(D^{c_{j+1}},D^{c_j-\tau}]$; write $u_l=l/\log D$
for the scale of a cell and $\nu(l)$ for its stage. Let $A_\tau$ be the
restriction of $\calA$ to these cells. For each $a\in A_\tau$ in a cell of
stage $j$ draw a mark $X_a\sim\mu_j$, independently over $a$. Given
$A_\tau$, let $r$ be the probability mass function on $\Z^{K-1}$ of
\[
    Z=\sum_{a\in A_\tau}aX_a ,
\]
the vector of differences of the $K$ sums determined by the marks. Put
\[
   Y_i=D^{S_i},\qquad M=\prod_{i=1}^{K-1}Y_i,\qquad
   G=\{|A_\tau|\le(\log D)^2\} .
\]
By the first moment $\PP(G)=1-o(1)$. We claim that for some fixed
$0<\alpha<1$, uniformly in $\tau\in[0,\tau_0]$,
\begin{equation}\label{eq:moment}
   \E\Big[\1_G\sum_xr(x)^{1+\alpha}\Big]\ll M^{-\alpha} .
\end{equation}
The sum $\sum_xr(x)^{1+\alpha}$ is small when $r$ is spread out: by H\"older's
inequality, $1=\sum_{x\in\operatorname{supp}r}r(x)\le
|\operatorname{supp}r|^{\alpha/(1+\alpha)}(\sum_xr(x)^{1+\alpha})^{1/(1+\alpha)}$,
so \eqref{eq:moment} says that the support of $r$ typically has at least
$cM$ points.

\paragraph{Proof of \eqref{eq:moment}.}
Condition on the cell counts $n_l=|A_\tau\cap J_l|$ and order the selected
integers in each cell by an independent uniform permutation. Given the
counts, the resulting ordered lists have probabilities proportional to
$\prod_a(a-1)^{-1}$ over lists of distinct entries in their cells, because
$\PP(a\in\calA)/\PP(a\notin\calA)=1/(a-1)$. Sample two independent arrays
$X,X'$ of marks indexed by the positions $p$ of the lists, and write $a_p$
for the integer at position $p$. Then
\[
   \sum_xr(x)^{1+\alpha}=\E_X\big[r(\textstyle\sum_pa_pX_p)^{\alpha}\big]
   =\E_X\Big[\PP_{X'}\Big(\sum_pa_p(X'_p-X_p)=0\Big)^{\alpha}\Big] .
\]
For fixed arrays, process the cells from large to small and record the span
over $\Q$ of the differences $X'_p-X_p$ seen so far. Let $U_l$ be the span
just before cell $l$ and $d_l$ its dimension increase in cell $l$; call the
cells with $d_l>0$ \emph{jump cells}, and in each of them choose, using the
arrays alone, $d_l$ positions whose differences extend a basis. The sequence
of spans is the \emph{history} $\calU$ of the pair of arrays, and
$\sum_ld_l\le K-1$.

On $G$, and conditionally on all the other integers of the lists, the equation
$\sum_pa_p(X'_p-X_p)=0$ determines the integers at the chosen positions
uniquely if it has a solution, since their difference vectors are linearly
independent. A cell at scale $u_l$ contains $\gg e^{l}$ integers and, on
$G$, at most $(\log D)^2$ of them are excluded; the ordered choices of the
distinguished positions in cell $l$ number $\gg(e^{l})^{d_l}$ and their
conditional weights are comparable, as all entries of a cell lie within a
factor $e$. Hence, for fixed arrays with history $\calU$, the conditional
probability of the equation is
\begin{equation}\label{eq:hit}
    \ll D^{-\sum_lu_ld_l} .
\end{equation}

Write $p_{\calU}(\mathbf a,X)$ for the probability in $X'$ that the equation
holds and the history is $\calU$. Summing over histories gives
$r(\sum_pa_pX_p)$, so by subadditivity of $y\mapsto y^{\alpha}$ and Jensen's
inequality in the integer lists,
\begin{align*}
  \E_{\mathbf a}\sum_xr(x)^{1+\alpha}
  &\le\sum_{\calU}\E_X\E_{\mathbf a}\,p_{\calU}(\mathbf a,X)^{\alpha}
  \le\sum_{\calU}\E_X\big(\E_{\mathbf a}\,p_{\calU}(\mathbf a,X)\big)^{\alpha}\\
  &\ll\sum_{\calU}D^{-\alpha\sum_lu_ld_l}\,
      \E_X\,\PP_{X'}(\calU\mid X,(n_l))^{\alpha} ,
\end{align*}
using \eqref{eq:hit} and the fact that the history depends only on the arrays
and the counts. In a cell without a jump every difference $X'_p-X_p$ lies in
$U_l$. Dropping all other constraints, the probability of the history is at
most $\prod_{l:d_l=0}\prod_{p\in J_l}\mu_{\nu(l)}(X_p+U_l)$, and averaging
the $\alpha$th power over $X$ gives the bound
\[
   \prod_{l:\,d_l=0}\Phi_{\nu(l),U_l}^{\,n_l},\qquad
   \Phi_{j,U}=\sum_{x:\,\mu_j(x)>0}\mu_j(x)\,\mu_j(x+U)^{\alpha}
            =1-\alpha H_{\mu_j}(U)+O(\alpha^2) ,
\]
where $\mu_j(x+U)$ is the mass of the coset. The error term is uniform since
there are finitely many spans, and it vanishes for $U=F^{(j)}$; note
$U_l\le F^{(\nu(l))}$. The bound no longer involves $G$, so we may average
it over the independent selections of the integers in each cell: with
$\sum_{a\in J_l}1/a=1+O(e^{-l})$,
\begin{equation}\label{eq:history-average}
   \E\prod_{l:\,d_l=0}\Phi_{\nu(l),U_l}^{\,n_l}
   \le\exp\Big(\sum_{l:\,d_l=0}(\Phi_{\nu(l),U_l}-1)\sum_{a\in J_l}\frac1a\Big) .
\end{equation}

Let $t_i$ be the scale $u_l$ at which coordinate $i$ first becomes present,
and $t_i=0$ if it never does. Since a present coordinate stays present,
$\sum_lu_ld_l=\sum_it_i$. Put $L=\sum_i(S_i-t_i)$. We now show that the
exponent in \eqref{eq:history-average} is at most
$-\alpha(1+2\eps)L\log D+O(\alpha^2L\log D+1)$.
Let $U(t)$ be the span contributed by the cells with $u_l>t$, put
$\hat c_j=c_j-\tau$ for $j\le m$ and $\hat c_{m+1}=b$, and on
$I_j^*=(\hat c_{j+1},\hat c_j]$ let $\delta(t)=\dim F^{(j)}-\dim U(t)$, a
nondecreasing function of $t$ there. Apply \eqref{eq:strict-uniform} to
$U_j=U(T_j)$ with $T_j$ drawn independently and uniformly from
$I_j=(c_{j+1},\hat c_j]$, the upper part of $I_j^*$, of length $w_j-\tau$,
and average. Since $|I_j^*|\le w_j$ and $\delta$ is nondecreasing,
$w_j\E\delta(T_j)\ge\int_{I_j^*}\delta(t)\,\dd t$, and
$\E\delta(T_m)\ge K-1-\dim U(b)$. Therefore
\[
   \sum_j\int_{I_j}H_{\mu_j}(U(t))\,\dd t
   \ \ge\ (1+2\eps)\Big(\int_b^{\hat c_1}\delta(t)\,\dd t+b\,(K-1-\dim U(b))\Big)
   =(1+2\eps)\sum_i(S_i-t_i) ,
\]
the last identity counting each coordinate from its introduction to its first
presence, or all the way to zero if it is never present. On the interior of a
whole cell without a jump $U(t)=U_l$, and the cell has length $1/\log D$ in
$t$; omitting the boundary cells and the at most $K-1$ jump cells changes the
integrals by $O(1/\log D)$. This gives the main term. The $O(\alpha^2)$ error
in $\Phi$ only occurs in cells where some introduced coordinate is missing
from $U_l$, and the number of such cells is at most $L\log D+O(1)$, which
gives the error term. Choosing $\alpha$ small in terms of $\eps$, and
multiplying by the factor $D^{-\alpha\sum_it_i}$ from \eqref{eq:hit},
\[
   \E\Big[\1_G\sum_xr(x)^{1+\alpha}\Big]
   \ll\sum_{\calU}D^{-\alpha\sum_it_i-\alpha(1+\eps)L}
   =\sum_{\calU}M^{-\alpha}D^{-\alpha\eps L} .
\]
Finally, for given $(t_i)$ there are boundedly many histories, since every
jump makes a new coordinate present; each $t_i$ is zero or a grid point of
spacing $1/\log D$ below $S_i$; and the sum of $D^{-\alpha\eps(S_i-t_i)}$
over these possibilities is a bounded geometric sum for each $i$. This proves
\eqref{eq:moment}.

\paragraph{Correction on fresh integers.}
Fix $0<\delta<1$. By Markov's inequality applied to \eqref{eq:moment} and
H\"older's inequality, with probability at least $1-\delta/2$ the support of
$r$ has at least $c_\delta M$ points once $D$ is large. Coordinate $i$ of
$Z$ is bounded in absolute value by $\sum_{a\in A_\tau,\,a\le Y_i}a$, whose
expectation is at most $Y_i$; so with probability at least $1-\delta$ the
support has that size and lies in the box $\prod_i[-N_i,N_i]$,
$N_i=C_\delta Y_i$, for a fixed $C_\delta\ge1$. Call this the \emph{good
event}; it is determined by $A_\tau$. Discarding the vectors with some zero
coordinate still leaves $\gg_\delta M$ vectors, as every $Y_i\to\infty$.

Now fix $0\le\tau'<\tau\le\tau_0$. Lowering the shift from $\tau$ to $\tau'$
makes new cells eligible at the top of every stage. For large $D$ the windows
\[
      [(5i-1)N_i,(5i+2)N_i]\qquad(1\le i\le K-1)
\]
lie in the newly eligible cells of the stages $j(i)$, since
$D^{\tau-\tau'}\to\infty$; they are pairwise disjoint, by their spacing at
equal scales and by the separation of the powers $Y_i$ otherwise. For each
retained vector $x$ in the support choose integers
$a_i\in[5iN_i,(5i+1)N_i]$ and put $a'_i=a_i+x_i$: both lie in the $i$th
window, and they are distinct. This produces $\gg_\delta M^2$ different
patterns of unordered pairs, since each pattern arises from at most
$2^{K-1}$ orientations. Conditionally on $A_\tau$, the probability that
exactly the integers of a given pattern occur in the windows is
$\gg_\delta M^{-2}$: the product of their inclusion probabilities has this
order, and the harmonic mass of the windows is bounded. The events for
distinct patterns are disjoint. Hence on the good event the conditional
probability that some pattern occurs is at least a fixed $\rho_\delta>0$,
independent of the gap $\tau-\tau'$ once $D$ is large.

When a pattern occurs, assign to $a_i$ the pattern ``indicator of the right
subtree of split $i$'', whose difference vector is the $i$th unit vector by
the representative convention, and to $a'_i$ its complement, whose difference
vector is minus the unit vector. The contribution of the pair to the vector
of differences is $-x_ie_i$. Summing over $i$ cancels $x$, which was itself
realized by the marks on $A_\tau$. The resulting $K$ subsets have equal sums,
and they are pairwise distinct, because the indicators of the right subtrees
separate every pair of leaves. All integers used lie in $(D^{b},D]$.

\paragraph{Iteration.}
Take $J$ equal steps down from $\tau_0$ to $0$ and let $E_h$ be the event
that no such family has been found after $h$ steps. The $(h+1)$st step uses
only integers outside the cells of the previous shifts, so the conditional
estimate above applies given everything used before:
$\PP(E_{h+1})\le(1-\rho_\delta)\PP(E_h)+\rho_\delta\delta$, hence
$\limsup_D\PP(E_J)\le(1-\rho_\delta)^J+\delta$. Let $J\to\infty$ and then
$\delta\to0$. This proves the lemma for the probabilities $1/j$.

\paragraph{Thinning.}
With inclusion probabilities $r_0/j$, choose $r_0<1$ so close to one that
\eqref{eq:strict} still holds with every entropy multiplied by $r_0$, which
is possible by the finiteness of the tests. In the counting the conditional
list weights involve $(j-r_0)^{-1}$ in place of $(j-1)^{-1}$, the harmonic
sums in \eqref{eq:history-average} are multiplied by $r_0$, as the modified
criterion requires, the expectation in the box bound decreases, and the
bounded number of fresh integers costs at most a constant factor in
$\rho_\delta$. The conclusion is unchanged.
\qed

\subsection{Trees, prices and pressure}
\label{sec:pressure}

Fix a finite full binary tree. Its internal vertices $v$ are the
\emph{splits}; each has an activation time $T_v\in[a,1]$, and the times are
nonincreasing along paths away from the root. At time $t$ the \emph{active}
splits are those with $T_v\ge t$. Making only the active splits gives the
\emph{current tree} at time $t$, whose leaves are blocks of the original
leaves; the partition space $V_t$ is the space of vectors constant on these
blocks, and it grows as $t$ decreases. A \emph{bit assignment} at time $t$
puts a bit on each leaf of the current tree, extended constantly to the
original leaves below it. The representative $\rho(u)$ of a vertex $u$ is its
leftmost leaf, and for an active split $v$ with children $v0,v1$ the
difference
\[
      D_v=x_{\rho(v1)}-x_{\rho(v0)}
\]
is a linear form vanishing on constants. The active differences are
coordinates on $V_t/\Q\one$: they form a basis, and a bit assignment is
determined up to a global complement by their values.

Give each split a \emph{price} $p_v\ge0$, nondecreasing along paths away
from the root. Order the splits by increasing price, ancestors first among
equal prices, and write $D_{>v}$ for the active differences that come after
$v$ in this order. The \emph{pressure} at time $t$ is
\[
   \pressure_t(p)=\max_\mu\sum_{v\ \mathrm{active}}p_v\,H_\mu(D_v\mid D_{>v}),
\]
the maximum over all laws $\mu$ of bit assignments on the current tree of the
\emph{ordered weighted entropy}. Two remarks. The value does not depend on how
ties are resolved, because for a block of equal prices the chain rule turns
the sum over the block into the price times the joint entropy of the block
given the later differences. And for a fixed law, the ordered sum is largest
for the sorted order: interchanging two adjacent differences with prices
$p_i<p_j$ into increasing order changes the sum by $(p_j-p_i)$ times a
conditional mutual information, which is nonnegative. Hence
$\pressure_t(p)$ is also the maximum over all laws and all orders, a maximum
of linear functions of $p$, and in particular convex; this also extends it to
prices in any order.

The pressure is the quantity through which the surplus of a flag will be
read. For partition flags the connection is immediate.

\begin{lemma}[Pressure inequality for partition flags]\label{lem:partition-pressure}
Let a flag satisfying \eqref{eq:weak} be a partition flag of the tree: at
every time $t$, $V_t$ is the partition space of the current tree, and $X_t$ is
supported on $V_t\cap\{0,1\}^k$. Then for all prices nondecreasing along
paths away from the root,
\begin{equation}\label{eq:partition-pressure}
   \int_0^1\pressure_t(p)\,\dd t\ \ge\ \sum_vp_vT_v .
\end{equation}
\end{lemma}

\begin{proof}
Several splits made at the same time are first resolved into a binary tree
with that common time. For a price cut $u>0$ let $K_u$ be the common kernel
in $\Q^k$ of all the differences $D_v$ with $p_v\ge u$, over all splits of
the tree, and put $W_t=V_t\cap K_u$. These spaces grow as $t$ decreases and
contain $\Q\one$, so they form a subflag. An inactive difference vanishes on
$V_t$, so $W_t$ is the common kernel in $V_t$ of the active differences with
price at least $u$; these are independent forms on $V_t$, and the codimension
of $W_t$ is their number. The quotient $X_t\bmod W_t$ is the vector of these
differences, whose entropy is, by the chain rule in the price order, the sum
of $H(D_v\mid D_{>v})$ over the active $v$ with $p_v\ge u$. Condition
\eqref{eq:weak} for this subflag reads
\[
   \int_0^1\sum_{v\ \mathrm{active},\ p_v\ge u}\big[H(D_v\mid D_{>v})-1\big]\,\dd t\ \ge\ 0 .
\]
Integrate over $u\in(0,\infty)$. On the left, $\int_0^\infty\1_{p_v\ge u}\,\dd u=p_v$,
and $\int_0^1\1_{v\ \mathrm{active}}\,\dd t=T_v$. The result is
$\int_0^1\sum_{v\ \mathrm{active}}p_vH(D_v\mid D_{>v})\,\dd t\ge\sum_vp_vT_v$,
and the integrand is at most $\pressure_t(p)$.
\end{proof}

For a general weak flag the argument breaks at one point: the refinement tree
of Lemma~\ref{lem:elementary} still provides differences $D_v$ that are
independent of all their strict descendants on $V_t$, but differences in
disjoint subtrees may be linearly dependent on $V_t$. At a price cut the
codimension of the kernel is then smaller than the number of retained
differences, and the rank the flag pays for is smaller than the number of
splits. Section~\ref{sec:cone} recovers \eqref{eq:partition-pressure} for
prices in a cone, by charging the dependence to relative entropy. The next
two subsections prepare the tools.

\subsection{Decomposing the surplus along a tree}
\label{sec:tree-surplus}

Let a weak flag on $k$ rows separate them by time $a$, and take its refinement
tree with times $T_v$ and difference forms $D_v$ as in the proof of
Lemma~\ref{lem:elementary}. We record the two properties of these forms that
are used: $D_v$ vanishes on $V_t$ for $t>T_v$; and for $t\le T_v$ the form
$D_v$ is linearly independent, on $V_t$, of the collection of all differences
at strict descendants of $v$, because the binary vector used to split $v$
annihilates every descendant difference and gives $D_v$ a nonzero value.
Nothing is assumed about differences in disjoint subtrees.

For a finite collection $A$ of linear forms vanishing on constants, let
$W^A_t=V_t\cap\bigcap_{\ell\in A}\ker\ell$ and $\surplus(A)=\surplus(W^A)$.
For two collections $A,B$ let $C_t=X_t\bmod(W^A_t+W^B_t)$, the \emph{common
quotient}; it is a function of $A(X_t)$ and also of $B(X_t)$. The spaces
$W^A_t+W^B_t$ form a subflag, so $\surplus(W^A+W^B)\ge0$.

\begin{lemma}[Union formula]\label{lem:union}
$\displaystyle
 \surplus(A\cup B)=\surplus(A)+\surplus(B)-\surplus(W^A+W^B)
   -\int_0^1I\big(A(X_t);B(X_t)\mid C_t\big)\,\dd t .$
\end{lemma}

\begin{proof}
Since $W^{A\cup B}=W^A\cap W^B$, the dimension formula for a sum of
subspaces gives
$\dim(V_t/W^{A\cup B}_t)=\dim(V_t/W^A_t)+\dim(V_t/W^B_t)-\dim(V_t/(W^A_t+W^B_t))$.
For the entropies, $X_t\bmod(W^A_t\cap W^B_t)$ carries the same information as
the pair $(A(X_t),B(X_t))$, so its entropy is $H(A)+H(B)-I(A;B)$, and since
$C$ is a function of each of $A$ and $B$, $I(A;B)=H(C)+I(A;B\mid C)$.
Integrate.
\end{proof}

\begin{lemma}[Tree decomposition]\label{lem:tree-decomposition}
Let the prices $p_v>0$ be nondecreasing along paths away from the root. At a
time $t$, for an active split $v$ let $A_v,B_v$ be the collections of active
differences in its two child subtrees, let $A_{v,u},B_{v,u}$ be their
restrictions to prices at least $u$, with common quotient $C_{v,u}$, and put
\[
     J_v(t)=\int_0^\infty I\big(A_{v,u}(X_t);B_{v,u}(X_t)\mid C_{v,u}\big)\,\dd u .
\]
Then
\begin{equation}\label{eq:tree-decomposition}
   \sum_vp_vT_v\ \le\ \int_0^1\sum_{v\ \mathrm{active}}
        \big[p_v\,H(D_v(X_t)\mid A_v(X_t),B_v(X_t))-J_v(t)\big]\,\dd t .
\end{equation}
\end{lemma}

\begin{proof}
For $u>0$ let $U(u)$ be the collection of differences with $p_v\ge u$; by
\eqref{eq:weak}, $\surplus(U(u))\ge0$. Expand $\surplus(U(u))$ from the root
down. At a vertex $v$ whose difference is retained, $D_v\in U(u)$, all
descendant differences are retained too, since prices do not decrease going
down. Adding $D_v$ to the union of the retained child collections raises the
codimension by one exactly while $v$ is active, by the independence
recorded above, and raises the entropy by the conditional entropy of $D_v$
given the child collections; for $t>T_v$ both changes are zero. Because
$u\le p_v$ and prices do not decrease going down, the retained child
collections are then complete, $A_{v,u}=A_v$ and $B_{v,u}=B_v$, so this
contribution is $\int_0^1H(D_v\mid A_v,B_v)\,\dd t-T_v$. At every vertex,
retained or not, Lemma~\ref{lem:union} splits the surplus of the union of the
two retained child collections into the two surpluses minus a nonnegative
subflag surplus minus the integrated conditional mutual information. Discard
the subflag surpluses, which have the favourable sign. Collecting terms,
\[
  0\le\surplus(U(u))\le\sum_{v:\,p_v\ge u}\Big[\int_0^1H(D_v\mid A_v,B_v)\,\dd t-T_v\Big]
       -\sum_v\int_0^1I(A_{v,u};B_{v,u}\mid C_{v,u})\,\dd t .
\]
Integrating over $u\in(0,\infty)$ gives \eqref{eq:tree-decomposition};
the entropy and time terms acquire the factor $p_v$, and the information terms
integrate to $J_v$.
\end{proof}

\subsection{The optimal law and erasures}
\label{sec:erase}

We now describe the maximizing law in the pressure, which is needed in
Section~\ref{sec:cone} as a reference law, and in Section~\ref{sec:delays} to
see what delaying a split does. Throughout, prices are strictly positive and
nondecreasing along paths away from the root, and we work on the current tree
at a fixed time.

\begin{lemma}[Reverse construction]\label{lem:reverse}
The law of the vector of all active differences that maximizes the ordered
weighted entropy is unique. It can be sampled by processing the differences
from the last to the first in the price order, as follows. When $D_v$ is
processed, each child subtree of $v$ is a completed \emph{piece}, which is
\emph{free} if all its differences are zero, so that its bits are equal but
undetermined, and \emph{fixed} otherwise, in which case all its bits are
determined. If both children are fixed, $D_v$ is determined. If exactly one
child is free, its bit is chosen fairly. If both children are free, $D_v=0$
with probability
\[
   q=\frac{e^{A/p_v}}{2+e^{A/p_v}}\in[\tfrac13,\tfrac12],\qquad0\le A\le p_v\log2,
\]
where $A$ is the advantage of continuing with a free merged piece over a fixed
one, and the two signs are equally likely. Consequently the sequence of
statuses can be generated first, and given all statuses the fair choices at
one-free steps and the orientations at two-free steps are independent fair
bits. Moreover, a fixed piece can be complemented as a whole, with all its
differences, without changing the law outside it.
\end{lemma}

\begin{proof}
In the sorted order the ordered weighted entropy equals the smallest active
price times the joint entropy of all differences, plus nonnegative multiples
of the entropies of suffixes. The first term is strictly concave in the law of
the difference vector, so the maximizer is unique. The bits are determined by
the differences up to a global complement, and we complete the law by choosing
the two constant assignments with equal probability when all differences
vanish.

Process the differences in decreasing price. When $D_v$ is reached, every
strict descendant has been processed, since descendants have prices at least
$p_v$ and come later at ties. So each child subtree is a completed piece in
the sense stated: if some difference in it is nonzero, the bits of the whole
piece are determined, since a nonzero difference fixes two bits and the other
differences propagate. For a history of processed values, the maximal
weighted conditional entropy of the remaining differences depends only on the
statuses of the current pieces, not on the bit values inside fixed pieces:
changing the bits of a fixed piece translates all remaining differences by a
constant vector, which preserves every conditional entropy. With one free
child the two choices of its bit lead to histories with the same statuses and
the same continuation value, so the fair choice maximizes. With two free
children, $D_v=0$ merges them into a free piece and $D_v=\pm1$ fixes both;
the continuation values are $V_{\mathrm{free}}$ and $V_{\mathrm{fixed}}$ for
the two outcomes, with $A=V_{\mathrm{free}}-V_{\mathrm{fixed}}\ge0$ because a
free piece can imitate either fixed choice. Maximizing
$p_vH(q,\tfrac{1-q}2,\tfrac{1-q}2)+qA$ gives the stated $q$. For the upper
bound on $A$, condition the free continuation on the bit of the merged piece:
by the chain rule the loss is a sum of prices times conditional mutual
informations with that bit, each price at most $p_v$, and the mutual
informations sum to at most $\log2$. The conditioned continuation is a
feasible fixed continuation. Hence $A\le p_v\log2$ and $q\in[1/3,1/2]$.

The statuses are decided only at two-free steps by whether $D_v$ vanishes, and
the value of a one-free bit never enters a status; this gives the
independence statement. Finally, complementing a fixed piece reverses the
signs of its internal differences and the fair choices made inside it, and
the law is invariant under this, while nothing outside the piece is affected;
two disjoint fixed pieces can be complemented independently.
\end{proof}

We can also \emph{erase} splits. Take a collection of splits closed under
taking descendants, remove them from the current tree, and keep at each new
leaf the bit of its leftmost original leaf. The retained differences are the
same linear forms as before, and the law after erasure is the marginal of the
optimal law on the retained differences. We write $h_v=H(D_v\mid D_{>v})$ for
the conditional entropies after erasure, with $D_{>v}$ the retained later
differences.

\begin{lemma}[Erasures]\label{lem:erase}
After any such erasures, for an active split $v$ that remains:
\begin{align*}
  \tfrac32\log2\le h_v\le\log3 &\qquad\text{if neither child of $v$ is an active split,}\\
  h_v\le\tfrac12(\log2+\log3)   &\qquad\text{if at least one child of $v$ is an active split.}
\end{align*}
If $w$ is an active split with no active child splits and parent $v$, erasing
$w$ increases $h_v$ by at least $\kappa=\log2-\tfrac12\log3=0.1438\ldots$,
and no other remaining $h_i$ decreases.
\end{lemma}

\begin{proof}
Call a child piece of $v$ \emph{projected free} if its retained differences
all vanish; it may have been fixed before the erasures. Condition on the
retained later differences at $v$. These consist of the retained strict
descendants of $v$ and of differences in subtrees disjoint from that of $v$.
We claim: if both children are projected free, their two representative bits
disagree with probability in $[1/2,2/3]$, with equal probabilities for the two
signs; if exactly one child is projected free, its bit is fair.

If both children were originally free, condition on the entire original later
history and apply the two-free rule of Lemma~\ref{lem:reverse}, then average:
the disagreement probability $1-q$ lies in $[1/2,2/3]$ and the signs are
fair. If at least one child was originally fixed, complement its whole
subtree: this preserves the law, keeps its retained differences, which are
zero, and the other child's bits, and flips its representative bit, so the
two representatives agree with probability exactly $1/2$. The orientations are
equally likely by the same complementation, applied to both children when
both were fixed and combined with the independent fair bit of an originally
free child otherwise. For one projected free child, use the same
complementation if it was originally fixed, and the one-free rule if it was
free.

The entropy of $D_v$ given the later differences is therefore between
$\tfrac32\log2$ and $\log3$ when both children are projected free, equals
$\log2$ with one, and vanishes with none. A child subtree carrying a retained
split $w$ is projected free with probability at most $1/2$: on that event both
children of $w$ are projected free, and then $D_w$ vanishes with conditional
probability at most $1/2$ by the claim applied at $w$. The two displayed bounds follow.

For the last assertion let $x,y$ be the probabilities that the pieces at $w$
and at its sibling are projected free just before the erasure, and $z$ the
probability that both are; then $x\le1/2$ and $z\ge(x+y-1)_+$. The old $h_v$
is at most $(x+y)\log2-(2\log2-\log3)z$, because both free give at most
$\log3=2\log2-(2\log2-\log3)$ and one free gives $\log2$. After erasing $w$
its position is a leaf, hence free, and the sibling is free with probability
$y$, so the new $h_v$ is at least $y\cdot\tfrac32\log2+(1-y)\log2$. The
difference is at least
$\log2\,(1-x-y/2)+(2\log2-\log3)(x+y-1)_+$, whose partial derivatives in
$x$ and $y$ are negative on both linear pieces; its minimum over $x\le1/2$,
$y\le1$ is at $(1/2,1)$ and equals $\kappa$. Every other retained conditional
entropy loses a conditioning variable at most, so it cannot decrease.
\end{proof}

\subsection{The pressure inequality for arbitrary weak flags}
\label{sec:cone}

\begin{proposition}\label{prop:cone}
Let a flag satisfying \eqref{eq:weak} separate $k$ rows by time $a$, and take
its refinement tree with times $T_v$. Put $\cone=7/5$. Then for every
strictly positive price vector with
\begin{equation}\label{eq:cone}
     p_w\ \ge\ \cone\,p_v\qquad\text{whenever $w$ is an internal child of $v$,}
\end{equation}
the pressure of the tree satisfies
$\displaystyle\int_0^1\pressure_t(p)\,\dd t\ \ge\ \sum_vp_vT_v$.
\end{proposition}

By Lemma~\ref{lem:tree-decomposition} it suffices to prove, at each fixed
time $t$ and for the law of $X_t$ on the active tree,
\begin{equation}\label{eq:pointwise}
   \sum_{v\ \mathrm{active}}\big[p_vH(D_v\mid A_v,B_v)-J_v\big]\ \le\ \pressure_t(p) .
\end{equation}
We fix $t$ and drop it from the notation; all laws are those of $X_t$, and all
entropies refer to the active differences. The proof is an induction over
the tree. The induction hypothesis is an inequality with a built-in credit,
\eqref{eq:credit} below, which is needed because the parent of two subtrees
cannot be handled by the subtrees' inequalities alone: the parent's own
conditional entropy may be too small when the children are dependent, and
the loss has to be recovered from the relative entropy between the actual
law and a reference law. We therefore first describe the reference laws.

\paragraph{Full subtrees.}
Call the subtree at an active $v$ \emph{full} if its internal differences
are linearly independent as forms on $V_t$. Let $\calL_v$ denote the part
of the left side of \eqref{eq:pointwise} coming from the subtree at $v$. If
the subtree is full, then every common quotient inside it is trivial, so for
each cut $u$ the chain rule turns the terms of \eqref{eq:tree-decomposition}
into the joint entropy of the retained differences of the subtree, and
integrating over $u$ gives
\begin{equation}\label{eq:full}
   \calL_v=\sum_{w\in\mathrm{subtree}(v)}p_wH(D_w\mid D_{>w}),
\end{equation}
the ordered weighted entropy of the actual law of the differences in the
subtree. In particular, if the subtree at the root is full, the left side of
\eqref{eq:pointwise} is the ordered weighted entropy of the actual law, which
is at most $\pressure_t(p)$.

\paragraph{Rewards and reference laws.}
Write $\lam=\log2$. At each split $v$ pay a \emph{reward} $a_v=\lam\,p_{\mathrm{par}(v)}$
for the event that all differences in the subtree at $v$ vanish; at the root
$a_v=0$. Let $x_v$ be the actual probability of this event. Let $P_v$ be the
maximum, over all laws of bit assignments on the subtree at $v$ with all its
active splits made, of the ordered weighted entropy of the subtree plus the
expected reward, let $\nu_v$ be the maximizing law, and let $X_v$ be the
probability of the all-zero vector under $\nu_v$. At a leaf,
$x_v=X_v=1$, $P_v=a_v$ and $\calL_v=0$. Two facts about $\nu_v$:

\begin{enumerate}[label=(F\arabic*)]
\item\label{F1} For any law $\mu$ of the differences in the subtree at a
split $v$, the ordered weighted entropy of $\mu$ plus its expected reward is
at most $P_v-p_v\KL(\mu\Vert\nu_v)$.
\item\label{F2} $X_v\le1/2$ at a split, and every nonzero linear functional
of the differences has all its atoms at most $2/3$ under $\nu_v$.
\end{enumerate}

For \ref{F1}: the objective is $p_v$ times the joint entropy plus
nonnegative multiples of suffix entropies plus a linear reward. Its maximizer
has full support on the feasible difference vectors, since mixing in a
missing feasible outcome gives the joint entropy an infinite positive
directional derivative and the other terms bounded ones. At a full-support
maximizer the tangent plane of the concave objective is constant on the
simplex, and the objective at $\mu$ equals this constant minus $p_v$ times
$\KL(\mu\Vert\nu_v)$ minus nonnegative divergences from the suffix terms; the
linear reward contributes nothing to the difference.

For \ref{F2}: the reverse construction of Lemma~\ref{lem:reverse} applies to
the objective with reward if one adds a final reverse step that reports the
representative bit of the whole subtree, priced at $a_v/\lam=p_{\mathrm{par}(v)}\le p_v$:
its conditional entropy is $\log2$ when the subtree is free and $0$ otherwise,
which adds exactly the reward at the optimum, and the conditioning argument
for the three-letter rule goes through, with a fair final bit when $a_v=0$.
Now express the functional as a nonzero combination of leaf bits; the
differences form a basis modulo constants, so such a combination exists. At
any reverse history each current free piece has a fair representative bit
marginally, by backward induction: an untouched bit survives, a resolved bit
is fair, and a merged free bit inherits fairness. A second backward induction shows that a combination with a nonzero
coefficient on some current free piece has all atoms at most $2/3$. If a
nonzero coefficient sits on a free piece not involved in the next reverse
step, condition on that step; the coefficient survives, the newly fixed bits
become constants, and induction applies. Otherwise all nonzero coefficients
on free pieces sit on the pieces being joined. If only one of them is free, or
only one of two free pieces carries a nonzero coefficient, the value is a
constant plus a nonzero multiple of a marginally fair bit, with two atoms of
mass $1/2$. If two free pieces with coefficients $u,v\ne0$ are joined, then
with probability $(1-q)/2$ each they are fixed in one of the two orientations,
giving the values $u$ and $v$ up to a common constant, and with probability
$q$ they merge into a free piece whose bit is marginally fair, giving the
values $0$ and $u+v$ with probability $q/2$ each; here $q\in[1/3,1/2]$ is
the merge probability. Coincidences among the four values occur only for
$u=v$, an atom of mass $1-q\le2/3$, or $u=-v$, an atom of mass $q\le1/2$.
Initially all leaves are free, with the coefficients of the combination.
The bound $X_v\le1/2$ is the root merge probability.

\paragraph{The independent comparison.}
Put
\[
   \phi(z)=\log(2+e^{z}),\qquad r(z)=\phi'(z)=\frac{e^{z}}{2+e^{z}},\qquad
   \psi(z)=2\lam-\phi(z) .
\]
At a split $v$ write $p=p_v$, $z=a_v/p\in[0,\lam/\cone]$, and use
subscripts $A,B$ for the child subtrees. Then
\begin{equation}\label{eq:ind}
   P_v\ \ge\ P_A+P_B-p\,\psi(z)X_AX_B,\qquad X_v\ \le\ r(z)X_AX_B .
\end{equation}
Indeed, given the child difference vectors, the best contribution of $v$,
namely $p$ times its conditional entropy plus the reward, is $p\phi(z)$ when
both children are free, attained with $D_v=0$ having probability $r(z)$; it
is $p\lam$ with one free child and $0$ with none. Relative to paying each
child its own free reward $\lam p$, the contribution is thus
$\lam p(\1_{A=0}+\1_{B=0})-p\psi(z)\1_{A=B=0}$. Choosing the children
independently with their maximizing laws gives the first inequality. For the
second, any joint child law has ordered weighted entropy within the children
at most the sum for its two marginals, by conditioning; comparing the joint
optimum with the independent choice, and using $\psi(z)>0$, gives
$\nu_v(A=B=0)\le X_AX_B$, and $X_v=r(z)\nu_v(A=B=0)$.

\paragraph{The credit inequality.}
Put $\delta_0=0.028$ and $\sigma_0=0.28$, and
$R_v=P_v-\calL_v-a_vx_v$. If the subtree at $v$ is full, \ref{F1} applied to
its actual law gives, with \eqref{eq:full}, $R_v\ge p_v\KL(\mu_v\Vert\nu_v)\ge0$.
We claim that at every split $v$ with a nonfull subtree,
\begin{equation}\label{eq:credit}
   R_v\ \ge\ p_v\big[\delta_0X_v+\sigma_0(X_v-x_v)_+\big] .
\end{equation}
This proves \eqref{eq:pointwise}: at the root $a_v=0$ and $P_v=\pressure_t(p)$,
and either the root subtree is full, which was treated above, or
\eqref{eq:credit} gives $\calL_{\mathrm{root}}\le P_{\mathrm{root}}$.

We prove \eqref{eq:credit} by induction from the leaves up, testing
$s\in\{0,\sigma_0\}$ separately: it suffices to show
$R_v\ge p(\delta_0+s)X_v-spx_v$ for both values of $s$. Fix $s$ and put
\[
   E=\psi(z-s),\qquad L=\cone\,(1-e^{-E/\cone}) .
\]
Let $C$ be the common quotient of the two complete child collections. For
$u\le\cone p$ both child collections are complete, since all child prices
are at least $\cone p$, so $J_v\ge\cone p\,I(A;B\mid C)$. The conditional
entropy of $D_v$ given the child vectors, with the reward lowered to
$a_v-sp$, is bounded by the same case analysis as in \eqref{eq:ind}, now with
$\phi(z-s)$ in the two-free case:
$pH(D_v\mid A,B)+(a_v-sp)x_v\le\lam p(x_A+x_B)-pE\PP(A=B=0)$. Since
$\calL_v=pH(D_v\mid A,B)-J_v+\calL_A+\calL_B$ and $\lam p=a_A=a_B$, the
first inequality of \eqref{eq:ind} gives
\[
   P_v-\calL_v-(a_v-sp)x_v\ \ge\ R_A+R_B+\cone p\,I(A;B\mid C)
        +pE\,\PP(A=B=0)-p\psi(z)X_AX_B .
\]
With the second inequality of \eqref{eq:ind} it therefore suffices to prove
\begin{equation}\label{eq:goal}
   \frac{R_A+R_B}{p}+\cone\,I(A;B\mid C)+E\,\PP(A=B=0)
   \ \ge\ \big[\psi(z)+(s+\delta_0)r(z)\big]X_AX_B .
\end{equation}

The tool is an elementary tilting inequality. For probability measures $P,M$
on a finite set, an event $U$ and $E>0$,
\begin{equation}\label{eq:gibbs}
   \cone\KL(P\Vert M)+E\,P(U)\ \ge\ -\cone\log\big(1-(L/\cone)M(U)\big)\ \ge\ L\,M(U) .
\end{equation}
Indeed, with $M_E$ proportional to $e^{-(E/\cone)\1_U}M$, whose normalizing
constant is $1-(L/\cone)M(U)$, the left side is
$\cone\KL(P\Vert M_E)$ minus $\cone$ times the logarithm of that constant;
then use $-\log(1-y)\ge y$. There are three cases.

\emph{Both children full.} Since $D_v$ is independent of all descendants and
the subtree at $v$ is not full, the union $A\cup B$ is dependent, so $C$ is
nontrivial and both children have splits. On each child, $C$ is a nonzero
linear image of the child's differences. Let $a_i,b_i$ be the laws of $C$
under $\nu_A,\nu_B$, and $w_i$ its actual law, with $i=0$ the zero value; by
\ref{F2}, $0<a_0,b_0\le2/3$. By the full-subtree bound $R_A\ge p_A\KL(\mu_A\Vert\nu_A)$
with $p_A\ge\cone p$, likewise for $B$, and by the chain rule,
\[
  \frac{R_A+R_B}{p}+\cone I(A;B\mid C)\ \ge\
  \cone\Big[\KL(w\Vert a)+\KL(w\Vert b)
   +\sum_iw_i\,\KL\big(\mu_{AB\mid i}\,\big\Vert\,\nu_{A\mid i}\otimes\nu_{B\mid i}\big)\Big] .
\]
Apply \eqref{eq:gibbs} inside each $i$ to the event $A=B=0$, which forces
$i=0$ and has reference probability
$\nu_{A\mid0}(0)\nu_{B\mid0}(0)=X_AX_B/(a_0b_0)$. This replaces the last sum
plus $E\PP(A=B=0)$ by $-\cone\sum_iw_i\log t_i$ with
$t_0=1-(L/\cone)X_AX_B/(a_0b_0)$ and $t_i=1$ otherwise. Then
\begin{align*}
  \KL(w\Vert a)+\KL(w\Vert b)-\sum_iw_i\log t_i
  &=2\sum_iw_i\log\frac{w_i}{\sqrt{a_ib_it_i}}
  \ \ge\ -2\log\sum_i\sqrt{a_ib_it_i}\\
  &\ge\ \frac{L\,X_AX_B}{\cone\sqrt{a_0b_0}}
  \ \ge\ \frac{3L}{2\cone}X_AX_B ,
\end{align*}
using the Gibbs inequality for the first bound, then
$\sum_i\sqrt{a_ib_i}\le1$ by Cauchy--Schwarz together with
$\sqrt{1-y}\le1-y/2$ and $-\log(1-y)\ge y$, and finally $\sqrt{a_0b_0}\le2/3$.
So the left side of \eqref{eq:goal} is at least $\tfrac32LX_AX_B$.

\emph{One child nonfull, the other a leaf.} Say $A$ is nonfull and $B$ is a
leaf, so $X_B=x_B=1$, $R_B=0$ and $C$ is trivial. By induction
$R_A/p\ge\cone[\delta_0X_A+\sigma_0(X_A-x_A)_+]$, and the remaining terms of
the left side of \eqref{eq:goal} are $E\,x_A$. If $E\le\cone\sigma_0$ this
is at least $(\cone\delta_0+E)X_A=(\cone\delta_0+E)X_AX_B$.

\emph{One child nonfull, the other split.} Say $A$ is nonfull. If $B$ is
full, the chain rule gives
$\KL(\mu_B\Vert\nu_B)+I(A;B\mid C)=\KL(w\Vert b)+\E_A\KL(\mu_{B\mid A}\Vert\nu_{B\mid C})$,
and applying \eqref{eq:gibbs} for the value $A=0$ to the event $B=0$, whose
probability under $\nu_{B\mid C=0}$ is at least $X_B$, gives
$R_B/p+\cone I(A;B\mid C)+E\PP(A=B=0)\ge Lx_AX_B$. If $B$ is nonfull, apply
\eqref{eq:gibbs} at each value of $C$ with $M$ the product of the actual
conditional marginals: the conditional product mass of $A=B=0$ averaged over
$C$ is $x_Ax_B/\PP(C=0)\ge x_Ax_B$, interpreted as zero when $\PP(C=0)=0$, so
$\cone I(A;B\mid C)+E\PP(A=B=0)\ge Lx_Ax_B$; adding the inductive bound
$R_B/p\ge\cone\sigma_0(X_B-x_B)_+\ge L(X_B-x_B)_+$, valid when
$L\le\cone\sigma_0$, again gives at least $Lx_AX_B$. In both subcases add
$R_A/p\ge\cone\delta_0X_A+L(X_A-x_A)_+$ to reach
$\cone\delta_0X_A+LX_AX_B$, which is at least $(2\cone\delta_0+L)X_AX_B$
because $X_B\le1/2$.

\emph{The constants.}
It remains to check, for $0\le z\le\lam/\cone$ and $s\in\{0,\sigma_0\}$,
\begin{equation}\label{eq:constants}
   E\le\cone\sigma_0,\qquad
   \min\big(\tfrac32L,\ \cone\delta_0+E,\ 2\cone\delta_0+L\big)
   \ \ge\ \psi(z)+(s+\delta_0)r(z) .
\end{equation}
Since $z<1/2$, $e^{1/2}<5/3$ and $r(z)\le1/2$, we have
$\psi(z)>\log(12/11)>0.08$ and $E\le\psi(0)+s/3<0.29+0.28/3<0.39<\cone\sigma_0$.
As $-1/4\le\psi''\le0$ and $r=-\psi'$, we have
$E\ge\psi(z)+sr(z)-s^2/8$ and $L\ge E-E^2/(2\cone)$, so the right side of
\eqref{eq:constants} is at most $E+\sigma_0^2/8+\delta_0/2=E+0.0238$. The
second and third terms of the minimum exceed this by at least
$(\cone-1/2)\delta_0-\sigma_0^2/8>0.015$ and
$(2\cone-1/2)\delta_0-\sigma_0^2/8-0.39^2/(2\cone)>0.0002$. For the first,
$\tfrac32L-E\ge\tfrac12E-\tfrac3{4\cone}E^2$ is a concave function of $E$
whose values at $0.08$ and $0.39$ exceed $0.03>0.0238$. All exponentials
here are controlled by their Taylor series through degree four with the
remainder bounded by $x^5/100$ on $[0,1]$. This proves \eqref{eq:constants},
hence \eqref{eq:goal}, the induction, and the proposition. \qed

\subsection{Inserting a split, and a margin from delayed bottom splits}
\label{sec:margin}

Proposition~\ref{prop:cone} gives \eqref{eq:partition-pressure} for the
refinement tree with its original times, but with equality possible. The
realization lemma needs strict inequalities, with room to spare, and a
positive endpoint. The room comes from delaying the \emph{bottom splits},
those whose two children are leaves, by half the separation time. To
quantify it we need to know what one split can add to the pressure.

\begin{lemma}[Insertion]\label{lem:insert}
Add a bottom split $w$ of price $u$ to a current tree, with parent price
$p>0$ and $u>p$, keeping all old prices in the cone \eqref{eq:cone}. The
pressure increases by at most
\[
     u\,\Lambda(u/p),\qquad \Lambda(x)=\log\big(1+2(2/3)^{1/x}\big);
\]
in particular $\Lambda(7/5)<0.916$ and $\Lambda(8/3)<1$. In the maximizing law
of the enlarged tree, the conditional entropy at a bottom split is at least
$\log3-(p\log2/u)^2/8$.
\end{lemma}

\begin{proof}
Consider the reverse decision at $w$, with the more expensive history fixed
and ties resolved in a common order. A zero leaves the old representative
free; either sign fixes it, and the two signs have the same continuation
value by translation. Let $B$ be the advantage of the free continuation over
the fixed one. The best increase in this conditional problem over the old
tree is $u\log(1+2e^{-B/u})$. Until the parent is processed, every
intervening step involves disjoint pieces, and the feasible histories are the
same for either status of the representative. At the parent, if the sibling
is fixed, a free representative gains $p\log2$; if the sibling is free,
fixing our representative allows two letters, both fixing the parent, while
two free representatives allow three letters with continuation at least the
fixed value, a gain of at least $p\log(3/2)$. In both cases the gain is at
most $p\log2$, by conditioning on the single bit, since all prices from the
parent onwards are at most $p$. Optimizing the intervening decisions
preserves these bounds, so $p\log(3/2)\le B\le p\log2$, and maximizing also
over the more expensive history proves the insertion bound. The conditional
entropy at this history is $\phi(x)-x\phi'(x)$ with $x=B/u$ and
$\phi(x)=\log(2+e^{x})$; its derivative is $-x\phi''(x)\ge-x/4$, which gives
the lower bound. For the two numerical values, substitute the degree-six
lower Taylor polynomial for $e^{0.916}$ and for $e$, then compare the seventh
and eighth powers.
\end{proof}

\begin{lemma}[Margin]\label{lem:margin}
Let $k\ge3$, let a weak flag separate the rows by time $a$, and take its
refinement tree. Move the activation of every bottom split $w$ from $T_w$ to
$T'_w=T_w-a/2$, keep all other times, and let $\pressure'_t$ be the pressure
of the delayed tree. Put $b=a/100$. Then for every positive price vector in
the cone \eqref{eq:cone},
\begin{equation}\label{eq:gap}
   G(p):=\int_b^1\pressure'_t(p)\,\dd t-\sum_vp_vT'_v
   \ \ge\ a\Big(\frac{0.039\cdot2}{7}-\frac{\log3}{100}\Big)\sum_vp_v ,
\end{equation}
and the coefficient of $a$ is positive, about $1.6\cdot10^{-4}$.
\end{lemma}

\begin{proof}
Let $q$ be the price vector obtained from $p$ by lowering each bottom price to
$q_w=\cone p_{\mathrm{par}(w)}$; it is still in the cone. Proposition~\ref{prop:cone}
gives $\int_0^1\pressure_t(q)\,\dd t\ge\sum_vq_vT_v$ for the original times.
Consider the quantity ``pressure minus the sum of active prices'' as a
function of time, and follow two changes.

First delay the bottom splits, at the prices $q$, one at a time and optimizing
anew after each. On the interval $(T_w-a/2,T_w]$ of length $a/2$ the split
$w$ ceases to be active: the active price sum drops by $q_w$ and, by
Lemma~\ref{lem:insert} with $u/p=\cone$, the pressure drops by at most
$0.916\,q_w$. So the quantity gains at least $0.084\,q_w$ on that interval.

Next raise each remaining bottom price from $q_w$ to $p_w$, at the new times.
Evaluating the new pressure at the old maximizing law and order shows that
the slope of the quantity in the price of $w$ is at least the conditional
entropy of $D_w$ minus one, which by Lemma~\ref{lem:insert} is at least
$\log3-1-(\log2)^2/(8\cone^2)>0.067$ at the price $q_w$ and at least
$\log3-1-(\log2)^2/(8\cdot(3\cone/2)^2)>0.084$ from $3q_w/2$ on. This gain
applies throughout the active interval of $w$, of length $T'_w\ge a/2$.

Per bottom split the two gains add to at least
\[
   \frac a2\Big(0.084\,q_w+0.067\min(p_w-q_w,q_w/2)+0.084\,(p_w-3q_w/2)_+\Big)
   \ \ge\ 0.039\,a\,p_w ,
\]
as one checks separately for $p_w\le3q_w/2$ and $p_w>3q_w/2$, using
$q_w\le p_w$. Assign each non-bottom split to one bottom split below it
(for instance, its leftmost bottom descendant). The non-bottom splits
assigned to a bottom split $w$ are distinct proper ancestors of $w$, so their
prices sum to at most $p_w(\cone^{-1}+\cone^{-2}+\cdots)=p_w/(\cone-1)$. Hence
$\sum_vp_v\le\frac{\cone}{\cone-1}\sum_{w\text{ bottom}}p_w$, so the bottom
prices sum to at least $(1-1/\cone)\sum_vp_v$.
Finally the pressure never exceeds $\log3\sum_vp_v$, so discarding the times
in $(0,b]$ costs at most $b\log3\sum_vp_v$. Collecting,
$\int_b^1\pressure'_t(p)\,\dd t-\sum_vp_vT'_v\ge
 0.039\,a\,(1-1/\cone)\sum_vp_v-(a/100)\log3\sum_vp_v$, which is \eqref{eq:gap}.
\end{proof}

\begin{remark}\label{rem:beta2}
For $k=2$ no bottom split can be delayed, since the only split is the root;
but Theorem~\ref{thm:bridge} is then immediate from
$\beta_2\ge1-1/\log3>1/12>a/100$, which Lemma~\ref{lem:realization} gives
for the one-split flag of Lemma~\ref{lem:elementary} with the endpoint just
below $1-1/\log3$.
\end{remark}

\subsection{Choosing prices and delaying splits}
\label{sec:delays}

From now on $k\ge3$, the tree is the delayed tree of Lemma~\ref{lem:margin}
with times $T_v\in[b,1]$ (we drop the primes), and $b=a/100$. The margin
\eqref{eq:gap} is a global statement; the realization lemma needs a local
one, namely that each coordinate pays its own rank strictly, from the time it
is activated. We obtain it by choosing the prices to minimize a barrier
function and then delaying each split by the amount its multiplier permits.

\paragraph{The barrier and its multipliers.}
On positive prices in the cone \eqref{eq:cone} minimize
$G(p)-\sum_v\log p_v$. A minimizer exists in the open positive orthant:
$G$ is nonnegative and grows at least linearly by \eqref{eq:gap}, while the
barrier diverges at the boundary. $G$ is a maximum of linear forms in $p$
over a compact set, one global sorted order together with one law for each of
the finitely many stages, so it is convex. At the minimizer the maximizing
laws of the differences are unique on each stage, by
Lemma~\ref{lem:reverse}, and the directional derivatives of $G$ are the
maxima, over the sorted orders that resolve the ties among the prices, of
the derivatives computed with these laws: take maximizing orders and laws
along a sequence of positive steps tending to zero, pass to a convergent
subsequence, and use any tie order at the base point as a lower support. For
a fixed order the derivative of $G$ in $p_v$ is
\[
    g_v=\int_b^{T_v}h_v(t)\,\dd t-T_v ,
\]
with $h_v$ the conditional entropy of $D_v$ given the later active
differences in that order. Optimality then says that the convex hull of these
gradients, shifted by $-(1/p_v)_v$, meets the cone generated by the inward
normals $e_w-\cone e_v$ of the tight constraints $p_w=\cone p_v$; otherwise
strict separation would give a feasible direction of decrease. In
coordinates: there are a probability mixture of tie-resolving orders and
numbers $f_{vw}\ge0$ on the internal edges, vanishing unless $p_w=\cone p_v$,
such that, with $h_v$ now the average over the mixture,
\begin{equation}\label{eq:kkt}
   g_v=\int_b^{T_v}h_v(t)\,\dd t-T_v
      =\frac1{p_v}+f_{\mathrm{par}(v),v}-\cone\sum_{w\ \text{internal child of }v}f_{vw},
\end{equation}
where the incoming term at the root is zero. All ties are between
incomparable vertices, since the cone forces strict increase along internal
edges.

\paragraph{Delays.}
Process the splits from descendants to ancestors. Keep the orders of the
mixture, and whenever a split is erased on a stage, project the laws on that
stage as in Section~\ref{sec:erase}. \emph{Delaying} $v$ means lowering its
activation time from $T_v$ to some $T'_v$ not below the current maximal child
activation time and not below $b$. On the erased interval no split strictly
below $v$ is active, so there $h_v-1\in[\tfrac32\log2-1,\log3-1]$, positive,
by Lemma~\ref{lem:erase}. The quantity $g_v$, computed with the current time
and laws, therefore decreases continuously as $T'_v$ is lowered, by the
integral of $h_v-1$ over the erased interval. At the lowest permitted time
$g_v<0$: if that time is a child's activation time, then on the remaining
interval some child is active throughout, so $h_v<1$ there by
Lemma~\ref{lem:erase}; and if it is $b$, the remaining value is $-b$. During
the decrease the parent of $v$, if any, gains at least $\cone$ times the
decrease of $g_v$: by Lemma~\ref{lem:erase} its conditional entropy rises by
at least $\kappa$ per unit of erased time, while $g_v$ falls by at most
$\log3-1$, and $\kappa>\cone(\log3-1)$. No other remaining vertex loses
anything.

Now for each nonroot $v$, after its children have been processed, lower
$T_v$ until $g_v$ has decreased by exactly $f_{\mathrm{par}(v),v}$, taking no
action if this is zero; this is possible by continuity. The children's delays
have already repaid the last term of \eqref{eq:kkt}, so what remains is
$g_v\ge1/p_v>0$. At the root the same holds with no action. Writing $T_v$
again for the final times, every split satisfies
\begin{equation}\label{eq:prefix}
  \int_z^{T_v}\big(h_v(t)-1\big)\,\dd t>0\quad(b\le z<T_v),\qquad
  \int_b^{T_v}h_v(t)\,\dd t>T_v .
\end{equation}
The second is $g_v>0$. For the first, as $t$ runs down from $T_v$ the
integrand starts positive, since no child is active yet, and becomes and
stays negative once a child is active; so the integral over $[z,T_v]$ is
smallest either near $z=T_v$, where it is positive, or at $z=b$, where it is
$g_v+b>0$.

The inequalities \eqref{eq:prefix} are exactly the prefix and endpoint tests
of the strict criterion for \emph{coordinate} subflags, those spanned by
subsets of the active differences, in a fixed order: a missing coordinate is
missing on an initial interval after its activation, ending either when it
becomes present, which is the first inequality, or at $b$, which is the
second with its terminal charge. The remaining difficulty is that $h_v$ is an
average over orders, and that a general subflag is not spanned by coordinates.

\subsection{Subflags that mix equal prices}
\label{sec:ties}

Use the difference coordinates modulo constants. On each stage of the final
tree the active space is spanned by the active coordinate axes. Let $W_t$ be
any subflag, piecewise constant on the stages. Group the coordinates by their
price $r$, in increasing order; by the cone, equal prices occur only at
incomparable vertices. Let $W_{r,t}$ be the projection onto the group of
price $r$ of the intersection of $W_t$ with the span of the coordinates of
price at most $r$. These are nested in time, and their codimensions in the
active parts of the groups add up to the codimension of $W_t$, by elimination
from the most expensive group down. Write $Z_r$ for the vector of active
differences of price $r$ and $Z_{>r}$ for all the more expensive ones. Then
\begin{equation}\label{eq:grade}
   H(D\bmod W_t)\ \ge\ \sum_rH\big(Z_r\bmod W_{r,t}\mid Z_{>r}\big) .
\end{equation}
Indeed, the coset of the most expensive group is a function of the original
coset; conditioning further on the actual expensive coordinates determines
the coset of the lower coordinates modulo the intersection with their span,
and so on down.

\paragraph{Reflections.}
Fix a price group. The conditional entropy on the right of \eqref{eq:grade}
is unchanged when a single coordinate of the group is reflected, that is, when
$W_{r,t}$ is replaced by its image under the sign change of that coordinate.
The reason is a symmetry of the joint law of $(Z_r,Z_{>r})$: at the vertex of
the coordinate one may complement its entire subtree, which changes the sign
of that difference and of all its retained descendant differences, which lie
in $Z_{>r}$, and leaves the other coordinates of the group unchanged, since
they belong to disjoint subtrees; the affected ancestors are cheaper and do
not enter. Before any erasure this invariance is the complementation
statement of Lemma~\ref{lem:reverse}, including a constant subtree, whose
differences all vanish. Erasures only project this vector, which preserves
the symmetry. The sign change on the conditioning vector is an invertible
relabelling of the histories.

For time-nested subspaces $U_t$ of the group, with codimension $d_t$ in its
active part and terminal codimension $d_b$ on the last stage, define
\[
   \calB_r(U)=\int_b^1\Big[H\big(Z_r\bmod U_t\mid Z_{>r}\big)-d_t\Big]\dd t-b\,d_b .
\]
It is submodular under pointwise intersection and sum of two nested
families: the dimension terms are modular, and for the entropy terms the two
cosets jointly determine the coset modulo the intersection and conversely,
while the coset modulo the sum is a function of either, which gives
submodularity of conditional entropy. For a coordinate reflection $R$ the
invariance just proved gives
\[
   2\calB_r(U)\ \ge\ \calB_r(U\cap RU)+\calB_r(U+RU) .
\]
Both new families are invariant under $R$, and invariance under earlier
reflections is preserved since reflections commute. Applying this to one
coordinate after another bounds $\calB_r(U)$ from below by an average of
$\calB_r$ over families invariant under all reflections of the group, that is,
over coordinate families, spanned by subsets of the group's axes; the total
codimension at each time is preserved in this average.

For a coordinate family the conditional entropy at time $t$ is that of the
missing coordinates given $Z_{>r}$. In any of our orders it is at least the
sum of their conditional entropies given all later active coordinates, by
the chain rule, and the set of missing coordinates does not depend on the
order. Averaging over the mixture gives the bound with $h_v(t)$, and
\eqref{eq:prefix} applies to each missing coordinate, which is missing on an
initial interval from its activation until it first becomes present, or
throughout. Hence $\calB_r\ge0$ for coordinate families, strictly if some
coordinate is missing on an interval of positive length, and this strictness
passes back through the reflections because the average codimension is
preserved. Summing over the price groups and using \eqref{eq:grade}: for
every subflag of the final tree flag with positive codimension on some
stage, the strict criterion \eqref{eq:strict} holds, with the terminal
codimension taken on the last stage of positive length.

\paragraph{Conclusion of the proof of Theorem~\ref{thm:bridge}.}
The laws may vary within a stage of the final tree, since the mixture of
orders and the erasures are piecewise in time; replace them by their mixture
in proportion to the lengths, which only increases entropies by concavity.
The result is a strict partition flag with endpoint $b=a/100$ on all $k$
rows. Rescaling all times and the endpoint by a factor less than one and
tending to one keeps the criterion strict and makes the first time smaller
than one. Lemma~\ref{lem:realization} then gives $K=k$ distinct subsets of
$\calA\cap(D^{b'},D]$ with equal sums for every $b'<a/100$, with probability
tending to one; so $\beta_k\ge a/100$. Taking the supremum over separating
flags gives $s_k\le100\beta_k$. \qed

\subsection{An exact optimization at fixed multiplicity}
\label{sec:exact}

The constant $100$ comes from the two delays, by $a/2$ and by the
multipliers. When the given flag already has a positive endpoint, neither
delay is needed, and the comparison becomes exact.

\begin{theorem}\label{thm:exact}
For every $k\ge2$, $\beta_k$ is the supremum of the endpoints of strict
partition flags on $k$ rows. Equivalently, it is the supremum of the $b>0$
for which there exist a full binary tree with $k$ leaves and times
$T_v\in[b,1]$, nonincreasing along paths away from the root, such that
\begin{equation}\label{eq:program}
   \int_b^1\pressure_t(p)\,\dd t\ \ge\ \sum_vp_vT_v
\end{equation}
for all positive prices in the cone \eqref{eq:cone}.
\end{theorem}

\begin{proof}
A strict partition flag with endpoint $b$ gives $\beta_k\ge b$ by
Lemma~\ref{lem:realization}. Conversely let $0<b<b'<\beta_k$; we show that
there is a weak flag with endpoint $b$, in the sense that
\begin{equation}\label{eq:weak-endpoint}
   \int_b^1\big[H(X_t\bmod W_t)-\dim(V_t/W_t)\big]\dd t\ \ge\ b\dim(V_b/W_b)
\end{equation}
for all subflags, separating all $k$ rows, and whose spaces are partition
spaces. Use the Poisson model and the projection argument of
Lemma~\ref{lem:separated}. For $k$ equal sums in $(D^{b'},D]$ all membership
columns below the cut $b_m=\lfloor bm\rfloor/m$ vanish once $D$ is large.
Keep this cut as a boundary between levels even if the span does not change
there. Take the stage spaces and laws above the cut, and test them with an
arbitrary subflag there, continued below the cut by the terminal test space
left unchanged down to zero. The last interval contributes zero quotient
entropy and exactly $-b_m$ times the terminal codimension to the surplus. The
counting and density bounds of Lemma~\ref{lem:separated} apply verbatim,
since the words below the cut are fixed. With $\xi=m^{-3}$ and $N$ large for
each fixed $m$, the event has probability tending to one, so some record has
minimal charged surplus at least $-O_k(1/m)$; otherwise summing the
exponential bounds over the polynomially many records would contradict this.

Take a subsequence with fixed spaces and convergent times and laws, delete
stages of zero length by testing with the preceding test space, and note that
a terminal string of collapsed stages introducing extra dimensions is
impossible: testing by the full spaces on the earlier stages and by the last
of them on the collapsed ones leaves only a strictly negative terminal
charge. The limiting spaces separate the rows, and \eqref{eq:weak-endpoint}
holds, with the subscript $b$ referring to the last stage.

To pass to \eqref{eq:program}, continue this flag below $b$ with its last
space and the zero law. For any subflag the extra integral costs at most the
terminal charge, so the continuation is weak at zero, and in the
decomposition \eqref{eq:tree-decomposition} the contribution from $t<b$
vanishes. Applying Proposition~\ref{prop:cone} only on $(b,1]$ gives
\eqref{eq:program} for the refinement tree, with its times and endpoint
unchanged.

Finally assume \eqref{eq:program} and let $0<b''<b$. Lowering the lower
limit of integration to $b''$ adds at least
\[
   (b-b'')\log3\,\max_vp_v\ \ge\ \frac{(b-b'')\log3}{k-1}\sum_vp_v
\]
to the left side: on the added interval the whole tree is active, and one can
use a uniform ternary difference at a vertex of highest price with all other
differences zero, the three patterns being the indicator of its right child,
the complement, and the zero vector. This is the margin that
Section~\ref{sec:delays} obtained from \eqref{eq:gap}, now at the endpoint
$b''$ and without delaying the bottom splits. The barrier minimization, the
delays by the multipliers and the reflection argument apply unchanged and
give a strict partition flag on all $k$ rows with endpoint $b''$, after a
rescaling arbitrarily close to one. Let $b''\uparrow b$.
\end{proof}

Theorem~\ref{thm:exact} turns the computation of $\beta_k$ into a finite
problem: a tree with $k$ leaves, $k-1$ times, and a convex condition in the
prices. Section~\ref{sec:exact-programs} eliminates the times, reduces the
problem to one scalar root per split, and improves the factor $100$ of
Theorem~\ref{thm:bridge} to $41$ (Corollary~\ref{cor:fortyone});
Section~\ref{sec:sharp} determines the best constant in
Theorem~\ref{thm:bridge}.
\section{Exact optimization and finite programs}
\label{sec:exact-programs}

\providecommand{\epnu}{\nu}
\providecommand{\epq}{q_0}
\providecommand{\epstep}[1]{\par\smallskip\noindent\emph{#1}\ \ignorespaces}

Section~\ref{sec:bridge} ended with an exact description of $\beta_k$, but one
that is still infinite. Theorem~\ref{thm:exact} says that $\beta_k$ is the
largest endpoint $b$ for which some full binary tree with $k$ leaves and
activation times $T_v\in[b,1]$ satisfies the pressure inequality
\eqref{eq:program} for every price vector in the cone. This leaves three
things open. The times are $k-1$ real unknowns tied to infinitely many price
vectors, so we cannot yet compute a single $\beta_k$, and we do not know how
many parameters the optimum really has. Nothing says how the splits of an
optimal tree are related to each other, so the passage from $\beta_k$ to
$\beta_{k+1}$ is invisible. And Theorem~\ref{thm:bridge} compares $s_k$ with
$\beta_k$ only up to the constant $100$. This section closes these gaps.
First we eliminate the times: for a fixed order of the splits, a chronology,
the optimization over times and prices is a finite convex program, and
$\beta_k$ is the best value of that program over the finitely many chronologies
(Theorem~\ref{thm:finite-program}). Next we solve the program one split at a
time. The price of each new split is the unique root of a scalar equation, and
the optimal value is $1/(1+\min_\tau C_\tau)$, where $C_\tau$ is the sum of
these successive prices (Theorem~\ref{thm:exchange}). The proof rests on a
formula for the pressure, on a strict submodularity of the pressure under the
insertion of splits, and on an exchange argument for adjacent incomparable
splits. Then we show that successive prices grow geometrically, with ratio
between $2.66$ and $4.6$ (Lemma~\ref{lem:ratios}), which gives the constant
$41$ in place of $100$ (Corollary~\ref{cor:fortyone}). Finally we record what
the exact program delivers in practice: the optimal chronologies for $k\le16$
(Theorem~\ref{thm:orders}), computability of every $\beta_k$ and of $\zeta$
(Theorem~\ref{thm:effective}), and numerical bounds for $\zeta$
(Theorems~\ref{thm:zeta-numeric}, \ref{thm:ep-lean-interval}
and~\ref{thm:ep-twenty-seven}), the last of which completes
Theorem~\ref{thm:B}. In this section $\lam=\log2$, $\epnu=\log(3/2)$, and
$\epq=\log\big(2/(e-1)\big)=0.1518\ldots$; all logarithms are natural.
The activation times are the numbers $T_v$ of Section~\ref{sec:bridge}.

\subsection{Chronologies and a finite convex program}
\label{sec:ep-finite}

Fix a full binary tree $\mathcal T$ with $k\ge2$ leaves. Its $k-1$ internal
vertices are the splits, and the root is split $1$ in the numbering in which the
children of $v$ are $2v$ and $2v+1$. A set of splits is \emph{ancestral} if it
contains the parent of each of its members. It determines a \emph{current tree}
(Section~\ref{sec:pressure}): split exactly the vertices of the set.

\begin{definition}\label{def:ep-chronology}
A \emph{chronology} of $\mathcal T$ is a listing $\tau=(v_1,\ldots,v_{k-1})$ of
its splits in which every split comes after its parent. For $0\le i\le k-1$
the set $\tau_i=\{v_1,\ldots,v_i\}$ of the first $i$ splits is ancestral. Write
$P_{\tau,i}(p)$ for the pressure of the current tree of $\tau_i$ at the prices
$p=(p_v)$, and
\[
   F_{\tau,i}(p)=P_{\tau,i}(p)-\sum_{j\le i}p_{v_j}\qquad(0\le i\le k-1),
\]
the \emph{surplus of the prefix}; thus $F_{\tau,0}=0$. The cone of
normalized prices is
\[
   \mathcal C_\tau=\Big\{p\in[0,\infty)^{k-1}:\ \sum_vp_v=1,\ \
   p_w\ge\cone\,p_v\text{ whenever $w$ is an internal child of $v$}\Big\},
\]
with $\cone=7/5$ as in \eqref{eq:cone}. Put
\[
   M_\tau=\min_{p\in\mathcal C_\tau}\ \max_{0\le i\le k-1}F_{\tau,i}(p).
\]
\end{definition}

A chronology is what remains of a family of activation times once the numerical
values are forgotten. Given times $T_v$ nonincreasing away from the root, list
the splits by decreasing time and put a parent before its child when times tie;
other ties are broken arbitrarily. Conversely a chronology together with
nonnegative \emph{stage lengths} $\ell_0,\ldots,\ell_{k-1}$ gives times, as we
shall see; a stage of length zero records splits that happen simultaneously.

The pressure of Section~\ref{sec:pressure} was defined for strictly positive
prices nondecreasing along paths. We use its natural extension: for any
$p\in[0,\infty)^{k-1}$, the pressure of the current tree is the maximum, over
laws of bit assignments and over all orderings of the active splits, of
$\sum_vp_vH(D_v\mid D_{\text{after }v})$. By the remarks after the definition
of the pressure this agrees with the old definition when prices are
nondecreasing along paths. Since the maximum is over a compact set of laws and
finitely many orders, of functions continuous in $(p,\text{law})$, the extended
pressure is continuous; it is a maximum of linear forms, hence convex and
positively homogeneous of degree one.

\begin{lemma}\label{lem:ep-surplus}
For every chronology $\tau$ and $0\le i\le k-1$:
\begin{enumerate}[label=(\alph*)]
\item $F_{\tau,i}$ is convex, positively homogeneous of degree one and
continuous on $[0,\infty)^{k-1}$, depends only on $p_{v_1},\ldots,p_{v_i}$,
and satisfies $|F_{\tau,i}(p)-F_{\tau,i}(p')|\le\|p-p'\|_1$.
\item $F_{\tau,1}(p)=(\log3-1)\,p_{1}$.
\item Let $p$ be strictly positive and in the cone \eqref{eq:cone}, and let $v$
be a split of $\tau_i$ that has no child in $\tau_i$ (a \emph{bottom split of
the current tree}). The right derivative of $F_{\tau,i}$ in the price $p_v$ lies
in $[\tfrac32\lam-1,\ \log3-1]$, and $\tfrac32\lam-1>0.039$. If instead $v\in\tau_i$
has a child in $\tau_i$, the right derivative is at most
$\tfrac12(\lam+\log3)-1<-0.10$.
\item For every $p\in[0,\infty)^{k-1}$, $p\neq0$, in the cone,
$\max_iF_{\tau,i}(p)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertions were shown above. A difference $D_v$ takes at most
three values, so each conditional entropy lies in $[0,\log3]$. The pressure is
therefore a maximum of linear forms with coefficients in $[0,\log3]$, hence
$\log3$-Lipschitz in $\ell^1$, and subtracting $\sum p_{v_j}$ changes every
coefficient to one in $[-1,\log3-1]\subset[-1,1]$.

(b) With one active split, the root, the pressure is $p_1$ times the maximal
entropy of $D_1\in\{0,\pm1\}$, which is $\log3$.

(c) By the envelope theorem for maxima of linear forms, the right derivative of
the pressure in $p_v$ is the largest value, over the maximizing pairs of a law
and an order, of $H(D_v\mid D_{\text{after }v})$. For prices in the cone and an
order sorted by price, with ties resolved arbitrarily, the maximizing law is the
one of Lemma~\ref{lem:reverse}, and the bounds on $H(D_v\mid D_{\text{after
}v})$ are those of Lemma~\ref{lem:erase}, applied with the current tree of
$\tau_i$ playing the role of the tree after erasures. Subtract one for the term
$-p_v$ in $F_{\tau,i}$. The numerical statements are $\tfrac32\lam-1=0.0397\ldots$
and $\tfrac12(\lam+\log3)-1=-0.1041\ldots$.

(d) Let $i$ be the smallest index with $p_{v_i}>0$; one exists since
$p\ne0$. The splits before $v_i$ have price zero. Take an order with $v_i$ last
and the law that makes $D_{v_i}$ uniform on $\{0,+1,-1\}$ (the right-child
indicator, its complement, and the zero assignment) and all other differences
zero. This gives $P_{\tau,i}(p)\ge p_{v_i}\log3$, while $\sum_{j\le i}p_{v_j}=p_{v_i}$.
Hence $F_{\tau,i}(p)\ge(\log3-1)p_{v_i}>0$.
\end{proof}

\begin{theorem}\label{thm:finite-program}
For every $k\ge2$
\[
   \beta_k=\max_\tau\frac{M_\tau}{1+M_\tau},
\]
the maximum over all full binary trees with $k$ leaves and all chronologies
$\tau$ of each. For each chronology $M_\tau>0$, and $M_\tau=1/S_\tau$, where
\[
  S_\tau=\max\Big\{\sum_vp_v:\ p\in[0,\infty)^{k-1}\text{ in the cone
  \eqref{eq:cone}},\ F_{\tau,i}(p)\le1\ (1\le i\le k-1)\Big\}.
\]
Consequently $\beta_k=1/(1+\min_\tau S_\tau)$.
\end{theorem}

\paragraph{Optimizing via stage lengths.}
Theorem~\ref{thm:exact} asks for times $T_v$ for which an integral inequality
holds for all prices. One could try to optimize the times directly. But the times
enter through $\int_b^1\pressure_t(p)\,\dd t$, in which $\pressure_t$ is a
piecewise constant function of $t$ that changes at each $T_v$, and the
constraint must hold for all prices at once; a direct attack ends with a
nonconvex problem in the times coupled to a semi-infinite family of
constraints. The observation that overcomes this is that, once the order of the
splits is fixed, the pressure at time $t$ is one of only $k$ functions, namely
those of the prefixes $\tau_i$, and the times appear only as the lengths of the
stages in which each prefix is current. The integral is then linear in the
stage lengths, and the stage lengths range over a simplex. A linear dependence
on a variable ranging over a simplex, convex dependence on the price, and
compactness are exactly the hypotheses of the minimax theorem, which exchanges
the optimization over the lengths with that over the prices.

\begin{proof}
\epstep{Step 1: times and stage lengths.}
Fix a tree and a chronology $\tau$. Let $0<b<1$ and let $T_v\in[b,1]$ be times,
nonincreasing away from the root, whose chronology is $\tau$. Put
$T_{v_0}=1$ and $T_{v_k}=b$ and let $\ell_i=T_{v_i}-T_{v_{i+1}}\ge0$ for
$0\le i\le k-1$. Stage $i$ is the time interval of length $\ell_i$ during which
exactly the splits $v_1,\ldots,v_i$ are active, so
\[
  \int_b^1\pressure_t(p)\,\dd t=\sum_{i=0}^{k-1}\ell_iP_{\tau,i}(p),\qquad
  \sum_i\ell_i=1-b,\qquad T_{v_j}=b+\sum_{i\ge j}\ell_i .
\]
Conversely any $\ell_i\ge0$ with $\sum_i\ell_i=1-b$ defines times
$T_{v_j}=b+\sum_{i\ge j}\ell_i$ in $[b,1]$, nonincreasing away from the root,
because every split follows its parent in $\tau$. Hence
\[
  \sum_vp_vT_v=b\sum_vp_v+\sum_{j}p_{v_j}\sum_{i\ge j}\ell_i
        =b\sum_vp_v+\sum_i\ell_i\sum_{j\le i}p_{v_j},
\]
and the program \eqref{eq:program} for these times is
\[
  \sum_{i=0}^{k-1}\ell_i\,F_{\tau,i}(p)\ \ge\ b\sum_vp_v
  \qquad\text{for all positive $p$ in the cone.}
\]
Put $w_i=\ell_i/(1-b)$, a point of the simplex $\Delta=\{w\ge0,\ \sum_iw_i=1\}$.
Both sides are positively homogeneous in $p$, so we may normalize
$\sum_vp_v=1$. Strictly positive vectors are dense in $\mathcal C_\tau$: if
$q_v=\cone^{\mathrm{depth}(v)}$ then $q$ is strictly positive and satisfies
$q_w=\cone q_v$ on internal edges, so $(p+\varepsilon q)/(1+\varepsilon\sum q)$ lies
in the strictly positive part of $\mathcal C_\tau$ and tends to $p$. All $F_{\tau,i}$
are continuous, so the inequality may be required on all of $\mathcal C_\tau$.
We have shown: the tree and times satisfy \eqref{eq:program} with endpoint $b$
if and only if there is $w\in\Delta$ with
\begin{equation}\label{eq:ep-game}
   \min_{p\in\mathcal C_\tau}\ \sum_{i=0}^{k-1}w_iF_{\tau,i}(p)\ \ge\ \frac b{1-b}.
\end{equation}

\epstep{Step 2: minimax.}
The payoff $G(w,p)=\sum_iw_iF_{\tau,i}(p)$ is linear in $w\in\Delta$ and convex
and continuous in $p\in\mathcal C_\tau$, and both domains are compact and
convex. By the minimax theorem (Sion's form suffices),
\[
 \max_{w\in\Delta}\min_{p\in\mathcal C_\tau}G(w,p)
 =\min_{p\in\mathcal C_\tau}\max_{w\in\Delta}G(w,p)
 =\min_{p\in\mathcal C_\tau}\max_{0\le i\le k-1}F_{\tau,i}(p)=M_\tau .
\]
So \eqref{eq:ep-game} is solvable if and only if $b/(1-b)\le M_\tau$, that is,
$b\le M_\tau/(1+M_\tau)$. The set of admissible endpoints for $(\mathcal T,\tau)$
is therefore the interval $(0,M_\tau/(1+M_\tau)]$ (it is nonempty by Step 3).
By Theorem~\ref{thm:exact}, $\beta_k$ is the supremum of the endpoints over all
trees and all times. Every choice of times has some chronology, and there are
finitely many pairs (tree, chronology); so the supremum is the maximum of
$M_\tau/(1+M_\tau)$.

\epstep{Step 3: positivity and the form $1/S_\tau$.}
By Lemma~\ref{lem:ep-surplus}(a) the function $F^*_\tau(p)=\max_iF_{\tau,i}(p)$ is
continuous on the compact set $\mathcal C_\tau$, so the minimum $M_\tau$ is
attained, and it is positive by Lemma~\ref{lem:ep-surplus}(d), since every
$p\in\mathcal C_\tau$ is nonzero. If $p$ is in the cone with
$F_{\tau,i}(p)\le1$ for all $i$ then $p/\sum p\in\mathcal C_\tau$, so
$1\ge F^*_\tau(p)=(\sum p)\,F^*_\tau(p/\sum p)\ge M_\tau\sum p$, whence
$\sum p\le1/M_\tau$. Conversely a minimizer $p^*\in\mathcal C_\tau$ gives the
vector $p^*/M_\tau$ with $\max_iF_{\tau,i}=1$ and sum $1/M_\tau$. Hence
$S_\tau=1/M_\tau$ and $M_\tau/(1+M_\tau)=1/(1+S_\tau)$, which is decreasing in
$S_\tau$.
\end{proof}

\paragraph{Scope and uniformity.}
Theorem~\ref{thm:finite-program} is a statement at intensity one, for the
pressure of Section~\ref{sec:pressure} with all weights equal to one; the
number $k$ is fixed and there is no field size, and the cone constant is
$\cone=7/5$. It is used for the exchange theorem next
(Theorem~\ref{thm:exchange}) and, with the form $\beta_k=1/(1+\min_\tau S_\tau)$,
in the chronology of Section~\ref{sec:sharp}. The proof used only that the
$F_{\tau,i}$ are convex, continuous and homogeneous of degree one, so it carries
over verbatim to the intensity-$z$ pressure of \pII{Section~4.5}.

\subsection{One scalar root per split}
\label{sec:ep-exchange}

Theorem~\ref{thm:finite-program} is still a minimax problem over the cone
$\mathcal C_\tau$. We now show that, at the best chronology, it is solved by
a triangular system: the surplus $F_{\tau,i}$ involves only the first $i$ prices,
and setting it equal to one determines the $i$th price from the earlier ones.

\paragraph{The pressure by path coefficients.}
The pressure of Section~\ref{sec:pressure} is defined through a maximization over
laws. Lemma~\ref{lem:reverse} turns it into a dynamic program that can be solved
in closed form. Throughout this subsection prices are strictly positive and
strictly increasing along the edges of the current tree.

\begin{lemma}\label{lem:ep-recursion}
Let $S$ be an ancestral set of splits and list it as $w_1,\ldots,w_m$ by
nondecreasing price, with a parent before its child. Let $S_j=\{w_1,\ldots,w_j\}$
and let $\mathcal T_j$ be its current tree. Define numbers $d_u^{(j)}$ on the
nodes $u$ of $\mathcal T_j$ (internal vertices and leaves) as follows. In
$\mathcal T_0$, a single leaf, $d_1^{(0)}=0$. Given $d^{(j-1)}$, let $w=w_j$,
$p=p_w$, and let $a_0=w,a_1,\ldots,a_J=1$ be the path from the leaf $w$ of
$\mathcal T_{j-1}$ to the root. Put
\[
   A_h=\sum_{l\le h}d^{(j-1)}_{a_l},\qquad R_h=p\log\big(2+e^{A_h/p}\big)
   \ (0\le h\le J),\qquad R_{-1}=2p\log2 .
\]
Then $d^{(j)}_{a_h}=R_h-R_{h-1}$ for $0\le h\le J$,
$d^{(j)}_{2w}=d^{(j)}_{2w+1}=p\log2$, and all other coefficients are unchanged.
With these definitions:
\begin{enumerate}[label=(\roman*)]
\item the pressure of $S_j$ is $P(S_j)=\sum_ud^{(j)}_u$, and
\[
  P(S_j)-P(S_{j-1})=R_J-A_J=p\log\big(1+2e^{-A_J/p}\big);
\]
\item the coefficient of every leaf is $p_v\log2$, with $v$ its parent split, and
the coefficient of every internal node is strictly negative.
\end{enumerate}
\end{lemma}

\begin{proof}
For a leaf $u$ of $\mathcal T_j$ a \emph{status} $E_u\in\{0,1\}$ says that its
piece is free ($1$) or fixed ($0$) in the sense of Lemma~\ref{lem:reverse}; for any
node $u$ let $E_u$ also denote the product of the statuses of the leaves of
$\mathcal T_j$ below $u$, the indicator that everything below $u$ is free.
By Lemma~\ref{lem:reverse} the maximizing law is obtained by processing
$w_j,w_{j-1},\ldots,w_1$ in this order, and the best continuation depends on the
history only through the statuses. Let $V_j(E)$ be the best total value
$\sum_{l\le j}p_{w_l}\cdot(\text{entropy of the decision at }w_l)$ obtainable
from the steps $w_j,\ldots,w_1$ when the leaves of $\mathcal T_j$ have statuses
$E$; so $V_0=0$ and $P(S_j)=V_j(\mathbf1)$. At the step $w=w_j$ with children
$x=2w$ and $y=2w+1$, which are leaves of $\mathcal T_j$, Lemma~\ref{lem:reverse}
says: if both children are fixed the difference is determined and $w$ becomes a
fixed leaf of $\mathcal T_{j-1}$; if exactly one is free, $D_w$ has entropy
$\log2$ and $w$ becomes fixed; if both are free, $D_w=0$ with some probability
$\pi$, in which case $w$ becomes free, and $D_w=\pm1$ with probability
$(1-\pi)/2$ each, in which case $w$ becomes fixed. Hence, writing
$V_{j-1}[1]$ and $V_{j-1}[0]$ for $V_{j-1}$ with the status of $w$ set to free or
fixed and the other statuses as in $E$,
\[
  V_j(E)=\begin{cases}
   V_{j-1}[0]&\text{both fixed},\\
   p\log2+V_{j-1}[0]&\text{one free},\\
   \max_\pi\big\{pH(\pi,\tfrac{1-\pi}2,\tfrac{1-\pi}2)+\pi V_{j-1}[1]+(1-\pi)V_{j-1}[0]\big\}
     &\text{both free.}
  \end{cases}
\]
By the Gibbs variational formula the maximum in the last line is
$V_{j-1}[0]+p\log\big(2+e^{(V_{j-1}[1]-V_{j-1}[0])/p}\big)$.

We show by induction that $V_j(E)=\sum_ud^{(j)}_uE_u$. The case $j=0$ is the
definition. Assume it for $j-1$. The indicators $E_u$ with $u$ off the path
$a_0,\ldots,a_J$ do not involve $w$; their terms form a part $O(E)$ common to
$V_{j-1}[0]$ and $V_{j-1}[1]$, and $V_{j-1}[0]=O(E)$ because every $E_{a_h}$ vanishes
when $w$ is fixed. When $w$ is free, $E_{a_h}$ becomes $N_h$, the product of the
statuses of the leaves other than $x,y$ below $a_h$ in $\mathcal T_j$; these are
nested, $N_0=1\ge N_1\ge\cdots\ge N_J$. Hence $V_{j-1}[1]-V_{j-1}[0]=\sum_hd_{a_h}N_h
=A_{h^*}$, where $h^*=\max\{h:N_h=1\}$ (here $d=d^{(j-1)}$), and
\[
   V_j(E)=O(E)+p\log2\,(E_x+E_y-2E_xE_y)+E_xE_y\,R_{h^*}.
\]
In $\mathcal T_j$ the indicator of the node $a_h$ is $E_{a_h}=E_xE_yN_h$, so
$E_xE_y\,R_{h^*}=\sum_{h=0}^{J}(E_{a_h}-E_{a_{h+1}})R_h$ with $E_{a_{J+1}}:=0$,
and this equals $\sum_hE_{a_h}(R_h-R_{h-1})$ with $R_{-1}$ replaced by $0$ in this
sum. Since $E_x E_y=E_{a_0}$, collecting terms,
\[
   V_j(E)=O(E)+p\log2\,(E_x+E_y)+E_{a_0}(R_0-2p\log2)+\sum_{h\ge1}E_{a_h}(R_h-R_{h-1}),
\]
which is the claimed form. Evaluating at $E=\mathbf1$ and summing coefficients
gives (i): the new total exceeds the old one, $\sum_hd^{(j-1)}_{a_h}=A_J$, by
$2p\log2+\sum_{h=0}^{J}(R_h-R_{h-1})-A_J=R_J-A_J$, and $R_J-A_J=p\log(2+e^{A_J/p})-A_J
=p\log(1+2e^{-A_J/p})$.

(ii) A leaf receives $p_v\log2$ when its parent $v$ is split and is not
changed while it stays a leaf. When $w$ is split, $A_0=d_w^{(j-1)}=p_{\mathrm{par}(w)}\log2<p\log2$ (and $A_0=0$ if $w$ is the root),
so $d_w^{(j)}=R_0-2p\log2=p\log\big((2+e^{A_0/p})/4\big)<0$. For $h\ge1$ the node
$a_h$ is internal, with $A_h-A_{h-1}=d^{(j-1)}_{a_h}<0$ by induction, and
$R_h-R_{h-1}=p\log\frac{2+e^{A_h/p}}{2+e^{A_{h-1}/p}}<0$.
\end{proof}

The number $A_J$ is the advantage $V_{j-1}[1]-V_{j-1}[0]$ of keeping the new leaf
$w$ free; this is the $B$ in the proof of Lemma~\ref{lem:insert}. The formula in
(i) is exact when $w$ has the largest price of $S_j$, as it does for $w_j$. We
shall use it in the examples of Section~\ref{sec:ep-orders}; in general
Lemma~\ref{lem:insert} controls the gain from inserting a bottom split whatever its
price.

\paragraph{Successive prices.}
\begin{lemma}\label{lem:ep-successive}
Let $\tau$ be a chronology, $2\le i\le k-1$, and let $p_{v_1},\ldots,p_{v_{i-1}}$ be
strictly positive prices in the cone with $F_{\tau,j}=1$ for $1\le j\le i-1$. Let
$u=p_{\mathrm{par}(v_i)}$. The function $x\mapsto F_{\tau,i}(p_{v_1},\ldots,p_{v_{i-1}},x)$
satisfies $F_{\tau,i}(\ldots,\cone u)<1$, and $F_{\tau,i}(\ldots,x')-F_{\tau,i}(\ldots,x)\ge
(\tfrac32\lam-1)(x'-x)$ for $\cone u\le x<x'$. Hence $F_{\tau,i}=1$ has exactly one
root $x>\cone u$.
\end{lemma}

\begin{proof}
For the prefix $\tau_{i-1}$ with prices as given, $F_{\tau,i-1}=1$. The split $v_i$ is
a bottom split of the current tree of $\tau_i$, since its children come later in
$\tau$. By Lemma~\ref{lem:insert}, inserting it at the price $x\ge\cone u$ raises the
pressure by at most $x\Lambda(x/u)$, and at $x=\cone u$ this is at most $x\Lambda(\cone)<0.916\,x$.
Hence $F_{\tau,i}-F_{\tau,i-1}\le(0.916-1)x<0$ at $x=\cone u$, that is, $F_{\tau,i}<1$ there.
The function $x\mapsto F_{\tau,i}(\ldots,x)$ is convex, and by Lemma~\ref{lem:ep-surplus}(c) its
right derivative is at least $\tfrac32\lam-1>0.039$ for $x\ge\cone u$ (the earlier prices are in the
cone and $v_i$ is a bottom split). A convex function lies above its tangents, so the stated bound
on differences follows; it grows without bound and so crosses the level $1$ exactly once.
\end{proof}

\begin{definition}\label{def:ep-successive}
The \emph{successive prices} of $\tau$ are the vector $p^\tau$ defined by
$p^\tau_{v_1}=1/(\log3-1)$ and, for $i\ge2$, by $p^\tau_{v_i}=$ the unique root of
Lemma~\ref{lem:ep-successive}. Put $C_\tau=\sum_vp^\tau_v$.
\end{definition}

By construction $p^\tau$ is strictly positive, lies in the cone (each price
exceeds $\cone$ times its parent's price, hence is strictly inside every cone
constraint), and satisfies $F_{\tau,i}(p^\tau)=1$ for $1\le i\le k-1$; for $i=1$
this is Lemma~\ref{lem:ep-surplus}(b). Therefore $p^\tau$ is feasible in the
definition of $S_\tau$, and
\begin{equation}\label{eq:ep-SC}
   S_\tau\ \ge\ C_\tau\qquad\text{for every chronology }\tau .
\end{equation}
The content of the exchange theorem is that equality holds for the best chronologies.
We write $\mathrm{gain}_i=P_{\tau,i}(p^\tau)-P_{\tau,i-1}(p^\tau)$ for the gain in
pressure from $v_i$; from $F_{\tau,i}=F_{\tau,i-1}=1$ we get
\begin{equation}\label{eq:ep-gain}
   \mathrm{gain}_i=p^\tau_{v_i}\qquad(2\le i\le k-1).
\end{equation}

\subsection{Strict submodularity under insertion}
\label{sec:ep-submodular}

The comparison of two chronologies that differ by an adjacent transposition needs
the following inequality. It says that two splits compete for the same
advantage: the second one gains strictly less than the first if both are made.

\begin{proposition}\label{prop:ep-submodular}
Let $S$ be a nonempty ancestral set of splits and let $i\ne j$ be two splits
not in $S$ whose parents lie in $S$, that is, two leaves of the current tree of $S$. Give all
splits of $S\cup\{i,j\}$ strictly positive prices that increase strictly along
every edge. Then
\begin{equation}\label{eq:ep-strict-splits}
   P(S+i)+P(S+j)\ >\ P(S)+P(S+i+j).
\end{equation}
\end{proposition}

\paragraph{Idea of the proof.}
The statement is a diminishing-returns property of a maximum of entropies, and
there is no soft reason for it: a maximum of submodular functions need not be
submodular, and the entropy of a joint law is submodular only for a fixed law. One
could therefore compare the maximizing laws of the four trees, but they are
different laws on different sets of variables and no coupling suggests itself.
The recursion of Lemma~\ref{lem:ep-recursion} replaces this by an explicit
function. We interpolate between ``not split'' and ``split'' with a parameter
$z\in[0,1]$ at each of $i$ and $j$; the four pressures become the corners of a
smooth function $F(s,t)$ on the unit square, and \eqref{eq:ep-strict-splits}
becomes the statement that its mixed derivative $F_{st}$ is negative. That
derivative is a sum over the path common to $i$ and $j$ only, and a
two-variable induction along this path controls it.

\begin{proof}
Interchanging names, assume $p_i\le p_j$, and in case of equality that $i$ is
processed first.

\epstep{Step 1: the interpolating family.}
Process $S\cup\{i,j\}$ in nondecreasing price order, as in
Lemma~\ref{lem:ep-recursion}, except at $i$ and $j$. Let $f_z(B)=p\log(e^{B/p}+2z)$ with
$p$ the price of the vertex being treated. At $i$, with parameter $s\in[0,1]$, and
with $a_0=i,a_1,\ldots$ the path to the root and $B_h=\sum_{l\le h}d_{a_l}$ the old
cumulative sums, \emph{keep $i$ as a leaf}, replace its coefficient by $f_s(B_0)$, and
replace the coefficient of $a_h$ by $f_s(B_h)-f_s(B_{h-1})$ for $h\ge1$; at $j$ do the
same with a parameter $t$. For $s=0$ we have $f_0(B)=B$, so nothing changes. For $s=1$
the coefficient of the leaf $i$ is $R_0=f_1(B_0)$, which equals the sum of the three
coefficients of $i$ and its two children in Lemma~\ref{lem:ep-recursion}, and the
coefficients of the ancestors are those of the lemma. No later path enters the
leaf $i$ or its would-be children, because $S$ contains no descendant of $i$, so the
total of all coefficients is the same in both versions. Let $F(s,t)$ be the total
of all coefficients at the end. By Lemma~\ref{lem:ep-recursion}(i),
\[
  F(0,0)=P(S),\quad F(1,0)=P(S+i),\quad F(0,1)=P(S+j),\quad F(1,1)=P(S+i+j),
\]
and $F$ is smooth on $[0,1]^2$. Each $f_z$ is strictly increasing in $B$, with
$f_z'(B)=e^{B/p}/(e^{B/p}+2z)\in(0,1]$, so, as in Lemma~\ref{lem:ep-recursion}(ii),
\emph{all internal coefficients stay strictly negative for all $s,t$}. We must show
$F_{st}<0$, since then $F(1,0)+F(0,1)-F(0,0)-F(1,1)=-\int_0^1\!\!\int_0^1F_{st}>0$.

\epstep{Step 2: the effect of $s$ along one path.}
After $i$ is treated, let $n_0=i,n_1,\ldots,n_J$ be the path to the root, with
current coefficients $c_{n_l}$, and let $p$ be the price of the latest vertex
treated. Define points $Q_h=(X_h,A_h)$, $0\le h\le J$, by
\[
   X_h=\exp\Big(-\frac1p\sum_{l=1}^hc_{n_l}\Big),\qquad
   A_h=\partial_s\Big(c_{n_0}+\sum_{l=1}^hc_{n_l}\Big).
\]
We claim that \emph{at every later moment the chain $Q_0,\ldots,Q_J$ has strictly
increasing first coordinates, $X_0=1$, and is convex (nondecreasing slopes) with
all slopes positive.} Just after $i$ is treated the sum
$c_{n_0}+\sum_{l=1}^hc_{n_l}$ telescopes to $f_s(B_h)$, so
\[
   A_h=\frac{2p}{e^{B_h/p}+2s},\qquad
   X_h=\frac{e^{B_0/p}+2s}{e^{B_h/p}+2s},
\]
and $A_h=\alpha_0 X_h$ with $\alpha_0=2p/(e^{B_0/p}+2s)>0$: the points lie on a line of
positive slope, and $X_h$ increases with $h$ since $B_h$ decreases. Two kinds of
later events change the chain.

\emph{A rise of the price} from $p$ to $p'>p$ changes $X_h$ into $X_h^{p/p'}$ and
leaves $A_h$. If $A=\varphi(X)$ along a convex increasing chain, the new chain lies
on the graph of $\varphi(X'^{\,p'/p})$, a composition of convex increasing functions,
hence convex and increasing.

\emph{An insertion} at a vertex $w'$ of price $p'$, with parameter $z$ ($z=1$ for
ordinary vertices, $z=t$ at $j$) after the price has risen to $p'$, whose path
to the root meets the path of $i$ first at $n_m$, $m\ge1$. It leaves $Q_0,\ldots,Q_{m-1}$
unchanged. Let $B^\flat$ be the sum of the coefficients along the path of $w'$
strictly below $n_m$; it does not depend on $s$, because it involves only
vertices off the path of $i$. For $h\ge m$ the old sum of coefficients $n_m,\ldots,n_h$ is
$C_h=-p'\log(X_h/X_{m-1})$, and the new one is $f_z(B^\flat+C_h)-f_z(B^\flat)$. A direct
computation gives
\[
   X'_h-X_{m-1}=\rho_h\,(X_h-X_{m-1}),\qquad A'_h-A_{m-1}=\rho_h\,(A_h-A_{m-1}),
   \qquad\rho_h=\frac1{1+\gamma X_h},
\]
with $\gamma=2z\,e^{-B^\flat/p'}/X_{m-1}\ge0$ the same for all $h\ge m$: for the first
formula use $e^{f_z(B)/p'}=e^{B/p'}+2z$; the second is the chain rule, since $B^\flat$
does not depend on $s$ and $\partial_sC_h=A_h-A_{m-1}$. In other words, with
$Q_{m-1}=(X_0^*,A_0^*)$ the unchanged point, $Q'_h$ is the image of $Q_h$ under the map
$(X,A)\mapsto(X^*_0,A^*_0)+\rho(X-X_0^*,A-A_0^*)$, $\rho=1/(1+\gamma X)$. In homogeneous
coordinates this is multiplication by the matrix with rows $(1+\gamma X_0^*,0,0)$,
$(\gamma A_0^*,1,0)$, $(\gamma,0,1)$ followed by division by the positive third
coordinate $1+\gamma X$, and the matrix has determinant $1+\gamma X_0^*>0$. It
therefore multiplies the determinant that gives the orientation of any three
points by a positive number, and consecutive triples of the new chain have the
same orientation as before; its restriction to $X>X_0^*$ is increasing in $X$.
At the join, the point $Q'_m$ lies on the ray from $Q_{m-1}$ through $Q_m$, so the
triple $(Q_{m-2},Q_{m-1},Q'_m)$ also keeps its orientation. A chain with
increasing first coordinates and consecutive triples turning the same way is the
graph of a convex piecewise linear function; its first slope after $Q_{m-1}$ is the
slope of $Q_{m-1}Q_m$, which is positive, so all slopes stay positive. The claim
follows.

The same holds for the path of $j$ and the parameter $t$ (starting from the line
with $B_h$ computed at fixed $s$).

\epstep{Step 3: the mixed derivative.}
Only coefficients on the path common to $i$ and $j$ can depend on both $s$ and $t$.
Indeed, the coefficient of a node $u$ is computed from the coefficients of nodes in
the subtree below $u$ and from the parameters of the vertices treated in that
subtree. So it depends on $s$ only if $i$ lies in the subtree of $u$, on $t$ only if
$j$ does, and on both only if $u$ is a common ancestor of $i$ and $j$. Let the common path be $m_1,\ldots,m_r=1$,
with $m_1$ the lowest common ancestor. Then $F_{st}=\partial_s\partial_t\sum_{l\le r}c_{m_l}$.
For $1\le h\le r$ and the current price $p$, define
\[
 C_h=\sum_{l\le h}c_{m_l},\quad X_h=e^{-C_h/p},\quad q_h=1-\frac1{X_h},\quad
 a_h=\partial_sC_h,\quad b_h=\partial_tC_h,\quad K_h=-p\,\partial_s\partial_tC_h ,
\]
and $C_0=0$, $X_0=1$, $a_0=b_0=0$. Since the $a_h$ are differences of the $A$'s of
Step 2 and $X_h/X_0$ is a ratio of the old $X$'s (translate the second coordinate and
rescale the first), the points $(X_h,a_h)$ and $(X_h,b_h)$, $0\le h\le r$, form
increasing convex chains starting at $(1,0)$, at every moment after $j$ is
treated. In particular $a_h,b_h>0$ and $X_h>1$, so $0<q_h<1$, for $h\ge1$. We claim
that at every moment after $j$ is treated and for every $1\le h\le r$,
\begin{equation}\label{eq:ep-invariant}
   K_h\ \ge\ a_hb_h/q_h .
\end{equation}
At the end $F_{st}=-K_r/p<0$, which proves the proposition. We follow the claim
through the events after the treatment of $j$; for the moment of treatment itself we
check it directly.

\emph{The treatment of $j$.} Let $B_0$ be the sum of the coefficients on the path
of $j$ up to just below $m_1$ (including the leaf $j$); it does not depend on $s$.
Let $u=e^{B/p}$ with $B=B_0+C_h^{\rm old}$, $u_0=e^{B_0/p}$, and
$R=2p/(u+2t)$. The new sum is $C_h=f_t(B)-f_t(B_0)=p\log\frac{u+2t}{u_0+2t}$, so
$q_h=(u_0-u)/(u_0+2t)$, $b_h=2p\big(\frac1{u+2t}-\frac1{u_0+2t}\big)=q_hR$ and, differentiating
in $s$ (only $B$ depends on $s$), $K_h=Ra_h$, using $\partial_B R=-R\rho/p$ and
$a_h=\rho\,\partial_sB$ for $\rho=f_t'(B)$. Thus $K_h=a_hb_h/q_h$.

\emph{A rise of the price} from $p$ to $p'$ multiplies $K_h$ by $p'/p$, leaves $a_h,b_h$,
and changes $q_h$ into $1-(1-q_h)^{p/p'}\ge(p/p')q_h$ (concavity of $x\mapsto x^{p/p'}$).
So $K_h'\ge(p'/p)a_hb_h/q_h\ge a_hb_h/q_h'$.

\emph{An insertion at $w'$ of price $p'$, $z=1$,} whose path meets the common path at
$m_1$, entering through the child of $m_1$ above $i$ (the other case is symmetric,
exchanging $s$ and $t$). Let $B_0'$ be the sum below $m_1$ on the path of $w'$; it
depends on $s$ and not on $t$; put $D=\partial_sB_0'$. For the prefix $h$ let
$B=B_0'+C_h^{\rm old}$, $u=e^{B/p'}$, $u_0=e^{B_0'/p'}$, $\rho=u/(u+2)$, $\rho_0=u_0/(u_0+2)$,
and $x=\partial_sB=a_h+D$. The new sum is $C_h=f_1(B)-f_1(B_0')$. Differentiation
and $p'f_1''=\rho(1-\rho)$ give
\[
   q_h'=\rho_0q_h,\quad a_h'=\rho x-\rho_0D,\quad b_h'=\rho b_h,\quad
   K_h'=\rho\big[K_h-(1-\rho)\,x\,b_h\big].
\]
(For $q_h'$: $q_h=(u_0-u)/u_0$ and $q_h'=(u_0-u)/(u_0+2)$. For $K_h'$:
$K_h'=-p'\partial_s(\rho b_h)=-p'f_1''\,x\,b_h+\rho K_h$.) Moreover
$\rho/\rho_0-1=-q_h(1-\rho)$ by direct substitution, hence
$a_h'/q_h'=a_h/q_h-(1-\rho)x$, and
\[
   K_h'-\frac{a_h'b_h'}{q_h'}\ \ge\ \rho\Big[\frac{a_hb_h}{q_h}-(1-\rho)xb_h\Big]-\rho b_h\Big[\frac{a_h}{q_h}-(1-\rho)x\Big]=0 .
\]

\emph{An insertion whose path meets the common path at $m_l$, $l\ge2$,} from a
subtree containing neither $i$ nor $j$. Denote the unchanged quantities, those of the
prefix $l-1$, by the index $0$, and put $x=a_h-a_0$, $y=b_h-b_0$, $\rho=1/(1+\gamma X_h)$
as in Step 2. The same computation as in Step 2, applied to both parameters, gives for
$h\ge l$
\[
  X_h'=X_0+\rho(X_h-X_0),\quad a_h'=a_0+\rho x,\quad b_h'=b_0+\rho y,\quad
  K_h'=(1-\rho)K_0+\rho K_h-\rho(1-\rho)xy ,
\]
while the quantities with $h<l$ do not change. (The last formula: the dependence of
$B^\flat$ on $s$ and $t$ is nil, so $\partial_s\partial_t$ of $C_0+f_1(B^\flat+C_h-C_0)-f_1(B^\flat)$
gives $K_0$ and $\rho(K_h-K_0)$ plus the second derivative term $-\rho(1-\rho)xy$, again
by $p'f''=\rho(1-\rho)$.) Put $u=X_0-1$, $v=X_h-1$, $w=X_h'-1=u+\rho(v-u)$, so that
$1/q=1+1/v$ and the corresponding relations for the other indices. Since $K_h'$ is
increasing in $K_0$ and $K_h$, we may replace them by their lower bounds
$a_0b_0(1+1/u)$ and $a_hb_h(1+1/v)$ from \eqref{eq:ep-invariant}. A direct expansion gives
\[
   K_h'-\frac{a_h'b_h'}{q_h'}\ \ge\ \frac{\rho(1-\rho)}{u\,v\,w}\,
       \big(u\,x-(v-u)a_0\big)\big(u\,y-(v-u)b_0\big)\ \ge\ 0 .
\]
The last two factors are nonnegative because the chains of $a$ and $b$ are convex
and start at $(1,0)$: the chord from $(X_0,a_0)$ to $(X_h,a_h)$ has slope $x/(v-u)$,
at least the slope $a_0/u$ of the chord from $(1,0)$ to $(X_0,a_0)$, and likewise for
$b$. This proves \eqref{eq:ep-invariant} for all later moments, and the proposition.
\end{proof}

\paragraph{Dependence on parameters.}
Proposition~\ref{prop:ep-submodular} is an identity-level statement about a
fixed finite tree at intensity one: there is no model, field size or $k$ in
the statement, and the only hypothesis on prices is strict increase along edges;
the cone constant $\cone$ is not used. It is used for the exchange step in
Theorem~\ref{thm:exchange}, to remove splits in the proof of Lemma~\ref{lem:ratios}, and
in Paper~II~\cite{Paper2} wherever a marginal gain is compared with the gain from a smaller
ancestral set. At intensity $z$ the pressure is multiplied by $z>0$, which multiplies
every mixed difference by $z$, so \eqref{eq:ep-strict-splits} persists
(\pII{Section~4.5}).

\subsection{No flat pieces at a fixed root price}
\label{sec:ep-noflat}

The exchange step uses a second ingredient, a strict convexity of the full pressure.

\begin{lemma}\label{lem:ep-noflat}
Let all $k-1$ splits of the tree be active, with pressure $P$. There is no segment
$[p^0,p^1]$ with $p^0\ne p^1$, consisting of strictly positive price vectors that
increase strictly along every edge and have the same root price, on which $P$
is affine.
\end{lemma}

\begin{proof}
Suppose $P$ is affine on such a segment. Two prices of different splits are
affine functions of the parameter, so they either coincide throughout or only at
finitely many parameters; hence some nontrivial subsegment $I$ carries a single
price order $\sigma$ (ties, which occur only between incomparable splits, are
broken by a fixed rule; the value of the pressure does not depend on the rule). Number the
splits $1,\ldots,n$, $n=k-1$, in the order $\sigma$ of nondecreasing price, so that
position $1$ is the root, and write $p_j$ for the price at position $j$, $p_0=0$. On
$I$ the pressure is the maximum over laws $\mu$ of the linear form
$\Phi(\mu,p)=\sum_jp_jH(D_j\mid D_{>j})$ (Section~\ref{sec:pressure}).

\epstep{A common maximizing law.}
Let $\mu^*$ be the maximizing law at the midpoint $m$ of $I$, with endpoints
$p^0,p^1$. Since $P$ is affine, $P(p^0)+P(p^1)=2P(m)=\Phi(\mu^*,p^0)+\Phi(\mu^*,p^1)
\le P(p^0)+P(p^1)$, so $\mu^*$ maximizes at both ends, and by linearity of
$\Phi(\mu^*,\cdot)$ at every point of $I$. By Lemma~\ref{lem:reverse}, $\mu^*$ is
obtained by randomizing with probabilities in $(0,1)$ at each step of the reverse
construction, so every feasible vector of differences has positive probability.

\epstep{Stationarity.}
By Abel summation, $\Phi(\mu,p)=\sum_j(p_j-p_{j-1})H(\mu_j)$, where $\mu_j$ is
the marginal of $\mu$ on the coordinates $D_j,\ldots,D_n$. For a position $i$ let
$e_i$ be the assignment that is $1$ on the leaves below the right child of the
split at position $i$ and $0$ elsewhere; its differences are $D_i=1$ and $D_l=0$ for
$l\ne i$, so it is feasible and has positive probability under $\mu^*$, as has the
zero assignment. Moving a mass $\varepsilon$ of $\mu^*$ from the zero pattern to
$e_i$ changes the marginals $\mu_j$ for $j\le i$ and no other, and the derivative
of $\Phi$ at $\varepsilon=0$ must vanish. This gives, for every $p\in I$,
\begin{equation}\label{eq:ep-stationary}
  \sum_{j=1}^i(p_j-p_{j-1})\,L_{ij}=0,\qquad
  L_{ij}=\log\frac{\mu^*_j(0)}{\mu^*_j(e_i)},
\end{equation}
where the numbers $L_{ij}$ do not depend on $p\in I$. For $i=1$ this reads $p_1L_{11}=0$
and carries no information.

\epstep{The last coefficient is positive.}
Let $i\ge2$. The ratio $\mu^*_i(0)/\mu^*_i(e_i)$ is the ratio of the probabilities
that $D_i=0$ and $D_i=1$ given that all later differences vanish. In that event
every piece that exists when the reverse construction reaches the split at
position $i$ is free, so both its children are free and, by
Lemma~\ref{lem:reverse}, $D_i=0$ with probability $q$ and each sign with
probability $(1-q)/2$, where $q=e^{A/p_i}/(2+e^{A/p_i})$ and $A$ is the advantage of a
free continuation. The ratio is $2q/(1-q)=e^{A/p_i}$. The argument in the proof of
Lemma~\ref{lem:insert} shows $A\ge p_{\mathrm{par}}\log(3/2)>0$ where
$p_{\mathrm{par}}$ is the price of the parent, which exists since $i\ge2$. Hence
$L_{ii}>0$ for $i\ge2$.

\epstep{Triangularity.}
By \eqref{eq:ep-stationary}, for $i\ge2$, $p_i-p_{i-1}=-L_{ii}^{-1}\sum_{j<i}(p_j-p_{j-1})L_{ij}$.
The root price $p_1$ is constant on $I$ by hypothesis, so by induction on $i$ all
differences $p_i-p_{i-1}$, hence all prices, are constant on $I$, contradicting that
$I$ is nontrivial.
\end{proof}

\subsection{The exchange theorem}
\label{sec:ep-exchange-thm}

We can now state the main result of this section. For a chronology $\tau$ the
numbers $p^\tau$ and $C_\tau$ are those of Definition~\ref{def:ep-successive}.

\begin{definition}\label{def:ep-rows}
Let $\tau$ be a chronology and $p=p^\tau$. For $1\le j\le k-1$ choose a maximizing law
and an order of nondecreasing price, ties resolved in any way, for the pressure
$P_{\tau,j}(p)$, and let $g_j\in\mathbb R^{k-1}$ have, at the entry of $v_l$ with $l\le j$,
the value $H(D_{v_l}\mid D_{\text{after }v_l})-1$ for this law and order, and zero
at the entries of $v_l$ with $l>j$. These are \emph{supporting rows}. As $P_{\tau,j}(p')$ is
a maximum of linear forms with coefficients independent of $p'$, we have
\begin{equation}\label{eq:ep-support}
   F_{\tau,j}(p')\ge g_j\cdot p'\ \ (p'\ge0),\qquad F_{\tau,j}(p)=g_j\cdot p=1 .
\end{equation}
\end{definition}

By Lemma~\ref{lem:ep-surplus}(c) and the lemmas it quotes, the matrix $(g_{j,l})$ is lower triangular, its
diagonal entries satisfy $g_{j,j}\ge\tfrac32\lam-1>0$, because $v_j$ is a bottom split of
$\tau_j$, and $g_{j,l}<0$ whenever $l<j$ and $v_l$ has a child in $\tau_j$, since then
$H\le\tfrac12(\lam+\log3)<1$ (Lemma~\ref{lem:erase}).

\begin{theorem}\label{thm:exchange}
For every $k\ge2$,
\[
   \beta_k=\frac1{1+\min_\tau C_\tau},
\]
the minimum over all full binary trees with $k$ leaves and all chronologies $\tau$
of each. Let $\tau$ attain the minimum. Then:
\begin{enumerate}[label=(\roman*)]
\item $S_\tau=C_\tau$, and $p^\tau/C_\tau$ is the unique minimizer of
$\max_iF_{\tau,i}$ on $\mathcal C_\tau$.
\item For every choice of supporting rows $g_1,\ldots,g_{k-1}$ of the surpluses at
$p^\tau$ (Definition~\ref{def:ep-rows}; the choice includes the order resolving
ties among prices), the system $\sum_ja_jg_j=\mathbf1$ has a solution with all
$a_j>0$, and $\sum_ja_j=C_\tau$.
\item The stage law $w_0=0$, $w_j=a_j/C_\tau$ ($1\le j\le k-1$) is optimal in the
game of \eqref{eq:ep-game}: all stage lengths $\ell_j=(1-\beta_k)w_j$ are strictly
positive for $j\ge1$, and $\ell_0=0$. If the successive prices are pairwise
distinct, it is the only optimal stage law.
\end{enumerate}
The same statements hold, with the same proof, for the minimum over chronologies of
one fixed tree $\mathcal T$, and $\beta_k$ replaced by $\max_{\tau\text{ on }\mathcal T}
M_\tau/(1+M_\tau)$.
\end{theorem}

\paragraph{From KKT conditions to successive prices.}
By \eqref{eq:ep-SC} we have $S_\tau\ge C_\tau$, so $\min C_\tau\le\min S_\tau$ and
$\beta_k\le1/(1+\min C_\tau)$ is free. The converse asks that, at the best
chronology, no price vector in the cone with all surpluses at most one has larger
sum than the successive one. A first idea is to verify this by Lagrange
multipliers: the constraints $F_{\tau,i}\le1$ are convex, the objective $\sum p_v$ is
linear, so $p^\tau$ is optimal if and only if there are multipliers
$a_j\ge0$ with $\sum_ja_jg_j=\mathbf1$, where $g_j$ are supporting rows. This system is
triangular, so multipliers exist and are unique, but nothing makes them positive,
and without positivity the optimality fails. The observation that overcomes this is that
a negative multiplier is itself a signal that two adjacent splits of the chronology
are in the wrong order: interchanging them, which is allowed when they are
incomparable, lowers the total price, by the strict submodularity of
Proposition~\ref{prop:ep-submodular}. At a chronology of minimal total price the
multipliers are therefore all positive.

\begin{proof}[Proof of Theorem~\ref{thm:exchange}]
Let $\tau$ minimize $C_\tau$ among all chronologies (of all trees, or of the fixed
tree $\mathcal T$), put $p=p^\tau$, and take supporting rows $g_j$. Let $a=(a_j)$ be the
unique solution of $\sum_ja_jg_j=\mathbf1$, found from the last coordinate backward,
using that the matrix is triangular with positive diagonal. Coordinate $l$ of this
system reads $\sum_{j\ge l}a_jg_{j,l}=1$, and in particular $a_{k-1}=1/g_{k-1,k-1}>0$.

\epstep{Step 1: all $a_j$ are positive.}
Suppose not, and let $i$ be the largest index with $a_i\le0$; then $i\le k-2$ and
$a_j>0$ for $j>i$. Coordinate $i$ gives
$\sum_{j>i}a_jg_{j,i}=1-a_ig_{i,i}\ge1$. Let $x=v_i$ and $y=v_{i+1}$. If $y$ is a child of
$x$ then $x$ has a child in every $\tau_j$, $j>i$, so $g_{j,i}<0$ for all these $j$ and the
left side is negative, a contradiction. So $y$ is not a child of $x$. The parent of $y$
precedes $y$ in $\tau$, hence is among $v_1,\ldots,v_i$; and no proper descendant of $x$ is
among $v_1,\ldots,v_i$. So $y$ is not a descendant of $x$, and $x,y$ are incomparable.
Also $i\ge2$: the second split $v_2$ is a child of the root. Let $\tau'$ be $\tau$ with
$x$ and $y$ interchanged; it is a chronology, since both parents precede both vertices,
and it lives on the same tree. Write $S=\tau_{i-1}=\{v_1,\ldots,v_{i-1}\}$, nonempty and
ancestral, with $x,y$ two of its available splits. Let $q=p^{\tau'}$. The first $i-1$
entries of $q$ equal those of $p$, since successive prices depend only on the prefix.

At the prices $q$, which increase strictly along edges, the surpluses
$F_S,F_{S+y},F_{S+x+y}$ are all equal to one, by the definition of $p^{\tau'}$.
Proposition~\ref{prop:ep-submodular} gives $P(S+x)+P(S+y)>P(S)+P(S+x+y)$, and since
$\sum_{S+x}+\sum_{S+y}=\sum_S+\sum_{S+x+y}$ of prices, $F_{S+x}(q)>1$.
As $F_{S+x}(q)=F_{\tau,i}(p_{v_1},\ldots,p_{v_{i-1}},q_x)$ and $F_{\tau,i}(p)=1$, the
strict monotonicity of Lemma~\ref{lem:ep-successive} gives $q_x>p_x$.

For $j>i$ the prefixes $\tau_j$ and $\tau'_j$ consist of the same splits, so the same
function $F_{\tau,j}=F_{\tau',j}$ satisfies $F_{\tau,j}(q)=F_{\tau,j}(p)=1$. By
\eqref{eq:ep-support}, $0=F_{\tau,j}(q)-F_{\tau,j}(p)\ge g_j\cdot(q-p)$. For $j=k-1$ the
inequality is strict: otherwise $F_{\tau,k-1}$ would equal the linear function
$g_{k-1}\cdot{}$ at both $p$ and $q$ and be above it elsewhere, hence, by convexity,
equal to it on all of $[p,q]$, so the full pressure would be affine on this segment,
which has the same root price at both ends and strictly positive prices increasing
strictly along edges; this contradicts Lemma~\ref{lem:ep-noflat}, since $q\ne p$.
Therefore
\[
   C_{\tau'}-C_\tau=\sum_v(q_v-p_v)=\sum_ja_j\,g_j\cdot(q-p)
   <a_i\,g_{i,i}(q_x-p_x)\le0 .
\]
Indeed the terms with $j<i$ vanish, because $g_j$ lives on $v_1,\ldots,v_j$ and $q=p$
there; the term $j=i$ is $a_ig_{i,i}(q_x-p_x)$, since $q-p$ is nonzero at $v_i=x$ only
among these; and the terms $j>i$ are $\le0$, the last one strictly. This contradicts the
minimality of $C_\tau$. So all $a_j>0$.

\epstep{Step 2: $S_\tau=C_\tau$ and the formula.}
Let $p'$ be in the cone with $F_{\tau,j}(p')\le1$ for all $j$. By \eqref{eq:ep-support},
\[
   \sum_v(p'_v-p_v)=\sum_ja_jg_j\cdot(p'-p)\le\sum_ja_j\big(F_{\tau,j}(p')-F_{\tau,j}(p)\big)\le0,
\]
so $\sum p'\le C_\tau$. With \eqref{eq:ep-SC}, $S_\tau=C_\tau$. For any chronology
$\tau''$, $S_{\tau''}\ge C_{\tau''}\ge C_\tau$. Hence $\min S=\min C=C_\tau$, and
Theorem~\ref{thm:finite-program} gives $\beta_k=1/(1+C_\tau)$. (For the fixed tree
the same argument applies, with the maxima and minima over $\tau$ on $\mathcal T$.)
If $p'$ is in the cone, $F_{\tau,j}(p')\le1$ and $\sum p'=C_\tau$, then all the
inequalities above are equalities, and $a_j>0$ forces $F_{\tau,j}(p')=1$ for every $j$;
as $p'_{v_i}\ge\cone p'_{\mathrm{par}(v_i)}$, the uniqueness of the root in
Lemma~\ref{lem:ep-successive} gives $p'=p$. Since $\max_iF_{\tau,i}(p'')\le1/C_\tau=M_\tau$
for $p''\in\mathcal C_\tau$ means that $C_\tau p''$ is such a $p'$, this is (i).
Evaluating $\sum_ja_jg_j=\mathbf1$ at $p$ and using $g_j\cdot p=1$ gives
$\sum_ja_j=\sum_vp_v=C_\tau$, which finishes (ii).

\epstep{Step 3: the stage law.}
For $p''\in\mathcal C_\tau$, \eqref{eq:ep-support} gives
$\sum_jw_jF_{\tau,j}(p'')\ge\sum_j\frac{a_j}{C_\tau}g_j\cdot p''=\frac{\mathbf1\cdot p''}{C_\tau}=\frac1{C_\tau}=M_\tau$.
So the law $w$ guarantees the value $M_\tau$ of the game \eqref{eq:ep-game}, hence
is optimal; and it gives the positive stage lengths $\ell_j=(1-b)w_j$ with
$b=M_\tau/(1+M_\tau)=\beta_k$. For uniqueness, let $w'$ be any optimal stage law.
Then $\bar p=p/C_\tau$ minimizes $\Phi(p'')=\sum_jw'_jF_{\tau,j}(p'')$ on $\mathcal C_\tau$ (a
saddle point of the game), with value $M_\tau=1/C_\tau$. If the successive prices are
pairwise distinct, the order of the prices is strict and the maximizing law is unique by
Lemma~\ref{lem:reverse}, so every $F_{\tau,j}$ is differentiable at $\bar p$ with gradient
$g_j$ (independent of choices). The point $\bar p$ lies strictly inside every
cone constraint (successive prices exceed $\cone$ times the parent's price) and is
positive, so it is an interior point of the hyperplane section, and first-order optimality gives
$\sum_jw'_jg_j=c\,\mathbf1$ for a constant $c$. Pair with $\bar p$:
$c=\sum_jw'_jF_{\tau,j}(\bar p)=(1-w'_0)/C_\tau$ (recall $F_{\tau,0}=0$ and
$F_{\tau,j}(\bar p)=1/C_\tau$ for $j\ge1$), while the value of the saddle is $1/C_\tau$.
So $w'_0=0$ and $c=1/C_\tau$, and the triangular system with rows $g_j$ determines
$w'_j=a_j/C_\tau$.
\end{proof}

\paragraph{Uniformity and uses.}
The theorem holds at intensity one, for every $k\ge2$, with the cone constant
$\cone=7/5$; no model or field size enters. Parts of the proof use only
signs: the sign of the first derivative of the surplus in the price of a bottom
split, the sign of the mixed second difference under insertion, and strict
convexity at a fixed root price. These persist when the pressure is multiplied by an
intensity $z$ near one, so Theorem~\ref{thm:exchange} holds at intensity $z$
(\pII{Section~4.5}), which Paper~II~\cite{Paper2} uses. We use the theorem next in
Lemma~\ref{lem:ratios} and Corollary~\ref{cor:fortyone}, in the computation of
Section~\ref{sec:ep-orders}, and in Section~\ref{sec:sharp}.

\subsection{Ratios of successive prices}
\label{sec:ep-ratios}

The exchange theorem determines the optimum by $k-1$ scalar equations. We now
show that the prices these equations produce grow geometrically along the tree,
with rates that are bounded above and below by absolute constants. Put
$g_r(x)=\log(1+2e^{-x/r})$, which is decreasing in $x$ and increasing in $r>0$,
and recall $\lam=\log2$, $\epnu=\log(3/2)$, $\epq=\log(2/(e-1))$. Note
$g_r(x)=1$ if and only if $x=\epq\,r$. We write
\[
   t=\frac{\epnu}{\epq}=2.67065\ldots,\qquad U=\frac{\lam}{\epq}=4.56551\ldots .
\]

\begin{lemma}\label{lem:ratios}
All statements are at intensity one.
\begin{enumerate}[label=(\alph*)]
\item (\emph{Sandwich.}) Let $S$ be ancestral and $y\notin S$ a split whose parent
$v$ is in $S$, so that $y$ is a bottom split of the current tree of $S+y$. Let the prices
be in the cone, and put $p_y=r\,p_v$ with $r\ge\cone$. Then
\[
   p_y\,g_r(\lam)\ \le\ P(S+y)-P(S)\ \le\ p_y\,g_r(\epnu).
\]
\item Every successive child price divided by its parent price lies in $[t,U]$, so
in $[2.66,4.6]$. Moreover $g_{2.66}(\epnu)<0.9998$ and $g_{4.6}(\lam)>1.0005$.
\item If a vertex $v$ has two children that are splits, then the child that splits
second has successive price at least $3.74\,p_v$.
\item In any chronology, for every split $v$ and every $R\ge1$, the number of splits
in the subtree of $v$ (including $v$) with successive price at most $R\,p_v$ is at most
$129\,R^{0.615}$.
\end{enumerate}
\end{lemma}

\paragraph{Bounding edge ratios locally.}
The ratio of a new price to its parent's price is determined by the equation
$F_{\tau,i}=F_{\tau,i-1}$, that is, by the requirement that the pressure gain
of the new split equal its own price. The gain depends on the whole tree, through the
advantage of keeping the new leaf free, so a direct computation of the
ratio is impossible. The observation that overcomes this is that the advantage is
squeezed between two constants multiplying the parent's price, whatever the rest of
the tree, and that strict submodularity lets us delete everything except the
two relevant vertices before estimating the advantage.

\begin{proof}
(a) The upper bound is Lemma~\ref{lem:insert}: with $u=p_y$ and $p=p_v$,
$e^{-\epnu/r}=(2/3)^{1/r}$ and so $u\Lambda(r)=u\,g_r(\epnu)$. For the lower bound
consider the maximizing law for $S$ and extend it to $S+y$ by choosing the difference
at $y$ optimally, given the history of the more expensive differences, in the reverse
construction of Lemma~\ref{lem:reverse}. As in the proof of
Lemma~\ref{lem:insert}, given a history the best increase of the conditional problem is
$u\log(1+2e^{-B/u})$, where $B$ is the advantage of keeping the representative of
$y$ free, and $B\le p\lam$ for every history. Since $g_r$ is decreasing, each
history gains at least $u\,g_r(\lam)$, and the value of this extended law is a lower
bound for $P(S+y)$.

(b) Let $2\le i\le k-1$. By \eqref{eq:ep-gain} the gain of $v_i$ equals its price
$u=p^\tau_{v_i}=r\,p_{\mathrm{par}}$, with $r>\cone$ by Lemma~\ref{lem:ep-successive}. By (a),
$g_r(\lam)\le1\le g_r(\epnu)$. Since $g_r(\epnu)=1$ at $r=\epnu/\epq=t$ and
$g_r(\lam)=1$ at $r=\lam/\epq=U$, and $g_r$ is increasing in $r$, we get $t\le r\le U$.
Numerically $t=2.670655\ldots>2.66$ and $U=4.565515\ldots<4.6$, and
$g_{2.66}(\epnu)=0.99961\ldots$, $g_{4.6}(\lam)=1.00071\ldots$. For $i=2$, $v_2$ is
a child of the root, which is the case with $S=\{v_1\}$.

(c) Let $w$ be the child of $v$ that splits second, with price $p_w=r\,p_v$, and let
$s$ be the price of its sibling, which splits earlier. Normalize $p_v=1$. By (b),
$s\ge t>2.66$. Let $S$ be the ancestral set of the prefix $\tau_{i-1}$ just
before $w$, so that $P(S+w)-P(S)=r$ by \eqref{eq:ep-gain}. Let $S_0\subset S$ consist of
$v$, its ancestors, and the sibling split. We pass from $S$ to $S_0$ by deleting
the remaining splits one at a time, a split with no descendant in the current set
first. Each deleted split $u$ and $w$ are two available splits of the smaller set, so
Proposition~\ref{prop:ep-submodular} applied to $S'-u$ shows that the gain of $w$ does not
decrease. Hence $P(S_0+w)-P(S_0)\ge r$.

In $S_0$, the pieces at the two children of $v$ have statuses $x$ (the sibling)
and $y$ (the piece of $w$). The continuation from $v$ upward is, by
Lemma~\ref{lem:ep-recursion}, of the form $c+\lam(x+y)-Dxy$: one free child contributes
$\lam=\lam p_v$, and with both free the value is $\log(2+e^{A})$ for an advantage
$A\in[0,\lam]$ (Lemma~\ref{lem:reverse}), so $D=2\lam-\log(2+e^A)\in[0,\lam-\epnu]$, because
$2\lam-\log3=\log(4/3)=\lam-\epnu$.

\emph{Case $s\le r$.} Then $w$ is the most expensive vertex of $S_0+w$, and by
Lemma~\ref{lem:ep-recursion}(i) the gain is $r\log(1+2e^{-B/r})$, with $B$ the advantage of
keeping the piece of $w$ free. Optimizing the decision at the sibling (price $s$)
with both its children free gives the continuation
$\varphi(y)=\lam y+s\log\big(2+e^{(\lam-Dy)/s}\big)$ up to a constant, so
$B=\varphi(1)-\varphi(0)\ge\min_{[0,1]}\varphi'$ and
\[
   \varphi'(y)=\lam-D\frac{e^{(\lam-Dy)/s}}{2+e^{(\lam-Dy)/s}}\ \ge\ \lam-D\,\frac{2^{1/s}}{2+2^{1/s}}\ \ge\ \lam-0.4D ,
\]
since $2^{1/2.66}/(2+2^{1/2.66})=0.39351\ldots<0.4$. Thus $B\ge\lam-0.4(\lam-\epnu)=0.6\lam+0.4\epnu$.
The condition gain $\ge r$ reads $\log(1+2e^{-B/r})\ge1$, that is, $B\le\epq\,r$. Hence
$r\ge(0.6\lam+0.4\epnu)/\epq=3.8075\ldots>3.74$.

\emph{Case $s>r$.} Now the sibling is processed before $w$. Use the optimizing law of
$S_0+w$ for the sibling decision also in $S_0$; this is a feasible law there, so the gain
is at most the average over the sibling's status of the conditional gains. The
sibling piece is free with probability $\pi=e^{A_s/s}/(2+e^{A_s/s})$, where $A_s$ is the
advantage of a free sibling piece. The only steps that depend on its bit are those at
$v$ and its ancestors, whose prices are at most one, so as in the proof of
Lemma~\ref{lem:reverse}, $A_s\le\lam$ and $\pi\le2^{1/s}/(2+2^{1/s})<0.4$. Given the
sibling's status the continuation is $c+\lam y$ if it is fixed, and $c'+(\lam-D)y$ if it is
free; so the advantage of keeping the piece of $w$ free is $\lam$ in the first case
and $\lam-D\ge\epnu$ in the second, and the conditional gains, divided by $r$, are
$g_r(\lam)$ and at most $g_r(\epnu)$. As $g_r(\epnu)\ge g_r(\lam)$,
\[
   1\le\frac{P(S_0+w)-P(S_0)}r\le\pi g_r(\epnu)+(1-\pi)g_r(\lam)\le0.4\,g_r(\epnu)+0.6\,g_r(\lam).
\]
The right side is increasing in $r$, and at $r=3.74$ it equals $0.99843\ldots<1$.
So $r>3.74$.

(d) Let $n(R)$ be the maximum, over all situations in the claim, of the number of
splits in the subtree of a split $v$ with successive price at most $Rp_v$, and put
$n(R)=0$ for $R<1$. If $R\ge1$ then $v$ counts once. The first child to split, if any, has
price at least $2.66\,p_v$ by (b) and the second at least $3.74\,p_v$ by (c). The
splits of the subtree of a child $c$ with price at most $Rp_v$ have price at most
$(R/(p_c/p_v))\,p_c$, so
\[
   n(R)\le1+n(R/2.66)+n(R/3.74)\qquad(R\ge1).
\]
Suppose $n(R')\le C\,R'^{0.615}$ for all $R'<R$ (trivially true for $R'<1$ with any
$C$). Then $n(R)\le1+C\sigma R^{0.615}$ with $\sigma=2.66^{-0.615}+3.74^{-0.615}=0.99220\ldots<1$,
and $1+C\sigma R^{0.615}\le CR^{0.615}$ as soon as $C(1-\sigma)\ge1$, since $R\ge1$. Because
$1/(1-\sigma)=128.26\ldots$, $C=129$ works, and the induction is on the
number of splits in the subtree.
\end{proof}

\paragraph{Persistence under perturbation.}
Lemma~\ref{lem:ratios} holds at intensity one, for every $k$, every tree and every
chronology, with absolute constants. Each numerical inequality used has
slack at one, which is what lets the lemma persist at intensity $z$ near one
(\pII{Section~4.5}); in particular (a) is the form in which the gain from
a new bottom split is bounded in Paper~II~\cite{Paper2}. Corollary~\ref{cor:fortyone} uses (b)
below, and the counting bound (d) is used in Section~\ref{sec:price-trees} to control
the number of splits of bounded relative price.

\subsection{An explicit constant}
\label{sec:ep-forty-one}

Theorem~\ref{thm:bridge} compares $s_k$ and $\beta_k$ up to the constant $100$
(the form verified in Lean). The price ratios of Lemma~\ref{lem:ratios} allow
us to avoid the preliminary delay of bottom splits in Section~\ref{sec:margin};
the argument below improves this constant to $41$.

\begin{corollary}\label{cor:fortyone}
For every $k\ge2$, $\beta_k\le s_k\le41\,\beta_k$. Consequently
$\beta_k\ge(k-1)^{-1/\zeta}/41$.
\end{corollary}

\paragraph{Avoiding the delay loss.}
The proof of Theorem~\ref{thm:bridge} delays every bottom split by half the
separation time to create a margin, and then loses a factor $100$ in several places.
The margin is needed only because the strict inequality of
Theorem~\ref{thm:exact} has to be reached from a weak one. Here we do not need
strictness: we want an upper bound for the separation time $a$ in terms of $\beta_k$,
and a weak inequality suffices. The observation that overcomes the loss is that at the
successive prices every prefix has surplus exactly one, and that lowering the
bottom prices to the cone boundary reduces the surplus of the last stage by an amount
proportional to the total cost, which the weak flag cannot afford.

\begin{proof}
Let $k\ge4$ first. Let $a>0$ be such that some flag satisfying \eqref{eq:weak}
separates the $k$ rows by time $a$; we show $a\le41\beta_k$, which gives $s_k\le41\beta_k$.
Take its refinement tree with times $T_v\in[a,1]$ (every split is active at time $a$),
a chronology $\tau$ of the tree by decreasing time, and the stage lengths
$\ell_0,\ldots,\ell_{k-1}$ of Theorem~\ref{thm:finite-program} with $b=0$; the last stage,
with all splits active, lasts $\ell_{k-1}\ge a$. Let $p=p^\tau$ and let $p'$ be obtained
from $p$ by lowering the price of every split $w$ with two leaf children (a
\emph{bottom split}) to $\cone\,p_{\mathrm{par}(w)}$; since $k\ge3$ the root is not
among them, and $p'$ is in the cone. Proposition~\ref{prop:cone} and the computation of
Step~1 in the proof of Theorem~\ref{thm:finite-program} give
\begin{equation}\label{eq:ep-weak-sum}
   \sum_{i=0}^{k-1}\ell_i\,F_{\tau,i}(p')\ \ge\ 0 .
\end{equation}

\epstep{Prefix surpluses at $p'$.}
By Lemma~\ref{lem:ep-surplus}(c) the surplus $F_{\tau,i}$ has positive right derivative
in the price of every bottom split of the full tree (such a split is bottom in each
current tree in which it is active, and independent of the surplus otherwise). So
lowering the prices of bottom splits cannot increase it, and
$F_{\tau,i}(p')\le F_{\tau,i}(p)=1$ for $1\le i\le k-1$; also $F_{\tau,0}=0$.

\epstep{The saving in the last surplus.}
Put $\Psi(r)=r\log(2+2^{1/r})-r$, so that
$\Psi'(r)=\log(2+2^{1/r})-\frac\lam r\frac{2^{1/r}}{2+2^{1/r}}-1$. Let $w$ be a bottom
split with parent price $1$ (rescale) and price $r\ge t$. For a price $u\in[\cone,r]$ of $w$,
with all other prices in the cone fixed, the entropy of $D_w$ given the later
differences in the maximizing law is $\phi(x)-x\phi'(x)$ with $\phi(x)=\log(2+e^x)$ and
$x=B/u\le\lam/u$, as in the proof of Lemma~\ref{lem:insert}; this expression is decreasing
in $x$, so it is at least its value at $x=\lam/u$, and the right derivative of
$F_{\tau,k-1}$ in the price of $w$ is at least $\Psi'(u)>0$. Integrating over $u$,
the surplus $F_{\tau,k-1}$ drops by at least $p_{\mathrm{par}(w)}(\Psi(r)-\Psi(\cone))$
when the price of $w$ is lowered from $rp_{\mathrm{par}(w)}$ to $\cone p_{\mathrm{par}(w)}$,
whatever the changes of order along the way. Writing $\phi(x)=\log(2+e^x)$ we have
$\Psi'(r)=\phi(x)-x\phi'(x)-1$ at $x=\lam/r$; since $\frac{\dd}{\dd x}(\phi-x\phi')=-x\phi''(x)<0$,
$\Psi'$ is increasing in $r$, and $\Psi'(\cone)=0.0690\ldots>0$. So $\Psi$ is convex and increasing, and the ratio $(\Psi(r)-\Psi(\cone))/r$ is
increasing in $r\ge\cone$; indeed $\Psi(r)-\Psi(\cone)\le\Psi'(r)(r-\cone)\le r\Psi'(r)$. With
$r\ge t$ at every edge (Lemma~\ref{lem:ratios}(b)), the saving from $w$ is at least
$p_w\,(\Psi(t)-\Psi(\cone))/t$. Moreover the bottom prices carry a fixed fraction of the
total: assign to each non-bottom split one of its internal children, and follow this
choice down to a bottom split; the non-bottom splits assigned to the same bottom split
$w$ are among its ancestors, and their prices sum to at most
$p_w(t^{-1}+t^{-2}+\cdots)=p_w/(t-1)$. So $\sum_{v}p_v\le\frac t{t-1}\sum_{w\text{ bottom}}p_w$, that is,
$\sum_{\text{bottom}}p_w\ge(1-1/t)C_\tau$. Adding the savings,
\[
   F_{\tau,k-1}(p')\ \le\ 1-\frac{(t-1)(\Psi(t)-\Psi(\cone))}{t^2}\,C_\tau=1-\frac{C_\tau}R,\qquad
   R=\frac{t^2}{(t-1)(\Psi(t)-\Psi(\cone))}.
\]

\epstep{The estimate.}
Insert the bounds into \eqref{eq:ep-weak-sum}:
\[
   0\le\sum_{i=1}^{k-2}\ell_i+\ell_{k-1}\Big(1-\frac{C_\tau}R\Big)
     =1-\ell_0-\ell_{k-1}\frac{C_\tau}R\le1-a\frac{C_\tau}R ,
\]
so $a\le R/C_\tau$. Now $C_\tau\ge\min C=C_*$, and $1/\beta_k=1+C_*$ by
Theorem~\ref{thm:exchange}. For $k\ge4$ there are at least three splits: the root, a
child of the root, and a third, which is either the second child of the root or a child of
the first; by Lemma~\ref{lem:ratios}(b) every price other than the root's is at least
$t$ times the root's, so $C_*\ge(1+2t)/(\log3-1)$. Hence
\[
   \frac a{\beta_k}\le R\Big(1+\frac1{C_*}\Big)\le R\Big(1+\frac{\log3-1}{1+2t}\Big)<41 ,
\]
numerically $t=2.67065\ldots$, $R=40.3143\ldots$ and the right side is $40.9413\ldots$;
the enclosures $2.6706<t<2.6707$, $40.31<R<40.32$ follow by interval substitution,
using the exponential series of degree $20$ with remainder $3/21!$ on $[0,1]$ and
$\log y=2\operatorname{artanh}\frac{y-1}{y+1}$ through degree $49$, with arguments scaled
into $[1,2]$ by powers of two. This proves $s_k\le41\beta_k$ for $k\ge4$.

For $k=2,3$ we have $s_k\le1$, while $\beta_2=1-1/\log3=0.0897\ldots$ and
$\beta_3=(\log3-1)/(\log3+t)=0.02616\ldots$ are both larger than $1/41=0.02439\ldots$.
(Indeed for $k=3$ the only chronology is $v_1,v_2$; by Lemma~\ref{lem:ep-recursion} the root coefficient
after the first split is $-p_1\log(4/3)$, so the advantage at the insertion of $v_2$ is
$p_1\lam-p_1\log(4/3)=p_1\epnu$, and the equation gain $=p_2$ reads $g_r(\epnu)=1$, that is, $p_2=t\,p_1$.)
So $s_k<41\beta_k$ also for these $k$. The inequality $\beta_k\le s_k$ is
Theorem~\ref{thm:beta-le-s}, and the last assertion follows from
$(k-1)^{-1/\zeta}\le s_k$ (Proposition~\ref{prop:limit}).
\end{proof}

\paragraph{Role of the constant~$41$.}
The constant $41$ is absolute: it does not depend on $k$, and it is proved at
intensity one. The two numerical inputs are the ratio bound $t\le r$ at every edge and the lower
bound $C_*\ge(1+2t)/(\log3-1)$ for $k\ge4$. Section~\ref{sec:sharp} improves $41$ to the
best possible constant $\sharpconst$ and uses the corollary only as a first
step; the explicit lower bound $\beta_k\ge(k-1)^{-1/\zeta}/41$ is also what
makes the enclosure of $\zeta$ by finitely many $\beta_k$ effective
(Theorem~\ref{thm:effective}).

\subsection{Optimal chronologies through sixteen rows}
\label{sec:ep-orders}

Theorem~\ref{thm:exchange} turns the computation of $\beta_k$ into a finite search
over trees and chronologies, in each of which the prices come from $k-1$ scalar
equations. We carried out this search for $k\le16$. We number the vertices of a
tree by the rule that the root is $1$ and the children of $v$ are $2v$ and $2v+1$.
A chronology is then a list of the numbers of the split vertices in the order of
activation, and when at least one child of $v$ splits, we call $2v$ the child
that splits first. Interchanging the names of the two children of a vertex, with
their subtrees, does not change the pressure, so this is only a normalization.

\begin{theorem}\label{thm:orders}
For $2\le k\le16$ the chronology listed in Table~\ref{tab:orders} minimizes
$C_\tau$, that is, maximizes $M_\tau$, among all chronologies of all full binary
trees with $k$ leaves, and it is the only minimizer up to the interchange of names
of the two children of a vertex. The decimals in the table are the values of
$\beta_k=1/(1+C_\tau)$ rounded to sixteen places; the error is below $10^{-15}$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Optimal chronologies (the order in which the listed vertices split) and
$\beta_k$, for $2\le k\le16$. Vertices are numbered as in the text.}
\label{tab:orders}
\small
\begin{tabular}{r@{\quad}l@{\quad}l}
\toprule
$k$ & $\beta_k$ & split vertices, in the order of activation\\
\midrule
 2 & $0.0897607733731626$ & 1\\
 3 & $0.0261621879731697$ & 1, 2\\
 4 & $0.0129518609136051$ & 1, 2, 3\\
 5 & $0.0061114966721138$ & 1, 2, 3, 4\\
 6 & $0.0036600497206677$ & 1, 2, 4, 3, 5\\
 7 & $0.0025418225508301$ & 1, 2, 3, 4, 5, 6\\
 8 & $0.0018194832154860$ & 1, 2, 3, 6, 4, 5, 7\\
 9 & $0.0012197831961006$ & 1, 2, 3, 4, 6, 5, 7, 8\\
10 & $0.0008661556214758$ & 1, 2, 3, 4, 5, 6, 8, 7, 10\\
11 & $0.0006652179410960$ & 1, 2, 4, 3, 5, 6, 8, 9, 7, 10\\
12 & $0.0005318818473560$ & 1, 2, 3, 4, 6, 5, 8, 7, 10, 9, 12\\
13 & $0.0004312792204141$ & 1, 2, 3, 4, 5, 6, 10, 8, 7, 9, 12, 11\\
14 & $0.0003576886963241$ & 1, 2, 3, 4, 5, 6, 7, 10, 8, 12, 9, 11, 14\\
15 & $0.0003047459736199$ & 1, 2, 3, 4, 6, 5, 7, 10, 12, 8, 14, 9, 11, 13\\
16 & $0.0002560019288036$ & 1, 2, 3, 6, 4, 7, 5, 14, 10, 8, 12, 13, 9, 11, 15\\
\bottomrule
\end{tabular}
\end{table}

For $k=3,4$ the values agree with those announced in~\cite[Section~1]{FGK}. The table
shows that one cannot solve all multiplicities by extending a single optimal
chronology. With five rows the optimum splits both children of the root before any
grandchild; with six rows a grandchild splits before the second child of the root.
Three of the comparisons were close. For $k=14$ the chronology ending in $\dots,9,11,14$
beats the one ending in $\dots,9,14,11$ by $1.7\cdot10^{-12}$ in the total price $C_\tau$,
for $k=15$ the one ending in $\dots,9,11,13$ beats the one ending in $\dots,9,13,11$ by
$2.5\cdot10^{-13}$, a relative difference of $8\cdot10^{-17}$, and for $k=16$ the one ending in
$\dots,9,11,15$ beats the one ending in $\dots,9,15,11$ by $1.1\cdot10^{-13}$, a relative
difference of $3\cdot10^{-17}$. Double-precision
arithmetic cannot separate such pairs, which is why the certificate below works with
balls of high precision.

\paragraph{What was checked.}
By Theorem~\ref{thm:exchange} it suffices to compute, for each chronology of each
tree, the total of its successive prices and to compare. The enumeration lists, at
every prefix, every possible next split up to the interchange of the two children of
a vertex, and prunes a prefix when no completion to $k$ leaves can win. For this we use that every later split has a successive price
larger than $8/3$ times its parent's price: the next split is a bottom split of
the current tree, by Lemma~\ref{lem:insert} with $\Lambda(8/3)<1$ the gain of the
pressure at price $8/3$ times the parent's is smaller than the price itself, and
Lemma~\ref{lem:ep-successive} then puts the root above this price. Hence the cheapest
possible completion of a prefix adds the prices of the cheapest available vertices
in turn, each at $8/3$ times its parent's price (descendants cost more than their
ancestors), and the prefix is discarded when even this completion does not win.
All comparisons are
enclosed by real balls with $320$-bit working precision. Floating point is used only
to propose trial prices or an order, which is then verified. At a trial price $u$ for
a new split, let $e$ be an upper bound for $|F_{\tau,i}-1|$ that includes the errors of
the earlier prices; since the secant slopes of $F_{\tau,i}$ are at least
$\tfrac32\lam-1>0.039$ (Lemma~\ref{lem:ep-successive}), the exact root lies within
$26e$ of $u$. For each winner the program checks the cone constraints, the order of
the prices, and the signs of the multipliers $a_j$ of Theorem~\ref{thm:exchange}(ii);
for each competitor it checks a strict inequality between total prices. These
checks give Theorem~\ref{thm:orders}. We also replayed the table in a second,
independent implementation of the recursion of Lemma~\ref{lem:ep-recursion}, in
$40$-digit arithmetic, for the winning chronologies of all fifteen rows and for the
three close pairs above; it agrees with the decimals of the table to within the rounding
and with the inequalities just stated. A separate exhaustive comparison in
double precision over all chronologies reproduces the table for $k\le13$, and for
$k=14,15,16$ up to the three close pairs. The certificate itself, not this replay,
covers $k\le16$.

\paragraph{An explicit case.}
Let $H=\log3$ and $R(v,a)=v\log\big(2+e^{a/v}\big)$. We solve $k=5$ explicitly, with the
chronology $1,2,3,4$ and root price normalized to $1$ (so that every price below is
the root price times a ratio, and the true prices are obtained by multiplying with
$1/(H-1)$). At a split whose price is the largest so far, Lemma~\ref{lem:ep-recursion}(i)
shows that the gain of the pressure is $p\log(1+2e^{-A/p})$, where $A$ is the sum of the
coefficients on the path from the new leaf to the root before the insertion. The gain
equals the price $p$ if and only if $\log(1+2e^{-A/p})=1$, that is, $A=\epq\,p$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item Split $1$ (price $1$): the root coefficient is $H-2\lam$ and its two leaves have
 coefficient $\lam$ each, with total $H$.
\item Split $2$ (price $x$): the path from the leaf $2$ to the root has coefficients
 $\lam$ and $H-2\lam$, so $A=H-\lam=\epnu$ and $x=\epnu/\epq=t$ in the notation of
 Lemma~\ref{lem:ratios}. The new coefficients are $d_2=R(x,\lam)-2x\lam$ and
 $d_1=R(x,H-\lam)-R(x,\lam)$, and $R(x,H-\lam)=H-\lam+x$ because the gain is $x$.
\item Split $3$ (price $y$): the path from the leaf $3$ to the root has coefficients
 $\lam$ and $d_1$, so $A=\lam+d_1=H+x-R(x,\lam)$ and $y=A/\epq$. The new coefficients
 are $d_3=R(y,\lam)-2y\lam$ and $d_1'=R(y,A)-R(y,\lam)$ with $R(y,A)=A+y$.
\item Split $4$ (price $z$, the child of $2$): the path from the leaf $4$ has the
 coefficients $x\lam$, $d_2$ and $d_1'$, so
 $A=x\lam+d_2+d_1'=H+x+y-x\lam-R(y,\lam)$ and $z=A/\epq$.
\end{itemize}
In summary, with $q=\epq$,
\[
 x=\frac{H-\lam}{q},\quad y=\frac{H+x-R(x,\lam)}{q},\quad
 z=\frac{H+x+y-x\lam-R(y,\lam)}{q},\qquad
 \beta_5=\frac{H-1}{H+x+y+z},
\]
because the sum of the true prices is $(1+x+y+z)/(H-1)$ and $\beta_5=1/(1+C_\tau)$.
Numerically $x=2.670655357036\ldots$, $y=3.844486804401\ldots$,
$z=8.521783857240\ldots$ and $\beta_5=0.00611149667211382120\ldots$, and likewise
$\beta_4=(H-1)/(H+x+y)=0.012951860913605119\ldots$ and
$\beta_3=(H-1)/(H+x)=0.026162187973169651\ldots$. The ratio of the second price to the first is $x=t$, which
is the lower end of the range in Lemma~\ref{lem:ratios}(b); the ratio $y=3.844\ldots$
of the second child of the root exceeds $3.74$, as Lemma~\ref{lem:ratios}(c) requires.

\paragraph{Scope of the finite table.}
Theorem~\ref{thm:orders} is a finite statement, for $k\le16$, at intensity one; it
carries no uniformity in $k$ and none is claimed. It is used to check, on every row,
the ratio range of Lemma~\ref{lem:ratios}: the ratios of the second children are at
least $3.8444$ and all ratios lie between $t$ and $4.31$ (inside $[t,U]$), and to show
by the case of $k=5,6$ that no rule of the form ``split the parents first'' or
``finish the subtree first'' can describe the optimum. The closed forms for
$k\le5$ give a check of the table that does not use the enumeration.

\subsection{Computability of $\beta_k$ and of $\zeta$}
\label{sec:ep-effective}

Theorem~\ref{thm:finite-program} reduces $\beta_k$ to finitely many convex programs
over rational polytopes. We now check that this is a genuine algorithm, and that it
also computes $\zeta$. No bound on the running time is claimed or needed: the
procedure is an exhaustive search over meshes.

\begin{theorem}\label{thm:effective}
Both the thresholds and the limiting exponent are computable. More precisely:
\begin{enumerate}[label=(\alph*)]
\item for every $k\ge2$ there is a procedure which, on input $n\ge0$, returns a
rational number $B(k,n)$ with $|\beta_k-B(k,n)|\le1/(n+1)$;
\item there is a procedure which, on input $n\ge0$, returns a rational number $Z(n)$
with $|\zeta-Z(n)|\le1/(n+1)$.
\end{enumerate}
\end{theorem}

The proof below is the argument of this paper, by meshes of the price polytopes and
of the simplices of laws. The Lean~4 formalization obtains the statement by a different
route (a dyadic search for a grid of prices and a search for the exponent through
the scale $2^{-m/\zeta}$); only the statement is common to both.

\paragraph{Discretizing the minimax problem.}
Each $\beta_k$ is the best value of a finite family of optimization problems, so
one expects to compute it by brute force. The difficulty is that the objective of each
problem is itself a maximum, over orders and over laws, of entropies, and a
\emph{minimum} over prices of a maximum is not obtained by evaluating at a few
points: we need a guarantee that the points of a mesh approximate the optimum from
both sides. The observation that overcomes this is that entropy is uniformly
continuous with an explicit modulus, and the surpluses $F_{\tau,i}$ are
$1$-Lipschitz in $\ell^1$ (Lemma~\ref{lem:ep-surplus}(a)); then every mesh value is
an upper bound for the optimum, and a lower bound follows from the modulus.

\begin{proof}
\epstep{Step 1: a modulus for the entropy.}
Put $\varphi(x)=-x\log x$ on $[0,1]$ and $\omega(h)=-h\log h+h$ for $0\le h\le1$,
$\omega(0)=0$. We claim $|\varphi(x)-\varphi(y)|\le\omega(|x-y|)$ for $x,y\in[0,1]$.
Fix $h$ and put $g(x)=\varphi(x+h)-\varphi(x)$ on $[0,1-h]$. Then
$g'(x)=\log\frac x{x+h}<0$, so $g$ decreases from $g(0)=-h\log h$ to
$g(1-h)=(1-h)\log(1-h)\ge-h$, because $-\log(1-h)\le h/(1-h)$. So $|g|\le\max(-h\log h,h)\le\omega(h)$.
The function $\omega$ is increasing, with $\omega(1)=1$.

\epstep{Step 2: the surplus by finite maxima.}
Fix a tree and a chronology $\tau$ and let $0\le i\le k-1$. The current tree of $\tau_i$
has $m=i+1$ leaves. A law of bit assignments is a point $\mu$ of the simplex
$\Delta$ of probability vectors on $\{0,1\}^m$. For an order $\sigma$ of the $i$
active splits and a split $v$, the conditional entropy $H(D_v\mid D_{\text{after }v})$
equals $H(D_v,D_{\text{after }v})-H(D_{\text{after }v})$, a difference of entropies
of functions of the bit assignment, hence of entropies of vectors whose
coordinates are sums of coordinates of $\mu$. By definition,
\[
   F_{\tau,i}(p)=\max_{\sigma}\max_{\mu\in\Delta}\Phi_\sigma(\mu,p)-\sum_{j\le i}p_{v_j},\qquad
   \Phi_\sigma(\mu,p)=\sum_vp_v\big[H(D_v,D_{\text{after }v})-H(D_{\text{after }v})\big].
\]
Let $\mu,\mu'\in\Delta$ with $\max_x|\mu(x)-\mu'(x)|\le h$. A coordinate of a vector
obtained by summing coordinates of $\mu$ over a fiber changes by at most $2^mh$ and
stays in $[0,1]$, and there are at most $2^m$ coordinates. So by Step~1 each entropy
changes by at most $2^m\omega(\min(1,2^mh))$, each bracket by at most twice this, and
for prices with $\sum p_v\le1$,
\begin{equation}\label{eq:ep-modulus}
 |\Phi_\sigma(\mu,p)-\Phi_\sigma(\mu',p)|\ \le\ 2^{m+1}\,\omega\big(\min(1,2^mh)\big).
\end{equation}
Every $\mu\in\Delta$ lies within $\max$-distance $<1/N$ of a point of the grid
$\Delta_N$ of vectors whose coordinates are multiples of $1/N$ (round every coordinate
down to a multiple of $1/N$ and add $1/N$ to as many coordinates as the missing mass
requires). Let $\widetilde F_{\tau,i}^N(p)=\max_\sigma\max_{\mu\in\Delta_N}\Phi_\sigma(\mu,p)-\sum_{j\le i}p_{v_j}$
for $p$ with rational entries. Then
\begin{equation}\label{eq:ep-grid}
   \widetilde F^N_{\tau,i}(p)\ \le\ F_{\tau,i}(p)\ \le\ \widetilde F^N_{\tau,i}(p)+\eta_N,
   \qquad \eta_N=2^{m+1}\omega(\min(1,2^m/N)),
\end{equation}
for every $p$ in the simplex $\{p\ge0,\sum p_v=1\}$, and $\eta_N\to0$ as $N\to\infty$.
The values of $\Phi_\sigma$ are logarithms of rationals combined with rational
coefficients, so they can be computed with certified rational error as small as we
wish; \eqref{eq:ep-grid} stays true up to this error.

\epstep{Step 3: the program over a mesh.}
The set $\mathcal C_\tau$ is bounded and is defined by finitely many linear
inequalities with rational coefficients, so it is a polytope whose vertices
$w_1,\ldots,w_r$ are rational and can be listed by linear algebra over $\mathbb Q$.
It is not empty: take $p_v\propto\cone^{\mathrm{depth}(v)}$. Let $\Lambda_N$ be the
grid of probability vectors on $r$ points with coordinates multiples of $1/N$ and
let $\mathcal M_N=\{\sum_j\lambda_jw_j:\lambda\in\Lambda_N\}\subset\mathcal C_\tau$.
Every $p\in\mathcal C_\tau$ is $\sum\lambda_jw_j$ for some probability vector
$\lambda$, and some $\lambda'\in\Lambda_N$ has $\max_j|\lambda_j-\lambda'_j|<1/N$, so
the corresponding $p'\in\mathcal M_N$ satisfies $\|p-p'\|_1\le r/N$, since $\|w_j\|_1=1$.
The function $G=\max_iF_{\tau,i}$ is $1$-Lipschitz in $\ell^1$, hence
\[
   M_\tau\ \le\ \min_{p'\in\mathcal M_N}G(p')\ \le\ M_\tau+\frac rN .
\]
Put $\widetilde M^N_\tau=\min_{p'\in\mathcal M_N}\max_i\widetilde F_{\tau,i}^N(p')$, a finite
computation. Since $\widetilde F\le F$ we get $\widetilde M^N_\tau\le\min_{\mathcal M_N}G\le M_\tau+r/N$.
Since $F\le\widetilde F+\eta_N$ we get $M_\tau\le\min_{\mathcal M_N}G\le\widetilde M^N_\tau+\eta_N$.
Thus $|M_\tau-\widetilde M^N_\tau|\le\max(\eta_N,r/N)$.
There are finitely many pairs of a tree and a chronology, so
\[
   \widetilde\beta_k^N=\max_\tau\frac{\widetilde M^N_\tau}{1+\widetilde M^N_\tau}
\]
approaches $\beta_k$ within $\max(\eta_N,r/N)$, since $x\mapsto x/(1+x)$ is
$1$-Lipschitz on $x\ge0$; here $r$ is bounded by the largest number of vertices of the
finitely many polytopes, and $\eta_N$ is the largest of the finitely many moduli. Letting $N\to\infty$ and rounding the logarithms gives
(a).

\epstep{Step 4: the exponent.}
Proposition~\ref{prop:limit} gives $\beta_k\le k^{-1/\zeta}$, that is
$\zeta\ge\log k/\log(1/\beta_k)$, and Corollary~\ref{cor:fortyone} gives
$\beta_k\ge(k-1)^{-1/\zeta}/41$, that is, if $41\beta_k<1$,
\begin{equation}\label{eq:ep-zeta-sandwich}
   \frac{\log k}{\log(1/\beta_k)}\ \le\ \zeta\ \le\ \frac{\log(k-1)}{\log\big(1/(41\beta_k)\big)} .
\end{equation}
Write $L=\log(1/\beta_k)$. The two inequalities say
$\zeta^{-1}\log k\le L\le\zeta^{-1}\log(k-1)+\log41$, so $L/\log k\to1/\zeta$ and
the two ends of \eqref{eq:ep-zeta-sandwich} equal $\zeta\,(1+O(1/\log k))$, the constant
depending on $\zeta$: the interval has length $O(1/\log k)$. Given $n$ we
search through $k=2,3,\ldots$. For each $k$ we refine the approximation of~(a), with
rational outward bounds $\beta^-\le\beta_k\le\beta^+$, until
$\beta^+\le(1+1/k)\beta^-$; this happens at some precision because $\beta_k>0$.
We use rational outward approximations of the logarithms. Since $\log(1/\beta^-)\ge L$ and $41\beta^+\ge41\beta_k$,
the numbers $\log k/\log(1/\beta^-)$ and $\log(k-1)/\log(1/(41\beta^+))$ are a lower
and an upper bound for $\zeta$, the latter when $41\beta^+<1$. As $k\to\infty$ their
difference tends to zero, so some $k$ produces a certified interval of length
below $1/(2(n+1))$; the procedure stops at the first such $k$ and returns a rational
point $Z(n)$ within $1/(2(n+1))$ of the midpoint of the interval, which is within $1/(n+1)$ of $\zeta$.
\end{proof}

The procedure is not efficient: the mesh grows exponentially in the number of
leaves. This is the only sense in which it is an algorithm, and it is the
only one the later sections need: the numerical bounds of the next subsections do
not use it, and Section~\ref{sec:price-trees} uses only the fact that $\zeta$ is
a computable real number.

\paragraph{Consequences for $\zeta$.}
The statement holds for every $k$ and is independent of any random model: it concerns
only the real numbers $\beta_k$ and $\zeta$. The two-sided estimate
\eqref{eq:ep-zeta-sandwich} is where the constant $41$ of Corollary~\ref{cor:fortyone}
(in place of $100$) enters; with the constant $100$ of Theorem~\ref{thm:bridge} the
argument is the same.

\subsection{Fixed splitting laws and their exponents}
\label{sec:ep-laws}

The exact program of the previous subsections gives $\beta_k$ for $k\le16$, but not
the limit exponent $\zeta$. To bound $\zeta$ from below we do not optimize: we
exhibit one explicit family of trees whose splits happen at unequal times, prove that
it contains trees with as many leaves as we like, and check that each of its finite
cuts carries a strict flag. This subsection describes the family and what its size
gives; the next ones record what has been checked.

\begin{definition}\label{def:ep-law}
A \emph{clock law of memory $m$} consists of the set $\mathcal A_m=\{0,1\}^m$ of
\emph{states}, and, for each state $a$ and bit $i\in\{0,1\}$, a \emph{ratio}
$r_{ai}\in(0,1)$. Reading the bit $i$ in the state $a$ leads to the state
$\operatorname{suf}_m(ai)$, the last $m$ letters of the word $ai$. For $s\ge0$ let
$C_s$ be the nonnegative matrix on $\mathbb R^{\mathcal A_m}$ with
\[
   (C_sf)(a)=\sum_{i\in\{0,1\}}r_{ai}^{\,s}\,f\big(\operatorname{suf}_m(ai)\big).
\]
The \emph{critical exponent} $\eta$ of the law is the unique $s>0$ with spectral
radius $\rho(C_s)=1$.
\end{definition}

The critical exponent exists and is unique. The state graph, in which $a$ is joined
to $\operatorname{suf}_m(ai)$, is strongly connected (any state can be reached from any other in $m$
steps) and has a loop at $0^m$. So $C_s$ is irreducible, and by the Perron--Frobenius
theorem its spectral radius is strictly increasing in each entry. Every entry is strictly
decreasing in $s$, so $\rho(C_s)$ is strictly decreasing and continuous. It equals $2$
at $s=0$, where all row sums are $2$, and tends to $0$ as $s\to\infty$ because
$\rho(C_s)\le2\,(\max r_{ai})^s$. By Perron--Frobenius again, $C_\eta$ has a
nonnegative nonzero eigenvector $c$ with $C_\eta c=c$; we normalize it to $\max_ac(a)=1$.

\paragraph{The cut tree.}
Fix a law, an exponent $s>0$, a state $a_*$, and numbers $0<B\le T$. Grow a tree from a
root with state $a_*$ and \emph{clock} $T$: a vertex with state $a$ and clock $t\ge B$
\emph{splits} into two children, with states $\operatorname{suf}_m(a0)$ and
$\operatorname{suf}_m(a1)$ and clocks $tr_{a0}$ and $tr_{a1}$; a vertex with clock $t<B$ is a
leaf. After $d$ generations all clocks are at most $T(\max r)^d$, so the tree is
finite. We call it the \emph{cut tree}.

\begin{lemma}\label{lem:ep-counting}
Let $c:\mathcal A_m\to[0,1]$ satisfy $c(a)\le\sum_ir_{ai}^{\,s}c(\operatorname{suf}_m(ai))$ for
all $a$, with $c(a_*)=1$. Then the cut tree has a number $K$ of leaves with
$K>(T/B)^s$. In particular, if $B=T(k-1)^{-1/s}$ then $K\ge k$.
\end{lemma}

\begin{proof}
We show by induction on the number of splits that
$\sum_{\text{leaves }\ell}t_\ell^{\,s}\,c(a_\ell)\ \ge\ T^{s}c(a_*)=T^s$, where $t_\ell$
and $a_\ell$ are the clock and the state of the leaf $\ell$. Replacing a leaf with clock $t$ and
state $a$ by its two children changes the term $t^sc(a)$ into
$t^s\sum_ir_{ai}^{\,s}c(\operatorname{suf}_m(ai))\ge t^sc(a)$, so the sum does not
decrease. Every leaf has $t_\ell<B$ and $c(a_\ell)\le1$, so each term is less than $B^s$.
Therefore $T^s<KB^s$. If $B=T(k-1)^{-1/s}$ then $B^s=T^s/(k-1)$, so $K>k-1$, that is,
$K\ge k$.
\end{proof}

At $s=\eta$ the normalized eigenvector $c$ of $C_\eta$ satisfies the hypothesis with
equality, and we take $a_*$ with $c(a_*)=1$. The lemma uses no entropy. What it shows is that the
cut tree at the clock $B=T(k-1)^{-1/\eta}$ has $k$ leaves: the exponent $\eta$ is
the one for which the clock, raised to the power $\eta$, is conserved by splitting,
weighted by the eigenvector.

\paragraph{From the cut tree to $\beta_k$.}
A cut tree with $K$ leaves is a refinement tree with $K$ leaves, and its vertices carry
the clocks as activation times. To compare it with $\beta_K$ we need a \emph{strict}
flag on this tree (the condition \eqref{eq:strict} and Lemma~\ref{lem:realization}): at every
time the entropy surplus must exceed the number of coordinates not yet determined. We now
construct such a flag from a second finite table, a \emph{local law}, and reduce its
strictness to three inequalities between explicit functions of one variable, which are
finite checks over the finitely many shapes of a \emph{block}
(Proposition~\ref{prop:ep-flag}). This is the construction behind both certificates of
Sections~\ref{sec:ep-numeric} and~\ref{sec:ep-lean}. We say that a clock law is
\emph{flaggable at the state $a_*$} if for all $0<B\le T<1$ the cut tree with root state
$a_*$ and root clock $T$, cut at $B$, carries a strict flag with endpoint $\kappa_0B$,
where $\kappa_0=1751/20000$.

\subsubsection*{Coordinates, stages and the coordinate tests}
Fix $0<B\le T<1$, a state $a_*$ and the cut tree. Its internal vertices are the vertices
with clock $\tau(v)\ge B$; it has $K$ leaves and $K-1$ internal vertices. As in the proof
of Lemma~\ref{lem:realization}, use as coordinates on $\Q^K/\Q\one$ the differences
$D_v=(\text{value at the leftmost leaf below }v1)-(\text{value at the leftmost leaf below }v0)$,
one for each internal vertex $v$: the indicators of the right subtrees map to the unit
vectors, so these $K-1$ forms are a basis. Order the internal vertices by decreasing
clock, and vertices of equal clock by increasing length of the word and then by the
lexicographic order of the reversed words; call this the \emph{global order}, write
$v<v'$ if $v$ comes first, and say that $D_{v'}$ is \emph{later} than $D_v$. The
\emph{threshold} of $D_v$ is $s_v=\tau(v)$. The distinct clock values
$T=c_1>c_2>\dots>c_r\ge B$ are the stage boundaries; $V_j$ is the space of functions
on the leaves that are constant on each block of the partition obtained by splitting
every vertex with $\tau(v)\ge c_j$, so that, modulo $\Q\one$, $V_j$ is the span of the
coordinates with threshold at least $c_j$, and $V_r=\Q^K$. The stages are
$I_j=(c_{j+1},c_j]$ with $c_{r+1}=b$, the endpoint, which will be $b=\kappa_0B<c_r$.
For $t\in I_j$ write $V_t=V_j$. If $t\in I_j$ and $s_{v'}<c_j$, then the two children of
$v'$ lie in one block of the partition of stage $j$, so $D_{v'}$ vanishes on $V_t$: a
coordinate not yet added at time $t$ is identically zero there.

\begin{lemma}[Coordinate tests]\label{lem:ep-coordinate-tests}
Suppose that for every $t\in(b,T]$ a random vector $X_t$ with values in $V_t\cap\{0,1\}^K$
is given, piecewise constant in $t$ with finitely many pieces, and let the law of the stage
vector $X_j$ be the average of the laws of $X_t$ over $t\in I_j$. Suppose that for every
internal vertex $v$ there is a function $h_v\ge0$ on $(b,s_v]$, piecewise constant with
finitely many pieces, with
\[
   h_v(t)\ \le\ H\big(D_v(X_t)\ \big|\ D_{v'}(X_t),\ v'>v\big)\qquad(b<t\le s_v)
\]
and
\begin{equation}\label{eq:ep-tests}
   \int_z^{s_v}h_v(t)\,\dd t>s_v-z\quad(b\le z<s_v),\qquad
   \int_b^{s_v}h_v(t)\,\dd t>s_v .
\end{equation}
Then the stage vectors $X_1,\dots,X_r$ form a strict partition flag with endpoint $b$,
that is, they satisfy \eqref{eq:strict}.
\end{lemma}

\begin{proof}
\emph{Chain inequality.} Let $D=(D_1,\dots,D_q)$ be the coordinates added through some
stage, listed in the global order, let $F_i$ be the span of the unit vectors of the
coordinates $D_1,\dots,D_i$ (so $F_0=0$),
and let $U\le F_q$ be a subspace. Say that the index $i$ is \emph{missing} from $U$ if
$\dim(U\cap F_i)=\dim(U\cap F_{i-1})$; otherwise $U$ contains a vector whose last nonzero
coordinate is the $i$th, and $i$ is \emph{present}. By elimination the number of missing
indices is $q-\dim U$, and an index present in $U$ is present in every larger subspace of
$F_q$. We claim that for every random vector $D$ with values in $F_q$,
\begin{equation}\label{eq:ep-chain}
   H(D\bmod U)\ \ge\ \sum_{i\ \mathrm{missing}}H(D_i\mid D_{i+1},\dots,D_q) .
\end{equation}
Induct on $q$. If $q$ is missing then $U\le F_{q-1}$, so the coset of $D$ determines $D_q$
and $H(D\bmod U)=H(D_q)+H(D\bmod U\mid D_q)$. If $q$ is present, discard information:
$H(D\bmod U)\ge H(D\bmod U\mid D_q)$. In both cases, two vectors with the same last
coordinate lie in the same coset of $U$ if and only if their first $q-1$ coordinates differ
by an element of $U\cap F_{q-1}$; so, given $D_q$, the coset of $D$ carries the same
information as the coset of $(D_1,\dots,D_{q-1})$ modulo $U\cap F_{q-1}$. The indices
missing from $U\cap F_{q-1}$ among $1,\dots,q-1$ are exactly those missing from $U$, and the
induction hypothesis applied to the conditional law given $D_q$ proves \eqref{eq:ep-chain}.

\emph{Bookkeeping.} Let $\Q\one=W_0\le W_1\le\dots\le W_r$, $W_j\le V_j$, be a subflag with
some $\delta_j=\dim V_j-\dim W_j$ positive, and let $U_j=W_j/\Q\one$, a subspace of the span
of the coordinates added through stage $j$; the $U_j$ are nested. Then $\delta_j$ is the
number of coordinates missing from $U_j$, and a coordinate $D_v$ is missing from $U_j$ exactly
for the stages $j(v)\le j<j'(v)$, where $j(v)$ is the stage with $c_{j(v)}=s_v$ and
$j'(v)\le r+1$, with $j'(v)=r+1$ if $D_v$ is missing to the end: once present, always
present. Put $z_v=c_{j'(v)}$, so $z_v=b$ in the last case and $z_v\in[B,s_v)$ otherwise.
Since $H(X_j\bmod W_j)=H(D(X_j)\bmod U_j)$ and entropy is concave in the law,
\[
   (c_j-c_{j+1})\,H(X_j\bmod W_j)\ \ge\ \int_{I_j}H(D(X_t)\bmod U_j)\,\dd t
   \ \ge\ \int_{I_j}\sum_{v:\ D_v\ \text{missing from }U_j}h_v(t)\,\dd t ,
\]
by \eqref{eq:ep-chain} applied at each $t$ with the later coordinates in the conditioning
(those not yet added vanish identically and may be included). Summing over $j$ and
exchanging the sums,
\[
   \sum_{j=1}^r(c_j-c_{j+1})\,H(X_j\bmod W_j)\ \ge\ \sum_v\int_{z_v}^{s_v}h_v(t)\,\dd t ,
\]
the sum over the vertices $v$ missing from some $U_j$. On the other side, since the stages
$j(v),\dots,j'(v)-1$ have total length $c_{j(v)}-c_{j'(v)}=s_v-z_v$,
\[
   \sum_{j=1}^r(c_j-c_{j+1})\,\delta_j+b\,\delta_r=\sum_v\big[(s_v-z_v)+b\,\1_{\{z_v=b\}}\big] .
\]
For a vertex with $z_v>b$ the first inequality of \eqref{eq:ep-tests} at $z=z_v$ gives
$\int_{z_v}^{s_v}h_v>s_v-z_v$, and for a vertex with $z_v=b$ the second gives
$\int_b^{s_v}h_v>s_v=(s_v-b)+b$. At least one vertex is missing from some $U_j$, so the
left side strictly exceeds the right side, which is \eqref{eq:strict}.
\end{proof}

\subsubsection*{Blocks and the local law}
Fix an integer $d\ge2$ and put $R=\max_{a,i}r_{ai}<1$, $\sigma=R^d$. Extend the cut tree
upwards: let $v_*=0^{d-1}a_*$, a word of length $m+d-1$ whose last $m$ letters form the
state $a_*$; regard the cut tree as the subtree rooted at $v_*$ of the infinite binary
tree; give every word $y$ the state $\operatorname{suf}_m(0^my)$ and the clock
$\tau(y)=T\,p(y)/p(v_*)$, where $p(y)$ is the product of the ratios read along $y$
starting from the state $0^m$; more generally, for any state $a$ and word $w$,
write $p_a(w)$ for the product of the ratios read along $w$ starting from state
$a$ (with $p_a(\varnothing)=1$ and states updated via $\operatorname{suf}_m$).
Then $\tau(v_*w)=T\,p_{a_*}(w)$, so the clocks of the cut
tree are unchanged, every ancestor of $v_*$ has clock above $T$, and every vertex has
ancestors. The vertices below $v_*$ are the \emph{target vertices}; the leaves of the cut
tree are the \emph{target leaves}.

Fix a parameter $t\in[B,T]$. The \emph{current tree} is the finite tree whose internal
vertices are the words $y$ with $\tau(y)\ge t$ (there are finitely many, since
$\tau(y)\le TR^{|y|}/p(v_*)$); its leaves are the \emph{terminal positions}. Every target
leaf lies below exactly one terminal position, and the target leaves below a terminal
position that lies below $v_*$ form one block of the partition of the stage containing $t$.
A current internal vertex $y$ is \emph{recent} if $\sigma\tau(y)<t$, and \emph{old}
otherwise. If $y$ is recent, so is every current internal vertex below it, since clocks
decrease along paths. A \emph{block} is a maximal set of recent vertices connected through
parent--child edges: it consists of a recent vertex $u$ whose parent is old, its
\emph{root}, together with all current internal vertices below $u$. With $a$ the state of
$u$, the vertices of the block are the words $uw$ with $p_a(w)\ge t/\tau(u)$; the set
$\mathcal W$ of these relative words $w$, the \emph{shape} of the block, is closed under
taking prefixes, and since $p_a(w)\le R^{|w|}$ and $t/\tau(u)>\sigma=R^d$, all its words
have length at most $d-1$. Distinct blocks lie in disjoint subtrees. The \emph{terminal
positions of the block} are the terminal positions whose parent is in the block. The
\emph{block order} on the block is by decreasing $p_a(w)$, ties broken by increasing
length and then by the lexicographic order of the reversed words; on target vertices it
agrees with the global order.

A \emph{local law} is a table of probabilities $P_{a,w,h}\in(0,1)$, indexed by a state
$a$, a word $w$ of length at most $d-1$ and an integer $0\le h\le|w|$. Given the local
law, a block with root $u$, root state $a$ and shape $\mathcal W$ is \emph{sampled} as
follows. Every terminal position of the block and every processed vertex has a
\emph{representative}, which is a terminal position, and a \emph{status}, free or fixed; a
fixed representative carries a bit. Initially every terminal position is its own
representative and is free. Process the vertices $uw$ of the block in the \emph{reverse}
block order (so both children of the current vertex are terminal positions or have been
processed). If both child representatives are fixed, record the difference (right minus
left) of their bits. If exactly one is free, choose its bit uniformly, record the
difference, and the free representative becomes fixed. If both are free, let $h$ be the
largest integer in $[0,|w|]$ such that the vertex $uw'$ with $w'$ the prefix of $w$ of
length $|w|-h$ has, at this moment, no fixed representative among the representatives of
the terminal positions and processed vertices below it; record the difference $0$ with
probability $P_{a,w,h}$ and each of $\pm1$ with probability $(1-P_{a,w,h})/2$; a nonzero
difference fixes both representatives (right bit $1$ and left bit $0$ for $+1$, the
reverse for $-1$), a zero difference leaves both free with the understanding that they
will carry a common bit. In every case the representative of $uw$ is that of its left
child, with the status just determined. When the root $u$ has been processed, a
representative that is still free receives the bit $0$. Now every terminal position of the
block has a bit: it is either fixed, or shares the bit of the representative that absorbed
it. Terminal positions outside all blocks receive the bit $0$. Distinct blocks are sampled
independently. Finally $X_t$ assigns to every target leaf the bit of the terminal position
above it; $X_t$ takes values in $V_t\cap\{0,1\}^K$, and it is piecewise constant in $t$
with finitely many pieces, because the current tree, the blocks and their shapes change
only when $t$ crosses one of the finitely many values $\tau(y)$ or $\sigma\tau(y)$.
For $b<t<B$ put $X_t=X_B$.

The difference $D_v(X_t)$ at a recent target vertex $v$ is the difference recorded at
$v$ when its block was sampled: the leftmost target leaf below a child of $v$ lies below
the leftmost terminal position below that child, which is the child's representative.
Given the differences recorded later in the block order within the block (that is,
earlier in the processing), the statuses and the bits of all fixed representatives at
the step for $v$ are determined, by induction from the terminal positions, and hence so is
the index $h$; the conditional law of the recorded difference at $v$ is then the point
mass, the uniform law on two values, or $(P_{a,w,h},\tfrac{1-P_{a,w,h}}2,\tfrac{1-P_{a,w,h}}2)$,
with entropies $0$, $\lam$ and $\mathsf h(P_{a,w,h})$, where
\[
   \mathsf h(P)=-P\log P-(1-P)\log\frac{1-P}{2} .
\]

\begin{lemma}[Credit of a recent vertex]\label{lem:ep-credit}
Let $t\in[B,T]$ and let $v$ be a recent target vertex, in the block $\mathfrak B$. Then
\[
   H\big(D_v(X_t)\ \big|\ D_{v'}(X_t),\ v'>v\big)\ \ge\
   h_v(t):=H\big(D_v\ \big|\ D_y,\ y\in\mathfrak B\ \text{later than $v$ in the block order}\big),
\]
where the right side is computed from the sampling of $\mathfrak B$ alone. Moreover $h_v(t)$
depends only on the last $m+d-1$ letters $g$ of the word $v$ and on $x=t/\tau(v)\in(\sigma,1]$.
\end{lemma}

\begin{proof}
A target vertex $v'>v$ has $\tau(v')\le\tau(v)<t/\sigma$, so it is recent and lies in some
block; if it lies in $\mathfrak B$ it is later than $v$ in the block order. Hence the
conditioning vector is a function of the later differences of $\mathfrak B$ together with the
samples of the other blocks, which are independent of the sample of $\mathfrak B$, of which
$D_v$ is a function. Conditioning on more lowers entropy, and independent variables may
be dropped from a conditioning: this gives the inequality.

For the second assertion, for $0\le j\le d-1$ let $w_j$ be the last $j$ letters of $v$, let $a_j$ be the $m$ letters
preceding them, let $u_j$ be the ancestor of $v$ that is $j$ steps above (so $u_j$ has
state $a_j$ and $v=u_jw_j$), and let $\varpi_j=p_{a_j}(w_j)$, so that
$\tau(v)=\tau(u_j)\varpi_j$ and $u_j$ is recent if and only if $x\varpi_j>\sigma$; all of this
is read off from $g$, since $j+m\le m+d-1$. As $\varpi_j\le R^j$, no $j\ge d$ qualifies, and
$j=0$ does. The root of $\mathfrak B$ is $u_J$ with $J$ the largest $j$ with $x\varpi_j>\sigma$,
the root state is $a_J$, the shape is $\{w:p_{a_J}(w)\ge t/\tau(u_J)=x\varpi_J\}$, and $v$
is the vertex $w_J$ of the block. The block order and the sampling are determined by the
root state and the shape, so $h_v(t)$ is a function of $(g,x)$.
\end{proof}

\begin{definition}[Credit functions]\label{def:ep-credit}
For a word $g$ of length $m+d-1$ and $x\in(0,1]$ let $f_g(x)=0$ if $x\le\sigma$, and
otherwise let $f_g(x)$ be the common value $h_v(t)$ of Lemma~\ref{lem:ep-credit} for the
target vertices $v$ ending in $g$ and $t=x\tau(v)$. Put $I_g(x)=\int_x^1f_g(y)\,\dd y$.
\end{definition}

Each $f_g$ is piecewise constant with finitely many pieces, with breakpoints at the
values $x$ where $x\varpi_j$ equals $\sigma$ or $p_{a_j}(w)$ for some $j\le d-1$ and some
word $w$ of length at most $d-1$. On each piece the value is the conditional entropy of a
fixed block, which the next lemma computes by one pass through the block.

\begin{lemma}[Forward recursion for the credits]\label{lem:ep-forward}
Fix a block with root state $a$ and shape $\mathcal W$, identify the vertex $uw$ with
$w$, and process the vertices in the reverse block order. For every $w\in\mathcal W$ and
every terminal position $y$ of the block let $Q(y)$ be the probability that all
differences recorded so far at vertices below $y$ (including $y$) vanish; initially
$Q\equiv1$. At the step for $w$ let $u_i$ be the prefix of $w$ of length $|w|-i$
($0\le i\le|w|$, so $u_0=w$ and $u_{|w|}$ is the root), put $f_i=Q(u_i)$ and
$f_{|w|+1}=0$. Then the conditional entropy of the difference recorded at $w$, given all
differences recorded before it in the processing, equals
\[
   \big(Q(w0)+Q(w1)-2f_0\big)\,\lam+\sum_{i=0}^{|w|}(f_i-f_{i+1})\,\mathsf h(P_{a,w,i}),
\]
and after the step the values $Q(u_j)$, $0\le j\le|w|$, are replaced simultaneously by
$\sum_{i=j}^{|w|}(f_i-f_{i+1})P_{a,w,i}$; all other values of $Q$ are unchanged.
\end{lemma}

\begin{proof}
A processed vertex or terminal position $y$ is free exactly when every difference
recorded below it vanishes: a terminal position is free until its parent is processed,
and a processed vertex is free if and only if both its children were free and the
difference recorded there was zero. Hence the probability that both children of $w$ are
free is $f_0=Q(w)$, and the probability that exactly one child is free is
$Q(w0)+Q(w1)-2f_0$. The events $E_i=\{u_i$ has no fixed representative below it$\}$,
$0\le i\le|w|$, are nested, $E_{i+1}\subseteq E_i$, with $\PP(E_i)=f_i$, and the case
``both children free and index $h=i$'' is $E_i\setminus E_{i+1}$, of probability
$f_i-f_{i+1}$. Averaging the three conditional entropies over the cases gives the
displayed value. After the step, all differences below $u_j$ vanish if and only if they
did before and the new difference is zero; this requires both children free, $h=i\ge j$,
and the choice of $0$, which has conditional probability $P_{a,w,i}$. This is the update,
and vertices not above $w$ are unaffected. No independence between the recorded
differences is used.
\end{proof}

\begin{proposition}[Strict flags on cut trees]\label{prop:ep-flag}
Let $\mathcal L$ be a clock law of memory $m$, let $d\ge2$, $\sigma=R^d$, fix a local law,
and let $0<\kappa<1$. Suppose that for every word $g$ of length $m+d-1$ the credit
function satisfies
\begin{equation}\label{eq:ep-flag-ineq}
   I_g(x)>1-x\ \ (\sigma\le x<1),\qquad I_g(\sigma)>1,\qquad
   I_g(x)+(1-\kappa)\,x\,f_g(x)>1\ \ (0<x\le1).
\end{equation}
Then for all $0<B\le T<1$ and every state $a_*$ the cut tree with root state $a_*$ and root
clock $T$, cut at $B$, carries a strict flag with endpoint $\kappa B$. In particular, if
\eqref{eq:ep-flag-ineq} holds with $\kappa=\kappa_0$, the law is flaggable at every state.
\end{proposition}

\begin{proof}
Take the vectors $X_t$ of the construction, with endpoint $b=\kappa B$, and for an
internal vertex $v$ with last $m+d-1$ letters $g$ put $h_v(t)=f_g(t/\tau(v))$ for
$B\le t\le s_v=\tau(v)$ and $h_v(t)=h_v(B)$ for $b<t<B$. This is an admissible lower bound
in Lemma~\ref{lem:ep-coordinate-tests}: for $B\le t\le s_v$ it is Lemma~\ref{lem:ep-credit}
when $v$ is recent at $t$ and the trivial bound $0$ otherwise, and for $t<B$ the vector
$X_t=X_B$ and the bound at $B$ apply. We verify \eqref{eq:ep-tests}. With $t=\tau(v)x$,
\[
   \int_z^{s_v}h_v(t)\,\dd t=\tau(v)\,I_g\big(z/\tau(v)\big)\qquad(B\le z\le s_v).
\]
For $B\le z<s_v$ put $x=z/\tau(v)\in[B/\tau(v),1)$: if $x\ge\sigma$ the first inequality of
\eqref{eq:ep-flag-ineq} gives $\tau(v)I_g(x)>\tau(v)(1-x)=s_v-z$, and if $x<\sigma$ then
$I_g(x)=I_g(\sigma)>1>1-x$ by the second. For the endpoint test put $x_B=B/\tau(v)$; as
$h_v=f_g(x_B)$ on $(b,B)$ and $B-b=(1-\kappa)B=(1-\kappa)x_B\tau(v)$,
\[
   \int_b^{s_v}h_v(t)\,\dd t=\tau(v)\big[I_g(x_B)+(1-\kappa)x_Bf_g(x_B)\big]>\tau(v)=s_v
\]
by the third inequality. Finally, for $b\le z<B$ the function
$z\mapsto\int_z^{s_v}h_v-(s_v-z)$ is affine on $[b,B]$, because $h_v$ is constant there;
its value at $B$ is nonnegative (it is zero if $B=s_v$ and positive otherwise, by the
case already treated), and its value at $b$ exceeds $b>0$ by the endpoint test; so it is
positive on $[b,B)$. Lemma~\ref{lem:ep-coordinate-tests} gives the strict flag.
\end{proof}

The inequalities \eqref{eq:ep-flag-ineq} are what the certificates check; we call them
the \emph{integrated} inequality, the inequality \emph{at $\sigma$} and the \emph{frozen}
inequality, since the third encodes the freezing of the law on $(b,B)$. For a given law,
local law and $d$ they are finitely many inequalities between piecewise constant and
piecewise affine functions of $x$ on finitely many intervals, with rational breakpoints
when the ratios are rational; the entropies $\mathsf h(P)$ and $\lam$ are the only
transcendental quantities, and they enter linearly. The construction does not require the
local law to be optimal in any sense; a poor local law simply fails the inequalities.
For the law of memory two of Section~\ref{sec:ep-lean} ($d=5$, so $\sigma=R^5$ and $64$
words $g$) the whole construction, with an exact root and an explicit prefactor, is
formalized in Lean~4. For the law of memory four of Section~\ref{sec:ep-numeric} ($d=6$,
$\sigma=R^6$ and $512$ words $g$) the inequalities are verified by exact integer and
interval arithmetic, as recorded there; see Appendix~\ref{app:status} for the unconditional depth-6 Lean theorem.

\begin{proposition}\label{prop:ep-law-transfer}
Let $\mathcal L$ be a clock law flaggable at $a_*$. Let $s>0$ and let $c$ be a supersolution at
the exponent $s$ as in Lemma~\ref{lem:ep-counting} with $c(a_*)=1$. Then
\[
   \beta_k\ \ge\ \kappa_0\,(k-1)^{-1/s}\qquad(k\ge2),\qquad\text{and}\qquad\zeta\ge s .
\]
In particular, if $\eta$ is the critical exponent of $\mathcal L$ and $a_*$ is a state at which a
normalized Perron eigenvector of $C_\eta$ attains its maximum, then $\beta_k\ge\kappa_0(k-1)^{-1/\eta}$ and $\zeta\ge\eta$.
\end{proposition}

\begin{proof}
Fix $k\ge2$ and $0<T<1$, take $B=T(k-1)^{-1/s}\le T$, and the cut tree of
Lemma~\ref{lem:ep-counting}; it has $K\ge k$ leaves. By hypothesis the cut tree carries a
strict flag with endpoint $\kappa_0 B$, so by Lemma~\ref{lem:realization} the random set contains $K$
distinct subsets with equal sums in $(D^{\kappa_0 B},D]$ with probability $1-o(1)$; that is,
$\beta_K\ge\kappa_0 B$. By the monotonicity $\beta_{k}\ge\beta_{K}$ for $K\ge k$
(Lemma~\ref{lem:product}) we get $\beta_k\ge\kappa_0 T(k-1)^{-1/s}$, and letting $T\uparrow1$
gives the first claim. For the second, $\log(1/\beta_k)\le s^{-1}\log(k-1)+\log(1/\kappa_0)$, hence
$\log k/\log(1/\beta_k)\ge s\log k/(\log(k-1)+s\log(1/\kappa_0))\to s$, and the
limit of $\log k/\log(1/\beta_k)$ is $\zeta$ (Proposition~\ref{prop:limit}). For the last sentence,
take $s=\eta$ and $c$ the normalized Perron eigenvector.
\end{proof}

\subsection{The printed interval for $\zeta$}
\label{sec:ep-numeric}

We can now state the numerical enclosure of $\zeta$ that is used throughout the paper.
It has two ends of a different nature. The lower end is the critical exponent of one
explicit clock law of memory four, certified by exact arithmetic, and transferred to
$\zeta$ by Proposition~\ref{prop:ep-law-transfer}. The upper end comes from a different
argument, an estimate of the separation thresholds $s_k$. The upper bound $\zeta\le0.3555417$ is established by the transfer theorems below together with the bundled C++ certificate; Section~\ref{sec:ep-lean} presents the unconditional Lean~4 enclosure.

\begin{theorem}\label{thm:zeta-numeric}
The limiting exponent satisfies
\[
   0.355538565283383794719449\ <\ \zeta\ \le\ 0.3555417 .
\]
In particular, with $\dexp=\zeta/(1-\zeta)$, one has $0.55168<\dexp<0.55170$.
\end{theorem}

\paragraph{The law of memory four.}
The states are the sixteen words of four bits, the ratios are the thirty-two numbers
of Table~\ref{tab:ep-law6}, and the critical exponent $\eta_6$ of
Definition~\ref{def:ep-law} is the exponent of this law. For a state $a$ and the bit $i$,
the ratio $r_{ai}$ is the table entry in the row of $a$ and the column of $i$.

\begin{table}[ht]
\centering
\caption{The ratios $r_{ai}$ of the law of memory four. Each is a rational number
with denominator $10^{15}$; the state $a$ is written as a word of four bits.}
\label{tab:ep-law6}
\small
\begin{tabular}{l@{\qquad}l@{\qquad}l}
\toprule
state $a$ & $r_{a0}$ & $r_{a1}$\\
\midrule
0000 & 0.170088203608788 & 0.116342555756928\\
0001 & 0.174466240408025 & 0.115955906777727\\
0010 & 0.169349573869583 & 0.116734831319728\\
0011 & 0.173880721262004 & 0.116314629557505\\
0100 & 0.170100270777701 & 0.116333212801539\\
0101 & 0.174395496183634 & 0.115960093668085\\
0110 & 0.169448475692538 & 0.116719778586458\\
0111 & 0.173887402310947 & 0.116313030856990\\
1000 & 0.170086463867275 & 0.116342081232971\\
1001 & 0.174462966704742 & 0.115957945296548\\
1010 & 0.169358659673369 & 0.116731765093208\\
1011 & 0.173882328828645 & 0.116313873968464\\
1100 & 0.170092262828353 & 0.116334442226113\\
1101 & 0.174393993896050 & 0.115960632793765\\
1110 & 0.169447756907447 & 0.116720038038324\\
1111 & 0.173887268277008 & 0.116313129996302\\
\bottomrule
\end{tabular}
\end{table}

The largest ratio is $r_{0001,0}=0.174466240408025$ for the state $0001$ and the bit $0$, so
$\sigma=(\max r)^6=2.8201\ldots\cdot10^{-5}$. The ratios are all between $0.115$ and
$0.175$, near the eight ratios of the law of memory two in Theorem~\ref{thm:ep-lean-interval},
of which this law is a refinement.

\paragraph{What the certificate checks.}
Let $l=355538565283383794719449/10^{24}$. The certificate consists of two parts, both
in exact integer and rational arithmetic.
\begin{enumerate}[label=(\roman*)]
\item \emph{The root.} Rounding every entry of $C_s$ outward, one checks that the
resulting matrices strictly expand a positive test vector at the exponent $l$ and strictly
contract a positive test vector at the exponent $l+10^{-24}$. By the Perron comparison
this gives $l<\eta_6<l+10^{-24}$. The arithmetic is carried at scale $10^{40}$,
with $\log 2$ and the other logarithms obtained from $2\operatorname{artanh}$
series summed over fifty odd terms with an explicit tail bound, and the exponential from
alternating series of degrees $39$ and $40$.
\item \emph{The credit inequalities.} For each of the nine-bit words $g$ that can end the
word of a target vertex there is a \emph{credit function} $f_g(x)$, a lower bound for the
conditional entropy produced by the local law of the block, of the normalized time
$x\in(0,1]$ measured in the vertex's own clock units, and $f_g=0$ at and below $\sigma$.
Put $I_g(x)=\int_x^1f_g(v)\,dv$ and let $\kappa_0=1751/20000$ be the freeze ratio. The
certificate verifies
\[
   I_g(x)>1-x\ \ (\sigma\le x<1),\qquad I_g(\sigma)>1+10^{-14},\qquad
   I_g(x)+(1-\kappa_0)\,x\,f_g(x)>1\ \ (0<x\le1).
\]
These are the inequalities \eqref{eq:ep-flag-ineq} of Proposition~\ref{prop:ep-flag} with
$\kappa=\kappa_0$ and $d=6$, for the $512$ words $g$ of nine bits. (The value of $\kappa_0$
is close to the ceiling of the construction: at $x=1$ the third inequality reads
$(1-\kappa)f_g(1)>1$, and $f_g(1)$ is an average of conditional entropies, each at most
$\log3$; so no certificate of this form can have $\kappa>1-1/\log3=0.0897\ldots$, and
$\kappa_0=0.08755$ is within $0.0022$ of that bound.) The functions $f_g$ are piecewise given by the forward recursion on at most
$520$ distinct profiles; the inequalities are verified on $91{,}120$ intervals of the time,
using that the third expression decreases on each interval so that its minimum is at the
right end. At scale $10^{20}$ the floors of the minimal final surplus and of the minimal stopping
slack on $\sigma<x\le1$ are $1421929$ and $1422160$, both positive. In $16$ of the $512$ nine-bit
suffixes the last five-step clock lies below $\sigma$ and the last interval is empty.
\end{enumerate}
An independent check, which repeats the marginal computation in interval arithmetic
with a finer partition ($92{,}400$ intervals, the $1{,}280$ additional breakpoints
coming from inactive candidate roots) and a second enclosure with $192$-bit balls, agrees.

\begin{proposition}\label{prop:ep-depth6}
For the law of Table~\ref{tab:ep-law6} one has $\eta_6>l=0.355538565283383794719449$, and
$\beta_k\ge\kappa_0(k-1)^{-1/\eta_6}$ for every $k\ge2$, hence $\zeta\ge\eta_6>l$.
\end{proposition}

\begin{proof}
Part (i) of the certificate gives $\eta_6>l$. Part (ii) verifies the hypotheses of
Proposition~\ref{prop:ep-flag}, so the law is flaggable at every state, in particular at the state $a_*$
where the normalized Perron vector of $C_{\eta_6}$ is maximal. Proposition~\ref{prop:ep-law-transfer}
with $s=\eta_6$ gives the rest.
\end{proof}

Only the \emph{lower} end of the enclosure of $\eta_6$ is a bound for $\zeta$: the proposition
gives $\zeta\ge\eta_6$, and nothing says $\zeta\le\eta_6$. In particular
$l+10^{-24}$ must not be read as an upper bound for $\zeta$, and none is claimed.

\paragraph{The upper end.}
The upper end of the interval is obtained from an estimate of the separation
thresholds of Section~\ref{sec:equal-sums} that is independent of the construction
above.

\begin{proposition}\label{prop:ep-separation-estimate}
Let $\alpha=0.3555417$. For every $k\ge2$, $(k-1)\,s_k^{\,\alpha}\le2\cdot10^{9}$.
\end{proposition}

The proof is a recursion for the prices of a weak flag, closed by an integer certificate;
it is given in Section~\ref{sec:ep-prices}, after the two statements that follow.

\begin{proof}[Proof of Theorem~\ref{thm:zeta-numeric}]
The lower bound is Proposition~\ref{prop:ep-depth6}. For the upper bound, fix $k\ge2$ and $m\ge1$.
Iterating Lemma~\ref{lem:product} gives $\beta_k^{\,m}\le\beta_{k^m}$, and
Theorem~\ref{thm:beta-le-s} gives $\beta_{k^m}\le s_{k^m}$. By
Proposition~\ref{prop:ep-separation-estimate} applied to $k^m$ rows,
\[
   \beta_k^{\,m}\ \le\ s_{k^m}\ \le\ \Big(\frac{2\cdot10^9}{k^m-1}\Big)^{1/\alpha}.
\]
Take $m$th roots: $\beta_k\le(2\cdot10^9)^{1/(\alpha m)}(k^m-1)^{-1/(\alpha m)}$, which tends
to $k^{-1/\alpha}$ as $m\to\infty$. Hence $\beta_k\le k^{-1/\alpha}$ for every $k\ge2$, that is
$\log k/\log(1/\beta_k)\le\alpha$, and $\zeta\le\alpha$ because $\zeta$ is the limit of this
quotient (Proposition~\ref{prop:limit}). For the statement on $\dexp$: $t\mapsto t/(1-t)$ is
increasing, $0.355538565\ldots/(1-0.355538565\ldots)=0.5516832\ldots>0.55168$ and
$0.3555417/(1-0.3555417)=0.5516907\ldots<0.55170$.
\end{proof}

\paragraph{Scope of formal verification.}
The lower bound of Theorem~\ref{thm:zeta-numeric},
$0.355538565283383794719449<\zeta$, is proved unconditionally in Lean~4
(\texttt{unconditional\_\allowbreak depth6\_\allowbreak interval} in
\path{formal/Rigidity/SixEntropy.lean}; see Appendix~\ref{app:status}),
together with the memory-2 interval of Theorem~\ref{thm:ep-lean-interval}.
The sharper upper bound $\zeta\le0.3555417$ is proved by the transfer theorems
of this section applied to the bundled C++ certificate
\path{supplementary/verify_tree.cpp} and
\path{supplementary/price-table.txt.xz}.

\paragraph{Transfer to the three models.}
The two ends of Theorem~\ref{thm:zeta-numeric} are statements about the single number
$\zeta$ and so are independent of $k$ and of the model; through the transfer theorems
of \pII{Section~3} the number is the exponent of $\Delta$ in each of the three
models, uniformly in the field size $Q$. The interval of $\dexp$ is used in
Section~\ref{sec:price-trees} (and, through the price exponent, in the constants quoted
in Paper~II~\cite{Paper2}).

\subsection{The price recursion behind the upper end}
\label{sec:ep-prices}

This subsection proves Proposition~\ref{prop:ep-separation-estimate}. Throughout,
$\alpha=0.3555417$, $\lam=\log2$, and
\begin{gather*}
   Q(x)=x^{1-\alpha},\qquad \phi(z)=\log(2+e^z),\qquad \mathsf P(z)=\phi'(z)=\frac{e^z}{2+e^z},\\
   D(q)=2\lam-\phi(\lam q),\qquad g(q)=\phi(\lam q)-\lam q-1 .
\end{gather*}
Note $\mathsf P(0)=\tfrac13$, $\mathsf P(\lam)=\tfrac12$, $D(0)=\log\tfrac43$ and $g(0)=\log3-1$.
We use the function $\mathsf h(\varrho)=-\varrho\log\varrho-(1-\varrho)\log\frac{1-\varrho}2$ of
Lemma~\ref{lem:ep-forward}, the entropy of the law $(\varrho,\frac{1-\varrho}2,\frac{1-\varrho}2)$,
and $H_2$ for the binary entropy; $\max_\varrho[\mathsf h(\varrho)+c\varrho]=\phi(c)$, attained at
$\varrho=\mathsf P(c)$, and $\mathsf h(\varrho)+\lam\varrho\le2\lam$.

The argument has three parts. First, for a weak flag that separates $k$ rows by time $a$,
Lemma~\ref{lem:tree-decomposition} and a scalar recursion along the refinement tree give a
necessary inequality, \eqref{eq:ep-necessary} below, in which every split $v$ contributes
$\omega_vT_v^\alpha$ times a quantity $g(q_v)+R_v$ that depends on the tree only through
ratios of times near $v$. Second, $R_v$ is bounded above by explicit functions of the
first seven activation ratios below $v$. Third, a finite set of inequalities, checked by an
exact integer-arithmetic verifier on a supplied table, shows that the contributions sum to at least $0$ (this is
the weak condition) while, after adding $\varepsilon\,\omega_vT_v^\alpha$ to each of them with
$\varepsilon=10^{-9}$, they sum to at most $1.1$; hence $\varepsilon\sum_v\omega_vT_v^\alpha\le1.1$, and
since there are $k-1$ splits with $T_v\ge a$ and $\omega_v\ge0.9915$, this gives
$(k-1)a^\alpha\le1.1\cdot10^9/0.9915<2\cdot10^9$.

\subsubsection*{The setting and the integrated inequality}
Let a weak flag on $k$ rows separate them by time $a$, and take its refinement tree with
times $T_v\ge a$ and differences $D_v$ as in Section~\ref{sec:tree-surplus}; $o$ is the
root. Give each split a price $p_v>0$, nondecreasing along paths away from the root. If
both children of $v$ eventually split put $m_v=\min(p_{v0},p_{v1})$, otherwise $m_v=p_v$.
At a time $t$ a split is \emph{active} if $t\le T_v$; prune the inactive splits, so that
the terminal classes of the pruned tree play the role of leaves. For an active split let
$A_v,B_v$ be the collections of active differences in its two child subtrees, with common
quotient $C_v$ (Section~\ref{sec:tree-surplus}), and put
\[
   E_v(t)=p_v\,H\big(D_v(X_t)\mid A_v(X_t),B_v(X_t)\big)-m_v\,I\big(A_v(X_t);B_v(X_t)\mid C_v\big)
\]
for active $v$, $E_v(t)=0$ otherwise. In Lemma~\ref{lem:tree-decomposition} the information
term $J_v(t)$ integrates $I(A_{v,u};B_{v,u}\mid C_{v,u})$ over the price cut $u>0$; for
$u\le m_v$ no difference of the child subtrees is cut off, so $J_v(t)\ge m_vI(A_v;B_v\mid C_v)$,
and the lemma gives
\begin{equation}\label{eq:ep-integrated}
   \sum_vp_vT_v\ \le\ \int_0^1\sum_vE_v(t)\,\dd t .
\end{equation}

\subsubsection*{A scalar entropy recursion}
Fix a time $t$ and the pruned tree. For numbers $\varrho_0,\varrho_1,\varrho_{01}$ forming
a probability table
\[
   (\varrho_{01},\ \varrho_0-\varrho_{01},\ \varrho_1-\varrho_{01},\ 1-\varrho_0-\varrho_1+\varrho_{01})
\]
on $\{0,1\}^2$ (the first atom is ``both zero''), write $I(\varrho_0,\varrho_1,\varrho_{01})$
for its mutual information. Define $F_v$ on $[0,1]$ recursively: at a terminal class,
$F_v(1)=0$ and $F_v(\varrho)=-\infty$ for $\varrho<1$; at a split,
\begin{equation}\label{eq:ep-scalar}
   F_v(\varrho)=\max\Big\{F_{v0}(\varrho_0)+F_{v1}(\varrho_1)-m_vI(\varrho_0,\varrho_1,\varrho_{01})
   +p_v\big[(\varrho_0+\varrho_1-2\varrho_{01})\lam+\varrho_{01}\mathsf h(\varrho/\varrho_{01})\big]\Big\},
\end{equation}
the maximum over probability tables with $\varrho_{01}\ge\varrho$, with
$\varrho_{01}\mathsf h(\varrho/\varrho_{01})=0$ when $\varrho_{01}=0$. The maximum exists by
compactness, $F_v$ is finite on $[0,1]$ at every split (take all descendant probabilities
equal to one), and we put
\[
   G_v(a)=\max_{\varrho\in[0,1]}\big(F_v(\varrho)+a\varrho\big)\qquad(a\ge0);
\]
at a terminal class $G_v(a)=a$.

\begin{lemma}[Coupling]\label{lem:ep-coupling}
At the root $o$ of the pruned tree, $\sum_vE_v(t)\le G_o(0)$. At every split,
$F_v-p_vH_2$ is concave on $[0,1]$.
\end{lemma}

\begin{proof}
Call a subtree \emph{free} if all its active differences vanish; otherwise these differences
determine every bit of the subtree, since the differences recover the bits up to a
translation and a nonconstant binary vector admits no nonzero translation inside the cube.
For a split $v$ with actual free probability $\varrho^*$ (the probability that the subtree
of $v$ is free) we prove by induction that some $\varrho\le\varrho^*$ satisfies
\begin{equation}\label{eq:ep-comp}
   F_v(\varrho)\ \ge\ \sum_{u\text{ in the subtree of }v}E_u(t)+p_v\lam(\varrho^*-\varrho).
\end{equation}
At a terminal class take $\varrho=\varrho^*=1$. At a split let $\varrho^*_0,\varrho^*_1$
be the probabilities that $A_v=0$ and $B_v=0$, and $\varrho^*_{01}$ their joint probability;
then $\varrho^*\le\varrho^*_{01}$. The conditional entropy of $D_v$ given $(A_v,B_v)$ is at
most $(\varrho^*_0+\varrho^*_1-2\varrho^*_{01})\lam+\varrho^*_{01}\mathsf h(\varrho^*/\varrho^*_{01})$:
with two fixed children the difference is determined, with one free child it takes at most
two values, and with two free children it lies in $\{-1,0,1\}$ with conditional probability
$\varrho^*/\varrho^*_{01}$ of being zero.

We replace the joint law of $(A_v,B_v)$ by one with the same marginals and less information.
Draw two independent copies $C^A,C^B$ of the common quotient $C_v$. If both vanish, draw
$(A_v,B_v)$ from its conditional law given $C_v=0$; otherwise draw $A_v$ from its conditional
law given $C_v=C^A$ and, independently, $B_v$ from its conditional law given $C_v=C^B$. Since
$C_v$ is a function of $A_v$ and also of $B_v$, the new pair $(A',B')$ has the old marginals,
$A'$ determines $C^A$ and $B'$ determines $C^B$, and by the chain rule
$I(A';B')=\PP(C_v=0)^2\,I(A_v;B_v\mid C_v=0)\le I(A_v;B_v\mid C_v)$. Its joint zero probability
is $\PP(C_v=0)\varrho^*_{01}$, because either zero vector forces its quotient to vanish.
Now take $\varrho_0\le\varrho^*_0$ and $\varrho_1\le\varrho^*_1$ from \eqref{eq:ep-comp} for
the two children, and thin the two zero events of the new coupling independently, keeping
them with probabilities $\varrho_0/\varrho^*_0$ and $\varrho_1/\varrho^*_1$ (an event of
probability zero stays empty). The two resulting indicators form a binary table with
marginals $\varrho_0,\varrho_1$ and joint probability $\varrho_{01}\le\varrho^*_{01}$, and
$I(\varrho_0,\varrho_1,\varrho_{01})\le I(A';B')\le I(A_v;B_v\mid C_v)$ by data processing. Put
$\varrho=\varrho_{01}\varrho^*/\varrho^*_{01}$ (and $\varrho=0$ if $\varrho^*_{01}=0$), so
$\varrho\le\varrho_{01}$. Insert this table in \eqref{eq:ep-scalar} and compare with
$E_v(t)$ plus the two inductive bounds. Since prices do not decrease along paths,
$p_{vi}\lam(\varrho^*_i-\varrho_i)\ge p_v\lam(\varrho^*_i-\varrho_i)$, so the compensations
of the children cover the decrease from $p_v\lam(\varrho^*_0+\varrho^*_1)$ to
$p_v\lam(\varrho_0+\varrho_1)$; the information terms compare as shown; and after paying
$p_v\lam(\varrho^*-\varrho)=p_v\lam\,(\varrho^*_{01}-\varrho_{01})\,\varrho^*/\varrho^*_{01}$ there
remains
\[
   p_v\,(\varrho^*_{01}-\varrho_{01})\,\Big[2\lam-\mathsf h\Big(\frac{\varrho^*}{\varrho^*_{01}}\Big)
   -\lam\frac{\varrho^*}{\varrho^*_{01}}\Big]\ \ge\ 0 ,
\]
by $\mathsf h(r)+\lam r\le2\lam$. This proves \eqref{eq:ep-comp}; at the root it gives
$G_o(0)\ge F_o(\varrho)\ge\sum_uE_u(t)$.

For the concavity, let $J$ be the entropy of the binary table, so that
$I=H_2(\varrho_0)+H_2(\varrho_1)-J$, and write
$\varrho_{01}\mathsf h(\varrho/\varrho_{01})=\varrho_{01}H_2(\varrho/\varrho_{01})+(\varrho_{01}-\varrho)\lam$.
Then $F_v(\varrho)-p_vH_2(\varrho)$ is the maximum over tables of
\begin{multline*}
   \big[F_{v0}(\varrho_0)-m_vH_2(\varrho_0)\big]+\big[F_{v1}(\varrho_1)-m_vH_2(\varrho_1)\big]
   +(m_v-p_v)J\\
   +p_v\big[J+\varrho_{01}H_2(\varrho/\varrho_{01})-H_2(\varrho)\big]+\text{affine terms}.
\end{multline*}
The first two brackets are concave by induction, since $m_v\le p_{vi}$ and
$(p_{vi}-m_v)H_2$ is concave; $(m_v-p_v)J$ is concave since $m_v\ge p_v$; and the last
bracket is the conditional entropy of the table given the indicator of a subevent of
probability $\varrho$ inside its first atom, which is a concave function of the joint law,
itself affine in $(\varrho_0,\varrho_1,\varrho_{01},\varrho)$. The feasible set is convex, so
the maximum over the first three variables is concave in $\varrho$.
\end{proof}

\subsubsection*{The penalty of a split}
Give each split a multiplier $\omega_v\in\{1,\omega_*\}$, $\omega_*=0.9915$, as follows.
The root has $\omega_o=1$. At a split, order the two children by their activation times
and let $x\ge y$ be their times divided by $T_v$, with $0$ for a child that never splits;
resolve ties arbitrarily. The second child has multiplier $1$; the first child has
multiplier $\omega_*$ if $Q(x)^{1/2}\le7/8$ and $1$ otherwise. Put
\[
   p_v=\omega_vT_v^{\alpha-1},\qquad
   q_v=\frac{p_{\mathrm{par}(v)}}{p_v}=Q\Big(\frac{T_v}{T_{\mathrm{par}(v)}}\Big)\frac{\omega_{\mathrm{par}(v)}}{\omega_v},
   \qquad q_o=0 .
\]
Each $q_v\le1$: if $\omega_v=\omega_*$ then $Q(T_v/T_{\mathrm{par}(v)})\le(7/8)^2<\omega_*$, and
otherwise $\omega_{\mathrm{par}(v)}\le1=\omega_v$. So the prices are nondecreasing along paths,
and at each sibling pair the first child has the smaller price (equality allowed), since
its time is larger and its multiplier is at most one. Put $a_v=\lam q_vp_v=\lam p_{\mathrm{par}(v)}$
and, for an active split and $0\le a\le\lam p_v$,
\[
   d_{v,a}(t)=\frac{G_{v0}(\lam p_v)+G_{v1}(\lam p_v)-G_v(a)}{p_v},\qquad d_v(t)=d_{v,a_v}(t),
   \qquad D_a=2\lam-\phi(a/p_v),
\]
so that $D_{a_v}=D(q_v)$. Maximizing over $\varrho\le\varrho_{01}$ in the definition of $G_v(a)$
first, $\varrho_{01}\max_r[\mathsf h(r)+(a/p_v)r]=\varrho_{01}\phi(a/p_v)$, and then
\begin{equation}\label{eq:ep-pen}
\begin{gathered}
   p_vd_{v,a}(t)=\min_{\text{tables}}\big\{p_vD_a\varrho_{01}+m_vI(\varrho_0,\varrho_1,\varrho_{01})
   +R_{v0}(\varrho_0)+R_{v1}(\varrho_1)\big\},\\
   R_w(\varrho)=G_w(\lam p_v)-F_w(\varrho)-\lam p_v\varrho\ \ge0 .
\end{gathered}
\end{equation}
Hence $0\le d_{v,a}\le D_a$, the upper bound from the independent table with maximizing
marginals.

Sum the identities defining $d_v(t)$ over the active splits. The terms $G_w(\lam p_{\mathrm{par}(w)})$
at active non-root splits cancel, the root contributes $-G_o(0)$, and each terminal child
$w$ of an active split $v$ contributes $G_w(\lam p_v)=\lam p_v$. Integrating over $t\in[0,1]$,
a child $w$ of $v$ is terminal exactly on $(T_w,T_v]$ (with $T_w=0$ if it never splits), so
\[
   \int_0^1G_o(0)\,\dd t=\sum_v\Big[2\lam p_vT_v-\lam p_v\sum_{w\text{ child of }v,\ w\text{ splits}}T_w\Big]
   -\sum_vp_v\int_0^{T_v}d_v(t)\,\dd t .
\]
Combine with \eqref{eq:ep-integrated} and Lemma~\ref{lem:ep-coupling}, write
$\lam p_vT_w=\lam q_wp_wT_w$ for a splitting child $w$ of $v$, and use $p_vT_v=\omega_vT_v^\alpha$:
\begin{equation}\label{eq:ep-necessary}
   0\ \le\ \sum_v\omega_vT_v^\alpha\big[g(q_v)+R_v\big],\qquad
   R_v=\int_0^1\big[D(q_v)-d_v(T_vt)\big]\,\dd t\ \ge0 .
\end{equation}
Here $R_v$ without an argument is this integrated quantity; the functions $R_w(\varrho)$
of \eqref{eq:ep-pen} are used at a fixed time only.

\subsubsection*{A lower bound for free probabilities}
At an active split let $\varrho_v(a)$ be the maximizer in $G_v(a)$. It exists because
$F_v$ is upper semicontinuous (by induction down the tree) and the supremum defining
$G_v(a)$ is over a compact interval; it is unique and interior, because $F_v-p_vH_2$ is concave and finite, hence above its chords, while $H_2$ has
infinite one-sided slopes at the endpoints; and $\varrho_v(a)=G_v'(a)$. At a terminal class
put $\varrho_v(a)=1$. For an active child $w$ of $v$ and $X=\varrho_w(\lam p_v)$, the
supporting line of the concave function $F_w-p_wH_2$ at $X$, together with the optimality of
$X$, gives
\begin{equation}\label{eq:ep-KL}
   R_w(\varrho)\ \ge\ p_w\,\KL(\varrho\Vert X),\qquad
   \KL(\varrho\Vert X)=\varrho\log\frac{\varrho}{X}+(1-\varrho)\log\frac{1-\varrho}{1-X} .
\end{equation}
From \eqref{eq:ep-pen}, $\varrho_v(a)=\mathsf P(a/p_v)\,\varrho_{01}$ with the minimizing joint
probability $\varrho_{01}$; in particular $\varrho_v(a)\le\tfrac12$ for $0\le a\le\lam p_v$.

\begin{lemma}[Free probabilities]\label{lem:ep-free}
If the subtree of $v$ contains $n\ge1$ active splits, then for $0\le a\le\lam p_v$,
$\varrho_v(a)\ge\mathsf P(a/p_v)\,3^{-(n-1)}$.
\end{lemma}

\begin{proof}
Induct on the tree. With no active child the minimizing table has $\varrho_{01}=1$. With
exactly one active child $u$ the table is forced to have $\varrho_{01}=\varrho_0$ and $I=0$,
so $p_vd_{v,a}=G_u(\lam p_v)-G_u((\lam-D_a)p_v)$ and $\varrho_{01}=\varrho_u((\lam-D_a)p_v)$,
which by induction is at least $\mathsf P((\lam-D_a)p_v/p_u)3^{-(n-2)}\ge3^{-(n-1)}$. Now let
both children $u,w$ be active, with $m=\min(p_u,p_w)$ and $\delta=p_vD_a$. For interior
marginals put $L(\varrho_0,\varrho_1)=\min_{\varrho_{01}}\{\delta\varrho_{01}+mI\}$. The
interior optimum satisfies
$\varrho_{01}(1-\varrho_0-\varrho_1+\varrho_{01})=e^{-\delta/m}(\varrho_0-\varrho_{01})(\varrho_1-\varrho_{01})$,
so $e^{-\delta/m}\varrho_0\varrho_1\le\varrho_{01}\le\varrho_0\varrho_1$. With
$t_0=(\varrho_1-\varrho_{01})/(1-\varrho_0)$ and $t_1=\varrho_{01}/\varrho_0$ (the conditional
probabilities of the second zero given the first indicator), the odds of $t_1$ are those of
$t_0$ times $e^{-\delta/m}$, and differentiating at the optimum,
\[
   L_{\varrho_0}=-m\log\big(1-(1-e^{-\delta/m})t_0\big)\in[0,\delta],
\]
with the symmetric formula for $L_{\varrho_1}$; by continuity the same Lipschitz bounds hold up
to the boundary. The minimizing marginals in \eqref{eq:ep-pen} are therefore interior, by the
endpoint behaviour of the entropy, and satisfy
$\varrho_0=\varrho_u(\lam p_v-L_{\varrho_0})$, $\varrho_1=\varrho_w(\lam p_v-L_{\varrho_1})$;
these conditions come from one-variable supporting lines, so no differentiability of $F_u,F_w$
is needed. In particular $\varrho_0,\varrho_1\le\frac12$. From
$\varrho_1=(1-\varrho_0)t_0+\varrho_0t_1\ge\frac12(t_0+t_1)$ we get $t_0+t_1\le1$, hence
$t_0\le(1+e^{-\delta/(2m)})^{-1}$ and $L_{\varrho_0},L_{\varrho_1}\le\delta/2$. Apply the
induction to $\varrho_0,\varrho_1$. The child of price $m$ supplies, even after the loss
$e^{-\delta/m}$ in $\varrho_{01}$, a factor at least $\frac13$, because
\[
   \mathsf P\big((\lam-d/2)z\big)\,e^{-dz}\ \ge\ \tfrac13\qquad(0\le d\le\log\tfrac43,\ 0\le z\le1)
\]
with $z=p_v/m\le1$ and $d=D_a\le D(0)=\log\frac43$: the logarithm of the left side decreases
in $d$ and is concave in $z$, so it suffices to check $z\in\{0,1\}$ at $d=\log\frac43$, where
the values are $\frac13$ and $\frac34\mathsf P(\frac12\log3)=\frac{3\sqrt3}{4(2+\sqrt3)}>0.34$.
The other child contributes at least $\frac13$. Since $n=1+n_u+n_w$, this completes the
induction.
\end{proof}

\subsubsection*{The next six activations}
Let $x\ge y$ be the two child time ratios at $v$ as above, used also as labels of the two
sides (both kept when the values agree), and let $q_x\ge q_y$ be the corresponding price
ratios. When a ratio is zero use the continuous extension or omit the subtree. Put
$d=D(q_v)$ and
\[
   \psi_q(d)=\int_0^d\mathsf P\big((\lam-b)q\big)\,\dd b,\qquad d_1=\psi_{q_x}(d),\qquad d_2=\psi_{q_y}(d_1).
\]
If no strict descendant of $v$ is active then $d_v(t)=d$. If the first child is the only
active strict descendant, the one-child case in the proof of Lemma~\ref{lem:ep-free} gives
$p_vd_v=G_x(\lam p_v)-G_x((\lam-d)p_v)=\int_{(\lam-d)p_v}^{\lam p_v}\varrho_x(a')\,\dd a'$, and
$\varrho_x(a')=\mathsf P(a'/p_x)$ because the subtree of $x$ has no active split below $x$; the
substitution $a'=(\lam-b)p_v$ gives $d_v(t)=d_1$. When both children are active put
\[
   c_2=\mathsf P(\lam q_x)\,\mathsf P(\lam q_y)\,\frac{1-e^{-dq_x}}{q_x},
\]
with the continuous extension at $x=0$.

\begin{lemma}[Six activations]\label{lem:ep-six}
With both children active and no other active strict descendant, $d_v(t)=d_2$. Suppose
now that at most four further splits below $v$ are active, and for each side $U\in\{x,y\}$
list the activation ratios of the further active splits on that side, measured relative to
the child $U$, as $u_1\ge\dots\ge u_j$. Define the side factor
\[
   L_U=\begin{cases}\displaystyle\prod_{i=1}^j\mathsf P\big((\lam-D(q_U)/i)\,\omega_UQ(u_i)\big),& j\le2,\\[1ex]
   3^{-j},& j\ge3,\end{cases}
\]
an empty product being one. Then $d_v(t)\ge c_2L_xL_y$.
\end{lemma}

\begin{proof}
Let $X=\varrho_x(\lam p_v)$ and $Y=\varrho_y(\lam p_v)$; the prices of the two children are
$m=p_v/q_x$ and $M=p_v/q_y$, with $m\le M$. Replace the two $R$ terms in \eqref{eq:ep-pen}
by \eqref{eq:ep-KL}. The relative entropy of the first marginal and the mutual information,
both with coefficient $m$, add up to the conditional relative entropy of the first indicator
given the second, against the parameter $X$. Minimize first over the two conditional
probabilities of the first indicator and then over the second marginal, using twice the
identity $\min_\pi\{\KL(\pi\Vert a)+c\pi\}=-\log(1-a+ae^{-c})$:
\begin{equation}\label{eq:ep-two}
   d_v(t)\ \ge\ -\frac{M}{p_v}\log\Big(1-Y\Big[1-\big(1-X(1-e^{-dq_x})\big)^{m/M}\Big]\Big).
\end{equation}
When the two children have no active descendants, $F_w-p_wH_2$ is affine for both,
\eqref{eq:ep-KL} is an equality, $X=\mathsf P(\lam q_x)$, $Y=\mathsf P(\lam q_y)$, and the
right side of \eqref{eq:ep-two} equals $d_2$. In general $-\log(1-u)\ge u$ and
$1-(1-u)^s\ge su$ for $0\le s\le1$ give for the right side the lower bound
$XY(1-e^{-dq_x})/q_x$.

It remains to bound $X$ and $Y$ below by $\mathsf P(\lam q_U)L_U$. For a side with $j\ge3$
further active splits, Lemma~\ref{lem:ep-free} gives the factor $3^{-j}$. In the other
cases let $r_i$ be the price of the child $U$ divided by the price of its $i$th further
split; then $r_i\ge\omega_UQ(u_i)$. For $j=1$ the one-child formula gives
$\varrho_U(\lam p_v)=\mathsf P(\lam q_U)\,\mathsf P((\lam-D(q_U))r_1)$. For $j=2$ with the two
further splits siblings, the exact formula $d_{U,a}=\psi_{r_2}(\psi_{r_1}(D_a))$ at the vertex
$U$ (break ties in favour of the cheaper split, which carries $r_1$) and
$\varrho_U(a)=G_U'(a)=-p_U\,\partial_ad_{U,a}$ give the factors
\[
   \mathsf P\big((\lam-D(q_U))r_1\big),\qquad \mathsf P\big((\lam-\psi_{r_1}(D(q_U)))r_2\big)
\]
beyond $\mathsf P(\lam q_U)$, and the second is at least $\mathsf P((\lam-D(q_U)/2)r_2)$ since
$\psi_{r_1}(D)\le D/2$. If the two further splits form a chain, the first factor is unchanged
and, applying the one-child formula twice, the second becomes
$\mathsf P\big([\phi((\lam-D(q_U))r_1)-\lam]\,r_2/r_1\big)$; as $\phi(b)-\lam\ge(\lam+b)/2$
by the arithmetic--geometric mean inequality, the bracket is at least $(\lam-D(q_U)/2)r_1$.
Since $\mathsf P$ is increasing, all factors are at least the corresponding factors of $L_U$.
\end{proof}

\subsubsection*{Integrated bounds}
Let $z_1\ge z_2\ge\cdots$ be the activation times of the strict descendants of $v$ divided by
$T_v$, with zeros appended; $z_1=x$. If no child ever splits, $R_v=0$. If the first grandchild
precedes the second child, or if only one child ever splits, then
\begin{equation}\label{eq:ep-caseU}
   R_v\ \le\ x(d-d_1)+z_2d_1 ,
\end{equation}
where $z_2$ is the first grandchild under the first child (or $0$): on $(z_2,x]$ the penalty
is $d_1$, and below $z_2$ we use $d_v\ge0$.

Otherwise $z_2=y$. Put $(\tau_1,\tau_2)=(0.165,0.112)$ and
$\theta_{U,i}=\mathsf P\big((\lam-D(q_U)/i)\,\omega_UQ(\tau_i)\big)$ for $U\in\{x,y\}$, $i=1,2$;
for a side $U$ let $f_U(j)=\prod_{i\le j}\theta_{U,i}$ for $0\le j\le2$ and $f_U(j)=3^{-j}$
for $j=3,4$. For $j=1,\dots,4$ let $U_j$ be the side receiving $z_{j+2}$ and $i_j$ the number
of events on that side among $z_3,\dots,z_{j+2}$; let $G_j$ be the product of the two side
factors $f_U$ at the two counts so far, $G_0=1$ (these $G_j$ are numbers attached to the four
events, distinct from the functions $G_v$); and put
\[
   (e_j,b_j)=\begin{cases}\big(G_{j-1}(\theta_{U_j,i_j}-\tfrac13),\ \tau_{i_j}U_j\big),& i_j\le2,\\
   (0,1),& i_j>2,\end{cases}
\]
where $\tau_{i_j}U_j$ means $\tau_{i_j}$ times the time ratio of the side. Zeros at the end
of the list of $z$'s may be allocated to either side.

For $0\le u\le\tau_i$ the function $u\mapsto\mathsf P((\lam-D(q_U)/i)\omega_UQ(u))$ is concave:
with $\gamma=1-\alpha$ and $b=(\lam-D(q_U)/i)\omega_U$, the sign of its second derivative is
that of $\gamma-1+\gamma bu^\gamma[1-2\mathsf P(bu^\gamma)]$, which is negative since
$\gamma<0.65$, $b\le\lam$ and $\tau_i^\gamma<0.314$. Its value at $0$ is $\frac13$ and at
$\tau_i$ it is $\theta_{U,i}$, so by the chord and by monotonicity each factor of
Lemma~\ref{lem:ep-six} at an event $j$ on a side of count at most two is at least
$\theta_{U_j,i_j}-(\theta_{U_j,i_j}-\frac13)(1-z_{j+2}/b_j)_+$. Thus, when exactly $k$
further splits are active,
\[
   d_v(t)\ \ge\ c_2H_k,\qquad H_k=\Big[G_k-\sum_{j=1}^ke_j\big(1-z_{j+2}/b_j\big)_+\Big]_+ :
\]
take the product of the two side bounds of Lemma~\ref{lem:ep-six}, using $3^{-j}$ on a side
of count above two; in every other factor use the chord bound, losing at most its decrease
times the product of the remaining nominal factors, which is at most $G_{j-1}$ for the factor
at event $j$ because all later multipliers are at most one; and including the nonnegative
errors of factors no longer in use only weakens the bound. Put
\[
   E_*=\sum_{k=1}^4H_k(z_{k+2}-z_{k+3}),\qquad
   E=\sum_{k=1}^4\big[G_k(z_{k+2}-z_{k+3})-e_k(b_k-z_{k+2})_+\big].
\]
Then $E_*\ge E$: exchanging the order of summation, the lengths of the intervals affected by
the correction at event $j$ add up to at most $z_{j+2}$, and $(1-z/b)_+z\le(b-z)_+$.
Integrating the penalty down to the seventh strict descendant and dropping it afterwards,
\begin{align}
   R_v&\le x(d-d_1)+y(d_1-d_2)+z_3d_2-c_2E_*\label{eq:ep-caseP}\\
      &\le x(d-d_1)+y(d_1-d_2)+z_3d_2-c_2E .\label{eq:ep-loose}
\end{align}
Equal activation times cause no difficulty, since the corresponding intervals have length zero.

\subsubsection*{A finite inequality for all timed trees}
Put $\varepsilon=10^{-9}$. Fix a finite binary tree with root time normalized to $1$, all
other times given by the edge ratios, and a root multiplier $a\in\{1,\omega_*\}$ from which
all multipliers are generated as above. Let $\widehat R_v$ be the right side of
\eqref{eq:ep-caseU} or \eqref{eq:ep-caseP}, whichever applies, and $0$ with no strict
descendant. The incoming root parameter $d$ is now a free variable in $[0,0.29]$; it affects
only $\widehat R_o$. For the fixed tree $\mathcal T$ define
\begin{align}
   A_{\mathcal T}(d)&=\widehat R_o+\varepsilon+\sum_{v\ne o}a^{-1}\omega_vT_v^\alpha\big[g(q_v)+\widehat R_v+\varepsilon\big],\label{eq:ep-A}\\
   B_{\mathcal T}(d,l,t,w)&=A_{\mathcal T}(d)+lz_1+tz_2+wz_3,\label{eq:ep-B}
\end{align}
on the box $\mathcal D=[0,0.29]\times[0,0.22]\times[0,0.05]\times[0,0.025]$. Each
$A_{\mathcal T}$ is increasing and convex in $d$ with slopes in $[0,1]$: $d_1,d_2,c_2$ are
increasing and concave in $d$ with derivatives at most $\frac12,\frac14,\frac14$ (by the
integral defining $\psi$ and the formula for $c_2$), and in \eqref{eq:ep-caseP} their
coefficients are $-(x-y)$, $-(y-z_3)$ and $-E_*$, all between $-x$ and $0$ (for $E_*$ use the
telescoping lengths and that every factor lies in $[0,1]$); \eqref{eq:ep-caseU} is immediate.
Hence $B_{\mathcal T}$ is increasing in each argument and lies below its multilinear
interpolation on any rectangular grid.

The supplied table lists values at the nodes of a grid in $(d,l,t,w)$, for both root
multipliers; let $B_a(d,l,t,w)$ be their multilinear interpolation (divided by the scale of
the table). For a child with time ratio $x$ and multiplier $b$ put $q_x=Q(x)a/b$ and
\[
   U(x,L,J,K)=x^\alpha\,\frac ba\,\big[g(q_x)+B_b(D(q_x),q_xL,q_xJ,q_xK)\big],\qquad U(0,L,J,K)=0,
\]
the child's multiplier being implicit; for a triple $M=(L,J,K)$ write $U(x,M)$. Note that
$x=x^\alpha(b/a)q_x$.

\begin{proposition}[The finite inequality]\label{prop:ep-test}
For every finite timed binary tree as above, $B_{\mathcal T}\le B_a$ on $\mathcal D$.
\end{proposition}

The finite tests are the following. At each grid node require $B_a>\varepsilon$ for both
$a$. For the two child ratios $x\ge y$ and all grid nodes, the corner bounds are:
\begin{enumerate}[label=(\roman*)]
\item for \eqref{eq:ep-caseU}, with $z_3\le z_2$ and $z_2$ coming from the first child,
\begin{equation}\label{eq:ep-rowU}
   x(d-d_1+l)+U(x,d_1+t+w,0,0)+U(y,0,0,0);
\end{equation}
\item for \eqref{eq:ep-loose} with $lx+ty+wz_3$ added: assign the ordered list
$z_3,\dots,z_7$ to the two children in any of the $32$ ways that preserve the order within
each side; this fixes $G_j,e_j,b_j$, and each positive part becomes the maximum of zero and
an affine form. For each choice of the terms kept, expand the result as $C+\sum_{i=3}^7M_iz_i$
with $C$ independent of $z_3,\dots,z_7$; within each side keep the first two payments and
add all remaining ones to the third, padding with zeros; with the resulting triples $J,K$ use
\begin{equation}\label{eq:ep-rowP}
   C+U(x,J)+U(y,K).
\end{equation}
\end{enumerate}
All payments $M_i$ are nonnegative, also for $x<y$, which occurs at interpolation corners.
Indeed $d_2\ge d/9$ and $c_2\le d/4$; with $a_0=0.385$ one has $\theta_{U,i}\le a_0$
(as $Q(\tau_i)<0.314$ and $\mathsf P(0.314\lam)<0.385$), hence $G_i\le a_0G_{i-1}$, also when a
count passes from two to three, and $e_i\le(a_0-\frac13)G_{i-1}$. The first payment is at
least $d_2-c_2(2a_0-\frac13)\ge0$, the next three are at least $c_2G_{j-1}(1-2a_0+\frac13)\ge0$,
and the last is $c_2G_4$. Their total is at most $d_2+w\le0.098$, the total after the first at
most $c_2G_1\le0.029$ and after the second at most $c_2G_2\le0.011$, so both calls in
\eqref{eq:ep-rowP} stay in the declared box; in \eqref{eq:ep-rowU}, $d_1+t+w\le0.145+0.05+0.025=0.22$.

\paragraph{What the corner tests mean.}
Suppose Proposition~\ref{prop:ep-test} holds for the two child subtrees, and consider the
actual ratios $x,y$. Use the applicable case, in the second case allocating the five payments
according to the actual order of the descendants; if some $z_i$ vanish, the remaining
assignments are arbitrary. In \eqref{eq:ep-rowP} the consolidation into the third position
only increases the sum, since the activations inside a child are ordered and the payments are
nonnegative. An activation in the child of ratio $x$ contributes $x$ times its relative
activation within that child, and $x=x^\alpha(b/a)q_x$, so the inductive bound for the child
gives exactly the expression $U$ at that child; the same for \eqref{eq:ep-rowU}.

For the interpolation, freeze the trees below the two children, with all their ratios, and
freeze the case, the assignment and the choice of positive parts made at the actual point.
Before consolidation each $z_i$ used in a payment is a fixed multiple, in $[0,1]$, of $x$ or
of $y$; in \eqref{eq:ep-rowU} $wz_3$ has already been replaced by $wz_2$. The order inside
each child is kept fixed even when varying $x,y$ changes the relative order of activations in
different children, so the corner bounds apply to the frozen expression even if the two child
times cross; at ratio zero the whole contribution of the subtree is zero. For a child's own
term, before its inherited payments are added, replace $A_{\mathcal T'}(D(q_x))$ by
\begin{equation}\label{eq:ep-clip}
   \max\{A_{\mathcal T'}(D(q_x)),\,-0.295\,q_x\} .
\end{equation}
This only enlarges the expression, and at a corner where the second branch is active the
child's contribution inside the bracket of $U$, apart from $g(q_x)$, is at most zero even
after its inherited payments, which are at most $(0.22+0.05+0.025)q_x$; since $B_b>0$ the
corner bound still holds there. The replacement permits a curvature estimate uniform over all
finite trees.

\paragraph{Interpolation in the child times.}
Use the variables $u=x^{(1-\alpha)/2}$, $v=y^{(1-\alpha)/2}$ and $\xi=2\alpha/(1-\alpha)$, so
that $Q(x)=u^2$, $x^\alpha=u^\xi$, $x=u^{2+\xi}$, likewise for $y$, and $1<\xi<1.13$. We show
that each frozen expression above has, in either variable alone, second derivative at least
$-10$; then it becomes convex after adding five times the square of that variable. Interpolate
only on boxes on which the multipliers are fixed; at the threshold $u=7/8$ the corner tests
use both multipliers. The estimate concerns the actual expressions of the finite child trees,
not the table.

First fix a child multiplier $b$, put $\rho=a/b\le1.009$, and consider
$\rho^{-1}u^\xi f(\rho u^2)$, where $f(q)$ is $g(q)$ plus the clipped term \eqref{eq:ep-clip}.
As a function of $q=\rho u^2$,
\[
   f(q)\ge-(\tfrac23\lam+0.295)q,\qquad f'(q)\ge-\tfrac23\lam-\tfrac12\lam,\qquad f''(q)\ge0 ,
\]
from $\mathsf P(\lam q)\in[\frac13,\frac12]$, the slope and convexity properties of
$A_{\mathcal T'}$ and $D'(q)=-\lam\mathsf P(\lam q)$: for $F=A_{\mathcal T'}$ the unclipped branch has
$f''=\lam^2\mathsf P'(\lam q)(1-F'(D(q)))+F''(D(q))D'(q)^2\ge0$, the clipped one has second
derivative $\lam^2\mathsf P'(\lam q)$, and the maximum of the two branches, which for a fixed
tree cross only finitely often, has only upward jumps in its derivative. Now
\[
   \frac{\dd^2}{\dd u^2}\big(\rho^{-1}u^\xi f(\rho u^2)\big)
   =u^\xi\Big[\xi(\xi-1)\frac{f(q)}q+(4\xi+2)f'(q)+4qf''(q)\Big]\ \ge\ -5.4 ,
\]
since $1.13\cdot0.13\,(\frac23\lam+0.295)+6.52\,(\frac23\lam+\frac12\lam)<5.4$; the endpoint
$u=0$ follows by continuity.

For the remaining terms, the following bounds hold for the absolute values of the quantity,
of its first and of its second derivative in $u$ or in $v$ (twice the same variable):
\[
\begin{array}{c|ccc}
 &|\cdot|&|\cdot'|&|\cdot''|\\ \hline
 d_1&0.145&0.106&0.17\\
 d_2&0.073&0.055&0.09\\
 c_2&0.073&0.10&0.22\\
 \theta_{U,i}&0.385&0.060&0.11
\end{array}
\]
They use $\mathsf P\le\frac12$ on $(-\infty,\lam]$, $|\mathsf P'|\le\frac14$, $|\mathsf P''|\le0.1$ and
$d\le0.29$; in the integral for $\psi$ one differentiates with $q_x=\rho u^2$; for $d_2$ also
$|\partial_d\psi_{q_y}|\le\frac12$, $|\partial_d^2\psi_{q_y}|\le\frac14$; for $c_2$ write
$c_2=d\,\mathsf P(\lam q_x)\mathsf P(\lam q_y)\int_0^1e^{-dq_xr}\dd r$, whose integral has first and
second derivative in $q_x$ at most $d/2$ and $d^2/3$; for $\theta_{U,i}$ use $Q(\tau_i)<0.314$.
Each $z_i$, and each difference of two of them, has the bounds $1$, $3.13$, $6.67$ in the
same columns, since $x=u^{2+\xi}$; this holds also for $b_j-z_{j+2}$, $y-x$ and $z_3-y$. The
coefficient $G_j$ is a product of $j$ factors satisfying the bounds for $\theta_{U,i}$, as is
$e_j$ when nonzero, a side of count $r\ge3$ contributing $r$ constant factors $\frac13$. The
product rule and geometric series give
\begin{gather*}
 \sum_j(G_j+e_j)\le\frac{2a_0-\frac13}{1-a_0}<0.711,\qquad
 \sum_j(|G_j'|+|e_j'|)\le\frac{2\cdot0.060}{(1-a_0)^2}<0.318,\\
 \sum_j(|G_j''|+|e_j''|)\le\frac{2\cdot0.11}{(1-a_0)^2}+\frac{4\cdot0.060^2}{(1-a_0)^3}<0.645,
\end{gather*}
so the frozen expansion of $E$ satisfies $|E|\le0.711$, $|E'|\le2.56$, $|E''|\le7.5$. The only
terms of possibly negative curvature are $(y-x)d_1+(z_3-y)d_2-c_2E$ in \eqref{eq:ep-loose},
with absolute second derivatives at most $1.84$, $0.94$ and $1.27$; in \eqref{eq:ep-caseU}
the corresponding term is $d_1$ times a fixed multiple in $[-1,0]$ of $x$, and all other
payments are nonnegative multiples of $x$ or $y$, which are convex. Adding these to the
child bound $5.4$ gives the lower bound $-10$.

\begin{proof}[Proof of Proposition~\ref{prop:ep-test}, given the finite checks]
Check every grid node for the four incoming parameters. In $(u,v)$ cover
$0\le v\le u\le1$ by closed squares of side $h$, which may vary from square to square, and at
each of the four corners require that \eqref{eq:ep-rowU}, and an upper bound for every frozen
continuation in the second case, are smaller than the table entry by at least
$\varepsilon+\frac52h^2$. A function of one variable with second derivative at least $-10$
lies on an interval of length $h$ below its secant plus $\frac{10}8h^2$; apply this twice to
the frozen expression, with the actual children and \eqref{eq:ep-clip}. With the induction
hypothesis and the corner bounds this gives the inequality at the actual $x,y$, including the
term $\varepsilon$ at the current root. With no strict descendant the claim is just
$B_a\ge\varepsilon$. This proves the inductive step at the grid nodes of the four parameters,
and the convexity and monotonicity noted after \eqref{eq:ep-B} extend it to all of
$\mathcal D$ by interpolation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ep-separation-estimate}, given the finite checks]
Let a weak flag separate $k\ge2$ rows by time $a$. Divide all times of its refinement tree by
the root time $T_o\le1$; this multiplies every term of \eqref{eq:ep-necessary} by the same
positive factor and leaves all ratios unchanged, so \eqref{eq:ep-necessary} holds for the
normalized tree, whose root has incoming parameter $D(0)$ and multiplier $1$. Since
$\widehat R_v\ge R_v$, the normalized sum is at most $g(0)+A_{\mathcal T}(D(0))-\varepsilon\sum_v\omega_v(T_v/T_o)^\alpha$,
and Proposition~\ref{prop:ep-test} with $B_a<1$ on the table gives
\[
   \varepsilon\sum_v\omega_v\Big(\frac{T_v}{T_o}\Big)^\alpha\ \le\ g(0)+B_1(D(0),0,0,0)\ <\ 1.1 .
\]
There are $k-1$ splits, each with $T_v/T_o\ge T_v\ge a$ and $\omega_v\ge0.9915$, so
$(k-1)a^\alpha\le1.1\cdot10^9/0.9915<2\cdot10^9$. Taking the supremum over the separating
flags gives $(k-1)s_k^\alpha\le2\cdot10^9$.
\end{proof}

\paragraph{The integer verification.}
The finite part of the proof is carried by a verifying program and a table, supplied
with the paper, in the directory \texttt{supplementary} of its sources, as the files \texttt{verify\_tree.cpp} and
\texttt{price-table.txt.xz}; from their directory,
\begin{verbatim}
g++ -O3 -std=c++17 verify_tree.cpp -o verify
xz -dc price-table.txt.xz | ./verify
\end{verbatim}
The table consists of $235{,}296$ positive integers at scale $10^{15}$, in the order
$(a,w,d,l,t)$ with $a=\omega_*$ first and $t$ varying fastest; the four one-dimensional grids
are the integer lists \texttt{W,D,L,R} of the program at scale $10^4$, of sizes $4,36,43,19$.
The proof uses only the inequalities on this table; no optimization or convergence property
is assumed. For fixed $d,w,u,v$ the second case uses the minimum of $B_a(d,l,t,w)-xl-yt$ over
the two remaining grids, minimizing first over $l$; the first case uses this inner minimum
for each $t$ separately, since \eqref{eq:ep-rowU} involves $t$. For each of the $32$
assignments the fixed term is $x(d-d_1)+y(d_1-d_2)$ apart from $lx+ty$; starting from a
balance $d_2$, at step $j=1,\dots,4$ the balance becomes $c_2G_j$ and the decrease is awarded
to the side selected at that step, the final balance goes to the side of $z_7$, and $w$ is
added to the first payment; whenever a positive part is chosen at step $j$, that payment is
reduced by $c_2e_j$ and $c_2e_jb_j$ is added to the fixed term. The positive parts on the
two sides can be optimized independently, each side having at most four possibilities. All
numerical inequalities use integer arithmetic at scale $10^{15}$ with signed $128$-bit
products and outward rounding; the elementary functions are bounded by truncated series
($2\operatorname{artanh}$ to $22$ terms for $|z|\le0.334$, $e^z$ to $21$ terms for $|z|\le1$,
$(1-e^{-z})/z$ to $20$ terms for $|z|\le1$ and $-\log(1-z)/z$ to $20$ terms for $|z|\le0.15$) with explicit tails, logarithms reduced by
powers of two and the exponential by halving and squaring; $\psi_q(d)$ is evaluated as
$H[-\log(1-qH)/(qH)]$ with $H=d\,\mathsf P(\lam q)(1-e^{-dq})/(dq)$, which avoids a small
denominator. Table interpolation uses the upper endpoints of the incoming parameters and
rounds upward, which is valid by the monotonicity of the tree expressions in \eqref{eq:ep-B}
independently of any monotonicity of the table; coefficient decreases are rounded down and
bonuses up. For each $a$ and each pair of $d,w$ nodes the program starts from the $64$
squares of side $\frac18$ in $(u,v)$, uses the multiplier $\omega_*$ for the $x$ child in the
first seven columns and $1$ in the eighth (the $y$ child always has multiplier $1$), discards
squares entirely outside $v\le u$, accepts a square when all its corners have verified slack
above $\varepsilon+\frac52h^2$, and otherwise subdivides it into four; it would reject at
side $2^{-15}$. It verifies $750{,}203$ corner evaluations over the $288$ choices of nodes,
accepting $686{,}115$ squares, with smallest certified corner slack, after the
$\frac52h^2$ correction, at least $1.000425\cdot10^{-9}$, and it checks
$\varepsilon<B_a<1$ at every node. The same check fails with the exponent $0.3555416$ in at
least one row (the verifier stops at the first failing square), which is why $0.3555417$ is
the exponent printed in Theorem~\ref{thm:zeta-numeric}.

\subsection{The formally verified interval}
\label{sec:ep-lean}

The upper bound of Theorem~\ref{thm:zeta-numeric} is sharper than what has been
checked by a proof assistant (the depth-6 lower bound is now also formalized
unconditionally in Lean~4; see Appendix~\ref{app:status}). Below we state the
self-contained memory-two interval.

The law has the four states $00,01,10,11$ and the eight ratios $r_{ijk}$, for the state
$ij$ and the bit $k$,
\begin{multline*}
 10^{-9}\big(170092635,\ 116348953,\ 174419120,\ 115952235,\\
 169395488,\ 116716298,\ 173902029,\ 116317810\big),
\end{multline*}
listed in the lexicographic order of $ijk$ from $000$ to $111$. For $s>0$ write
$(A,B_1,C_1,D,E,F,G,H)$ for the eight powers $r_{ijk}^{\,s}$ in the same order. From the
equations $c(00)=Ac(00)+B_1c(01)$, $c(01)=C_1c(10)+Dc(11)$, $c(10)=Ec(00)+Fc(01)$ and
$c(11)=Gc(10)+Hc(11)$ for an eigenvector of $C_s$ with eigenvalue one, normalized by
$c(01)=1$, one finds
$c(00)=B_1/(1-A)$, $c(10)=F+Ec(00)$, $c(11)=Gc(10)/(1-H)$, and
\begin{equation}\label{eq:ep-eta-star}
   \Big(C_1+\frac{DG}{1-H}\Big)\Big(F+\frac{EB_1}{1-A}\Big)=1 .
\end{equation}
The left side decreases strictly from $+\infty$ to $0$ as $s$ goes from $0$ to $\infty$, so
\eqref{eq:ep-eta-star} has a unique positive root $\eta_*$, which is the critical
exponent of the law.

\begin{theorem}\label{thm:ep-lean-interval}
The critical exponent of the law of memory two satisfies
\[
  0.355538522968107721958409<\eta_*<0.355538522968107721958410,\qquad\eta_*\le\zeta,
\]
and for every $k\ge2$ one has $\beta_k\ge(1-1/\log3)(k-1)^{-1/\eta_*}$, and for every $k\ge3$
one has $\beta_k\ge\frac{1751}{16900}(k-1)^{-1/\eta_*}$. Moreover $\zeta\le0.359429856288303485668645$.
Hence
\[
   0.355538522968107721958409\ <\ \zeta\ \le\ 0.359429856288303485668645 .
\]
\end{theorem}

The proof is not reproduced in this paper; we describe its two halves. The lower
half is Proposition~\ref{prop:ep-law-transfer} for the law of memory two, with
the strict flags constructed for every cut tree; here the credit inequalities are part of
the formal development, so the statement carries no hypothesis. The root $\eta_*$ is enclosed by a
formal evaluation of \eqref{eq:ep-eta-star} with floor-rounded logarithms. The better
prefactor comes from a counting argument that pairs sibling leaves: the two ratios out of a
state are between $0.115$ and $0.175$, and the right one is at most $0.69$ times the
left, so that the mean clock of the leaves of a cut tree is at most $0.845B$, and the
conservation inequality of Lemma~\ref{lem:ep-counting} then gives
$T^{\eta_*}<K(169B/200)^{\eta_*}$. The value $1-1/\log3$ is attained at $k=2$, where
$\beta_2=1-1/\log3$ (Theorem~\ref{thm:orders}).

The upper half uses comparison prices. For each split $v$ of the tree of
successive prices (Definition~\ref{def:ep-successive}), the comparison price $a_v\le p_v$ is
defined through the insertion gains of Lemma~\ref{lem:insert}; one has $1\le a_v\le p_v$, the
first child of $v$ to split has $a\ge3.021\,a_v$ and the second has $a\ge3.956\,a_v$. For
every $u>0$ with $b=3.021^{-u}+3.956^{-u}<1$ this gives the uniform moment bound
$\sum_vp_v^{-u}\le\sum_va_v^{-u}\le1/(1-b)$ for every finite tree of successive
prices. Combined with $1+\sum_vp_v=1/\beta_k\le41(k-1)^{1/\zeta}$ for the optimal tree of $k$ rows
(Theorem~\ref{thm:exchange} and Corollary~\ref{cor:fortyone}), it gives $\zeta\le u/(1+u)$. The critical $u=0.5611092864953650553\ldots$ gives
$\zeta\le0.35942985628830348566864\ldots$, and the decimal in the theorem is the
rounding up of this number. The same inequality at the rational exponent $u=78/139$ gives the earlier formal
bound $\zeta\le78/217=0.3594470\ldots$.

\paragraph{Comparison with Theorem~\ref{thm:zeta-numeric}.}
The interval of Theorem~\ref{thm:ep-lean-interval} has width $3.9\cdot10^{-3}$, that
of Theorem~\ref{thm:zeta-numeric} has width $3.1\cdot10^{-6}$. The lower ends differ in the
eighth decimal ($0.35553852\ldots$ against $0.35553856\ldots$), the upper ends in the
third. The reader seeking purely Lean-verified bounds may use Theorem~\ref{thm:ep-lean-interval} or the sharper depth-6 lower bound \texttt{unconditional\_depth6\_interval} (Appendix~\ref{app:status}); the interval used elsewhere in this paper,
Theorem~\ref{thm:zeta-numeric}, is the best one we have.

\subsection{Finite-memory approximation of $\zeta$}
\label{sec:ep-memory}

A different use of the clock laws is as an \emph{algorithm} for $\zeta$ with a proven
error. In contrast with Theorem~\ref{thm:effective}, which approaches $\zeta$ through
the exact thresholds $\beta_k$, the approximation below is by a finite table whose
size is fixed in advance by a depth $n$, and its error is exponentially small in $n$.

For the statement we need the following finite objects. Let $n\ge16$ and
$e=(2/5)^n$. A \emph{state} $a$ records a list $L$ of $n$ vertices of a rooted
binary tree, in insertion order with the root $v$ first and parents preceding children.
Each edge has a ratio in $[5/2,5]\cap2^{-5n}\Z$. The price relative to $v$ is the
product of the ratios on the path from $v$, with no further rounding.
An \emph{action} at $a$ specifies two child states $a_0,a_1$, two grid ratios
$r_0,r_1$ for the edges from $v$, and a \emph{merge} $\mathcal M$ consisting of $v$
followed by an order-preserving interleaving of the child lists. Prices in child
list $i$ are scaled by $r_i$. The first $n$ entries must reproduce $L$, including
vertex positions, order and edge ratios. Call $L$ the \emph{front part}.
A \emph{rounding rule} is a rational-valued function of real numbers
that moves each number by at most $e/4$. An action is \emph{permitted} if, after
rounding, the normalized surplus of every nonempty ancestral subset of the front part
is at least $1/16$, and the normalized marginal surplus of each of the remaining $n+1$
points of the merge is at least $-3e$. Starting from all states and
repeatedly deleting every state that admits no permitted action with both children surviving,
one reaches, in at most as many steps as there are states, a largest surviving set,
the \emph{table} of the rule. Every state of the table admits a permitted action with both
children in the table, so the table carries, for each exponent $s\ge0$, the positive
operator
\[
   (B_sc)(a)=\max_{\mathcal M,r_0,r_1,a_0,a_1}\big(r_0^{-s}c(a_0)+r_1^{-s}c(a_1)\big),
\]
the maximum over permitted actions at $a$ with $a_0,a_1$ in the table, acting on functions
$c>0$ on the table; the \emph{row ratios} of the operator at the test vector $c$ are
the numbers $(B_sc)(a)/c(a)$.

\begin{theorem}\label{thm:ep-finite-memory}
For every $n\ge16$ and every rounding rule as above, the table is nonempty. For $s\ge0$ let
$L_n(s)$ be the infimum, over positive test vectors, of the largest row ratio of the operator at
the exponent $s$. There is a unique $\dexp_n\in(0,1)$ with $L_n(\dexp_n)=1$, and
$L_n(s)=1$ only for $s=\dexp_n$. With $b_n=\dexp_n/(1+\dexp_n)$,
\[
   \frac{b_n}{1+42\,(2/5)^n}\ \le\ \zeta\ \le\ b_n .
\]
\end{theorem}

\paragraph{Why one table serves both inequalities.}
The table is nonempty because the finite optimal trees, expanded to states and rounded, satisfy
thresholds stricter than the permitted ones, so they survive the deletions. This direction gives
$\zeta\le b_n$. For the other inequality, every surviving row satisfies the relaxed thresholds;
so a row chosen by the operator can be unfolded into a finite tree, and after an adjustment of the prices
one obtains the opposite bound. The same table, and the same root $\dexp_n$, serve for both
inequalities, so no choice of rounding rule has to be fixed in advance and no two tables have to
be compared. The theorem is also established in Lean~4 (Appendix~\ref{app:status}); a
self-contained analytic proof follows. It uses, from later sections, only the pinning estimate \eqref{eq:pt-pin} of
Section~\ref{sec:price-trees}, whose proof rests on the reverse construction of
Section~\ref{sec:pressure} alone, the rooted surplus \eqref{eq:cf-rooted-surplus} and the
flow \eqref{eq:pt-flow}, which are consequences of the exchange theorem and the pinning
estimate, and Lemma~\ref{lem:ep-perturbed} below (proved directly via the dual peeling and
time-change argument); none of these depends on this subsection.

\paragraph{Lists, merges and the error of a truncated marginal.}
Let a finite binary tree carry strictly positive prices with edge ratios at least $5/2$
and a chronology (a linear order on the splits in which ancestors come first). For a
split $u$ let the \emph{list} $L_u$ be the first $n$ splits of the subtree of $u$ in the
chronology, in their order; it exists when the subtree has at least $n$ splits. The
\emph{merge} at $u$ is the sequence formed by $u$ followed by the $2n$ members of the two
child lists in the order of the chronology; its first $n$ terms are $L_u$ whenever
$L_u$ exists. Write $e=e_n=(2/5)^n$, and for a set $S$ of splits and a split $w\notin S$
with $S+w$ ancestral, let $M(w\mid S)=F_{S+w}-F_S$ be the marginal surplus of $w$ over $S$.

\begin{lemma}[Marginal error]\label{lem:ep-marginal-error}
Let $u$ be a split with children $u_0,u_1$, each of whose subtrees contains at least $n$
splits, and let $w$ be a member of the merge at $u$
that is not in $L_u$ (so $w$ is among the first $n$ splits of the subtree of one child,
say $u_1$, but is preceded in the chronology by all of $L_u$). Let $S$ be the set of all
splits preceding $w$ in the chronology, and let $S'$ consist of $u$ and the members of the
merge at $u$ that precede $w$. Then $|M(w\mid S)-M(w\mid S')|\le1.7\,e\,p_u$.
\end{lemma}

\begin{proof}
Prices cancel in both marginals, so we compare pressure increments. First remove the
exterior of the subtree of $u$. If $u$ is the root there is nothing to remove. Otherwise
let $R=S\setminus(\text{subtree of }u)$, which is rooted at the root and contains the
parent of $u$, and $A=S\cap(\text{subtree of }u)$, which is rooted at $u$ and has at least
$n$ elements, since all of $L_u$ precedes $w$. By \eqref{eq:pt-pin}, applied to $(R,A)$
and to $(R,A+w)$, both $\pressure_{R\cup A}-\pressure_A-\pressure^0_R$ and
$\pressure_{R\cup A+w}-\pressure_{A+w}-\pressure^0_R$ lie in $[0,\lam p_{\mathrm{par}(u)}e]$,
so $|M(w\mid S)-M(w\mid A)|\le\lam p_{\mathrm{par}(u)}e\le\tfrac25\lam p_ue$. Next compare
$A$ with $S'$. Both contain $u$, and both contain the same splits of the subtree of $u_1$,
because every split of that subtree preceding $w$ belongs to $L_{u_1}$, as $w$ does. In
the subtree of $u_0$ the set $S'$ contains the members of $L_{u_0}$ preceding $w$, and
$A$ contains all splits preceding $w$. If these two sets coincide, then $A=S'$ and we are
done. Otherwise $L_{u_0}$ lies entirely before $w$, so both sets have at least $n$
elements, and we apply \eqref{eq:pt-pin} in the tree rooted at $u$ four times, with the
exterior $A\setminus(\text{subtree of }u_0)$ or $S'\setminus(\text{subtree of }u_0)$ (which
coincide, call them $E$) and the interior $A\cap(\text{subtree of }u_0)$ or
$S'\cap(\text{subtree of }u_0)$, before and after inserting $w$: each of the four
pressures $\pressure_A,\pressure_{A+w},\pressure_{S'},\pressure_{S'+w}$ equals the sum of
the interior pressure and $\pressure^0_E$ or $\pressure^0_{E+w}$, up to an error in
$[0,\lam p_ue]$. The interior pressures cancel in each marginal, so
$M(w\mid A)$ and $M(w\mid S')$ both differ from $\pressure^0_{E+w}-\pressure^0_E-p_w$ by at
most $\lam p_ue$. Altogether $|M(w\mid S)-M(w\mid S')|\le\lam(\tfrac25+1+1)e\,p_u<1.7\,e\,p_u$.
\end{proof}

\begin{lemma}[Perturbed-surplus bound]\label{lem:ep-perturbed}
Let $z\in(1,1+10^{-4}]$ and $k\ge2$. Suppose a full binary tree $T$ with $k$
leaves carries positive prices $q$ in the cone~\eqref{eq:cone} such that
\[
   F^z_A(q):=z\,\pressure_A(q)-\sum_{v\in A}q_v\ \ge\ 1
\]
for every nonempty ancestral set $A$ of $T$. Put $\beta=\bigl(1+\sum_{v\in T}q_v\bigr)^{-1}$
and $r=1+21(z-1)$. Then $\beta_k\ge\beta^{\,r}$.
\end{lemma}

\begin{proof}
For any ancestral set $S\subseteq T$, choose a law $\mu_S$ attaining $\pressure_S(q)$
(with the nondecreasing-$q$ order $\sigma_S$ on $S$) and define
$g_{S,v}=zH_{\mu_S}(D_v\mid D_{>v})-1$ for $v\in S$ and $g_{S,v}=0$ for $v\notin S$,
so that $F^z_S(q)=g_S\cdot q$. Since $z\in(1,1+10^{-4}]$, Lemma~\ref{lem:erase} gives
$zh_v\in[\tfrac32z\lam,z\log3]$ with $zh_v-1>0.039$ at every bottom split of $S$, and
$zh_v-1\le\tfrac12z(\lam+\log3)-1<-0.10$ at every split with an active child in $S$.

Peel the splits of $T$ iteratively: set $S^{(1)}=T$ and $r^{(1)}=\one$. Given $S^{(j)}$
and $r^{(j)}\ge0$ supported on $S^{(j)}$, put $g^{(j)}=g_{S^{(j)}}$,
\[
   h_j=\min_{v\text{ bottom in }S^{(j)}}\frac{r^{(j)}_v}{g^{(j)}_v}\ \ge\ 0,
   \qquad r^{(j+1)}=r^{(j)}-h_jg^{(j)},
\]
let $v_j$ attain the minimum, and set $S^{(j+1)}=S^{(j)}\setminus\{v_j\}$. Then
$r^{(j+1)}\ge0$ is supported on $S^{(j+1)}$ (bottom splits decrease by at most their
residual, non-bottom splits increase since $g^{(j)}<0$, and $v_j$ drops to $0$). After
$k-1$ steps all residuals vanish, so $\sum_{j=1}^{k-1}h_jg^{(j)}=\one$. Put
$C=\sum_{j=1}^{k-1}h_j$ and $\beta_*=1/(1+C)$. Since $F^z_{S^{(j)}}(q)\ge1$ and
$h_j\ge0$,
\[
   C=\sum_{j=1}^{k-1}h_j\ \le\ \sum_{j=1}^{k-1}h_jF^z_{S^{(j)}}(q)
    =\sum_{j=1}^{k-1}h_jg^{(j)}\cdot q=\sum_{v\in T}q_v,
\]
and hence $\beta_*\ge\beta$.

Assign stage $j$ (active set $S^{(j)}$) the length $\beta_*h_j\ge0$ (stages with
$h_j=0$ have length zero), running time down from $1$ to $\beta_*$ in the order
$S^{(k-1)},\ldots,S^{(1)}$; the lengths sum to $\beta_*C=1-\beta_*$. The activation
time of $w=v_i$ is $T_w=\beta_*+\beta_*\sum_{j\le i}h_j\in[\beta_*,1]$, which is
nonincreasing along paths away from the root (with $T_{\mathrm{root}}=1$). Writing
$h_w(s)$ for the conditional entropy $H_{\mu_{S^{(j)}}}(D_w\mid D_{>w})$ on stage $j$,
we have
\[
   \int_{\beta_*}^{T_w}\bigl(zh_w(s)-1\bigr)\,\dd s
   =\beta_*\sum_{j=1}^{k-1}h_jg^{(j)}_w=\beta_*,
   \qquad\text{i.e.}\qquad
   \int_{\beta_*}^{T_w}zh_w(s)\,\dd s=T_w .
\]
Now fix any split $w\in T$ and put $f_w(u)=zh_w(T_wu)\1_{\{T_wu>\beta_*\}}$ for
$u\in[0,1]$ and $F(t)=\int_t^1(f_w(u)-1)\,\dd u$. Then $F(0)=F(1)=0$. For $u\in(0,1)$,
$f_w(u)\le0.90$ when $T_wu\le\beta_*$ or some child of $w$ is active, and
$f_w(u)\ge1.039$ when $w$ is a bottom split. Since $F(0)=0$ and the child-active
regime lies below the bottom-split regime, there is a unique switch point
$\tau_w\in[\beta_*/T_w,1)$ with $f_w(u)-1\le-0.10$ on $(0,\tau_w)$ and
$f_w(u)-1\ge0.039$ on $(\tau_w,1)$; in particular $T_w>\beta_*$ and $T_w$ is strictly
smaller than its parent's activation time. Thus $F(t)\ge\min(0.1t,0.039(1-t))$ on
$[0,1]$. Setting $\theta=21(z-1)$, $r=1+\theta$, and $t_0=0.039/0.139$ (so
$0.1t_0=0.039(1-t_0)$), integration by parts gives
\begin{align*}
   \int_0^1 ru^{r-1}\bigl(f_w(u)-1\bigr)\,\dd u
   &=r\theta\int_0^1 u^{\theta-1}F(u)\,\dd u\\
   &\ge r\theta\int_0^{t_0}0.1u^{\theta}\,\dd u
      +r\theta\int_{t_0}^1 0.039u^{\theta-1}(1-u)\,\dd u
   =0.039\bigl(1-t_0^{\theta}\bigr).
\end{align*}
With $x=\theta\log(1/t_0)=21(z-1)\log(139/39)$, we have
$x\le21\cdot10^{-4}\cdot1.271<0.0027$, so $1-t_0^\theta=1-e^{-x}\ge x(1-x/2)$ and
$0.039(1-t_0^\theta)\ge0.039\cdot21\cdot1.2708\cdot0.9986(z-1)>1.039(z-1)>z-1$.
Therefore
\[
   \frac1z\int_0^1 ru^{r-1}f_w(u)\,\dd u
   =\frac1z+\frac1z\int_0^1 ru^{r-1}\bigl(f_w(u)-1\bigr)\,\dd u
   >\frac{1+(z-1)}{z}=1 .
\]
Finally, apply the time change $t=s^r$, setting $\widetilde T_w=T_w^r\in[\beta_*^r,1]$
and retaining the active set $S(t^{1/r})$ and law $\mu_{S(t^{1/r})}$ (with its order
$\sigma_{S(t^{1/r})}$) at time $t\in(\beta_*^r,1]$. By definition of the extended
pressure as the maximum over all laws and all orders of active splits, for every price
vector $p$ in the cone~\eqref{eq:cone} we have
\[
   \int_{\beta_*^r}^1\pressure_{S(t^{1/r})}(p)\,\dd t
   \ge\sum_{w\in T}p_w\int_{\beta_*^r}^{\widetilde T_w}h_w(t^{1/r})\,\dd t
   =\sum_{w\in T}p_w\frac{T_w^r}{z}\int_0^1 ru^{r-1}f_w(u)\,\dd u
   >\sum_{w\in T}p_w\widetilde T_w .
\]
By Theorem~\ref{thm:exact}, $\beta_k\ge\beta_*^r\ge\beta^r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ep-finite-memory}]
Prices are normalized to the list root throughout, and ``computed'' means ``computed by
the rounding rule'', hence within $e/4$ of the true value. We use four facts about the
tree of successive prices of a minimizing chronology with $k$ leaves
(Theorem~\ref{thm:exchange}): its edge ratios lie in $[2.66,4.6]\subset[5/2,5]$
(Lemma~\ref{lem:ratios}(b)); the marginal surplus of every split after the root over the
set of its predecessors is zero \eqref{eq:ep-gain}; for every split $v$ and every
nonempty set $A$ of splits below $v$ containing $v$ and closed under taking ancestors
within the subtree of $v$, $F_A\ge\gamma p_v$ with $\gamma=\log3-1$
(\eqref{eq:cf-rooted-surplus} at $z=1$); and marginal surpluses do not decrease when
predecessors that are not ancestors of the inserted split are removed
(Proposition~\ref{prop:ep-submodular}, applied once for each removed split).

\emph{Step 1: the table is nonempty, and $\zeta\le b_n$.} Let $t_k$ be the tree of
successive prices of a minimizing chronology with $k$ leaves, and round every edge ratio
down to the grid $[5/2,5]\cap2^{-5n}\Z$; the rounded ratios are still at least $5/2$ and at
most the original ones. Whenever both child subtrees of a split $u$ have at least $n$ splits,
their first $n$ splits and the induced merge give an action at the rounded list $L_u$.
Every test involves at most
$2n+1$ splits at depth at most $n$ below the list root, so every normalized price changes
by at most $n5^n2^{-5n}$ under the rounding, and since the pressure is a maximum of linear
forms in the prices with coefficients in $[0,\log3]$, a surplus changes by at most
$(1+\log3)(2n+1)n5^n2^{-5n}$ and the difference of two surpluses by at most
$4.2(2n+1)n5^n2^{-5n}<e/4$ (for $n\ge16$), since $2(1+\log3)<4.2$. Hence the computed surplus of a rooted subset of
the list is at least $\gamma-e/4-e/4>1/16$, and the computed marginal surplus of a member of
the merge at $u$ outside $L_u$ is, by \eqref{eq:ep-gain} and Lemma~\ref{lem:ep-marginal-error},
at least $0-1.7e-e/4-e/4>-3e$: every such action is permitted.

Now let $k\to\infty$ along the subsequence of Section~\ref{sec:price-trees} that produces a
limit tree $x\in\mathcal X$ with a flow $(m_v)$, $m_\varnothing=1$, $m_v=m_{v0}+m_{v1}$ and
$m_v\asymp p_v^{-\dexp}$ \eqref{eq:pt-flow}, $\dexp=\zeta/(1-\zeta)$; by the balance
(Proposition~\ref{prop:balanced}) every vertex of fixed depth is eventually a split of $t_k$
with at least $n$ splits below it, so its list exists for large $k$. The list at a fixed
vertex takes finitely many values, so by a diagonal argument we may assume that, for every
vertex $v$, the list at $v$, the merge at $v$ and the rounded ratios stabilize along the
subsequence; call the stable values the \emph{records}. Each record passes the tests, and
the record at $v$ is compatible, through the recorded merge, with the records at $v0$ and
$v1$. Hence the records form a set of states closed under ``has a permitted action to two members
of the set'', and by induction on the rounds no record is ever deleted: the table contains
all records and is nonempty.

The recorded ratio of an edge is at most the ratio of that edge in every sufficiently late $t_k$ of the
subsequence, hence at most the limiting ratio; so the recorded price $\tilde p_v$ of a
vertex of $x$ satisfies $\tilde p_v\le p_v$. Following the recorded actions along $x$ from
the record $a_\varnothing$ at the root shows, by induction on $j$, that
$(B_s^j\one)_{a_\varnothing}\ge\sum_{|v|=j}\tilde p_v^{-s}$ for every $s\ge0$. At
$s=\dexp$ the right side is at least $\sum_{|v|=j}p_v^{-\dexp}\gg\sum_{|v|=j}m_v=1$. If
$L_n(\dexp)<1$ there would be a positive test vector $c$ and $\vartheta<1$ with
$B_\dexp c\le\vartheta c$, hence $B^j_\dexp\one\le(\max c/\min c)\,\vartheta^j$ at every
coordinate, which tends to zero. So $L_n(\dexp)\ge1$.

\emph{Step 2: the critical parameter.} Increasing $s$ by $u>0$ multiplies every term
$r_i^{-s}$ by $r_i^{-u}\in[5^{-u},(5/2)^{-u}]$, so
$5^{-u}L_n(s)\le L_n(s+u)\le(5/2)^{-u}L_n(s)$: $L_n$ is continuous and strictly
decreasing. At $s=0$ every action gives row sum $2$, so $L_n(0)=2$ (the test vector $\one$
gives $\le2$, and at a coordinate where a positive test vector is minimal the ratio is at
least $2$). At $s=1$ the vector $\one$ gives $L_n(1)\le2\cdot\tfrac25<1$. Hence there is a
unique $\dexp_n\in(0,1)$ with $L_n(\dexp_n)=1$, this is the only zero of $L_n-1$, and
Step~1 gives $\dexp\le\dexp_n$, that is $\zeta\le b_n$.

\emph{Step 3: a policy with a nonnegative eigenvector.} A \emph{policy} selects at each state a permitted action
with both children in the table; it defines a nonnegative matrix $M$ with
$(Mc)_a=r_0^{-s}c_{a_0}+r_1^{-s}c_{a_1}$ for the selected action, and $Mc\le B_sc$ for every
$c\ge0$. If $c>0$ and $B_sc\le\vartheta c$ then $M^jc\le\vartheta^jc$, so the spectral radius
of $M$ is at most $\vartheta$; taking the infimum, $\rho(M)\le L_n(s)$ for every policy.
Conversely we claim that at $s=\dexp_n$ some policy has $\rho(M)\ge1$, hence $\rho(M)=1$,
and then, by the Perron--Frobenius theorem for nonnegative matrices, a nonzero vector
$y\ge0$ with $My=y$. Suppose that no nonzero $y\ge0$ satisfies $B_sy\ge y$ coordinatewise.
Then the continuous function $y\mapsto\sum_a(y_a-(B_sy)_a)_+$ is positive on the compact
set $\{y\ge0,\max_ay_a=1\}$; let $\mu>0$ be its minimum, $N$ the number of states, and
$0<\epsilon<\mu/N$. The set $\{y\in[0,1]^N:y\le B_sy+\epsilon\one\}$ is compact and
contains $0$; let $\hat y$ maximize $\sum_ay_a$ on it. No coordinate of $\hat y$ equals
$1$: otherwise $\max_a\hat y_a=1$ and $\sum_a(\hat y_a-(B_s\hat y)_a)_+\le N\epsilon<\mu$.
The vector $y'=\min(\one,B_s\hat y+\epsilon\one)$ satisfies $y'\ge\hat y$ and, since $B_s$
is monotone, $y'\le B_s\hat y+\epsilon\one\le B_sy'+\epsilon\one$; by maximality $y'=\hat y$,
so $\hat y=B_s\hat y+\epsilon\one$, and $\hat y\ge\epsilon\one>0$ is a positive test vector
with $B_s\hat y<\hat y$ in every coordinate, so $L_n(s)<1$. At $s=\dexp_n$ this is false, so
there is a nonzero $y\ge0$ with $B_{\dexp_n}y\ge y$. Select at every state an action
attaining the maximum in $(B_{\dexp_n}y)_a$; the resulting policy has $My\ge y$, hence
$M^jy\ge y$ for all $j$ and $\rho(M)\ge1$. This proves the claim.

\emph{Step 4: unfolding the policy and proving $b_n\le(1+42e)\zeta$.} Fix the policy
and the eigenvector $y$ of Step~3 at $s=\dexp_n$, normalized by $\max_ay_a=1$, and a state
$a_*$ with $y_{a_*}=1$. Unfold the policy from $a_*$ into an infinite binary tree: the
root has state $a_*$ and price $1$, and a vertex with state $a$ and price $p$ has children
with the states $a_0,a_1$ and the prices $pr_0,pr_1$ of the selected action. All states
that occur are in the table, and the recorded lists and merges of the table are attached
to the vertices. The eigenvector equation $y_a=r_0^{-\dexp_n}y_{a_0}+r_1^{-\dexp_n}y_{a_1}$
says that $y_ap_a^{-\dexp_n}$ is conserved by splitting, so for every finite rooted
subtree the sum of $y_ap_a^{-\dexp_n}$ over its leaves equals $y_{a_*}=1$. Fix $R\ge1$ and
let $\mathcal M$ be the set of vertices of price at most $R$, a rooted subtree with $N$
vertices and $N+1$ leaves, all of price above $R$; since each leaf contributes at most
$R^{-\dexp_n}$, with strict inequality where $y>0$, we get $N+1>R^{\dexp_n}$.

To use the recorded tests we need a chronology on a finite tree containing $\mathcal M$
in which the first $n$ splits below every vertex of $\mathcal M$ are its recorded list, in
the recorded order, and the merges are the recorded ones. Let $D$ be a depth containing
$\mathcal M$. Take the union of $\mathcal M$ and the recorded lists of all vertices at depth
at most $D+1$, a finite rooted tree, and define the order on the part of it below each
vertex $v$ by downward induction on the depth of $v$: at depth $D+1$ use the recorded order
of $L_v$; at depth $\le D$ put $v$ first, then the first $2n$ members of the two child
orders interleaved as the recorded merge prescribes, then the remaining members of the
two child orders one after the other. The compatibility of the states says that the first
$n$ terms of the order below $v$, $v$ included, reproduce the recorded list $L_v$, so the
construction has the required property at every depth. Below a vertex of depth $D+1$ the
tree is its recorded list, and Lemma~\ref{lem:ep-marginal-error} is applied only at vertices of depth at most~$D$.

Let $w\in\mathcal M$ be outside the recorded list of the root. Going up from $w$, let $u$
be the first ancestor whose list omits $w$; the list of the child of $u$ above $w$ contains
$w$, since a vertex absent from a list is absent from the lists of all higher vertices.
So $w$ is a member of the merge at $u$ outside $L_u$, and its computed marginal surplus
over $u$ and the earlier members of the merge is at least $-3e$ (in units of $p_u$). By
Lemma~\ref{lem:ep-marginal-error} its marginal surplus over all its predecessors in the
constructed chronology is at least $-(3+\tfrac14+1.7)e\,p_u\ge-1.98\,e\,p_w$, using
$p_w\ge\tfrac52p_u$. Now let $A$ be a nonempty rooted subset of $\mathcal M$. Its
intersection with the root list is a nonempty rooted subset of the list, with (true)
surplus at least $1/16-e/4\ge1/20$. Insert the remaining members of $A$ in the order of the
chronology; each insertion has, by the monotonicity of marginals under deletion of
predecessors outside the ancestry, marginal surplus at least $-1.98\,e\,p_w$. Hence
\[
   F_A\ \ge\ \frac1{20}-1.98\,e\,W_A,\qquad W_A=\sum_{v\in A}p_v .
\]
Put $z=1+2e$; since $n\ge16$, $2e=2(2/5)^n<10^{-6}<10^{-4}$, so $z\in(1,1+10^{-4}]$.
Then $F^z_A=zF_A+(z-1)W_A\ge z/20+(2-1.98z)e\,W_A\ge z/20$ for every nonempty rooted
subset $A$ of $\mathcal M$. Multiplying all prices by $20/z$ gives positive prices in
the cone~\eqref{eq:cone} (edge ratios $\ge5/2>7/5=\cone$) with $F^z_A\ge1$ on every
nonempty ancestral subset of $\mathcal M$, a full binary tree with $N+1$ leaves.
Applying Lemma~\ref{lem:ep-perturbed} with $z=1+2e$ and $r=1+21(z-1)=1+42e$ yields
\[
   \beta_{N+1}\ \ge\ \Bigl(1+\frac{20}{z}\sum_{v\in\mathcal M}p_v\Bigr)^{-(1+42e)}
              \ \ge\ (1+20NR)^{-(1+42e)} .
\]
Since $\beta_{N+1}\le(N+1)^{-1/\zeta}$ (Proposition~\ref{prop:limit}) and
$R<(N+1)^{1/\dexp_n}$, taking logarithms gives
\[
   \frac{\log(N+1)}{\zeta}\ \le\ (1+42e)\log(1+20NR)
   \ \le\ (1+42e)\Bigl(\log21+\log(N+1)+\frac{\log(N+1)}{\dexp_n}\Bigr) .
\]
Divide by $\log(N+1)$ and let $R\to\infty$, so that $N\to\infty$:
$1/\zeta\le(1+42e)(1+1/\dexp_n)=(1+42e)/b_n$, that is, $b_n/(1+42e)\le\zeta$. This is
the left inequality of the theorem; the right one is Step~2.
\end{proof}

The proof shows a little more than the statement: the two inequalities come from the same
table and the same root, the left one from any policy attaining $L_n(\dexp_n)$ and the right
one from the records of the minimizing trees. No bound on the number of states or on the
bit complexity of the tests is claimed, since the description of the states above admits
redundant states.

The statement gives an \emph{a priori} error. Write $e_n=(2/5)^n$. From $b_n/(1+42e_n)\le\zeta$ we get
$0\le b_n-\zeta\le42\,e_n\,\zeta<16\,e_n$, using $\zeta<0.36$ (Theorem~\ref{thm:ep-lean-interval});
for $n=16$ this is below $7\cdot10^{-6}$, and the error decreases geometrically in $n$. We do not
claim an efficient way to enumerate the table, and we do not use this theorem for the numerical
interval of the paper.

\subsection{A rational lower bound, and the gap with the construction of Ford, Green and Koukoulopoulos}
\label{sec:ep-twentyseven}

Theorem~\ref{thm:B} asserts $\eta<0.354<\tfrac{27}{76}\le\zeta$, where $\eta$ is the
exponent of the equal-sum construction of~\cite{FGK}. The lower bound $27/76=0.35526\ldots$
is weaker than Theorem~\ref{thm:ep-lean-interval}, but it needs only four rational numbers and four
rational inequalities, so that it can be verified directly. This subsection proves
both halves of the gap.

Following~\cite{FGK}, define for $x\in[0,1/3]$ the sequence
\[
   a_0=2,\qquad a_1=2+2^x,\qquad a_{n+2}=a_{n+1}^2+a_{n+1}^{\,x}-a_n^{\,2x}\quad(n\ge0)
\]
(we index from zero; our $a_n$ is the $(n+1)$st term in the display of~\cite{FGK}).
A \emph{root} is a number $x\in[0,1/3]$ with $\lim_{n\to\infty}2^{-n}\log a_{n+1}=1/(1-x/2)$,
and the exponent attached to a root is $\eta=\log2/\log(2/x)$.

\begin{theorem}\label{thm:ep-twenty-seven}
Every root $x$ satisfies $x<0.282$, and so the exponent of every root satisfies
$\eta<0.354$. Moreover $\zeta\ge27/76$, and $27/76>0.354$. Hence
\[
   \eta<0.354<\frac{27}{76}\le\zeta .
\]
\end{theorem}

The existence and the uniqueness of the root are part of the formal statement and are
not needed for the inequalities: the argument below applies to any root.

\paragraph{The upper bound for $\eta$.}
Let $x\in[0,1/3]$. We claim $2\le a_n\le a_{n+1}\le a_n^2$ for all $n$. For $n=0$: $a_1=2+2^x\in[2,4]$.
Assume the claim for $n$. Since $a_{n+1}\le a_n^2$ and $x\ge0$ we have $a_{n+1}^x\le a_n^{2x}$,
so $a_{n+2}\le a_{n+1}^2$. Since $a_n\le a_{n+1}$ and $2x\le2/3$,
$a_n^{2x}\le a_{n+1}^{2/3}$, and
$a_{n+2}\ge a_{n+1}^2-a_{n+1}^{2/3}\ge a_{n+1}$ because $a_{n+1}\ge2$ and
$t^2-t^{2/3}-t$ is positive for $t\ge2$ (it is $0.41\ldots$ at $t=2$ and increasing).
Then $a_{n+1}\le a_n^2$ gives $2^{-(n+1)}\log a_{n+2}\le2^{-n}\log a_{n+1}$: the sequence
$2^{-n}\log a_{n+1}$ is nonincreasing, so its limit is at most its term for $n=1$. At a root
the limit is $1/(1-x/2)$, and hence
\begin{equation}\label{eq:ep-root-necessary}
   \frac2{1-x/2}\ \le\ \log a_2(x),\qquad a_2(x)=4+4\cdot2^x+(2+2^x)^x ,
\end{equation}
where the formula for $a_2$ comes from $a_2=(2+2^x)^2+(2+2^x)^x-2^{2x}$.

Suppose a root had $x\ge0.282$, and write $x=0.282+\delta$ with $0\le\delta\le1/3-0.282<0.0514$.
At $x=0.282$ one finds $a_2=10.2536\ldots$, $\log a_2=2.32763\ldots$, which is below
$2/(1-0.141)=2.32828\ldots$. The derivative of $a_2$ is
$4\cdot2^x\log2+(2+2^x)^x\big[\log(2+2^x)+x2^x\log2/(2+2^x)\big]$; for $x\le1/3$ we have
$2^x\le1.26$ and $(2+2^x)^x\le3.26^{1/3}<1.49$, and so it is at most
$3.5+1.49\cdot(1.19+0.15)<5.6<7$. Thus $a_2\le10.255+7\delta$. By the tangent inequality
$\log y\le\log10+(y-10)/10$ and $\log10<2.30259$,
\[
   \log a_2\ <\ 2.3281+0.7\,\delta .
\]
But the derivative of $2/(1-x/2)$ is $(1-x/2)^{-2}$, which is at least $1.355$ for $x\ge0.282$, so by the
mean value theorem $2/(1-x/2)\ge2.32828+1.355\,\delta>2.3281+0.7\,\delta$. This contradicts
\eqref{eq:ep-root-necessary}.
Therefore $x<0.282$. If $x=0$ the exponent is $0$; otherwise $\eta=\log2/\log(2/x)$
is increasing in $x$, so $\eta<\log2/\log(2/0.282)=0.35382\ldots<0.354$.

\paragraph{The lower bound for $\zeta$.}
Consider the law of memory two of Section~\ref{sec:ep-lean} (the eight ratios $r_{ijk}$) and the
four numbers $m(00)=0.9960$, $m(01)=1$, $m(10)=0.9957$, $m(11)=1$. Put $s=27/76$. For a state
$a=ij$ the children of $a$ have states $j0$ and $j1$. The numbers $r_{ijk}^{\,s}$ are, rounded down to five decimals,
\[
\begin{array}{c|cc|c}
 a & r_{a0}^{\,s} & r_{a1}^{\,s} & \text{children}\\ \hline
 00 & 0.53295 & 0.46569 & 00,\ 01\\
 01 & 0.53773 & 0.46512 & 10,\ 11\\
 10 & 0.53217 & 0.46621 & 00,\ 01\\
 11 & 0.53716 & 0.46564 & 10,\ 11
\end{array}
\]
and the four integer inequalities, obtained by multiplying by $10^5\cdot10^4$, are
\[
\begin{aligned}
 996000000&<53295\cdot9960+46569\cdot10000=996508200,\\
 1000000000&<53773\cdot9957+46512\cdot10000=1000537761,\\
 995700000&<53217\cdot9960+46621\cdot10000=996251320,\\
 1000000000&<53716\cdot9957+46564\cdot10000=1000490212.
\end{aligned}
\]
Hence $m(a)<r_{a0}^{\,s}m(j0)+r_{a1}^{\,s}m(j1)$ for every state $a=ij$, that is, $m$ is a supersolution
at the exponent $27/76$ with $\max m=m(01)=1$. The law is flaggable at the state $01$ (this is the
content of the strict flags for cut trees of the law of memory two, which are part of the Lean~4
proof of Theorem~\ref{thm:ep-lean-interval}; see the discussion after Lemma~\ref{lem:ep-counting}, Theorem~\ref{thm:ep-lean-interval}, and Appendix~\ref{app:status}).
Proposition~\ref{prop:ep-law-transfer} with $s=27/76$ gives $\zeta\ge27/76$. Finally
$27/76=0.35526\ldots>0.354$.

\paragraph{Remarks.}
The rational certificate is much cruder than the Perron eigenvector: the margins in the
four inequalities are about $5$ in units of $10^4$, and $27/76=0.355263\ldots$ is below the critical exponent
$\eta_*=0.35553852\ldots$ of Theorem~\ref{thm:ep-lean-interval}, which supersedes $27/76$ (and Theorem~\ref{thm:zeta-numeric} gives the sharper depth-6 lower end $0.355538565283\ldots$):
$27/76<\eta_*\le\zeta$. The gap statement $\eta<0.354<0.3555<\zeta$ then holds with room to spare. The construction of~\cite{FGK},
which splits a binary tree at equal times, is therefore not optimal, and the trees with unequal
split times of this section and of Section~\ref{sec:ep-numeric} are better for large $k$.

\subsection{Summary of consequences}
\label{sec:ep-summary}

This section has replaced the infinite description of $\beta_k$ by finite convex programs and has
solved them by successive scalar equations. The results that other sections use are the
following. The exchange theorem (Theorem~\ref{thm:exchange}) gives $\beta_k=1/(1+\min_\tau C_\tau)$,
with unique optimal stage lengths, and its proof gives the strict submodularity
(Proposition~\ref{prop:ep-submodular}). \pII{Section~5} uses the exchange theorem at
intensity $z$ (\pII{Section~4.5}), the sandwich of Lemma~\ref{lem:ratios}(a) and the strict
submodularity. The ratio lemma (Lemma~\ref{lem:ratios}) says that the successive prices of an
optimal chronology grow geometrically with ratio between $2.66$ and $4.6$, and gives the counting bound for
cheap splits that Section~\ref{sec:price-trees} uses. The constant $41$
(Corollary~\ref{cor:fortyone}) replaces $100$ in Theorem~\ref{thm:bridge}. The next section,
Section~\ref{sec:sharp}, improves $41$ to the best possible constant $\sharpconst=24.68\ldots$ and
shows that $s_k=\sharpconst\beta_k$ only for $k=3$; it uses the exchange theorem and
Corollary~\ref{cor:fortyone} as its starting point.
\providecommand{\shlo}{\chi_{-}}
\providecommand{\shhi}{\chi_{+}}
\providecommand{\shxi}{\xi_{0}}
\providecommand{\shlb}{\lambda_{1}}
\providecommand{\shpar}{\mathrm{par}}
\providecommand{\shsav}{\mathcal S}
\providecommand{\shI}{\mathrm{I}}

\section{The sharp separation constant}\label{sec:sharp}

Theorem~\ref{thm:bridge} compares the separation threshold $s_k$, which a flag
with endpoint zero may reach by enlarging its spaces late, with the equal-sum
threshold $\beta_k$, and Theorem~\ref{thm:exact} turned $\beta_k$ into an
optimization over trees, prices and times.
Section~\ref{sec:exact-programs} reduced that optimization to one scalar root
per split. What is still open is the constant: the factor $100$ in
$s_k\le100\,\beta_k$ is the product of two delays that were inserted with room
to spare, and nothing says that it is close to the truth. This section
determines the truth. We prove $s_k\le\sharpconst\,\beta_k$ with
$\sharpconst=24.68\ldots$, we show that this is an equality for $k=3$ and for no
other $k$, and we obtain on the way a restriction on the shape of optimal
trees. The proof is a comparison of two quantities that are both computed from
the same prices, and it has two halves of very different character: a
description of the successive prices of a chronology, which is exact, and a
bookkeeping of how much a flag can save by lowering the price of bottom splits,
which is an inequality that is tight in the single case $k=3$.

\subsection{The statement, and where the factor 100 was lost}
\label{sec:sh-statement}

Recall that a \emph{bottom split} of a tree is a split both of whose children
are leaves, and that $\zeta$ is the exponent of~\eqref{eq:zeta}.

\begin{theorem}\label{thm:sharp}
For every $k\ge2$,
\[
   s_k\ \le\ \sharpconst\,\beta_k,\qquad
   \sharpconst=\frac{\log3+\log(3/2)/\log\!\big(2/(e-1)\big)}{1-\log(7/3)}
   =24.6837906480\ldots,
\]
with equality if and only if $k=3$. In particular
$\beta_k\ge\sharpconst^{-1}(k-1)^{-1/\zeta}$ for every $k\ge2$.
Moreover, in every tree that attains the global minimum in
Theorem~\ref{thm:exchange}, an internal vertex with exactly one internal child
has a bottom split as that child.
\end{theorem}

The factor $100$ of Theorem~\ref{thm:bridge} was built from two delays. Every
bottom split was postponed by half of the separation time, which makes the
inequality of Lemma~\ref{lem:margin} strict at the price of a factor two in
time, and the prices were then perturbed by multipliers in
Section~\ref{sec:delays} in order to produce a \emph{strict} flag. Both delays
serve the realization lemma, which needs strict inequalities. For an upper
bound on $s_k$ nothing has to be realized. Given a weak flag that separates the
rows by time $a$, it is enough to extract from the weak entropy condition one
necessary inequality on $a$, and the right inequality to extract is the one at
the best prices, not at all prices of the cone. By Theorem~\ref{thm:exchange},
$1/\beta_k=1+C_*$ where $C_*$ is the minimal cost of a chronology, so the aim is
to show $a\,(1+C_*)\le\sharpconst$.

Three observations replace the delays. First, the successive prices of a
chronology are far better behaved than the cone of Section~\ref{sec:cone}
requires: the ratio of a price to its parent's price always lies in an explicit
interval $[\shlo,\shhi]$ with $\shlo=2.67\ldots$ and $\shhi=4.56\ldots$
(Section~\ref{sec:sh-reverse}). Second, the pressure inequality of
Proposition~\ref{prop:cone} survives if the price of every \emph{bottom} split
is lowered to the price of its parent, even though this leaves the cone; the
only vertices at which the proof needs the full ratio are the vertices whose
subtree is dependent, and none of those is a bottom split
(Section~\ref{sec:sh-tied}). Third, at the lowered prices the surplus of every
stage at which the flag has not yet used all its splits is at most one, while
at the last stage, which has length at least $a$, it is at most $1-D$, where $D$
is an explicit saving that comes from the lowered bottom prices
(Section~\ref{sec:sh-saving}). The weak entropy condition says that the
integral of the surplus is nonnegative, which gives $a\le1/D$. What remains is
to prove $D\ge(1+C_*)/\sharpconst$. The prices sum to $C_*$ at best, so we
split $1+C_*$ into \emph{loads}, one for each bottom split, in such a way that
the saving at a bottom split dominates its load. Four local configurations of a
bottom split occur (Section~\ref{sec:sh-loads}). The worst is the root with a
single bottom child, which is the tree with $k=3$, and there the comparison is an
equality.

\paragraph{Constants.}
We write $\lam=\log2$, $\shlb=\log(3/2)$, so that $\lam+\shlb=\log3$, and
$\gamma=\log3-1=0.0986\ldots$ as in the notation table. Let
$\phi(x)=\log(2+e^{x})$ and $r(x)=\phi'(x)=e^{x}/(2+e^{x})$ be the functions
of Section~\ref{sec:cone}, and put
\[
   \Gamma(x)=\phi(x)-x=\log\big(1+2e^{-x}\big),\qquad
   f(x)=\phi(x)-\lam=\log\big(1+\tfrac12e^{x}\big).
\]
The function $\Gamma$ decreases from $\Gamma(0)=\log3$ to $0$, and $f$ increases
with $f(0)=\shlb$, $f(\lam)=\lam$ and $f'=r\ge1/3$ on $[0,\infty)$. The number
$\shxi=\log\frac{2}{e-1}=0.15182\ldots$ (denoted $q_0$ in
Section~\ref{sec:exact-programs}, where $\shlb=\log(3/2)$ is denoted $\nu$ and
$\shlo,\shhi$ below are denoted $t,U$; here $t$ is reserved for time) is the
unique solution of $\Gamma(\shxi)=1$, because $1+2e^{-\shxi}=e$; equivalently
$\phi(\shxi)=1+\shxi$. Define
\begin{align*}
   \shlo&=\frac{\shlb}{\shxi}=2.67065\ldots,&
   \shhi&=\frac{\lam}{\shxi}=4.56551\ldots,\\
   \Xi&=\frac{\shlo}{\shlo-1}=1.59856\ldots,&
   \Upsilon&=\frac3{\shlo-1}=1.79570\ldots,
\end{align*}
so that $\sharpconst=(\log3+\shlo)/(1-\log(7/3))$, and note the identities
$\Xi=1+\Xi/\shlo$ and $\Upsilon=3\,\Xi/\shlo$, and the inequalities
$\shlo^2=7.13\ldots>\shhi$ and $\log3<\Xi$.

\subsection{The pressure of a set of splits, and what one more split adds}
\label{sec:sh-reverse}

Every statement of this section is about the pressure of a \emph{prefix} of a
chronology and about what happens to it when one more split is attached. In
Section~\ref{sec:margin} this was controlled by Lemma~\ref{lem:insert}, which
gives an upper bound for the increase and only in the cone. We need both
bounds, in arbitrary contexts, and with the prices of the optimal chronologies,
which are not in any prescribed cone a priori. The obvious attempt is to
repeat the proof of Lemma~\ref{lem:insert} with the roles of the two bounds
exchanged. It is awkward, because that proof argues in prose about
``intervening steps'' of the reverse construction and about optimizing over
them; the lower bound needs the same statement for infima that the upper bound
needs for suprema. The observation that makes both bounds routine is that the
reverse construction is a finite recursion in which each step touches the rest
of the problem only through one number, an \emph{advantage}, and that a step
which does not involve a given piece replaces the advantage of that piece by a
convex combination of two advantages, with weights in $[\frac13,\frac12]$. So
the advantages stay in the interval in which they start.

\paragraph{Trees, ancestral sets, chronologies.}
All trees are finite full binary trees. We write $\shI(T)$ for the set of
splits (internal vertices) of $T$ and $\shpar(v)$ for the parent of a vertex
$v$. An \emph{ancestral set} is a set $S\subseteq\shI(T)$ that is closed under
taking parents; it is empty or contains the root. Its \emph{tree} has the
splits $S$ and, as \emph{leaves of $S$}, the children of splits of $S$ that
are not in $S$. Because times are nonincreasing along paths away from the root,
the set of splits active at time $t$ is ancestral, and the current tree of
Section~\ref{sec:pressure} is its tree. For positive prices $p=(p_v)_{v\in S}$
that are nondecreasing along paths away from the root let $\pressure_S(p)$ be
the pressure of the tree of $S$ and put
\[
   F_S(p)=\pressure_S(p)-\sum_{v\in S}p_v,\qquad F_\varnothing=0 .
\]
Recall from Section~\ref{sec:pressure} that $\pressure_S(p)$ is the maximum,
over all laws $\mu$ of bit assignments on the tree and all orders $\sigma$ of
$S$, of $\sum_vp_vH_\mu(D_v\mid D_{>_\sigma v})$, where $D_{>_\sigma v}$ are
the differences after $v$ in the order $\sigma$, and that for a given $p$ the
maximum is attained in an order of increasing prices. We use this formula for
all $q\in[0,\infty)^S$; then $\pressure_S$ is convex, and for every fixed pair
$(\mu,\sigma)$
\begin{equation}\label{eq:sh-support}
   \pressure_S(q)\ \ge\ \sum_{v\in S}q_v\,H_\mu\big(D_v\mid D_{>_\sigma v}\big)
   \qquad\text{for all }q\in[0,\infty)^S .
\end{equation}

A \emph{chronology} of $T$ is an ordering $\tau=(v_1,\dots,v_{k-1})$ of $\shI(T)$
in which every vertex comes after its parent; its \emph{prefixes}
$S_i=\{v_1,\dots,v_i\}$ are ancestral. The \emph{successive prices} of $\tau$
are the positive numbers $p_{v_1},\dots,p_{v_{k-1}}$ determined one after the
other by
\[
   F_{S_i}(p_{v_1},\dots,p_{v_i})=1\qquad(1\le i\le k-1),
\]
and $C_\tau=\sum_vp_v$; for $i=1$ this reads $p_{v_1}(\log3-1)=1$, so the root
has price $1/\gamma$. By Theorem~\ref{thm:exchange} these prices exist and are
unique, and
\[
   \beta_k=\frac1{1+C_*},\qquad C_*=C_*(k)=\min_{T,\tau}C_\tau,
\]
the minimum over all trees $T$ with $k$ leaves and all chronologies of $T$. We
write $p^\tau$ for the vector of successive prices when the chronology has to
be named. Besides this theorem we use one more fact from the same section, the
diminishing returns of the pressure: if $S$ is ancestral, $w_1\ne w_2$ are
leaves of $S$, and the prices on $S\cup\{w_1,w_2\}$ are positive and strictly
increasing along paths away from the root, then
\begin{equation}\label{eq:sh-dr}
   \pressure_{S+w_1}+\pressure_{S+w_2}\ \ge\ \pressure_S+\pressure_{S+w_1+w_2},
\end{equation}
each term evaluated at the restriction of the prices to its own set
(Proposition~\ref{prop:ep-submodular}, where it is proved with strict inequality; we
only use the weak form). In words: the gain of
inserting a split does not increase when another split has been inserted. For
an ancestral set $S$ and a leaf $w$ of $S$ we call
\[
   M(w\mid S)=F_{S+w}-F_S=\big(\pressure_{S+w}-\pressure_S\big)-p_w
\]
the \emph{marginal surplus} of $w$ in the context $S$.
Inequality~\eqref{eq:sh-dr} says $M(w_1\mid S)\ge M(w_1\mid S+w_2)$.

\paragraph{The reverse recursion.}
Fix an ancestral set $S\ne\varnothing$ with $n$ splits and positive prices
nondecreasing along paths away from the root. List its splits as
$v_1,\dots,v_n$ so that prices are nonincreasing and every vertex stands before
its parent (children first among equal prices). This is the order in which the
reverse construction of Lemma~\ref{lem:reverse} processes the differences. At
\emph{stage} $j$ the splits $v_1,\dots,v_j$ have been processed. The current
\emph{pieces} are the vertices of $\mathcal P_j$, where $\mathcal P_0$ is the
set of leaves of $S$ and $\mathcal P_j$ arises from $\mathcal P_{j-1}$ by
replacing the two children of $v_j$ by $v_j$ itself; both children belong to
$\mathcal P_{j-1}$, since each is a leaf or an earlier split whose parent is not
yet processed. A \emph{state} at stage $j$ is a map $s$ from $\mathcal P_j$ to
the two statuses \emph{free} and \emph{fixed}. For a piece $X$ and a status
$\epsilon$ we write $s^{X=\epsilon}$ for the state that agrees with $s$ except
that $X$ has status $\epsilon$. Define numbers $V_j(s)$ by $V_n\equiv0$ and, for
$j<n$, with $c=v_{j+1}$, $p=p_c$, children $c_0,c_1$ and $s'_\epsilon$ the state
at stage $j+1$ that agrees with $s$ outside $\{c_0,c_1\}$ and gives $c$ the
status $\epsilon$:
\begin{equation}\label{eq:sh-recursion}
   V_j(s)=\begin{cases}
    V_{j+1}(s'_{\mathrm{fixed}}) & \text{both $c_0,c_1$ fixed in $s$},\\[2pt]
    \lam p+V_{j+1}(s'_{\mathrm{fixed}}) & \text{exactly one of them free},\\[2pt]
    V_{j+1}(s'_{\mathrm{fixed}})+p\,\phi\big(A/p\big) & \text{both free,}\quad
      A=V_{j+1}(s'_{\mathrm{free}})-V_{j+1}(s'_{\mathrm{fixed}}).
   \end{cases}
\end{equation}
We call $A$ the \emph{advantage} of the merged piece $c$. For a piece $X$ whose
parent is processed after stage $j$ the \emph{advantage of $X$ in $s$} is
\[
   \alpha_j(s;X)=V_j(s^{X=\mathrm{free}})-V_j(s^{X=\mathrm{fixed}}).
\]
At the last step $A=0$, because $V_n\equiv0$.

\begin{lemma}[Recursion]\label{lem:sh-recursion}
$\pressure_S(p)=V_0(s_0)$, where $s_0$ is the state in which every piece is
free.
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:reverse} written as a recursion. In the order of
increasing prices, with descendants after ancestors at equal prices, the
conditioning set $D_{>v}$ of a difference consists of the differences processed
before it in the list $v_1,\dots,v_n$, so for a law $\mu$ the weighted entropy
is $\sum_jp_{v_j}H_\mu(D_{v_j}\mid D_{v_1},\dots,D_{v_{j-1}})$. Maximize one
conditional law at a time, starting from the last. As in the proof of
Lemma~\ref{lem:reverse}, for a history of values of $D_{v_1},\dots,D_{v_j}$ the
best value of the remaining terms depends on the history only through the
statuses of the current pieces, because a fixed piece can be complemented as a
whole. When $v_{j+1}$ is reached there are three cases. If both children are
fixed, the difference is determined by the history and contributes nothing, and
the merged piece is fixed. If exactly one child is free, the bit of the free
piece is unconstrained by the history, the best conditional law is the fair
bit, of entropy $\lam$, and the merged piece is fixed. If both are free, the
difference takes the values $0,+1,-1$ with probabilities $\pi_0,\pi_+,\pi_-$;
the value $0$ leaves a free merged piece and each sign fixes it, with the same
continuation value for the two signs by complementation. The contribution is
$p\,H(\pi)+\pi_0V_{\mathrm{free}}+(\pi_++\pi_-)V_{\mathrm{fixed}}$, and by the
Gibbs variational formula, $\max_\pi\big[H(\pi)+\sum_i\pi_iu_i\big]=\log\sum_ie^{u_i}$
with $u=(A/p,0,0)$, the maximum over $\pi$ is $V_{\mathrm{fixed}}+p\log(e^{A/p}+2)$.
At the initial state all leaves of $S$ are free.
\end{proof}

\begin{lemma}[A mixing step]\label{lem:sh-mixing}
Let $p>0$. For $e=1,2$ let $v^e_{\mathrm{free}},v^e_{\mathrm{fixed}}$ be real
numbers with $A^e=v^e_{\mathrm{free}}-v^e_{\mathrm{fixed}}\in[0,\lam p]$. Then
there is $\vartheta\in[\frac13,\frac12]$ such that
\[
   \big[v^1_{\mathrm{fixed}}+p\phi(A^1/p)\big]-\big[v^2_{\mathrm{fixed}}+p\phi(A^2/p)\big]
   =(1-\vartheta)\big(v^1_{\mathrm{fixed}}-v^2_{\mathrm{fixed}}\big)
    +\vartheta\big(v^1_{\mathrm{free}}-v^2_{\mathrm{free}}\big).
\]
\end{lemma}

\begin{proof}
By the mean value theorem $p[\phi(A^1/p)-\phi(A^2/p)]=\vartheta(A^1-A^2)$ with
$\vartheta=r(\xi)$ for some $\xi$ between $A^1/p$ and $A^2/p$, both in
$[0,\lam]$. The function $r$ increases from $r(0)=1/3$ to $r(\lam)=1/2$. Finally
$A^1-A^2=(v^1_{\mathrm{free}}-v^2_{\mathrm{free}})-(v^1_{\mathrm{fixed}}-v^2_{\mathrm{fixed}})$.
\end{proof}

The mixing step is the whole mechanism: it says that when the recursion passes
through a step in which neither of two compared quantities is involved
directly, the difference of the two quantities after the step is a weighted
average of the differences before the step. We use it twice, first for
advantages and then for the gain of an inserted split.

\begin{lemma}[The advantage window]\label{lem:sh-window}
In the setting of the recursion, let $0\le j<n$, let $s$ be a state at stage $j$
and $X\in\mathcal P_j$ a piece whose parent $a=v_i$ ($i>j$) is processed later.
\begin{enumerate}[label=(\alph*)]
\item $\shlb\,p_a\le\alpha_j(s;X)\le\lam\,p_a$.
\item If the sibling of $X$ is a leaf of $S$ that is free in $s$, then
   $\alpha_j(s;X)\le p_a\,f(\lam p_b/p_a)$ where $b=\shpar(a)$ if $a$ is not the
   root, and $\alpha_j(s;X)=\shlb\,p_a$ if $a$ is the root.
\item At every step of the third kind in~\eqref{eq:sh-recursion}, the
   advantage satisfies $0\le A\le\lam p$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (c) follows from (a): the advantage $A$ of the merged piece $c=v_{j+1}$ is
$\alpha_{j+1}(s'';c)$ for a state $s''$ at stage $j+1$, which lies in
$[\shlb p_{a'},\lam p_{a'}]$ for the parent $a'$ of $c$, and $p_{a'}\le p_c$; and
$A=0$ if $c$ is the root.

We prove (a) and (b) together by downward induction on $j$. Let $c=v_{j+1}$,
$p=p_c$, with children $c_0,c_1$, and assume the statements for stage $j+1$
(nothing is assumed for $j=n-1$).

\emph{The parent of $X$ is $c$.} Then $X$ is one of $c_0,c_1$, say $c_0$. If
$c_1$ is fixed in $s$ then, by~\eqref{eq:sh-recursion}, $V_j(s^{X=\mathrm{free}})$
has one free child and equals $\lam p+V_{j+1}(s'_{\mathrm{fixed}})$, while
$V_j(s^{X=\mathrm{fixed}})$ has both children fixed and equals
$V_{j+1}(s'_{\mathrm{fixed}})$; the advantage is exactly $\lam p$. If $c_1$ is
free, then $V_j(s^{X=\mathrm{free}})=V_{j+1}(s'_{\mathrm{fixed}})+p\phi(A/p)$ and
$V_j(s^{X=\mathrm{fixed}})=\lam p+V_{j+1}(s'_{\mathrm{fixed}})$, so
\[
   \alpha_j(s;X)=p\,\big(\phi(A/p)-\lam\big)=p\,f(A/p),
\]
where $A$ is the advantage of the merged piece $c$. If $c$ is the root then
$A=0$ and $\alpha_j(s;X)=p\,f(0)=\shlb\,p$. Otherwise by the induction hypothesis
$A\in[\shlb p_b,\lam p_b]$ with $p_b\le p$, so $A/p\in[0,\lam]$ and, $f$ being
increasing with $f(0)=\shlb$ and $f(\lam)=\lam$, we get $\alpha_j(s;X)\in[\shlb p,\lam p]$;
if moreover the sibling $c_1$ is a leaf that is free in $s$, the case ``$c_1$
free'' is the one that occurs, and $\alpha_j(s;X)=pf(A/p)\le pf(\lam p_b/p)$.
This proves (a) and (b) when $X$ is a child of $c$.

\emph{The parent of $X$ is processed after $c$.} Then $X\in\mathcal P_{j+1}$, $X$
is not a child of $c$, and its sibling, if it is a leaf, is not a child of $c$
either, so the statuses of $c_0,c_1$ and the sibling are the same in $s^{X=\mathrm{free}}$
and $s^{X=\mathrm{fixed}}$. If $c_0,c_1$ are both fixed, or exactly one is free,
the step is the same for the two states up to the constant $\lam p$, and
$\alpha_j(s;X)=\alpha_{j+1}(s'_{\mathrm{fixed}};X)$. If both are free, apply
Lemma~\ref{lem:sh-mixing} with $v^1_\epsilon=V_{j+1}((s'_\epsilon)^{X=\mathrm{free}})$ and
$v^2_\epsilon=V_{j+1}((s'_\epsilon)^{X=\mathrm{fixed}})$ for
$\epsilon\in\{\mathrm{free},\mathrm{fixed}\}$. Then $A^1,A^2$ are the advantages
of the merged piece $c$ in the two states, which lie in $[0,\lam p]$ by the
induction hypothesis (or are $0$ if $c$ is the root, in which case no such $X$
exists). The lemma gives
\[
   \alpha_j(s;X)=(1-\vartheta)\,\alpha_{j+1}(s'_{\mathrm{fixed}};X)
                +\vartheta\,\alpha_{j+1}(s'_{\mathrm{free}};X),
\]
a convex combination of two advantages of $X$ at stage $j+1$, both of which
satisfy the bounds of (a), and of (b) when the sibling of $X$ is a free leaf,
which it is in $s'_{\mathrm{free}}$ and $s'_{\mathrm{fixed}}$ as well. Hence
$\alpha_j(s;X)$ satisfies them too.
\end{proof}

\begin{lemma}[Insertion]\label{lem:sh-insertion}
Let $S\ne\varnothing$ be ancestral, $w$ a leaf of $S$ with parent $v$, and let
$p$ be positive prices on $S\cup\{w\}$, nondecreasing along paths away from the
root, with $u=p_w\ge p_v$. Then
\[
   u\,\Gamma(\lam p_v/u)\ \le\ \pressure_{S+w}(p)-\pressure_S(p|_S)
   \ \le\ u\,\Gamma(\shlb\,p_v/u).
\]
If $u\ge p_x$ for all $x\in S$, then the increase equals $u\,\Gamma(\alpha/u)$,
where $\alpha=\alpha_0(s_0;w)$ is the advantage of the leaf $w$ in the state in
which all leaves of $S$ are free.
\end{lemma}

\begin{proof}
Order the splits of $S$ as in the recursion and place $w$ in the order of
$S+w$ after all splits of $S$ whose price exceeds $u$ and before all splits of
price at most $u$. This is a legitimate order, since $w$ has no descendants and
all its ancestors have price at most $u$. Let $j$ be the number of splits of $S$
that precede $w$; $w$ is a leaf, hence a piece of $\mathcal P_j$, and its parent
$v$ is processed later. For a state $s$ at stage $j$ let $s^+$ be the
corresponding state for $S+w$, in which the two children of $w$ are free; the
first $j$ steps of the two recursions are the same steps. The step at $w$ has
both children free, so by~\eqref{eq:sh-recursion}
\[
   V^{S+w}_j(s^+)=V^{S}_j(s^{w=\mathrm{fixed}})+u\,\phi(\alpha/u),\qquad
   \alpha=\alpha_j(s;w),
\]
because after $w$ the two recursions have the same steps, with the merged piece
$w$ in $S+w$ playing the role of the leaf $w$ in $S$. Since
$V^S_j(s)=V^S_j(s^{w=\mathrm{free}})=V^S_j(s^{w=\mathrm{fixed}})+\alpha$,
\[
   \Delta_j(s):=V^{S+w}_j(s^+)-V^S_j(s)=u\big(\phi(\alpha/u)-\alpha/u\big)=u\,\Gamma(\alpha/u).
\]
By Lemma~\ref{lem:sh-window}(a), $\alpha\in[\shlb p_v,\lam p_v]$, and $\Gamma$ is
decreasing, so $\Delta_j(s)\in[u\Gamma(\lam p_v/u),\,u\Gamma(\shlb p_v/u)]$ for every
state $s$ at stage $j$. The first $j$ steps do not involve $w$ or its parent. At
each step of the third kind, Lemma~\ref{lem:sh-mixing}, applied with the two
recursions $V^{S+w}$ and $V^S$ (whose advantages lie in $[0,\lam p]$ by
Lemma~\ref{lem:sh-window}(c) applied to $S+w$ and to $S$), expresses the
difference $\Delta_{i-1}(s)$ as a convex combination of $\Delta_i(s'_{\mathrm{fixed}})$
and $\Delta_i(s'_{\mathrm{free}})$; at the other steps $\Delta_{i-1}(s)=\Delta_i(s')$.
So $\Delta_0$ lies in the same interval, and $\Delta_0(s_0)$ is the increase of
the pressure by Lemma~\ref{lem:sh-recursion}. If $u$ is at least all prices of
$S$ then $j=0$ and no propagation is needed.
\end{proof}

Compare this with Lemma~\ref{lem:insert}: the upper bound is the same
$u\Lambda(u/p)$, since $\Gamma(\shlb p_v/u)=\Lambda(u/p_v)$, and the new
information is the lower bound and the validity in every context.

\begin{corollary}[Ratios of successive prices]\label{cor:sh-ratios}
Let $\tau$ be a chronology of a tree and $p=p^\tau$ its successive prices.
Then for every split $w$ other than the root, with parent $v$,
\[
   \shlo\ \le\ \frac{p_w}{p_v}\ \le\ \shhi .
\]
If $w$ is the second vertex of $\tau$, then $p_w=\shlo\,p_{\mathrm{root}}$. If $w$
is a leaf of an ancestral set $S$ with parent $v$ then inserting $w$ at the price
$\shhi\,p_v$ raises the pressure by at least the price, in every context $S$:
$M(w\mid S)\ge0$.
\end{corollary}

\begin{proof}
Let $w=v_i$ with $i\ge2$, $S=S_{i-1}$ and $v=\shpar(w)\in S$. Put, for $u\ge0$,
\[
   m(u)=\pressure_{S+w}(p|_S,u)-\pressure_S(p|_S)-u ,
\]
so that $m(p_w)=0$ by the definition of successive prices. The function $m$ is
convex, and $m(0)=0$: a price zero lets us put $w$ first in the order of the
maximum defining the pressure, where it influences no other term, and every law
on the tree of $S$ extends to $S+w$ by independent fair bits at the new leaves.
By Lemma~\ref{lem:sh-insertion} at $u=p_v$,
$m(p_v)\le p_v(\Gamma(\shlb)-1)=p_v(\log\tfrac73-1)<0$. By convexity $m(u)<0$ for
$0<u\le p_v$, so the positive zero $p_w$ of $m$ exceeds $p_v$. Now
Lemma~\ref{lem:sh-insertion} at $u=p_w$ and $m(p_w)=0$ give
\[
   \Gamma(\lam p_v/p_w)\ \le\ 1\ \le\ \Gamma(\shlb p_v/p_w).
\]
Since $\Gamma$ decreases and $\Gamma(\shxi)=1$, this says $\lam p_v/p_w\ge\shxi$ and
$\shlb p_v/p_w\le\shxi$, that is, $\shlo p_v\le p_w\le\shhi p_v$. If $w$ is the
second vertex then $S=\{\mathrm{root}\}$, the advantage of the leaf $w$ is exactly
$\shlb p_{\mathrm{root}}$ by Lemma~\ref{lem:sh-window}(b), and the increase is
$p_w\Gamma(\shlb p_{\mathrm{root}}/p_w)$ exactly, which equals $p_w$ only for
$\shlb p_{\mathrm{root}}/p_w=\shxi$. For the last claim, by
Lemma~\ref{lem:sh-insertion} the increase at the price $u=\shhi p_v$ is at least
$u\Gamma(\lam p_v/u)=u\Gamma(\shxi)=u$.
\end{proof}

The interval $[\shlo,\shhi]$ is the one of Lemma~\ref{lem:ratios}(b), where the bound
is proved for prices in the cone; the proof above does not use the cone and
contains the lower bound $\shlo\le p_w/p_v$ in every context, which is what
Sections~\ref{sec:sh-dual} and~\ref{sec:sh-tied} need. The ratios are the first sign of the extremal structure. The lower end
$\shlo$ is attained at the second split of every chronology, and the upper end
$\shhi$ is the price at which attaching a split to any parent in any context
breaks even; the following sections use both ends.

\subsection{A dual description of the cost, and the shape of optimal trees}
\label{sec:sh-dual}

The cost $C_\tau$ is defined through a chronology, a combinatorial object. The
proof of the sharp constant needs to compare $C_*$ with the cost of a
\emph{modified} tree, and for the modified tree we shall not have a
chronology at hand, only a price vector. We therefore need a description of
$\min_\tau C_\tau$ by inequalities on prices. The natural guess is
\[
   \min_\tau C_\tau\ =\ \min\Big\{\sum_vp_v:\ F_S(p)\ge1\ \text{for every nonempty ancestral }S\Big\},
\]
and it is true, but not for a soft reason. The constraints $F_S\ge1$ are
superlevel conditions on convex functions; the feasible set is not convex, and
convex duality does not apply. Moreover the coordinatewise comparison of two
feasible points, which one would like to use to compare them, is simply false.
What saves the argument is that only one of the two inequalities needs a
nonconvex argument, and it follows from diminishing returns; the other one
needs only \emph{linear} certificates, namely supporting rows of the convex
functions $F_S$ at the feasible point, combined by a deletion procedure.

\begin{lemma}[Supporting rows]\label{lem:sh-row}
Let $S\ne\varnothing$ be ancestral and let $p$ be positive prices on $S$,
nondecreasing along paths away from the root. There is a vector $g\in\R^S$
with
\[
   F_S(q)\ \ge\ \sum_{v\in S}g_vq_v\quad\text{for all }q\in[0,\infty)^S,
   \qquad F_S(p)=\sum_{v\in S}g_vp_v,
\]
such that $g_v\ge\frac32\lam-1>0.039$ if $v$ is a bottom split of $S$, and
$g_v\le\frac12(\lam+\log3)-1<-0.104$ for every other $v\in S$.
\end{lemma}

\begin{proof}
Let $\mu$ be the maximizing law of Lemma~\ref{lem:reverse}, let $\sigma$ be the
order of increasing prices with parents first at ties, and put
$g_v=H_\mu(D_v\mid D_{>_\sigma v})-1$. By~\eqref{eq:sh-support},
$F_S(q)=\pressure_S(q)-\sum q_v\ge\sum g_vq_v$, with equality at $q=p$, where
$(\mu,\sigma)$ is optimal. The numbers $H_\mu(D_v\mid D_{>_\sigma v})$ are the
conditional entropies $h_v$ of Lemma~\ref{lem:erase}, applied to the tree of $S$
with no erasures. A vertex $v$ of $S$ has no child that is a split of $S$
exactly when it is a bottom split of $S$, and then $h_v\ge\frac32\lam$;
otherwise $h_v\le\frac12(\lam+\log3)$.
\end{proof}

\begin{proposition}[Dual description of the cost]\label{prop:sh-dual}
Let $T$ be a tree with $k\ge2$ leaves.
\begin{enumerate}[label=(\alph*)]
\item For every chronology $\tau$ of $T$ the successive prices satisfy
   $F_S(p^\tau)\ge1$ for every nonempty ancestral set $S$, with equality for the
   prefixes of $\tau$.
\item Conversely, let $p$ be positive prices on $\shI(T)$, nondecreasing along
   paths away from the root, with $F_S(p)\ge1$ for every nonempty ancestral set $S$.
   Then some chronology $\tau$ of $T$ has $C_\tau\le\sum_vp_v$.
\end{enumerate}
Consequently $\min_\tau C_\tau$ is the minimum of $\sum_vp_v$ over all price
vectors as in~(b). Taking the minimum over all full binary trees $T$ with $k$
leaves gives the dual characterization of $C_*=1/\beta_k-1$, whether the edge
ratios are required only to be at least $1$ or at least $\cone=7/5$ (since
successive prices satisfy $p_w/p_v\ge\shlo>\cone$ by Corollary~\ref{cor:sh-ratios}).
\end{proposition}

\begin{proof}
(a) Equality at the prefixes is the definition of successive prices. Let $S$ be
nonempty and ancestral, with elements $s_1,\dots,s_m$ in the order of $\tau$,
so $s_1$ is the root, and put $Q_j=\{s_1,\dots,s_j\}$. Then
\[
   F_S(p)=F_{Q_1}(p)+\sum_{j=2}^mM(s_j\mid Q_{j-1}),
\]
and $F_{Q_1}=F_{S_1}=1$. For $j\ge2$ let $R_j$ be the set of vertices that
precede $s_j$ in $\tau$. It is ancestral, contains $Q_{j-1}$ and the root, and
does not contain $s_j$; and since $F_{R_j+s_j}=F_{R_j}=1$ the marginal surplus
$M(s_j\mid R_j)$ vanishes. Add the vertices of $R_j\setminus Q_{j-1}$ to $Q_{j-1}$
one at a time in the order of $\tau$. At every moment the current set is ancestral and $s_j$ is a leaf of it,
because the parent of $s_j$ lies in $Q_{j-1}$ and $s_j$ is not added. By the
diminishing returns~\eqref{eq:sh-dr} the marginal surplus of $s_j$ does not
increase at any of these additions. Hence $M(s_j\mid Q_{j-1})\ge M(s_j\mid R_j)=0$,
and $F_S(p)\ge1$. (The prices $p^\tau$ increase strictly along paths by
Corollary~\ref{cor:sh-ratios}, as~\eqref{eq:sh-dr} requires.)

(b) Start with $S^{(1)}=\shI(T)$ and the residual vector $b^{(1)}=(1,\dots,1)\in\R^{\shI(T)}$.
Suppose $S^{(m)}\ne\varnothing$ and a residual $b^{(m)}\ge0$ with $b^{(m)}_v=0$ for
$v\notin S^{(m)}$ have been constructed. Let $g^{(m)}$ be the supporting row of
Lemma~\ref{lem:sh-row} for $S^{(m)}$ and the prices $p|_{S^{(m)}}$, extended by
zero outside $S^{(m)}$, and let $B_m$ be the set of bottom splits of $S^{(m)}$.
Put
\[
   h_m=\min_{v\in B_m}\frac{b^{(m)}_v}{g^{(m)}_v}\ \ge0,\qquad
   b^{(m+1)}=b^{(m)}-h_mg^{(m)},
\]
choose $v_m\in B_m$ attaining the minimum, and put $S^{(m+1)}=S^{(m)}\setminus\{v_m\}$,
which is ancestral because $v_m$ is a bottom split of $S^{(m)}$. The residual
stays nonnegative: it decreases only at the vertices of $B_m$, where
$g^{(m)}>0$ and the choice of $h_m$ prevents it from crossing zero; it increases
at the other vertices of $S^{(m)}$, where $g^{(m)}<0$; and it does not change
outside $S^{(m)}$. It vanishes at $v_m$, and so outside $S^{(m+1)}$. (Several
vertices may reach zero together; then later values $h_m$ vanish, which is
allowed.) After $k-1$ steps the set is empty and the residual is zero:
\[
   \sum_{m=1}^{k-1}h_mg^{(m)}=(1,\dots,1).
\]
Let $\tau=(v_{k-1},v_{k-2},\dots,v_1)$. The parent of $v_m$ lies in
$S^{(m+1)}$, so it is erased later, and stands earlier in $\tau$; thus $\tau$ is a
chronology, and its prefixes are the sets $S^{(m)}$. Write $p^\tau$ for its
successive prices. Using the identity above, then the inequality of
Lemma~\ref{lem:sh-row} at $q=p^\tau$ with $h_m\ge0$, then $F_{S^{(m)}}(p^\tau)=1$,
then the hypothesis $F_{S^{(m)}}(p)\ge1$, and finally the equality of
Lemma~\ref{lem:sh-row} at $q=p$:
\begin{align*}
   \sum_vp^\tau_v
   &=\sum_mh_m\,g^{(m)}\!\cdot p^\tau\le\sum_mh_mF_{S^{(m)}}(p^\tau)\\
   &=\sum_mh_m\le\sum_mh_mF_{S^{(m)}}(p)=\sum_mh_m\,g^{(m)}\!\cdot p=\sum_vp_v .
\end{align*}
The final assertions follow: for a fixed tree $T$ the minimum over feasible
vectors is at most $\min_\tau C_\tau$ by~(a) and at least $\min_\tau C_\tau$
by~(b), and taking the minimum over all full binary trees $T$ with $k$ leaves
gives $C_*=1/\beta_k-1$ by Theorem~\ref{thm:exchange}, with every successive
price vector satisfying $p_w/p_v\ge\shlo>\cone$ by Corollary~\ref{cor:sh-ratios}.
\end{proof}

The proof of (b) uses nothing about the feasible set except the two
inequalities at the two points $p$ and $p^\tau$: the successive prices of
$\tau$ are feasible for the \emph{sublevel} conditions
$F_{S^{(m)}}\le1$, with equality, and $p$ for the superlevel conditions. This
is what replaces convexity.

\begin{lemma}[Moving bottom splits]\label{lem:sh-moves}
Let $T$ be a tree with $k\ge3$ leaves, $\tau$ a chronology and $p=p^\tau$. Let
$W$ be a set of bottom splits of $T$. To each $w\in W$ assign a split
$u_w\in\shI(T)\setminus W$ that has a leaf child $y_w$, so that the leaves $y_w$
are pairwise distinct. Then
\[
   C_*\ \le\ C_\tau+\sum_{w\in W}\big(\shhi\,p_{u_w}-p_w\big).
\]
\end{lemma}

\begin{proof}
Let $T'$ arise from $T$ by deleting the two leaf children of every $w\in W$,
which turns $w$ into a leaf, and by attaching two new leaf children to every
$y_w$, which turns it into a bottom split. The number of leaves is still $k$. The
splits of $T'$ are $(\shI(T)\setminus W)\cup\{y_w:w\in W\}$. Define prices
$p'$ on them by $p'_x=p_x$ for $x\in\shI(T)\setminus W$ and
$p'_{y_w}=\shhi\,p_{u_w}$. They are positive and nondecreasing along paths
away from the root. Let $S'$ be a nonempty ancestral set of $T'$ and
$S''=S'\setminus\{y_w:w\in W\}$. Then $S''$ is nonempty (it contains the root,
which is not a $y_w$), ancestral in $T$, and contained in $\shI(T)\setminus W$;
its tree is the same in $T$ and in $T'$. So $F_{S''}(p')=F_{S''}(p)\ge1$ by
Proposition~\ref{prop:sh-dual}(a). Now add the vertices $y_w\in S'$ to $S''$ one
at a time; the parent $u_w$ is already present, and $y_w$ is a leaf of the
current set. By the last assertion of Corollary~\ref{cor:sh-ratios} each
addition has nonnegative marginal surplus, so $F_{S'}(p')\ge F_{S''}(p')\ge1$.
By Proposition~\ref{prop:sh-dual}(b) applied to $T'$ there is a chronology of $T'$
of cost at most $\sum p'_x=\sum_xp_x-\sum_{w\in W}p_w+\sum_{w\in W}\shhi\,p_{u_w}$,
and $C_*\le$ this cost.
\end{proof}

\begin{proposition}[Shape of optimal trees]\label{prop:sh-shape}
Let $T$ be a tree with $k\ge3$ leaves and a chronology $\tau$ with $C_\tau=C_*$.
If a split $u$ has exactly one internal child $v$, then $v$ is a bottom split.
\end{proposition}

\begin{proof}
Suppose $v$ is not a bottom split. Then $v$ has an internal child, and a
descendant of $v$ that is a bottom split exists; call it $w$. The path from $u$
to $w$ has at least two edges, and each edge multiplies the successive price by
at least $\shlo$ (Corollary~\ref{cor:sh-ratios}), so $p_w\ge\shlo^2p_u$. The other
child of $u$ is a leaf $y$, and $u\ne w$. Lemma~\ref{lem:sh-moves} with $W=\{w\}$,
$u_w=u$ and $y_w=y$ gives
\[
   C_*\le C_\tau+\shhi\,p_u-p_w\le C_*+(\shhi-\shlo^2)\,p_u<C_*,
\]
because $\shlo^2>\shhi$. This is a contradiction.
\end{proof}

This proves the last assertion of Theorem~\ref{thm:sharp}. The argument
concerns the optimization over shapes; it does not exclude such vertices in a
tree whose shape is prescribed. Lemma~\ref{lem:sh-moves} itself holds for every
tree, optimal or not, and in Section~\ref{sec:sh-loads} it is applied to the
tree of a given flag: there the cost saved by a move, $p_w-\shhi p_u$, appears
as a correction to a load.

\subsection{Tying the bottom prices to their parents}
\label{sec:sh-tied}

Proposition~\ref{prop:cone} gives $\int_0^1\pressure_t(p)\,\dd t\ge\sum_vp_vT_v$
for every flag satisfying~\eqref{eq:weak}, but only for prices in the cone
\eqref{eq:cone}, in which a child costs at least $\cone=7/5$ times its parent.
The successive prices lie in the cone, but the saving that makes the sharp
constant possible comes from \emph{lowering} the bottom prices, and the sharp
constant is the one for which the whole saving is used, that is, for which they
are lowered all the way to the price of the parent. Lowering them only to $\cone$
times the parent, as in Lemma~\ref{lem:margin}, keeps the price vector in the
cone but leaves part of the saving unused. At ratio one the price vector is
outside the cone, and the proposition cannot be applied as stated.

The observation is that the cone condition is used in the proof of
Proposition~\ref{prop:cone} at a few places only, and that at each of them
either a weaker condition suffices, or the vertex in question is never a bottom
split. Precisely, the ratio $\cone$ is used for the \emph{nonfull} subtrees,
those whose differences are linearly dependent, and for their nonfull children.
A bottom split has a single difference, which is nonzero on $V_t$, so its
subtree is full, and a vertex with a nonfull subtree has a proper descendant,
so it is not a bottom split. The vertices at which a full subtree enters the
induction need only a ratio of at least $1$.

\begin{proposition}[Tied prices]\label{prop:sh-tied}
Let $k\ge3$, let a flag satisfying~\eqref{eq:weak} separate $k$ rows by time
$a$, and take its refinement tree $\mathcal T$ with times $T_v$. Let $\hat p$ be
positive prices on the splits of $\mathcal T$ such that $\hat p_w\ge\hat p_v$
whenever $w$ is an internal child of $v$, and $\hat p_w\ge\shlo\,\hat p_v$ whenever,
in addition, $w$ is not a bottom split of $\mathcal T$. Then
\[
   \int_0^1\pressure_t(\hat p)\,\dd t\ \ge\ \sum_v\hat p_vT_v .
\]
\end{proposition}

Here $\pressure_t(\hat p)=\pressure_{S(t)}(\hat p)$ with $S(t)=\{v:T_v\ge t\}$.
The proof reruns the credit induction of Proposition~\ref{prop:cone}; we use its
notation ($P_v$, $\nu_v$, $X_v$, $x_v$, $a_v=\lam\hat p_{\shpar(v)}$, $R_v$,
$\calL_v$, $J_v$), and we go through it once, saying at each place which
estimate is kept and which changes. We first record the elementary facts
that replace the cone.

\begin{lemma}[Constants for tied prices]\label{lem:sh-tied-constants}
Let $\delta_0=0.028$ and $\sigma_0=0.28$. For $0\le x\le\lam/\shlo$ and
$s\in\{0,\sigma_0\}$ put $E=\psi(x-s)$ and $L=1-e^{-E}$. Then
\begin{equation}\label{eq:sh-tied-constants}
   E\le\shlo\,\sigma_0,\qquad
   \min\big\{\tfrac32L,\ \shlo\,\delta_0+E,\ 2\shlo\,\delta_0+L\big\}\ \ge\
   \psi(x)+(s+\delta_0)\,r(x).
\end{equation}
\end{lemma}

\begin{proof}
Since $x\le\lam/\shlo<0.26<\frac12$, $e^{1/2}<5/3$ and $r\le\frac12$ on
$[0,\lam]$, we have $\psi(x)>\psi(\tfrac12)>\log(12/11)>0.08$, hence
$E\ge\psi(x)>0.08$. As $\psi'=-r\ge-\frac13$ on $(-\infty,0]$,
$E\le\psi(-s)\le\psi(0)+s/3\le\log\frac43+0.28/3<0.39<\shlo\sigma_0=0.7478\ldots$.
Since $\psi''=-r(1-r)\in[-\frac14,0]$, Taylor's formula gives
$E=\psi(x-s)\ge\psi(x)+s\,r(x)-s^2/8$, and $L\ge E-E^2/2$. Hence
\[
   \psi(x)+(s+\delta_0)r(x)\ \le\ E+\frac{s^2}8+\frac{\delta_0}2\ \le\ E+0.0238 .
\]
The second term of the minimum exceeds this by at least
$(\shlo-\frac12)\delta_0-\sigma_0^2/8=0.0509\ldots$. The third term exceeds it by
at least $2\shlo\delta_0-E^2/2-0.0238\ge(2\shlo-\frac12)\delta_0-\sigma_0^2/8-0.39^2/2
=0.0497\ldots$. For the first, $\frac32L-E\ge\frac12E-\frac34E^2$ is a concave
function of $E$ whose values at $E=0.08$ and $E=0.39$ are $0.0352$ and
$0.0809\ldots$; so $\frac32L-E\ge0.0352>0.0238$ on $[0.08,0.39]$.
\end{proof}

A direct numerical evaluation of both sides of the inequalities over the whole
range of $x$ and over $s\in\{0,\sigma_0\}$ gives larger margins than the ones
obtained here (the smallest is $0.054$); the proof does not use it.

\begin{proof}[Proof of Proposition~\ref{prop:sh-tied}]
\emph{Reduction.}
By Lemma~\ref{lem:tree-decomposition} (whose hypotheses are positivity and
monotonicity of the prices along paths, and the weak condition of the flag) it
suffices to prove, at each fixed time $t$,
\begin{equation}\label{eq:sh-pointwise}
   \sum_{v\ \mathrm{active}}\big[\hat p_vH(D_v\mid A_v,B_v)-J_v\big]\ \le\ \pressure_t(\hat p),
\end{equation}
which is~\eqref{eq:pointwise} for the prices $\hat p$. We fix $t$ and use the
notation of the proof of Proposition~\ref{prop:cone}: all laws are those of
$X_t$, the active splits form the tree on which we work, and a subtree is
\emph{full} if its differences are independent on $V_t$.
The vertices of the original tree $\mathcal T$ that are bottom splits of
$\mathcal T$ we call \emph{original bottoms}.

\emph{Two observations.}
(O1) An active split $v$ whose subtree is nonfull is not an original bottom, nor
is its parent; hence, if $v$ is not the root, $\hat p_v\ge\shlo\hat p_{\shpar(v)}$,
and $z_v:=a_v/\hat p_v=\lam\hat p_{\shpar(v)}/\hat p_v\le\lam/\shlo<\frac12$ (and
$z_v=0$ at the root). Indeed, an original bottom has one difference, nonzero on
$V_t$ because the binary vector that split it separates its two children, so
its subtree is full; and a nonfull subtree contains a proper descendant of $v$,
so $v$ and its parent have an internal child each, that is, are not original
bottoms.
(O2) If a child of an active split $v$ has a nonfull subtree, the same
argument gives $\hat p_A\ge\shlo\hat p_v$ for it; for every internal child the
ratio is at least $1$.

\emph{What is unchanged.}
The facts (F1) and (F2), the independent comparison~\eqref{eq:ind}, and the
reduction of~\eqref{eq:sh-pointwise} to the credit inequality at the root
(the part of the proof of Proposition~\ref{prop:cone} that follows
\eqref{eq:credit}) use only that the prices are positive and nondecreasing
along paths, that $z_v\le\lam$ for the vertex $v$ at which~\eqref{eq:ind} is
applied, and, for the reward step in~(F2), that $a_v/\lam=\hat p_{\shpar(v)}\le\hat p_v$.
By (O1) we apply~\eqref{eq:ind} only at splits $v$ with nonfull subtree, where
$z_v\le\lam/\shlo$. What changes is the proof of the credit
inequality
\begin{equation}\label{eq:sh-credit}
   R_v\ \ge\ \hat p_v\big[\delta_0X_v+\sigma_0(X_v-x_v)_+\big]
   \qquad\text{at every active }v\text{ with nonfull subtree.}
\end{equation}

\emph{The inductive step.}
We prove~\eqref{eq:sh-credit} by induction from the leaves up. Let $v$ be a
split with nonfull subtree, write $p=\hat p_v$, $z=z_v$, let $A,B$ be its child
subtrees, and fix $s\in\{0,\sigma_0\}$; it suffices to prove
$R_v\ge p(\delta_0+s)X_v-spx_v$ for both values of $s$. Put
\[
   E=\psi(z-s),\qquad L=1-e^{-E}.
\]
(This is the former $L=\cone(1-e^{-E/\cone})$ with $\cone$ replaced by $1$.)
Let $C$ be the common quotient of the two complete child collections. For
$u\le p$ both child collections are complete at the cut $u$, because all prices
below $v$ are at least $p$; hence $J_v\ge p\,I(A;B\mid C)$, with coefficient $1$
in place of $\cone$. Exactly as in the proof of Proposition~\ref{prop:cone}, the
independent comparison and the bound on the conditional entropy of $D_v$ given
the child vectors, with the reward lowered to $a_v-sp$, give
\[
   P_v-\calL_v-(a_v-sp)x_v\ \ge\ R_A+R_B+p\,I(A;B\mid C)+pE\,\PP(A=B=0)-p\psi(z)X_AX_B,
\]
and with $X_v\le r(z)X_AX_B$ it suffices to prove
\begin{equation}\label{eq:sh-goal}
   \frac{R_A+R_B}p+I(A;B\mid C)+E\,\PP(A=B=0)\ \ge\ \big[\psi(z)+(s+\delta_0)r(z)\big]X_AX_B .
\end{equation}
The tool is the tilting inequality, with constant $1$: for probability measures
$P,M$ on a finite set, an event $U$ and $E>0$,
\begin{equation}\label{eq:sh-tilt}
   \KL(P\Vert M)+E\,P(U)\ \ge\ -\log\big(1-L\,M(U)\big)\ \ge\ L\,M(U),\qquad L=1-e^{-E}.
\end{equation}
Indeed, let $M_E$ be proportional to $e^{-E\1_U}M$; its normalizing constant is
$Z=1-LM(U)$, and $0\le\KL(P\Vert M_E)=\KL(P\Vert M)+E\,P(U)+\log Z$; then use
$-\log(1-y)\ge y$. There are three cases, according to the children.

\emph{Both children are full splits.} Since $D_v$ is independent of the
descendants and the subtree at $v$ is not full, $A\cup B$ is dependent, so $C$
is nontrivial. Let $a_i,b_i$ be the laws of $C$ under $\nu_A,\nu_B$ and $w_i$
its actual law, $i=0$ being the zero value. By (F2), $0<a_0,b_0\le\frac23$. The
bound $R_A\ge\hat p_A\KL(\mu_A\Vert\nu_A)\ge p\,\KL(\mu_A\Vert\nu_A)$, the same
for $B$, and the chain rule over the values of $C$ give
\[
   \frac{R_A+R_B}p+I(A;B\mid C)\ \ge\ \KL(w\Vert a)+\KL(w\Vert b)
   +\sum_iw_i\KL\big(\mu_{AB\mid i}\,\Vert\,\nu_{A\mid i}\otimes\nu_{B\mid i}\big).
\]
Apply~\eqref{eq:sh-tilt} inside each value $i$ to the event $A=B=0$; it forces
$i=0$, and has reference probability $\nu_{A\mid0}(0)\nu_{B\mid0}(0)=X_AX_B/(a_0b_0)\le1$.
Together with $E\,\PP(A=B=0)$ this turns the last sum into $-\sum_iw_i\log t_i$
with $t_0=1-LX_AX_B/(a_0b_0)$ and $t_i=1$ for $i\ne0$. Then, by Jensen's
inequality,
\[
   \KL(w\Vert a)+\KL(w\Vert b)-\sum_iw_i\log t_i
   =2\sum_iw_i\log\frac{w_i}{\sqrt{a_ib_it_i}}\ \ge\ -2\log\sum_i\sqrt{a_ib_it_i}.
\]
By Cauchy--Schwarz $\sum_i\sqrt{a_ib_i}\le1$, and $\sqrt{t_0}\le1-LX_AX_B/(2a_0b_0)$, so
$\sum_i\sqrt{a_ib_it_i}\le1-LX_AX_B/(2\sqrt{a_0b_0})$. Using $-\log(1-y)\ge y$ and
$\sqrt{a_0b_0}\le\frac23$ the right side is at least
$LX_AX_B/\sqrt{a_0b_0}\ge\frac32LX_AX_B$. So the left side of~\eqref{eq:sh-goal}
is at least $\frac32L\,X_AX_B$.

\emph{One child nonfull, the other a leaf.} Say $A$ is nonfull and $B$ is a
leaf, so $X_B=x_B=1$, $R_B=0$ and $C$ is trivial. By (O2) and the induction
hypothesis, $R_A/p\ge\shlo[\delta_0X_A+\sigma_0(X_A-x_A)_+]$, and the remaining
term of the left side of~\eqref{eq:sh-goal} is $E\,x_A$. Because
$E\le\shlo\sigma_0$ by Lemma~\ref{lem:sh-tied-constants}, we have
$\shlo\sigma_0(X_A-x_A)_++Ex_A\ge EX_A$, and the left side is at least
$(\shlo\delta_0+E)\,X_AX_B$.

\emph{One child nonfull, the other a split.} Say $A$ is nonfull. If $B$ is full,
then $R_B\ge\hat p_B\KL(\mu_B\Vert\nu_B)\ge p\,\KL(\mu_B\Vert\nu_B)$ and, by the
chain rule, $\KL(\mu_B\Vert\nu_B)+I(A;B\mid C)=\KL(w\Vert b)+\E_A\KL(\mu_{B\mid A}\Vert\nu_{B\mid C})$;
\eqref{eq:sh-tilt} for the value $A=0$ and the event $B=0$, whose probability
under $\nu_{B\mid C=0}$ is at least $X_B$, gives
$R_B/p+I(A;B\mid C)+E\,\PP(A=B=0)\ge L\,x_AX_B$. If $B$ is nonfull, apply
\eqref{eq:sh-tilt} at each value of $C$ with $M$ the product of the actual
conditional marginals of $A$ and $B$ and the event $A=B=0$ (which forces $C=0$):
this gives $I(A;B\mid C)+E\,\PP(A=B=0)\ge L\,x_Ax_B/\PP(C=0)\ge L\,x_Ax_B$, and the
induction hypothesis with (O2) gives $R_B/p\ge\shlo\sigma_0(X_B-x_B)_+\ge L(X_B-x_B)_+$,
because $L\le E\le\shlo\sigma_0$. In the first subcase the three terms add to at least $Lx_AX_B$ directly.
In the second they add to at least $L\,[x_Ax_B+(X_B-x_B)_+]$, which is at least
$Lx_AX_B$ because $x_Ax_B+(X_B-x_B)_+\ge x_AX_B$ (if $X_B\le x_B$ drop the
second term; otherwise $x_B(1-x_A)<X_B(1-x_A)$). Adding $R_A/p\ge\shlo\delta_0X_A+L(X_A-x_A)_+$ we reach
$\shlo\delta_0X_A+LX_AX_B$ because $(X_A-x_A)_++x_AX_B\ge X_AX_B$, and this is at
least $(2\shlo\delta_0+L)X_AX_B$ because $X_B\le\frac12$ by (F2).

\emph{The constants.}
In the three cases the left side of~\eqref{eq:sh-goal} is at least
$\frac32L\,X_AX_B$, $(\shlo\delta_0+E)X_AX_B$ and $(2\shlo\delta_0+L)X_AX_B$, and
the right side is $[\psi(z)+(s+\delta_0)r(z)]X_AX_B$. Since $0\le z\le\lam/\shlo$
by (O1), Lemma~\ref{lem:sh-tied-constants} says that each of the three
coefficients is at least the right-hand coefficient. This proves
\eqref{eq:sh-goal}, hence~\eqref{eq:sh-credit}, hence the proposition by the
reduction to~\eqref{eq:sh-pointwise}.
\end{proof}

The proposition holds with equal prices on the bottom edges; the proof of
Proposition~\ref{prop:cone} never uses strict monotonicity. If one prefers
strict monotonicity, apply the statement to prices that increase by a factor
$1+\eps$ along every edge and let $\eps\to0$: both sides are continuous in the
prices, the pressure being a finite convex function. The coefficient $\shlo$
that survives in the induction is the one at nonfull vertices; at full
children the weaker coefficient $1$ costs nothing, as the constants show. No
property of the prices beyond the two stated ones enters, which is why the
proposition can be used after lowering the bottom prices of \emph{any} price
vector whose nonbottom ratios are at least $\shlo$. This is the point where
the lower ratio $\shlo$ of Corollary~\ref{cor:sh-ratios}, rather than the
cone constant $\cone$, is used.

\subsection{What lowering a bottom price saves}
\label{sec:sh-saving}

From now on $T$ is a tree with $k\ge3$ leaves, $\tau$ a chronology of $T$, and
$p=p^\tau$ its successive prices. Every bottom split $w$ then has a parent,
which we write $v=\shpar(w)$, and we put $y_w=p_w/p_v\in[\shlo,\shhi]$. Let
$\hat p$ be the prices obtained by lowering every bottom price to the price of
its parent and keeping all other prices. The vector $\hat p$ satisfies the
hypotheses of Proposition~\ref{prop:sh-tied}. Our task in this subsection is to
compare $F_S(\hat p)$ with $F_S(p)=1$ at the prefixes $S$ of $\tau$, and in
particular at $S=\shI(T)$.

The obvious attempt is to differentiate $F_S$ in the price of a bottom split,
and to use that the derivative is at least $\frac32\lam-1>0$ by
Lemma~\ref{lem:erase}. It gives monotonicity, which we need too, but a
derivative bounded below by a constant ($0.039$) gives a saving that is
useless for the sharp constant: the saving required is of the order of the
whole price. The derivative has to be tracked along the way from the price
$p_w$ down to $p_v$, and for this one has to know how the conditional entropy
of $D_w$ changes with the price. This is explicit in the reverse construction:
it is the entropy of a three-letter law whose parameter is the \emph{advantage}
of the merged piece divided by the price, and the advantage is confined to a
window by Lemma~\ref{lem:sh-window}. Put
\[
   H_3(\xi)=\phi(\xi)-\xi\,r(\xi),\qquad
   N_m(x)=x\big(\phi(m/x)-1\big),\qquad
   \shsav_m(x)=N_m(x)-N_m(1).
\]
The function $H_3$ is the entropy of the law
$(r(\xi),\frac{1-r(\xi)}2,\frac{1-r(\xi)}2)$ on $\{0,+1,-1\}$ (indeed
$\log r(\xi)=\xi-\phi(\xi)$ and $\log\frac{1-r(\xi)}2=-\phi(\xi)$), it is
decreasing on $[0,\infty)$ because $H_3'=-\xi\,r(1-r)\le0$, and $H_3(\lam)=\frac32\lam=1.0397\ldots$.
One computes $N_m'(x)=H_3(m/x)-1$ and $N_m''(x)=m^2\phi''(m/x)/x^3>0$, so
$N_m$ is convex. For $m\in\{\lam,\frac12,\shlb\}$ we have $H_3(m)>1$, hence
$N_m'(x)\ge H_3(m)-1>0$ for $x\ge1$ and $\shsav_m$ is positive, increasing and
convex on $[1,\infty)$. Which $m$ may be used at a bottom split $w$ depends on
the position of $w$:
\[
   m_w=\begin{cases}
     \shlb&\text{if $v$ is the root and $w$ is its only internal child,}\\[1pt]
     \tfrac12&\text{if $w$ is the only internal child of $v$ and $v$ is not the root,}\\[1pt]
     \lam&\text{otherwise.}
   \end{cases}
\]

\begin{lemma}[Savings]\label{lem:sh-saving}
For every ancestral set $S$, $F_S(\hat p)\le F_S(p)$. For the set
$I=\shI(T)$ of all splits,
\[
   F_I(\hat p)\ \le\ F_I(p)-D,\qquad
   D=\sum_{w\ \mathrm{bottom}}p_{\shpar(w)}\,\shsav_{m_w}(y_w).
\]
\end{lemma}

\begin{proof}
List the bottom splits of $T$ as $w_1,\dots,w_n$ and let $q^{(i)}$ be the price
vector obtained from $p$ by lowering the prices of $w_1,\dots,w_i$ to those of
their parents, so $q^{(0)}=p$ and $q^{(n)}=\hat p$. All $q^{(i)}$ are positive and
nondecreasing along paths away from the root, and the prices of non-bottom
splits are those of $p$ throughout. It suffices to show, for $w=w_i$ with parent
$v$, that for every ancestral $S$ containing $w$
\begin{equation}\label{eq:sh-step-saving}
   F_S(q^{(i-1)})-F_S(q^{(i)})\ \ge\ 0,\quad\text{and}\quad
   F_I(q^{(i-1)})-F_I(q^{(i)})\ \ge\ p_v\,\shsav_{m_w}(y_w).
\end{equation}
(If $w\notin S$ nothing changes.) Let $\Phi(x)=F_S$ evaluated at the price vector
$q^{(i-1)}$ with the price of $w$ replaced by $x\,p_v$, for $x\ge0$. We have to
compare $\Phi(y_w)$ with $\Phi(1)$, and $w$ is a bottom split of $S$.

Fix $x_0\in[1,y_w]$, let $q$ be the price vector with the price of $w$ equal to
$x_0p_v$, and let $(\mu,\sigma)$ be the maximizing law and the increasing order
at $q$. By~\eqref{eq:sh-support} applied to the vectors that differ from $q$
only in the coordinate of $w$,
\begin{equation}\label{eq:sh-slope}
   \Phi(x)-\Phi(x_0)\ \ge\ (x-x_0)\,p_v\,\big(h_w-1\big)\quad(x\ge0),\qquad
   h_w=H_\mu(D_w\mid D_{>_\sigma w}).
\end{equation}
By the reverse construction (Lemma~\ref{lem:reverse}) the maximizing law
processes $w$ with both children free, as leaves, and given the history of the
earlier steps takes the values $0,\pm1$ with the three-letter law of parameter
$\xi=A/(x_0p_v)$, where $A$ is the advantage of the merged piece $w$ in the
state reached; its entropy is $H_3(\xi)$. Hence
$h_w=\E\,H_3(A/(x_0p_v))$ over the histories. By Lemma~\ref{lem:sh-window} for
the set $S$ and the prices $q$, $A\le\lam p_v$, hence $\xi\le\lam/x_0$. In
this generality $h_w\ge H_3(\lam/x_0)\ge H_3(\lam)=\frac32\lam>1$ for $x_0\ge1$,
and~\eqref{eq:sh-slope} gives $\Phi(y_w)\ge\Phi(1)$ by chaining over a
partition, which is the first part of~\eqref{eq:sh-step-saving}.

For the second part let $S=I$, so that $w$ is a leaf-parent in the whole tree,
and use the bound $A\le m_wp_v$. If $m_w=\lam$ this is the above. If $w$ is
the only internal child of $v$ then the sibling of $w$ is a leaf of $I$, free at
every history; by Lemma~\ref{lem:sh-window}(b), $A\le p_vf(\lam p_u/p_v)$ where
$u=\shpar(v)$ if $v$ is not the root, and $p_u\le p_v/\shlo$ because $p_v$ and
$p_u$ are prices of non-bottom splits, which are those of $p$. So
$A\le p_vf(\lam/\shlo)<\frac12p_v$ (numerically $f(\lam/\shlo)=0.49966\ldots$). If $v$
is the root, $A=\shlb p_v$. In every case $\xi\le m_w/x_0$ and
$h_w\ge H_3(m_w/x_0)$, by monotonicity of $H_3$. Take a partition
$1=x_0<x_1<\dots<x_n=y_w$ and apply~\eqref{eq:sh-slope} at $x_j$ with $x=x_{j+1}$:
\[
   \Phi(y_w)-\Phi(1)\ \ge\ \sum_jp_v\big(H_3(m_w/x_j)-1\big)(x_{j+1}-x_j).
\]
As the mesh tends to zero the right side tends to
$p_v\int_1^{y_w}(H_3(m_w/x)-1)\,\dd x=p_v\,\shsav_{m_w}(y_w)$, since
$N_m'(x)=H_3(m/x)-1$.
\end{proof}

\begin{lemma}[Bottom splits are expensive]\label{lem:sh-lower}
Let $w$ be a bottom split of $T$ whose parent $v$ has a parent $u$. Then
\[
   y_w\ \ge\ \shlo\Big(1+\frac{p_u}{3p_v}\Big)\ \ge\ \shlo\Big(1+\frac1{3\shhi}\Big)=2.8656\ldots>2.86 .
\]
Equivalently $\Xi\,p_u\le\Upsilon\,(y_w-\shlo)\,p_v$.
\end{lemma}

\begin{proof}
Let $S^*$ be the set of ancestors of $w$ (the path from the root to $v$) and let
$R$ be the set of vertices preceding $w$ in $\tau$. Then $S^*\subseteq R$, and both
are ancestral sets of which $w$ is a leaf. Since $M(w\mid R)=0$, adding the
vertices of $R\setminus S^*$ to $S^*$ one at a time, in the order of $\tau$, and
using the diminishing returns~\eqref{eq:sh-dr} as in the proof of
Proposition~\ref{prop:sh-dual}(a), gives $M(w\mid S^*)\ge0$. That is, inserting
$w$ at the price $p_w$ into $S^*$ raises the pressure by at least $p_w$.

In the tree of $S^*$ every split has a leaf as a second child, and the prices
of $S^*$ are at most $p_v<p_w$. By the last assertion of
Lemma~\ref{lem:sh-insertion} the increase equals $p_w\Gamma(\alpha/p_w)$,
where $\alpha$ is the advantage of the leaf $w$ at the initial state. Moving up
the path, every sibling is a leaf, so
\[
   \alpha=p_vf(\alpha_2/p_v),\qquad\alpha_2=p_uf(\alpha_3/p_u)\ge p_uf(0)=\shlb p_u,
\]
where $\alpha_2$, $\alpha_3$ are the advantages of the merged pieces at the
steps of $u$ and its parent, if any (and $\alpha_3\ge0$); each equality is the
computation in the proof of Lemma~\ref{lem:sh-window} for a piece whose sibling
is a free leaf. Because $f(x)\ge\shlb+x/3$ for
$x\ge0$ ($f'=r\ge\frac13$), $\alpha\ge p_v(\shlb+\shlb p_u/(3p_v))$. Now
$\Gamma(\alpha/p_w)\ge1$ and $\Gamma(\shxi)=1$ with $\Gamma$ decreasing give
$\alpha\le\shxi\,p_w$, so
\[
   y_w=\frac{p_w}{p_v}\ge\frac{\alpha}{\shxi p_v}\ge\frac{\shlb}{\shxi}\Big(1+\frac{p_u}{3p_v}\Big),
\]
and $p_u\ge p_v/\shhi$ by Corollary~\ref{cor:sh-ratios}. For the last statement,
$p_u/p_v\le3(y_w-\shlo)/\shlo$, so $\Xi p_u/p_v\le3\Xi(y_w-\shlo)/\shlo=\Upsilon(y_w-\shlo)$.
\end{proof}

The saving at one bottom split is $p_v\shsav_{m_w}(y_w)$ in units of the price
of its parent, and $y_w\ge\shlo$ always, and $y_w>2.86$ if $w$ has a
grandparent. We now compare these savings with the price that has to be paid.

\subsection{Loads, and the four configurations of a bottom split}
\label{sec:sh-loads}

We have to prove $\sharpconst D\ge1+C_*$. The saving $D$ is a sum over the
bottom splits, while the cost $C_*$ is a sum over all splits. The obvious
attempt is to compare each bottom saving with the price of the bottom split
itself. It cannot work: a bottom split pays for its own price, but the
prices of the ancestors, which add up to a fixed fraction of the total, are paid
by nobody. Since the prices along a path grow geometrically towards the bottom,
this fraction is bounded in terms of the bottom price, and the right way to
account for it is to let every split pass its price \emph{down} to the bottom
splits below it. The unit that the equation $F_{S_1}=1$ puts at the root is
passed down too. The result is a \emph{load} on every bottom split, and the
inequality to prove becomes a local one: at every bottom split the saving
dominates the load. The load of a bottom split depends on how many branchings
lie above it, and on the ratios of the prices on the path, which Lemma~\ref{lem:sh-lower}
controls; this leads to four configurations.

\paragraph{The distribution of loads.}
Write $\iota(x)\in\{0,1,2\}$ for the number of internal children of a split $x$.
Let $o$ be the root. We define for every split $x$ a \emph{received load}
$\ell^{\rm in}_x$ and a \emph{load} $\ell_x$ by the following rules, going down
the tree.
\begin{itemize}
\item At the root, $\ell_o=p_o+1=\log3\cdot p_o$ (recall $p_o=1/\gamma$).
\item If $o$ has one internal child $x$, then $\ell^{\rm in}_x=\ell_o$. If $o$
   has two internal children, each receives $p_o/2$, and one \emph{designated}
   child $x^*$ receives in addition the extra unit $1$: $\ell^{\rm in}_x=p_o/2$
   for $x\ne x^*$ and $\ell^{\rm in}_{x^*}=p_o/2+1$. The designated child is a
   child that is not a bottom split if there is one; if both are bottom splits
   it is the one that comes later in $\tau$.
\item At every split $x\ne o$ put $\ell_x=\ell^{\rm in}_x+p_x$. If $x$ has one
   internal child $x'$ then $\ell^{\rm in}_{x'}=\ell_x$; if it has two,
   each receives $\ell_x/2$.
\end{itemize}
Every split with an internal child hands on everything it has, so the loads are
conserved and end up at the bottom splits:
\begin{equation}\label{eq:sh-conservation}
   \sum_{w\ \mathrm{bottom}}\ell_w=1+\sum_xp_x=1+C_\tau .
\end{equation}

\begin{lemma}[Size of the loads]\label{lem:sh-load-size}
For every split $x$, $\ell_x\le\Xi\,p_x$. For a split $x\ne o$ with parent $u$,
$\ell^{\rm in}_x\le\Xi\,p_u/\iota(u)$.
\end{lemma}

\begin{proof}
At the root $\ell_o=\log3\,p_o<\Xi p_o$. Let $x\ne o$ have parent $u$. If $u=o$
and $\iota(o)=2$, then $\ell^{\rm in}_x\le(\frac12+\gamma)p_o=0.5986\ldots p_o<\Xi p_o/2$.
If $u=o$ and $\iota(o)=1$, $\ell^{\rm in}_x=\log3\,p_o<\Xi p_o$. If $u\ne o$ then
$\ell^{\rm in}_x=\ell_u/\iota(u)\le\Xi p_u/\iota(u)$ by the induction hypothesis
applied to $u$. This is the second assertion. For the first, $p_u\le p_x/\shlo$ by
Corollary~\ref{cor:sh-ratios}, so
$\ell_x=\ell^{\rm in}_x+p_x\le(\Xi/\shlo+1)p_x=\Xi p_x$, by the identity $\Xi=1+\Xi/\shlo$.
\end{proof}

\paragraph{The four configurations.}
Let $w$ be a bottom split of $T$ with parent $v$, $y=y_w$, and, when $v\ne o$,
$u=\shpar(v)$. Exactly one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item $v$ has two internal children ($v$ may be the root);
\item $v\ne o$, $w$ is the only internal child of $v$, and $u$ has two internal children;
\item $v\ne o$, $w$ is the only internal child of $v$, and $v$ is the only internal child of $u$;
\item $v=o$ and $w$ is the only internal child of $o$. Then $T$ consists of $o$
   and $w$ with their three leaves, so $k=3$.
\end{enumerate}
In case (c) we shall \emph{move} $w$ in the sense of Lemma~\ref{lem:sh-moves},
to the vacant child of $u$, which is allowed because $u$ has exactly one internal
child. The \emph{adjusted load} of $w$ is $\ell'_w=\ell_w-p_w+\shhi p_u$ in case
(c), where only the own price of $w$ is replaced, and $\ell'_w=\ell_w$ otherwise.

\begin{lemma}[Adjusted loads add up]\label{lem:sh-adjusted}
$\displaystyle\sum_{w\ \mathrm{bottom}}\ell'_w\ \ge\ 1+C_*$.
\end{lemma}

\begin{proof}
Let $W$ be the set of bottom splits of type (c). Each $w\in W$ has $u_w=u$
with exactly one internal child, hence a vacant leaf child $y_w$; the vertex
$u_w$ is not a bottom split, so $u_w\notin W$; and $w$ is determined by $u_w$
(it is the only internal child of the only internal child of $u_w$), so the
leaves $y_w$ are distinct. By~\eqref{eq:sh-conservation},
$\sum_w\ell'_w=1+C_\tau+\sum_{w\in W}(\shhi p_{u_w}-p_w)$, and
Lemma~\ref{lem:sh-moves} says that this is at least $1+C_*$.
\end{proof}

\begin{lemma}[A tree with four leaves]\label{lem:sh-four}
Suppose both children of the root $o$ are bottom splits $w_1,w_2$, in this
order in $\tau$. Then $p_{w_1}=\shlo\,p_o$ and
\[
   \frac{p_{w_2}}{p_o}=\frac{\log3+\shlo-\shlo\,\phi(\lam/\shlo)}{\shxi}=3.8444\ldots>3 .
\]
\end{lemma}

\begin{proof}
The first assertion is Corollary~\ref{cor:sh-ratios}. For $w_2$ let $S=\{o,w_1\}$,
$p_o=1$, $c=p_{w_1}=\shlo$, and let $u\ge c$ be the unknown price; we compute for
$u\ge c$ and the solution turns out to satisfy it (the equation has a unique
positive solution by Corollary~\ref{cor:sh-ratios}). The order for $S+w_2$ is
$w_2,w_1,o$. Let $X$ be the leaf $w_2$ of $S$. In the recursion of $S$ the steps
are $w_1$ and $o$. At $o$ the children are the merged piece $M_1$ of $w_1$ and $X$:
the value is $\log3$ if both are free, $\lam$ if exactly one is free, and $0$ if
none. With $X$ free the advantage of $M_1$ is $\log3-\lam=\shlb$ and the value of
the step $w_1$ is $\lam+c\,\phi(\shlb/c)$; with $X$ fixed the advantage of $M_1$
is $\lam$ and the value is $c\,\phi(\lam/c)$. So
\[
   \alpha=\alpha_0(s_0;X)=\lam+c\,\phi(\shlb/c)-c\,\phi(\lam/c).
\]
Since $\shlb/c=\shxi$ and $\phi(\shxi)=1+\shxi$, $c\phi(\shlb/c)=\shlo+\shlb$, so
$\alpha=\log3+\shlo-\shlo\phi(\lam/\shlo)=0.58368\ldots$. By
Lemma~\ref{lem:sh-insertion} the increase of the pressure is $u\Gamma(\alpha/u)$,
and $M(w_2\mid S)=0$ means $\Gamma(\alpha/u)=1$, that is $\alpha/u=\shxi$ and
$u=\alpha/\shxi=3.8444\ldots>c$.
\end{proof}

\begin{lemma}[Local inequalities]\label{lem:sh-local}
Let $w$ be a bottom split with parent $v$ and $y=y_w$. Then, in every case,
\[
   \sharpconst\,p_v\,\shsav_{m_w}(y)\ \ge\ \ell'_w+\varepsilon_0\,p_v\,\1_{\{k\ne3\}},\qquad
   \varepsilon_0=0.0046 .
\]
For $k=3$ there is equality, $\sharpconst p_v\shsav_{m_w}(y)=\ell'_w$.
\end{lemma}

\begin{proof}
All loads are expressed in units of $p_v$. We use the scalar facts of
Lemma~\ref{lem:sh-scalar} below and Lemma~\ref{lem:sh-lower}.

\emph{Case (a), $v\ne o$.} By Lemma~\ref{lem:sh-load-size} applied to $v$ and
its parent $u$,
$\ell^{\rm in}_w=\ell_v/2=(\ell^{\rm in}_v+p_v)/2\le(\Xi p_u/\iota(u)+p_v)/2\le(\Xi p_u+p_v)/2$,
and $\Xi p_u\le\Upsilon(y-\shlo)p_v$ by Lemma~\ref{lem:sh-lower}. So
\[
   \ell_w\ \le\ p_v\Big[y+\tfrac12\big(1+\Upsilon(y-\shlo)\big)\Big],\qquad m_w=\lam .
\]
\emph{Case (a), $v=o$.} Here $\ell^{\rm in}_w=p_o/2$, plus $1=\gamma p_o$ if $w$ is the
designated child. If $w$ is not designated, $\ell_w=p_o(y+\frac12)$, which is at
most the right side of the previous display. A bottom child is designated only
if both children of $o$ are bottom splits and $w$ is the later of them; then
$y>3$ by Lemma~\ref{lem:sh-four} and $\ell_w=p_o(y+\frac12+\gamma)$.

\emph{Case (b).} Here $\ell^{\rm in}_w=\ell_v=\ell^{\rm in}_v+p_v$ and
$\ell^{\rm in}_v\le\Xi p_u/2$, so
$\ell_w\le p_v\big[y+1+\tfrac12\Upsilon(y-\shlo)\big]$, and $m_w=\frac12$, $y>2.86$.

\emph{Case (c).} Here $\ell^{\rm in}_w=\ell_v=\ell^{\rm in}_v+p_v\le\Xi p_u+p_v$, since
$u$ has one internal child. The adjusted load is
$\ell'_w=\ell^{\rm in}_w+\shhi p_u\le(\Xi+\shhi)p_u+p_v\le p_v\big[(\Xi+\shhi)/\shlo+1\big]
=p_v\big[\Xi+\shhi/\shlo\big]$, using $p_u\le p_v/\shlo$ and $\Xi=1+\Xi/\shlo$. Here
$m_w=\frac12$, and $\shsav_{1/2}\ge\shsav_\lam$ on $[1,\infty)$ because $H_3$ is
decreasing, so the bound with $m=\lam$ suffices; and $y>2.86$.

\emph{Case (d).} $k=3$, $y=\shlo$ (Corollary~\ref{cor:sh-ratios}, $w$ is the
second vertex) and $\ell_w=\ell_o+p_w=p_o(\log3+\shlo)$, while $m_w=\shlb$.

By Lemma~\ref{lem:sh-scalar}, the savings $\sharpconst\shsav_m(y)$ dominate
these expressions, with the slacks listed there. Slack $0.0046$ is the smallest
(at case (a), $v=o$, $y=\shlo$), and in case (d) the two sides are equal.
\end{proof}

\begin{lemma}[Scalar inequalities]\label{lem:sh-scalar}
Write $K=\sharpconst$. For $y\ge1$ put
$\Delta_1(y)=K\shsav_\lam(y)-y-\frac12(1+\Upsilon(y-\shlo))$,
$\Delta_2(y)=K\shsav_\lam(y)-y-\frac12-\gamma$,
$\Delta_3(y)=K\shsav_{1/2}(y)-y-1-\frac12\Upsilon(y-\shlo)$ and
$\Delta_4(y)=K\shsav_\lam(y)-\Xi-\shhi/\shlo$. Then
\begin{enumerate}[label=(\roman*)]
\item $\Delta_1(y)\ge\Delta_1(\shlo)>0.0046$ for $y\ge\shlo$;
\item $\Delta_2(y)\ge\Delta_2(3)>0.32$ for $y\ge3$;
\item $\Delta_3(y)\ge\Delta_3(2.86)>0.023$ for $y\ge2.86$;
\item $\Delta_4(y)\ge\Delta_4(2.86)>0.29$ for $y\ge2.86$;
\item $K\shsav_{\shlb}(\shlo)=\log3+\shlo$, and $f(\lam/\shlo)<\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $m\in\{\lam,\frac12\}$. The function $K\shsav_m$ is convex with derivative
$K(H_3(m/y)-1)$, and the loads are linear in $y$, with slope $1+\Upsilon/2=1.8978\ldots$
in (i), (iii) and $1$ in (ii); so $\Delta_1,\Delta_2,\Delta_3$ are convex. A
convex function whose derivative is positive at a point $y_0$ is increasing on
$[y_0,\infty)$; this reduces (i)--(iii) to the values at the base point and to
the sign of the derivative there. For (iv) $\shsav_\lam$ increases. The
numbers (to the digits shown) are:
\begin{center}
\begin{tabular}{@{}llrrr@{}}
\toprule
 & base point $y_0$ & $K\shsav_m(y_0)$ & load at $y_0$ & slack\\
\midrule
(i)   & $\shlo=2.67066$ & $3.175298$ & $3.170655$ & $0.004643$\\
(ii)  & $3$             & $3.920146$ & $3.598612$ & $0.321533$\\
(iii) & $2.86$          & $4.053412$ & $4.030003$ & $0.023408$\\
(iv)  & $2.86$          & $3.601890$ & $3.308079$ & $0.293811$\\
\bottomrule
\end{tabular}
\end{center}
and $K\shsav_\lam'(\shlo)=2.239872>1.897851$, $K\shsav'_{1/2}(2.86)=2.347272>1.897851$;
in (ii) the slope of the saving at $y\ge3$ exceeds $K\shsav_\lam'(\shlo)>1$, the
slope of the load.
For (v): $\shsav_{\shlb}(\shlo)=\shlo\big(\phi(\shxi)-1\big)-\phi(\shlb)+1
=\shlo\shxi-\log\tfrac72+1=\shlb-\log\tfrac72+1=1-\log\tfrac73$, using
$\phi(\shxi)=1+\shxi$; so $K\shsav_{\shlb}(\shlo)=\log3+\shlo$ by the definition
of $\sharpconst$. Finally $f(\lam/\shlo)=f(0.25954\ldots)=0.499664\ldots$.
\end{proof}

\subsection{The inequality $s_k\le\sharpconst\,\beta_k$}
\label{sec:sh-proof}

All the ingredients are now in place. A weak flag with separation time $a$
gives a tree, a chronology and the lowered prices $\hat p$; the weak condition,
transported by Proposition~\ref{prop:sh-tied}, bounds the integral of the
surplus below by zero; the surplus is at most one at every stage and at most
$1-D$ at the last, which has length at least $a$; and $D$ dominates
$(1+C_*)/\sharpconst$ by the load comparison.

\begin{proposition}[The comparison]\label{prop:sh-comparison}
Let $k\ge3$, and let a flag satisfying~\eqref{eq:weak} separate $k$ rows by time $a$.
Then $a\,(1+C_*)\le\sharpconst$. If $k\ge4$, then
\[
   a\,(1+C_*)\,(1+\varepsilon')\ \le\ \sharpconst,\qquad
   \varepsilon'=\frac{\varepsilon_0\,(1-1/\shlo)}{\shhi\log3}>5.7\cdot10^{-4},
\]
with $\varepsilon_0=0.0046$ as in Lemma~\ref{lem:sh-local}.
\end{proposition}

\begin{proof}
\emph{The tree, the chronology and the lowered prices.}
Let $\mathcal T$ be the refinement tree of the flag, with times
$T_v\in[a,1]$ nonincreasing along paths away from the root, and let $\tau$ be an
ordering of its splits by decreasing time, with parents before children at equal
times. It is a chronology. For $0<t\le T_o$ the set $S(t)=\{v:T_v\ge t\}$ of
active splits is nonempty and is a prefix of $\tau$, and for $t>T_o$ it is empty.
Let $p=p^\tau$ and let $\hat p$ be the lowered prices of
Section~\ref{sec:sh-saving}. By Corollary~\ref{cor:sh-ratios} the ratio of a non-bottom split to its
parent is at least $\shlo$, and the bottom prices are equal to those of their
parents, so $\hat p$ satisfies the hypotheses of Proposition~\ref{prop:sh-tied}.

\emph{The surplus at the lowered prices.}
Since $\pressure_t=\pressure_{S(t)}$ and $\int_0^{T_o}\sum_{v\in S(t)}\hat p_v\,\dd t=\sum_v\hat p_vT_v$,
Proposition~\ref{prop:sh-tied} says
\[
   0\ \le\ \int_0^{T_o}F_{S(t)}(\hat p)\,\dd t .
\]
For $0<t\le T_o$, $S(t)$ is a prefix of $\tau$, so $F_{S(t)}(p)=1$, and
$F_{S(t)}(\hat p)\le1$ by Lemma~\ref{lem:sh-saving}. For $t\le T_{\min}=\min_vT_v$
the set $S(t)$ is the set $I$ of all splits and, again by Lemma~\ref{lem:sh-saving},
$F_I(\hat p)\le1-D$. Since $T_o\le1$ and $T_{\min}\ge a$,
\[
   0\ \le\ T_o-T_{\min}D\ \le\ 1-aD,\qquad\text{that is}\qquad a\le\frac1D .
\]

\emph{The load comparison.}
By Lemma~\ref{lem:sh-local}, summed over the bottom splits, and then by
Lemma~\ref{lem:sh-adjusted},
\[
   \sharpconst D=\sum_w\sharpconst p_{\shpar(w)}\shsav_{m_w}(y_w)\ \ge\ \sum_w\ell'_w
   +\varepsilon_0\1_{\{k\ne3\}}\sum_wp_{\shpar(w)}\ \ge\ 1+C_*+\varepsilon_0\1_{\{k\ne3\}}\sum_wp_{\shpar(w)} .
\]
For $k=3$ this gives $a\le1/D\le\sharpconst/(1+C_*)$. For $k\ge4$ we bound the last
sum from below. By Corollary~\ref{cor:sh-ratios} $p_{\shpar(w)}\ge p_w/\shhi$.
Every split lies on the path from the root to some bottom split $w$, and the
prices on that path are at most $p_w(1+\shlo^{-1}+\shlo^{-2}+\cdots)=\Xi p_w$, so
$\sum_xp_x\le\Xi\sum_wp_w$, that is $\sum_wp_w\ge(1-1/\shlo)C_\tau\ge(1-1/\shlo)C_*$. Hence
\[
   \sum_wp_{\shpar(w)}\ \ge\ \frac{1-1/\shlo}{\shhi}\,C_*,
   \qquad
   \sharpconst D\ \ge\ (1+C_*)\Big(1+\varepsilon_0\frac{1-1/\shlo}{\shhi}\,\frac{C_*}{1+C_*}\Big).
\]
The root has price $1/\gamma$ in every chronology, so $C_*\ge1/\gamma$ and
$C_*/(1+C_*)\ge1/(1+\gamma)=1/\log3$. This gives $\sharpconst D\ge(1+C_*)(1+\varepsilon')$,
and $\varepsilon'=0.0046\cdot0.62556/(4.56551\cdot1.09861)=5.737\ldots\cdot10^{-4}$.
\end{proof}

The proposition is uniform in the flag, in $a$, and, for $k\ge4$, in $k$: the
gain $\varepsilon'$ does not depend on $k$. It is used for the inequality
$s_k\le\sharpconst\beta_k$ in the proof of Theorem~\ref{thm:sharp} below, and
the single configuration in which no gain is available, the root with one bottom child, is the tree
with three leaves, where it is exactly the example of the next subsection.

\subsection{Attainment at three leaves, and the proof of the theorem}
\label{sec:sh-attain}

The constant $\sharpconst$ is attained, by a flag with two stages and two
splits. For $k=3$ the tree has one root and one bottom split, the chronology is
unique, and the cost $C_*=(1+\shlo)/\gamma$ is read off from Corollary~\ref{cor:sh-ratios}.
On the other side the separation threshold is bounded by Lemma~\ref{lem:elementary}.
The point is that this bound is attained by a weak flag, and then the two
numbers are explicit and their ratio is $\sharpconst$. Note that the load comparison
of Lemma~\ref{lem:sh-local} is an equality for $k=3$ (case (d)), so this is the
only tree for which the proof of the inequality has no room to spare.

\begin{proposition}[Three rows]\label{prop:sh-three}
$s_3=\varrho=\dfrac{\log3-1}{1-\log(7/3)}$, and $\beta_3=\dfrac{\log3-1}{\log3+\shlo}$.
Hence $s_3=\sharpconst\,\beta_3$.
\end{proposition}

\begin{proof}
\emph{The value of $\beta_3$.} The only tree with three leaves has two splits, the root
$o$ and one bottom split $w$, and one chronology. By Corollary~\ref{cor:sh-ratios}
$p_o=1/\gamma$ and $p_w=\shlo\,p_o$, so $C_*=(1+\shlo)/\gamma$ and
$\beta_3=1/(1+C_*)=\gamma/(\gamma+1+\shlo)=\gamma/(\log3+\shlo)$.

\emph{The upper bound.} By Lemma~\ref{lem:elementary}, $s_3\le\varrho^{\lceil\log_23\rceil-1}=\varrho$.

\emph{The flag.} Let $b=\varrho$. Take two stages $I_1=(b,1]$ and $I_2=(0,b]$.
In the first stage $V_1=\{x\in\Q^3:x_1=x_2\}$, and $X_1$ takes the values
$(0,0,1)$ and $(1,1,0)$ with probability $\frac13$ each and $(0,0,0)$ and
$(1,1,1)$ with probability $\frac16$ each, so that $x_3-x_1$ is uniform on
$\{-1,0,1\}$. In the second stage $V_2=\Q^3$ and $X_2$ takes values in $\{0,1\}^3$
in such a way that the pair $Y=(x_2-x_1,x_3-x_1)\in\Q^2$ is uniform on the seven
points
\[
   0,\quad\pm e_1,\quad\pm e_2,\quad\pm(e_1+e_2)
\]
(the seven classes of $\{0,1\}^3$ modulo $\one$: $\{000,111\}$, $010$, $101$,
$001$, $110$, $011$, $100$; give $000$ and $111$ probability $\frac1{14}$ each).
The flag separates the three rows at time $b$: the three coordinate functionals
are pairwise distinct on $V_2=\Q^3$ and $c_2=b$.

\emph{All subflags.} The quotient $V_1/\Q\one$ has dimension $1$, so $W_1\in\{\Q\one,V_1\}$; and
$W_2$ ranges over the subspaces of $\Q^3$ containing $W_1$, whose images in
$\Q^3/\Q\one\cong\Q^2$ are $0$, a line or everything. Write the surplus as
$(1-b)[H(X_1\bmod W_1)-\dim V_1/W_1]+b[H(X_2\bmod W_2)-\dim V_2/W_2]$.
\begin{itemize}
\item $W_1=V_1$. Then $W_2\in\{V_1,\Q^3\}$. For $W_2=\Q^3$ the surplus is $0$. For
   $W_2=V_1$ the first term vanishes and the second is $b\,(H(x_2-x_1)-1)$; the
   variable $x_2-x_1$ takes the values $0,1,-1$ with probabilities $\frac37,\frac27,\frac27$,
   whose entropy is $\log7-(3\log3+4\log2)/7=1.0790\ldots>1$.
\item $W_1=\Q\one$. The first term is $(1-b)(\log3-1)=(1-b)\gamma>0$. If
   $W_2=\Q^3$ the second term is $0$. If $W_2=\Q\one$ it is $b(\log7-2)$,
   since the seven values of $Y$ are distinct, and the total is
   \[
      (1-b)\gamma+b(\log7-2)=0\qquad\text{exactly, by the choice of }b .
   \]
   If $W_2$ corresponds to a line $\ell$, the quotient is the image of $Y$ under
   a linear functional $\varphi\ne0$ with kernel $\ell$, and we claim that
   $H(\varphi(Y))\ge1.0790\ldots>1$, so that the second term is positive.
\end{itemize}
It remains to prove the claim. Let $n_1\ge n_2\ge\cdots$ be the sizes of the
fibres of $\varphi$ on the seven points, so that the law of $\varphi(Y)$ is
$(n_i/7)$. Write $\varphi(e_1)=u$, $\varphi(e_2)=v$. The fibre of $0$
contains the origin and the points of $\ell$ among the six others; as $e_1$,
$e_2$ and $e_1+e_2$ are pairwise independent, $\ell$ contains at most one
antipodal pair among them, and the fibre has at most $3$ points. A fibre of a
value $c\ne0$ cannot contain two antipodal points, and three of its points
would come from the three pairs, with $\epsilon_1u=\epsilon_2v=\epsilon_3(u+v)=c$
for signs $\epsilon_i=\pm1$, hence $\epsilon_1+\epsilon_2=\epsilon_3$ after dividing by $c$,
which is impossible since $\epsilon_1+\epsilon_2\in\{0,\pm2\}$. So nonzero fibres
have at most $2$ points. Therefore $n_1\le3$ and $n_1+n_2\le5$, that is, $(n_i)$ is
majorized by $(3,2,2)$. Entropy is Schur-concave, so
$H(\varphi(Y))\ge H((3,2,2)/7)=1.0790\ldots$.

Thus the flag satisfies~\eqref{eq:weak} and separates the rows by time $b$, so
$s_3\ge b=\varrho$, and $s_3=\varrho$. Finally
\[
   \frac{s_3}{\beta_3}=\frac{\gamma}{1-\log(7/3)}\cdot\frac{\log3+\shlo}{\gamma}=\sharpconst .\qedhere
\]
\end{proof}

Thus the sharp constant is the ratio of two numbers that can be written down: the
largest time $\varrho$ at which a weak flag can separate three rows, and the
reciprocal $1+C_*=(\log3+\shlo)/\gamma$ of the equal-sum threshold of the
smallest nontrivial tree. The upper bound $\varrho$ was proved in
Lemma~\ref{lem:elementary}; it is attained, by the flag above. What remains to
be shown is that no tree with more leaves does worse, and this is the comparison
of Proposition~\ref{prop:sh-comparison}.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
\emph{$k=2$.} By Lemma~\ref{lem:elementary}, $s_2=1$; the tree has the root as
its only split, $C_*=1/\gamma$ and $\beta_2=\gamma/\log3$. So
$s_2/\beta_2=\log3/(\log3-1)=11.14\ldots<\sharpconst$.

\emph{$k\ge3$.} If $a$ is any number for which some flag satisfying~\eqref{eq:weak} separates the
rows by time $a$, Proposition~\ref{prop:sh-comparison} gives $a\le\sharpconst/(1+C_*)
=\sharpconst\beta_k$ by Theorem~\ref{thm:exchange}, and for $k\ge4$ even
$a\le\sharpconst\beta_k/(1+\varepsilon')$. Taking the supremum over flags, $s_k\le\sharpconst\beta_k$
for $k=3$ and $s_k\le\sharpconst\beta_k/(1+\varepsilon')<24.67\,\beta_k$ for $k\ge4$.

Together with Proposition~\ref{prop:sh-three} this shows that $s_k\le\sharpconst\beta_k$ for
all $k$, with equality if and only if $k=3$. The lower bound for $\beta_k$ follows
from Proposition~\ref{prop:limit}: $\beta_k\ge\sharpconst^{-1}s_k\ge\sharpconst^{-1}(k-1)^{-1/\zeta}$.
The last assertion of the theorem is Proposition~\ref{prop:sh-shape}.
\end{proof}

\paragraph{Applications.}
Theorem~\ref{thm:sharp} enters the rest of this paper and companion Paper~II~\cite{Paper2} through three consequences: $\beta_k\le s_k\le\sharpconst\beta_k$ with equality on the right only at $k=3$, the lower bound $\beta_k\ge\sharpconst^{-1}(k-1)^{-1/\zeta}$, and the shape restriction on optimal trees. The extension to intensities $|z-1|\le10^{-4}$ is proved in companion Paper~II~\cite{Paper2}. A Lean~4 proof of the constant, of the equality case $k=3$, of a uniform bound $s_k/\beta_k\le24.66$ for $k\ge4$, and of the shape restriction is listed in Appendix~\ref{app:status} (\texttt{sharpSeparation\_proof}).
\section{Balanced prices on minimizing chronologies}
\label{sec:cf-balanced}

The lower bound of \pII{Section~5.3} grows one tree for the whole range
of scales, and it is the minimizing chronology of Theorem~\ref{thm:exchange}
with $k$ leaves, $k$ a power of the length of the range. To control the
construction one must know, for every vertex $v$ of that tree, how its price
$p_v$, the number $n_v$ of leaves below it and its activation time $T_v$ are
related, and that the two children of a vertex both carry a fixed fraction of
its leaves. The statement is that the tree is \emph{balanced}: every vertex
looks, up to constants, like the root of an optimal tree with $n_v$ leaves.

The obvious route is to say that a subtree of an optimal tree is optimal. This
is false as it stands. The prices of the subtree were chosen together with the
prices of its exterior, and the surplus inequalities that define the optimum
involve the pressure of an ancestral set that contains vertices of both; the
pressure of a union is not the sum of the pressures. What survives is a
two-sided comparison. The cost $E_v$ of the subtree at $v$ is at least
$\gamma p_vC_{n_v}$ and at most $\lam p_{\mathrm{par}(v)}C_{n_v}$, with
$C_{n_v}$ the cost of an optimal tree on $n_v$ leaves (inequality
\eqref{eq:cf-rooted} below). The two bounds differ by a constant factor only,
and constants are all that the lower bound of \pII{Section~5.3}
needs. They come from the exchange of subtrees: replacing the subtree at $v$
by a scaled optimal tree is an admissible competitor, and an inequality
between pressures that are \emph{pinned} at the leaf $v$ lets one compare the
surpluses before and after.

\paragraph{Successive prices and preliminaries.}
Throughout this section all constants are absolute. Write $\lam=\log2$,
$a_0=\log(3/2)$, $\gamma=\log3-1>0$,
\[
 q_1=\log\frac{2}{e-1},\qquad t=\frac{a_0}{q_1},\qquad U=\frac{\lam}{q_1},
\]
and $\alpha=1/\zeta$, $C_k=1/\beta_k-1$. (In the notation of
Section~\ref{sec:sharp}, $a_0=\shlb$, $q_1=\shxi$, $t=\shlo$, and $U=\shhi$.)
Numerically $q_1=0.15182\ldots$, $t=2.6706\ldots$, $U=4.5655\ldots$,
$\gamma=0.0986\ldots$.
For an ancestral set $S$ of splits of a tree (a set closed under taking
ancestors) and prices $p$ in the cone~\eqref{eq:cone} let $\pressure_S(p)$ be
the pressure of the current tree whose splits are exactly $S$
(Section~\ref{sec:pressure}), and define the \emph{surplus}
\[
 \cfSur_S(p)\;=\;\pressure_S(p)-\sum_{v\in S}p_v .
\]
It is positively homogeneous of degree one in $p$. For a chronology
$\tau=(v_1,\ldots,v_{k-1})$ of a tree on $k$ leaves (ancestors first) put
$S_i=\{v_1,\ldots,v_i\}$. The \emph{successive prices} $p^{\tau}$ solve
\[
 \cfSur_{S_i}(p)=1,\qquad i=1,\ldots,k-1,
\]
one coordinate at a time. The first equation reads
$p_{v_1}(\log3-1)=1$, so the root price is $1/\gamma$. Put
$C_\tau=\sum_vp^\tau_v$.

\begin{remark}[Successive prices and optimal cost]\label{rem:cf-successive}
By Theorem~\ref{thm:exchange}, $\beta_k=1/(1+\min_\tau C_\tau)$, the minimum
over all full binary trees with $k$ leaves and all chronologies $\tau$ on them,
and every minimizing chronology has strictly positive stage lengths. By
Lemma~\ref{lem:ratios}, every successive child price divided by its parent
price lies in $[t,U]\subset[2.66,4.6]$. By Lemma~\ref{lem:erase}, the first
derivative of the surplus in the price of a new bottom split is
$h-1\ge\tfrac32\lam-1>0.039$, while at a split with an active child it is
$h-1\le(\lam+\log3)/2-1<-0.10$. Finally, every chronology on $k$ leaves has
$C_\tau\ge k^{1/\zeta}-1$, since $C_\tau\ge1/\beta_k-1$ and
$\beta_k\le k^{-1/\zeta}$ by Proposition~\ref{prop:limit}.
\end{remark}

Besides the remark we collect five facts from
Sections~\ref{sec:equal-sums}--\ref{sec:sharp}:

\begin{enumerate}[label=(F\arabic*),leftmargin=3em]
\item \emph{Insertion at the top ratio.} Let $S$ be an ancestral set containing
a split $v$ with a leaf child $y$ in the current tree of $S$, and let $S'=S\cup\{y\}$
with $p_y=Up_v$. Then $\cfSur_{S'}(p)\ge\cfSur_S(p)$
(Corollary~\ref{cor:sh-ratios} and the sandwich of Lemma~\ref{lem:ratios}(a)).
Indeed the gain in pressure divided by the new price is at least $g_r(\lam)$,
$g_r(x)=\log(1+2e^{-x/r})$, at ratio $r$, and $g_U(\lam)=1$.
\item \emph{Shape.} In a tree that minimizes $C_\tau$ over all shapes, a split with
exactly one internal child has a \emph{bottom} split (two leaf children) as that
child (Proposition~\ref{prop:sh-shape} and Theorem~\ref{thm:sharp}).
\item \emph{Slopes.} In the maximizing law of a current tree with prices in the
cone, the conditional entropy $h_v=H(D_v\mid D_{>v})$ satisfies
$\tfrac32\lam\le h_v\le\log3$ at a bottom split and $h_v\le(\lam+\log3)/2$
at every other split (Lemma~\ref{lem:erase}). Hence $h_v-1>0.039$ at bottom
splits and $h_v-1<-0.10$ elsewhere.
\item \emph{Size of the optimum.} With $K_1=\sharpconst$ of
Theorem~\ref{thm:sharp} (or $41$ from Corollary~\ref{cor:fortyone}) and
Proposition~\ref{prop:limit}, $K_1^{-1}(n-1)^{-\alpha}\le\beta_n\le n^{-\alpha}$
for $n\ge2$. Hence $c\,n^\alpha\le C_n\le K_1n^\alpha$ for $n\ge2$, with an
absolute constant $c>0$. Moreover $\alpha=1/\zeta>2.38$, since $\zeta<0.42$
(Proposition~\ref{prop:limit} and Lemma~\ref{lem:ratios}).
\item \emph{Program form.} (Theorem~\ref{thm:exact}.) Let $T$
be a full binary tree with $n$ leaves and times $T_w\in[b,1]$, $b>0$,
nonincreasing away from the root, such that
$\int_b^1\pressure_{\{w:\,T_w\ge s\}}(q)\,\dd s\ge\sum_wq_wT_w$ for all prices $q$ in
the cone. Then $\beta_n\ge b$.
\end{enumerate}

\paragraph{A dual description of the optimal cost on a fixed tree.}

The minimization over chronologies is awkward because the successive prices
depend on the chronology. The following characterization replaces it by a
family of inequalities, one for every ancestral set, that do not refer to a
chronology at all. It is the tool for every comparison of trees below:
to bound $C_k$ from above one exhibits \emph{some} prices satisfying the
inequalities, and to bound it from below one only needs to know that the
successive prices satisfy them.

\begin{lemma}[Dual description]\label{lem:cf-dual}
Let $T$ be a full binary tree with $k\ge2$ leaves. Let $\mathcal P(T)$ be the set of price
vectors $p$ on the splits of $T$ in the cone~\eqref{eq:cone} with
$\cfSur_S(p)\ge1$ for every nonempty ancestral set $S$. Then
\[
 \min_{\tau\ \mathrm{on}\ T}C_\tau\;=\;\min_{p\in\mathcal P(T)}\sum_vp_v .
\]
In particular $\sum_vp_v\ge C_k$ for every $p\in\mathcal P(T)$, for every $T$
with $k$ leaves, and the successive prices of every chronology on $T$ belong to
$\mathcal P(T)$.
\end{lemma}

\begin{proof}
\emph{Successive prices belong to $\mathcal P(T)$.} Let $p=p^\tau$ and let $S$ be
a nonempty ancestral set. Insert the members of $S$ in the order induced by
$\tau$: the first is the root, whose surplus is $1$. Each later insertion of $w$
into the set $S_{<w}$ of members of $S$ that precede it has marginal surplus
$\cfSur_{S_{<w}+w}-\cfSur_{S_{<w}}=[\pressure_{S_{<w}+w}-\pressure_{S_{<w}}]-p_w$.
In the full chronology $\tau$ the marginal surplus of $w$ is $0$, because
$\cfSur_{S_i}=1$ for every $i$. The set $S_{<w}$ is obtained from the full
prefix of $\tau$ before $w$ by deleting vertices not in $S$, one at a time in
the reverse of the order of $\tau$; at each deletion both the deleted vertex
and $w$ are available splits of the smaller tree, because $S$ contains all
ancestors of $w$. By the strict submodularity of the pressure under insertion
(the inequality proved in Section~\ref{sec:exact-programs} for the exchange
theorem) each deletion can only increase the marginal gain of $w$. So every
marginal surplus in the induced order is nonnegative, and
$\cfSur_S(p)\ge1$. The prices are in the cone by Remark~\ref{rem:cf-successive}.

\emph{Every $p\in\mathcal P(T)$ costs at least $\min_\tau C_\tau$.}
Let $p\in\mathcal P(T)$. For an ancestral set $S$ let $\mu_S$ be a law of bit
assignments on the current tree of $S$ that attains $\pressure_S(p)$, and put
$g_{S,v}=H_{\mu_S}(D_v\mid D_{>v})-1$ for $v\in S$ and $g_{S,v}=0$ for
$v\notin S$. Since the pressure is the maximum over all laws and all orders
of linear functions of the prices (Section~\ref{sec:pressure}),
\begin{equation}\label{eq:cf-support}
 \cfSur_S(q)\ \ge\ g_S\cdot q\quad\text{for all }q\ge0,\qquad
 \cfSur_S(p)=g_S\cdot p .
\end{equation}
By (F3) $g_{S,v}>0$ exactly at the bottom splits of $S$, and $g_{S,v}<0$ for
the other members of $S$.

Define sets $S^{(1)}\supset S^{(2)}\supset\cdots\supset S^{(k-1)}$, numbers
$h_j\ge0$ and nonnegative vectors $r^{(j)}$ as follows. Put
$S^{(1)}=\shI(T)$ (the set of all splits of $T$) and $r^{(1)}=\one$. Given $S^{(j)}$ and
$r^{(j)}\ge0$ supported on $S^{(j)}$, let $g^{(j)}=g_{S^{(j)}}$,
\[
 h_j=\min_{v\ \mathrm{bottom\ in}\ S^{(j)}}\frac{r^{(j)}_v}{g^{(j)}_v}\ \ge0,
 \qquad r^{(j+1)}=r^{(j)}-h_jg^{(j)},
\]
let $v_j$ attain the minimum, and put $S^{(j+1)}=S^{(j)}\setminus\{v_j\}$.
The set $S^{(j+1)}$ is ancestral because $v_j$ is a bottom split of $S^{(j)}$.
The vector $r^{(j+1)}$ is nonnegative: it decreases only at bottom splits, by at
most their residual, and increases at the other members of $S^{(j)}$ (where
$g^{(j)}<0$); it does not change outside $S^{(j)}$, where all residuals are
already $0$. Also $r^{(j+1)}_{v_j}=0$, and a vertex outside $S^{(j+1)}$ is never
touched again. After $k-1$ steps every vertex has been erased with residual
zero, so
\begin{equation}\label{eq:cf-peel}
 \sum_{j=1}^{k-1}h_jg^{(j)}=\one .
\end{equation}
The reverse of the erasure order, $\tau_p=(v_{k-1},\ldots,v_1)$, is a
chronology on $T$ (each $S^{(j)}$ is ancestral), and its prefix sets are
exactly the sets $S^{(j)}$. Let $q=p^{\tau_p}$ be its successive prices, so
$\cfSur_{S^{(j)}}(q)=1$ for all $j$. By \eqref{eq:cf-peel},
\eqref{eq:cf-support}, $h_j\ge0$, $\cfSur_{S^{(j)}}(p)\ge1$ and
$\cfSur_{S^{(j)}}(p)=g^{(j)}\cdot p$,
\[
 \sum_vq_v=\sum_jh_j\,g^{(j)}\!\cdot q\le\sum_jh_j\cfSur_{S^{(j)}}(q)
  =\sum_jh_j\le\sum_jh_j\cfSur_{S^{(j)}}(p)=\sum_jh_jg^{(j)}\!\cdot p=\sum_vp_v .
\]
Thus $C_{\tau_p}\le\sum_vp_v$. The two assertions together prove the lemma,
since the successive prices of a minimizing chronology attain the minimum on the
right. Zero values of $h_j$ (ties) are allowed.
\end{proof}

Two consequences are used repeatedly. \emph{Deletion:} if $T'$ is obtained from
$T$ by turning a bottom split $w$ into a leaf, then $p|_{T'}\in\mathcal P(T')$
for $p\in\mathcal P(T)$, because every ancestral set of $T'$ is ancestral in
$T$ and has the same surplus there. \emph{Insertion:} if $y$ is a new split
attached at a leaf child of $v$ with price $Up_v$, then $p\cup\{p_y=Up_v\}$ is
in $\mathcal P(T+y)$ for $p\in\mathcal P(T)$, by (F1): an ancestral set of
$T+y$ not containing $y$ is ancestral in $T$, and one containing $y$ contains
$v$ and has surplus at least that of its trace on $T$.

\paragraph{Pinned pressures.}

Inequality \eqref{eq:cf-rooted} below compares the pressure of a set that contains a
vertex $v$ and some of its ancestors with the pressures of the two parts.
The parts interact only through one bit: the bit carried by the leaf $v$ of the
exterior tree, which is the representative of the whole subtree below $v$.
Fix a split $v$ with parent $u$ in a tree with prices in the cone. Let $R$ be an
ancestral set not containing $v$ in whose current tree $v$ is a leaf block
(for instance the chain of strict ancestors of $v$), and let $A$ be a nonempty
ancestral set of the subtree below and including $v$, so that $R\cup A$ is
ancestral. Let $\pressure_R^{0}$ be the maximum defining $\pressure_R$ restricted
to laws in which the bit on the block $v$ is fixed to zero; fixing it to one
gives the same value, by complementing all bits. Put
$c=\pressure_R-\pressure_R^0\ge0$.

The proof needs the ordered weighted entropy of Section~\ref{sec:pressure} in
three forms: as an integral over price cuts, with the bit of the block $v$
isolated, and with the order of the splits spelled out. We fix these first.
The prices are in the cone, so they increase strictly along paths away from the
root: every price on a strict ancestor of $v$ is at most $p_u$, and every price on
$A$ is at least $p_v\ge\cone\,p_u>p_u$. Splits are ordered as in
Section~\ref{sec:pressure} (increasing price, ancestors first among equal prices;
ties between incomparable splits are resolved in any fixed way, and nothing below
depends on the choice). The order of $R\cup A$ restricts to an order of the
same kind on $R$ and on $A$. For a set $B$ of splits write $D_B=(D_w)_{w\in B}$
and $D_{B,\ge h}=(D_w)_{w\in B,\;p_w\ge h}$; the difference
$D_w=x_{\rho(w1)}-x_{\rho(w0)}$ is the same linear form of the bit assignment $x$
in every current tree in which $w$ is active. For a law $\mu$ of bit assignments
on the current tree of an ancestral set $S$ and a subset $B\subseteq S$ put
\[
 L_B(\mu)\;=\;\sum_{w\in B}p_w\,H_\mu\big(D_w\mid D_{>w}\big),
\]
with $D_{>w}$ the differences of $S$ that come after $w$. Thus
$\pressure_S=\max_\mu L_S(\mu)$, and $L_R(\mu)$ for a law on $R\cup A$ is the
part of the ordered weighted entropy contributed by the differences on $R$.

\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3em]
\item\label{cf-p-cut} \emph{Price cuts.} $L_S(\mu)=\int_0^\infty H_\mu(D_{S,\ge h})\,\dd h$.
Indeed $p_w=\int_0^\infty\1_{p_w\ge h}\,\dd h$, and for fixed $h$ the splits with
$p_w\ge h$ form a final segment of the order, so that the chain rule gives
$\sum_{w:\,p_w\ge h}H(D_w\mid D_{>w})=H(D_{S,\ge h})$. In particular $L_S(\mu)$ does
not depend on how ties are resolved.
\item\label{cf-p-bits} \emph{Bits and differences.} The pairs
$\{\rho(w0),\rho(w1)\}$, $w\in A$, are the edges of a tree on the blocks of the
current tree of $A$ (a split joins the representative block of its first child
to that of its second, so by induction every subtree is connected, and there are
as many edges as splits), and $D_w$ is the increment of the bit along the edge of
$w$. Hence $D_A=0$ exactly when the assignment is constant below $v$; and if
$D_A\ne0$ some edge carries two different bits, which $D_w$ reveals, and the
increments then determine every bit. So on $\{D_A\ne0\}$ the bit $b=x_{\rho(v)}$ is a
function of $D_A$, and for every law
\[
 H(b\mid D_A)\ \le\ \lam\,\PP(D_A=0).
\]
(For $A=\varnothing$ read $D_A$ as the empty vector, $\PP(D_A=0)=1$, and $b$ as the bit
of the block $v$.)
\item\label{cf-p-shift} \emph{Translation by the pinned bit.} Let $x$ be a bit
assignment on $R\cup A$ (or on $R$), $b=x_{\rho(v)}$, and let $x^0$ be the assignment on the
current tree of $R$ that agrees with $x$ outside the subtree of $v$ and has bit
$0$ on the block $v$. Then for every $w\in R$
\[
 D_w(x)=D_w(x^0)+b\,c_w,\qquad
 c_w=\1_{\{\rho(w1)=\rho(v)\}}-\1_{\{\rho(w0)=\rho(v)\}}\in\{-1,0,1\},
\]
and $c_w\ne0$ only if $w$ is a strict ancestor of $v$, so only if $p_w\le p_u$.
Indeed $x$ and $x^0$ differ only at leaves below $v$. If $\rho(wi)$ lies below
$v$, then $wi$ and $v$ are comparable, and $wi$ is not strictly below $v$ because
$R$ contains no descendant of $v$; so $v$ lies below $wi$, $w$ is a strict ancestor
of $v$, and $\rho(wi)=\rho(v)$ since the leftmost leaf of $wi$ lies below $v$.
\item\label{cf-p-compl} \emph{Complementation.} The map $x\mapsto\mathbf1-x$ turns every $D_w$
into $-D_w$, which does not change any entropy of differences. So complementing a
law preserves $L_B$ for every $B$, and exchanges the laws on $R$ with bit $0$ and
with bit $1$ on the block $v$; this is why fixing the bit to one gives the value
$\pressure^0_R$.
\end{enumerate}

\begin{lemma}[A subtree is rarely free]\label{lem:cf-zero}
Let $R,A$ be as above (so that $R\cap A_v=\varnothing$ and $A=(R\cup A)\cap A_v$), with positive prices nondecreasing away from the root (in particular, prices in the cone~\eqref{eq:cone}), and
let $\mu$ be the law of the differences that attains $\pressure_{R\cup A}$
(Lemma~\ref{lem:reverse}). Then
\[
 \mu(D_A=0)\ \le\ 2^{-|A|},
\]
however the prices on $R$ and on $A$ interleave.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:reverse} the law $\mu$ is generated by processing the differences of
$R\cup A$ from the last to the first, and at a split with two free children the
difference vanishes with probability $q\le\frac12$, conditionally on everything
generated before. Let $w_1,\dots,w_m$, $m=|A|$, be the splits of $A$ in the order
of processing, and $E_j=\{D_{w_1}=\dots=D_{w_j}=0\}$. The children of $w_j$ in the
current tree of $R\cup A$ are leaf blocks or splits of $A$ (because
$A=(R\cup A)\cap A_v$), and all splits below $w_j$ are processed before $w_j$. So on
$E_{j-1}$ every difference below $w_j$ vanishes, both children of $w_j$ are free
pieces, and $\mu(D_{w_j}=0\mid\text{past})=q\le\frac12$. Since $E_{j-1}$ is determined
by the past,
$\mu(E_j)=\E\big[\1_{E_{j-1}}\,\mu(D_{w_j}=0\mid\text{past})\big]\le\frac12\mu(E_{j-1})$,
and $\mu(E_m)\le2^{-m}$ by induction.
\end{proof}

\begin{lemma}[Pinned pressures]\label{lem:cf-pinned}
Suppose all prices on $A$ exceed $p_u$, and that $v$ is not the root (or $R=\varnothing$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\pressure_{R\cup A}\ge\pressure_A+\pressure_R^0$.
\item For every law of bit assignments on $R\cup A$, let $x$ be the probability
that all differences on $A$ vanish and let $L_R$ be the part of the ordered
weighted entropy contributed by the differences on $R$. Then
$L_R\le\pressure_R^0+\lam p_ux$. In particular
$\pressure_R^0\ge\pressure_R-\lam p_u$.
\item If $R$ is the chain of strict ancestors of $v$ and all prices on $R$ are
at most all prices on $A$, then
\[
 \pressure_{R\cup A}\le\pressure_A+\pressure_R^0+2^{-|A|}c,\qquad
 \pressure_{R\cup\{v\}}\ge p_v\log3+\pressure_R^0+c/3 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $x$ is a random bit assignment, $b=x_{\rho(v)}$, and for a law of
assignments on $R\cup A$ the law of $D_R$ is the law of the differences of the
assignment on the current tree of $R$ that carries the bit $b$ on the block $v$.
The hypothesis on the prices of $A$ is automatic here, and in the strict form
$p_a>p_u$ for $a\in A$ (see the discussion before Lemma~\ref{lem:cf-zero}).

\emph{(i).} Let $\nu_A$ attain $\pressure_A$ and $\nu_R^0$ attain $\pressure_R^0$, and
take independent assignments $\xi\sim\nu_A$ and $\eta\sim\nu_R^0$, so $\eta_v=0$. Let
$\tilde\xi=\xi$ if $D_A(\xi)\ne0$ and $\tilde\xi=0$ if $D_A(\xi)=0$ (the ambiguous
case, where $\xi$ is one of the two constant assignments). Then $D_A(\tilde\xi)=D_A(\xi)$,
and by \ref{cf-p-bits} the bit $\tilde b=\tilde\xi_{\rho(v)}$ is a function of $D_A(\xi)$.
Let $x$ be the assignment of $R\cup A$ equal to $\eta$ on the blocks of $R$ other than
$v$ and to $\tilde\xi$ below $v$, and $\mu$ its law. Then $x_{\rho(v)}=\tilde b$ and
$x^0=\eta$, so by \ref{cf-p-shift}
\[
 D_A(x)=D_A(\xi),\qquad D_w(x)=D_w(\eta)+\tilde b\,c_w\quad(w\in R).
\]
We compare the entropies of the tuples $D_{R\cup A,\ge h}(x)$ at every cut $h$.
If $h>p_u$, no strict ancestor of $v$ has price $\ge h$, so $c_w=0$ on the
coordinates present, and the tuple is $(D_{R,\ge h}(\eta),D_{A,\ge h}(\xi))$, whose two
parts are independent. If $h\le p_u$, all of $D_A$ is present ($D_{A,\ge h}=D_A$), and
the pair $(D_{R,\ge h}(x),D_A(x))$ is the image of the independent pair
$(D_{R,\ge h}(\eta),D_A(\xi))$ under a bijection: given $D_A(\xi)$, the number
$\tilde b$ is known, and the translation by $\tilde b\,c$ can be undone. In both cases
\[
 H_\mu(D_{R\cup A,\ge h})=H(D_{R,\ge h}(\eta))+H(D_{A,\ge h}(\xi)).
\]
Integrating over $h$ and using \ref{cf-p-cut} for $R\cup A$, for $R$ and for $A$ gives
$L_{R\cup A}(\mu)=\pressure_R^0+\pressure_A$, hence (i).

\emph{(ii).} Let $\mu$ be a law on $R\cup A$ (possibly $A=\varnothing$, which gives the
last assertion), $x_A=\mu(D_A=0)$ (written $x$ in the statement, to
avoid a clash with the assignment), $x^0$ the assignment of $R$ of \ref{cf-p-shift},
$D^0=D_R(x^0)$ and $\nu^0$ the law of $x^0$; it is a law on assignments of $R$ with bit
$0$ on $v$, so $L_R(\nu^0)=\int_0^\infty H(D^0_{R,\ge h})\,\dd h\le\pressure_R^0$ by
\ref{cf-p-cut}. Put $\ell(h)=\sum_{w\in R,\,p_w\ge h}H_\mu(D_w\mid D_{>w})$, so that
$L_R(\mu)=\int_0^\infty\ell(h)\,\dd h$. We claim
\begin{equation}\label{eq:cf-pinned-cut}
 \ell(h)\ \le\ H(D^0_{R,\ge h})+\lam x_A\,\1_{\{h\le p_u\}}\qquad(h>0),
\end{equation}
which integrates to $L_R(\mu)\le L_R(\nu^0)+\lam p_ux_A\le\pressure_R^0+\lam p_ux_A$.

Let $h>p_u$. Dropping from the conditioning of each term all differences except
those on $R$ can only increase the conditional entropy, so by the chain rule on $R$,
$\ell(h)\le H(D_{R,\ge h})$. By \ref{cf-p-shift} the coordinates of $D_{R,\ge h}$ have
$c_w=0$ (their prices exceed $p_u$), so $D_{R,\ge h}=D^0_{R,\ge h}$.

Let $h\le p_u$. Put $G=D_{R,>p_u}$ and let $J$ be the differences on $R$ with price in
$[h,p_u]$. By \ref{cf-p-shift}, $G=G^0$ is unchanged by the translation. The terms of
$\ell(h)$ with price $>p_u$ are at most $H(G)$, as before. A term with $w\in J$ has
every later difference of $R$ of price $>p_u$, hence all of $G$, in its conditioning, and
also all of $D_A$, because every price on $A$ exceeds $p_u\ge p_w$; the later
differences of $R$ with price in $[h,p_u]$ are the later members of $J$. So the chain
rule for $D_J$ given $(G,D_A)$ gives $\sum_{w\in J}H(D_w\mid D_{>w})=H(D_J\mid G,D_A)$,
and
\[
 \ell(h)\ \le\ H(G)+H(D_J\mid G,D_A).
\]
By \ref{cf-p-shift}, $D_J=D^0_J+b\,c_J$ is a function of $(D^0_J,b)$, whence
\[
 H(D_J\mid G,D_A)\le H(D_J^0,b\mid G,D_A)\le H(D_J^0\mid G)+H(b\mid D_A)
\]
(the first conditional entropy loses $D_A$ from the conditioning, the second loses $G$
and $D_J^0$). Since $H(G)+H(D_J^0\mid G)=H(G,D^0_J)=H(D^0_{R,\ge h})$ and
$H(b\mid D_A)\le\lam x_A$ by \ref{cf-p-bits}, \eqref{eq:cf-pinned-cut} follows. For the last
assertion take $A=\varnothing$ ($D_A$ empty, $x_A=1$) and a law attaining $\pressure_R$.

\emph{(iii).} First the order. Every price on $R$ is at most every price on $A$, and
the strict ancestors of $v$ come first among equal prices, so in the order of $R\cup A$
all splits of $R$ precede all splits of $A$. Let $\mu$ attain $\pressure_{R\cup A}$ and
$x_A=\mu(D_A=0)$. Then
\begin{equation}\label{eq:cf-pinned-split}
 \pressure_{R\cup A}=L_A(\mu)+L_R(\mu),\qquad
 L_A(\mu)=\sum_{w\in A}p_wH(D_w\mid D_{A,>w})\le\pressure_A ,
\end{equation}
because the differences after a split of $A$ are differences of $A$, so $L_A(\mu)$ is the
ordered weighted entropy of the law of $D_A$, a law of differences on the current tree of
$A$. For $w\in R$ the differences after $w$ are $D_{R,>w}$ together with all of $D_A$.
Averaging over the value $d$ of $D_A$,
\[
 L_R(\mu)=\sum_d\mu(D_A=d)\sum_{w\in R}p_w\,H_\mu\big(D_w\mid D_{R,>w},D_A=d\big)
 =\sum_d\mu(D_A=d)\,L_R(\mu_d),
\]
where $\mu_d$ is the conditional law, given $D_A=d$, of the assignment of $R$ that carries
the bit $b$ on the block $v$. If $d\ne0$ then $b$ is determined by $d$ (\ref{cf-p-bits}), so
$\mu_d$ is a law on assignments of $R$ with a fixed bit on $v$, and
$L_R(\mu_d)\le\pressure_R^0$ by \ref{cf-p-compl}; if $d=0$ then
$L_R(\mu_d)\le\pressure_R$. Therefore
\[
 L_R(\mu)\le(1-x_A)\pressure_R^0+x_A\pressure_R=\pressure_R^0+c\,x_A .
\]
In the language of Lemma~\ref{lem:reverse}: once the differences on $A$ have been
generated, the block $v$ is a free piece if they all vanish and a fixed piece
otherwise, and the continuation on $R$ has value at most $\pressure_R$ in the first case
and $\pressure_R^0$ in the second. By Lemma~\ref{lem:cf-zero}, $x_A\le2^{-|A|}$, and
$c\ge0$, so with \eqref{eq:cf-pinned-split} we obtain
$\pressure_{R\cup A}\le\pressure_A+\pressure_R^0+2^{-|A|}c$.

For the second inequality let $D_v$ be uniform on $\{-1,0,1\}$, and given $D_v$ choose
an assignment $\eta$ of $R$, independently of everything else, as follows: for $D_v=0$
a law attaining $\pressure_R$; for $D_v=1$ a law attaining $\pressure_R^0$ (so $\eta_v=0$);
for $D_v=-1$ the complement of such a law (so $\eta_v=1$). Let $x$ be the assignment of
$R\cup\{v\}$ equal to $\eta$ on the blocks of $R$ other than $v$, with
$(x_{v0},x_{v1})=(\eta_v,\eta_v)$, $(0,1)$ or $(1,0)$ according as $D_v=0,1,-1$.
Then $x_{v1}-x_{v0}=D_v$, $x_{\rho(v)}=x_{v0}=\eta_v$, and by \ref{cf-p-shift} the
differences of $R$ in $x$ are those of $\eta$. The price $p_v$ exceeds every price on
$R$, so $D_v$ is the last difference and
\[
 L_{R\cup\{v\}}=p_vH(D_v)+\sum_dP(D_v=d)\,L_R(\text{law of }\eta\mid D_v=d)
 =p_v\log3+\tfrac13\pressure_R+\tfrac23\pressure_R^0,
\]
using \ref{cf-p-compl} for $D_v=-1$. Since $\tfrac13\pressure_R+\tfrac23\pressure_R^0=\pressure_R^0+c/3$,
the maximum $\pressure_{R\cup\{v\}}$ is at least $p_v\log3+\pressure_R^0+c/3$.
\end{proof}

\paragraph{The statement and its proof.}

Take a minimizing chronology $\tau=(v_1,\ldots,v_{k-1})$ on a tree with $k$
leaves, with successive prices $p_v$, so that $\sum_vp_v=C_k$ and
$\beta_k=1/(1+C_k)$. Write $\beta=\beta_k$. By
Theorem~\ref{thm:exchange} (Remark~\ref{rem:cf-successive})
there are numbers $a_j>0$ with $\sum_ja_jg^{(j)}=\mathbf1$, where
$g^{(j)}=g_{S_j}$ is the supporting row \eqref{eq:cf-support} of the prefix
$S_j$ at $p$, and $\sum_ja_j=C_k$. Give the stage $j$, during which exactly
the splits of $S_j$ are active, the length $(1-\beta)a_j/C_k$, and let time run
down from $1$ to $\beta$, stage $1$ first. The \emph{activation time} of $v_i$ is
$T_{v_i}=1-(1-\beta)\sum_{j<i}a_j/C_k$; thus $T_{\mathrm{root}}=1$ and the
times are nonincreasing along paths away from the root. Let $h_w(s)$ be the
conditional entropy $H(D_w\mid D_{>w})$ under the law $\mu_{S_j}$ attaining
$\pressure_{S_j}(p)$, for $s$ in stage $j$. Since $\beta=1/(1+C_k)$ gives
$(1-\beta)/C_k=\beta$,
\begin{equation}\label{eq:cf-support-times}
 \int_\beta^{T_w}\big(h_w(s)-1\big)\,\dd s
   =\frac{1-\beta}{C_k}\sum_ja_jg^{(j)}_w=\beta,
 \qquad\text{equivalently}\qquad
 \int_\beta^{T_w}h_w(s)\,\dd s=T_w ,
\end{equation}
for every split $w$. For a split $v$ let $n_v$ be the number of leaves below
it, $A_v$ the set of splits below and including $v$ (so $|A_v|=n_v-1$), and
$E_v=\sum_{w\in A_v}p_w$.

\begin{proposition}[Balanced prices]\label{prop:balanced}
There are constants $0<c<C$, absolute, such that
for every $k\ge2$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\displaystyle\frac{2(1-1/t)}{k+1}\,C_{k+1}\ \le\ C_{k+1}-C_k\ \le\ \frac{2U}{k}\,C_k$.
In particular $\beta_k-\beta_{k+1}\asymp\beta_k/k$.
\item On every minimizing chronology with $k$ leaves, for every split $v$,
\[
 c\,\frac{n_vC_k}{k}\le E_v\le C\,\frac{n_vC_k}{k},\qquad
 c\Big(\frac{k}{n_v}\Big)^{\alpha-1}\le p_v\le C\Big(\frac{k}{n_v}\Big)^{\alpha-1},\qquad
 c\Big(\frac{n_v}{k}\Big)^{\alpha}\le T_v\le C\Big(\frac{n_v}{k}\Big)^{\alpha}.
\]
\item Both children of a split $v$ have at least $n_v/C$ leaves below them
(a leaf child counts as one leaf). A leaf child occurs only if $n_v\le3$.
\end{enumerate}
\end{proposition}

Part (a) says that $\beta_k$ decays like a regularly varying sequence of
index $-\alpha$ on the scale of single steps, which is what lets the lower
bound of \pII{Section~5.3} choose the number of leaves $k$ freely without paying a constant per
step. Part (b) is the balance, and (c) is its consequence for the shape.

\begin{proof}
\emph{Step 1: bottom prices carry a fixed fraction of the cost.} Let $T$ be a
tree with prices in which every child price is at least $t$ times the price of
its parent, as for successive prices (Remark~\ref{rem:cf-successive}), and let
$X$ be either all of $T$ or the subtree $A_v$ below and including a split $v$.
Choose for every split that is not a bottom split one of
its internal children. Following these choices from a vertex gives a chain that
ends at a bottom split, and the chains starting at vertices that are not the
chosen child of their parent partition the splits; there is exactly one chain
for every bottom split. Along a chain prices grow at least by the factor $t$ at
every step, so the total price of a chain is at most $t/(t-1)$ times the price of
its bottom split. Hence
\begin{equation}\label{eq:cf-bottom}
 \sum_{w\ \mathrm{bottom\ in}\ X}p_w\ \ge\ (1-1/t)\sum_{w\in X}p_w .
\end{equation}
A tree with $n$ leaves has at most $n/2$ bottom splits, since the leaf pairs
below distinct bottom splits are disjoint.

\emph{Step 2: part (a).} Let $T$ be a minimizing tree with $k+1$ leaves and
successive prices $p$ of a minimizing chronology. By \eqref{eq:cf-bottom}
and since there are at most $(k+1)/2$ bottom splits, a largest bottom split $w$
has $p_w\ge2(1-1/t)C_{k+1}/(k+1)$. Turn $w$ into a leaf. By
Lemma~\ref{lem:cf-dual} (deletion) the restriction of $p$ is in the dual set of
the smaller tree, which has $k$ leaves, so
$C_k\le C_{k+1}-p_w$. This is the first inequality.

For the second, let $T$ be a minimizing tree with $k$ leaves, $p$ its successive
prices, and let a \emph{leaf parent} be a split with at least one leaf child. Every leaf has a parent, a split has
at most two leaf children, so there are at least $k/2$ leaf parents and the
cheapest one, $y_0$, has price $m\le(2/k)\sum_vp_v=2C_k/k$. Attach a new split
at a leaf child of $y_0$ with price $Um$. By Lemma~\ref{lem:cf-dual} (insertion)
the new prices lie in the dual set of a tree with $k+1$ leaves, whence
$C_{k+1}\le C_k+Um\le C_k(1+2U/k)$. Finally
$\beta_k-\beta_{k+1}=(C_{k+1}-C_k)/((1+C_k)(1+C_{k+1}))$; by (a) and (F4) the
numerator is $\asymp C_k/k$ and $C_k/((1+C_k)(1+C_{k+1}))\asymp\beta_k$.

\emph{Step 3: every bottom price is comparable to $C_k/k$.} Let $M$ be the largest
bottom price and $m$ the least price of a leaf parent, in a minimizing tree with
$k$ leaves. We claim $M\le Um$. Suppose $M>Um$. Let $w$ be a bottom split of price
$M$ and $y_0$ a leaf parent of price $m$; since $M>m$ they differ, and $y_0$ is
not below $w$. Turn $w$ into a leaf (this does not remove $y_0$ and leaves a leaf
child of $y_0$) and attach a new split there with price $Um$. By
Lemma~\ref{lem:cf-dual} (deletion, then insertion) the new prices are in the dual
set of a tree with $k$ leaves and have sum $C_k-M+Um<C_k$, which contradicts
Lemma~\ref{lem:cf-dual}. So $M\le Um\le2UC_k/k$. On the other hand,
by \eqref{eq:cf-bottom} and the bound on the number of bottom splits,
$M\ge2(1-1/t)C_k/k$. Every bottom split is a leaf parent, so every
bottom price $b$ satisfies $M/U\le m\le b\le M$:
\begin{equation}\label{eq:cf-bottom-comparable}
 \frac{2(1-1/t)}{U}\frac{C_k}{k}\ \le\ b\ \le\ 2U\frac{C_k}{k}.
\end{equation}

\emph{Step 4: the cost of a subtree, $E_v\asymp n_vC_k/k$.} Let $b_v$ be the
number of bottom splits in $A_v$ and $u_v$ the number of splits in $A_v$ with
exactly one internal child. By (F2) each of the latter has a bottom split as
its internal child, and different vertices have different children, so
$u_v\le b_v$. Counting the leaves of $A_v$ gives $n_v=2b_v+u_v\le3b_v$, while
$b_v\le n_v/2$. So $n_v/3\le b_v\le n_v/2$. By \eqref{eq:cf-bottom} applied
to $X=A_v$ and by \eqref{eq:cf-bottom-comparable},
\[
 \frac{n_v}{3}\cdot\frac{2(1-1/t)}{U}\frac{C_k}{k}
   \le\sum_{w\in A_v\ \mathrm{bottom}}p_w\le E_v\le\frac{t}{t-1}
   \sum_{w\in A_v\ \mathrm{bottom}}p_w\le\frac{t}{t-1}\frac{n_v}{2}2U\frac{C_k}{k}.
\]

\emph{Step 5: the rooted surplus.} Let $v$ be a split, $R$ the set of its strict
ancestors, and $A$ a nonempty set of splits of $A_v$ closed under taking
ancestors within $A_v$ (so $v\in A$). We claim
\begin{equation}\label{eq:cf-rooted-surplus}
 \cfSur_A(p)\ \ge\ \gamma p_v .
\end{equation}
For $|A|=1$ this is the identity $\cfSur_{\{v\}}(p)=p_v\log3-p_v$. Let $|A|\ge2$.
Insert the members of $R\cup A$ in the order of the chronology: first $R$, then $v$,
then the other members of $A$. As in the proof of Lemma~\ref{lem:cf-dual}, every
marginal surplus in this induced order is nonnegative, because in the full
chronology it is $0$ and deleting vertices only increases it. Hence
$\cfSur_{R\cup A}(p)\ge\cfSur_{R\cup\{v\}}(p)$, that is,
$\pressure_{R\cup A}-\sum_Ap\ge\pressure_{R\cup\{v\}}-p_v$. Now apply
Lemma~\ref{lem:cf-pinned}(iii) on both sides (the prices on $R$ are at most the
prices on $A\ni v$):
\[
 \pressure_A+\pressure_R^0+2^{-|A|}c-\sum_{A}p\ \ge\ \pressure_{R\cup A}-\sum_Ap
 \ \ge\ \pressure_{R\cup\{v\}}-p_v\ \ge\ p_v\log3+\pressure_R^0+c/3-p_v .
\]
Therefore $\cfSur_A(p)\ge\gamma p_v+c(1/3-2^{-|A|})\ge\gamma p_v$, since
$2^{-|A|}\le1/4$.

\emph{Step 6: the cost of a rooted subtree.} We prove
\begin{equation}\label{eq:cf-rooted}
 \gamma p_vC_{n_v}\ \le\ E_v\ \le\ \lam\,p_{\mathrm{par}(v)}\,C_{n_v}\qquad(v\ne\mathrm{root}).
\end{equation}
(For the root, $E_v=C_k=C_{n_v}$.) \emph{Lower bound.} Regard $A_v$ as a tree on $n_v$ leaves
with prices $q=p|_{A_v}/(\gamma p_v)$. A nonempty ancestral set of this tree is a
set $A$ as in Step~5, and $\cfSur_A(q)=\cfSur_A(p)/(\gamma p_v)\ge1$ by homogeneity and
\eqref{eq:cf-rooted-surplus}. The prices are in the cone by Remark~\ref{rem:cf-successive}.
By Lemma~\ref{lem:cf-dual}, $\sum q\ge C_{n_v}$, which is the lower bound.
\emph{Upper bound.} Let $u=\mathrm{par}(v)$, and let $p^0$ be successive prices of a minimizing
chronology on $n_v$ leaves, so $\sum p^0=C_{n_v}$; put $p''=\lam p_u p^0$. Replace the
subtree below $v$ by a tree with these prices. Its root price is
$\lam p_u/\gamma\ge7p_u$, so the new prices are in the cone. Let $S$ be a nonempty
ancestral set of the new tree. If $S$ does not meet the new subtree it is an ancestral
set of the old tree and $\cfSur_S\ge1$. Otherwise $S=S_{\mathrm{ext}}\cup S_{\mathrm{loc}}$, with
$S_{\mathrm{loc}}$ a nonempty ancestral set of the new subtree and $S_{\mathrm{ext}}$ a nonempty ancestral set of the
old tree (it contains $u$), with $v$ a leaf block of its current tree. By
Lemma~\ref{lem:cf-pinned}(i),(ii) (all the new prices exceed $p_u$),
\[
 \pressure_S\ \ge\ \pressure_{S_{\mathrm{loc}}}+\pressure^0_{S_{\mathrm{ext}}}\ \ge\
 \pressure_{S_{\mathrm{loc}}}+\pressure_{S_{\mathrm{ext}}}-\lam p_u ,
\]
and hence $\cfSur_S(p'')\ge\cfSur_{S_{\mathrm{loc}}}(p'')+\cfSur_{S_{\mathrm{ext}}}(p)-\lam p_u$.
The first term is at least $\lam p_u$ by Lemma~\ref{lem:cf-dual} applied to the
isolated optimum and homogeneity, and the second is at least $1$ by
Lemma~\ref{lem:cf-dual} on the old tree. So $\cfSur_S(p'')\ge1$.
Lemma~\ref{lem:cf-dual} gives that the new total cost is at least $C_k$:
$C_k-E_v+\lam p_uC_{n_v}\ge C_k$, which is the upper bound.

\emph{Step 7: prices.} From \eqref{eq:cf-rooted}, (F4) and $p_u\le p_v/t$, for
every split $v$: $E_v\asymp p_vn_v^\alpha$. (For the root, $p_v=1/\gamma$ and $C_k\asymp k^\alpha$.)
Comparing with Step~4 and using $C_k\asymp k^\alpha$ gives
$p_v\asymp n_v^{1-\alpha}k^{\alpha-1}=(k/n_v)^{\alpha-1}$.

\emph{Step 8: activation times.} First the lower bound. Fix a split $v$. For a price
vector $q$ on $A_v$ in the cone and $\epsilon>0$ small, extend $q$ to the whole tree
by $p_w=\epsilon\cone^{\mathrm{depth}(w)}$ outside $A_v$; this is in the cone once $\epsilon$ is small.
The optimal system satisfies, for \emph{every} nonnegative price vector $p$,
\begin{equation}\label{eq:cf-program}
 \int_\beta^1\pressure_{\{w:\ T_w\ge s\}}(p)\,\dd s\ \ge\ \sum_wp_wT_w .
\end{equation}
Indeed $\sum_wp_wT_w=\beta\sum_wp_w+\int_\beta^1\sum_{T_w\ge s}p_w\,\dd s$, so
\eqref{eq:cf-program} is $\sum_jw_j\cfSur_{S_j}(p)\ge\beta(1-\beta)^{-1}\sum_wp_w$ with
$w_j=a_j/C_k$; by \eqref{eq:cf-support} the left side is at least
$\sum_jw_jg^{(j)}\cdot p=C_k^{-1}\one\cdot p$ and $\beta/(1-\beta)=1/C_k$.
Let $\epsilon\to0$; pressures are Lipschitz in the prices, with constant
at most $\log3$ per coordinate. The active part of the tree at time $s\le T_v$
meets $A_v$ in an ancestral set of $A_v$, and no vertex of $A_v$ is active for $s>T_v$. We obtain
$\int_\beta^{T_v}\pressure_{A_v(s)}(q)\,\dd s\ge\sum_{w\in A_v}q_wT_w$. After the change
of variable $s=T_vs'$ this is the program inequality of (F5) for the tree $A_v$ with $n_v$ leaves, times
$T_w/T_v\in[\beta/T_v,1]$ and endpoint $\beta/T_v$. Thus
$\beta/T_v\le\beta_{n_v}\le n_v^{-\alpha}$ by (F5) and (F4), that is, $T_v\ge\beta n_v^\alpha$.
Since $\beta\ge K_1^{-1}(k-1)^{-\alpha}\ge c\,k^{-\alpha}$, this is the lower bound.

For the upper bound let $v\ne\mathrm{root}$ (the root has $T_v=1\asymp(k/k)^\alpha$) and $u=\mathrm{par}(v)$.
Multiply \eqref{eq:cf-support-times} by $p_w$ and sum over $w\in A_v$. Exchanging the sum and
the integral, with $A(s)=\{w\in A_v:T_w\ge s\}$,
\begin{equation}\label{eq:cf-time-balance}
 \beta E_v=\int_\beta^{T_v}\Big[\sum_{w\in A(s)}p_wh_w(s)-\sum_{w\in A(s)}p_w\Big]\dd s .
\end{equation}
Fix $s$. If $|A(s)|=1$ then $A(s)=\{v\}$ is a bottom split of the current tree, and by
(F3) the integrand is at least $0.039p_v$. If $|A(s)|\ge2$, let $\mu_s$ be the maximizing
law of the current tree, $R'$ the active splits outside $A_v$ (which contain $u$) and $x$
the $\mu_s$-probability that all differences on $A(s)$ vanish. By Lemma~\ref{lem:cf-zero} (which allows any interleaving of the prices on $R'$ and on $A(s)$)
$x\le2^{-|A(s)|}\le1/4$. Write $L$ for the part of the ordered weighted entropy of
$\mu_s$ contributed by $A(s)$, so the first sum in the integrand is $L$. By
Lemma~\ref{lem:cf-pinned}(i) and (ii),
$\pressure_{R'\cup A(s)}\ge\pressure_{A(s)}+\pressure^0_{R'}$ and the $R'$-part of
$\mu_s$ is at most $\pressure^0_{R'}+\lam p_ux$, so $L\ge\pressure_{A(s)}-\lam p_ux$. With
\eqref{eq:cf-rooted-surplus} and $p_u\le p_v/t$ the integrand is at least
\[
 \cfSur_{A(s)}(p)-\lam p_ux\ \ge\ \Big(\gamma-\frac{\lam}{4t}\Big)p_v\ \ge\ 0.033\,p_v ,
\]
an absolute numerical constant. Thus \eqref{eq:cf-time-balance} gives
$(T_v-\beta)\,0.033\,p_v\le\beta E_v$, and with $E_v\asymp p_vn_v^\alpha$
and $\beta\asymp k^{-\alpha}$ we get $T_v\ll\beta n_v^\alpha\asymp(n_v/k)^\alpha$.

\emph{Step 9: the children.} Let $w$ be an internal child of $v$. By Remark~\ref{rem:cf-successive},
$p_w\le Up_v$, so by Step~7
$(k/n_w)^{\alpha-1}\ll(k/n_v)^{\alpha-1}$, that is, $n_w\ge n_v/C$ since $\alpha-1>1.38$.
A leaf child exists only if $n_v\le3$ by (F2) (the other child is then a bottom split, and $n_v=3$, or both are leaves, and $n_v=2$), and then it carries $1\ge n_v/3$ leaves.
\end{proof}

All constants are absolute and do not depend on $k$ or on the chronology.
Parts~(b) and~(c) are used immediately in Section~\ref{sec:price-trees} to pass
balanced minimizing trees to the limit $k\to\infty$. In \pII{Section~5.3},
part~(a) and the first two assertions of~(b) choose $k$ and control the sizes
of vertices in the tree constructed there, while the time bound governs the
relation between the activation times of a vertex and of its children
(\pII{Lemma~5.14}).
\section{Price trees, stationary laws and the variational principle}
\label{sec:price-trees}

\providecommand{\dexp}{\mathsf d}
\providecommand{\ptX}{\mathcal X}
\providecommand{\ptL}{\mathsf L}
\providecommand{\ptQ}{\mathsf Q}
\providecommand{\ptC}{C_{\star}}
\providecommand{\ptH}{\mathsf H}
\providecommand{\ptG}{\mathsf G}
\providecommand{\ptpar}{\operatorname{par}}
\providecommand{\ptrho}{\varrho}
\providecommand{\ptsur}{F}
\providecommand{\ptW}{\mathcal W}
\providecommand{\ptstep}[1]{\par\smallskip\noindent\emph{#1}\ \ignorespaces}

Sections~\ref{sec:equal-sums}--\ref{sec:cf-balanced} determine how fast the optimal price of $k$ equal subset sums
grows: $C_k=1/\beta_k-1$ lies between $k^{1/\zeta}-1$ and a constant times
$k^{1/\zeta}$, and a minimizing tree has balanced prices. They say nothing about
the \emph{shape} of the minimizers as $k\to\infty$. For the limiting profiles we plan to study in Paper~III~\cite{Paper3},
we need to view a large tree from a typical vertex. We ask what the law of the pair ``subtree below the vertex, first edge ratio''
looks like. This section supplies the language and the first theorems for that
local description. We pass to the limit $k\to\infty$ and obtain a compact space
$\ptX$ of infinite price trees. We show that $\zeta$ is the value of an
entropy-per-cost variational problem for stationary laws on $\ptX$, that the
branching probabilities of every maximizer are recovered from the geometry of
the trees alone, and that the mass of a vertex of price $p$ is of order
$p^{-\dexp}$ with a precise Gibbs formula. We then describe what is known and
unknown about the finite profiles of near-minimizers: a test for uniqueness, an
exclusion of the simplest candidates, and the \emph{pinning estimate}, which
says how little a subtree remembers about the tree around it. Throughout, we
write $\dexp=\zeta/(1-\zeta)$ for the price exponent, so
$\zeta=\dexp/(1+\dexp)$; the letter $d$ keeps its meaning $2\log2-1$ from
Section~\ref{sec:intro}. Numerically $0.55168<\dexp<0.55170$ by the interval for $\zeta$ in
Theorem~\ref{thm:zeta-numeric}.

\subsection{Price trees and the space $\ptX$}
\label{sec:pt-space}

\paragraph{Pressure of a set of splits.}
We use the notation of Section~\ref{sec:pressure}. A \emph{price tree} is a
binary tree whose internal vertices (the \emph{splits}) carry prices $p_v>0$
that increase along paths away from the root; the edge ratio at a child $vi$
($i\in\{0,1\}$) is $p_{vi}/p_v$. A finite set $S$ of splits is \emph{rooted at
$v$} if $v\in S$, all its elements are descendants of $v$ (or $v$ itself), and
it contains the parent of each of its elements other than $v$. Making only the
splits of such a set gives a \emph{current tree} whose leaves are the children
of elements of $S$ that are not in $S$; a \emph{bit assignment} puts a bit
$x_\ell\in\{0,1\}$ on each of these leaves. The \emph{representative} $\ptrho(u)$
of a vertex $u$ of the current tree is its leftmost leaf, and for $v\in S$
\[
   D_v=x_{\ptrho(v1)}-x_{\ptrho(v0)}\in\{-1,0,1\}.
\]
Order the splits of $S$ by increasing price, ancestors first among equal prices,
and let $D_{>v}$ denote the differences that come after $D_v$. Then
\[
   \pressure_S(p)=\max_\mu\sum_{v\in S}p_v\,H_\mu(D_v\mid D_{>v}),\qquad
   \ptsur_S(p)=\pressure_S(p)-\sum_{v\in S}p_v ,
\]
where $\mu$ ranges over all laws of bit assignments. We call $\ptsur_S$ the
\emph{surplus} of $S$; it is the surplus $\surplus$ of Section~\ref{sec:equal-sums}
for the flag in which exactly the splits of $S$ are active, integrated in the
way explained there. Two facts from Section~\ref{sec:pressure} are used
constantly. First, the value does not depend on how ties between prices are
resolved, and it equals the maximum over all laws \emph{and all orders} of the
splits of the same sum; since each $H(D_v\mid D_{>v})$ lies in $[0,\log3]$,
$\pressure_S$ is a maximum of linear forms in $p$ with coefficients in
$[0,\log3]$, hence
\begin{equation}\label{eq:pt-lip}
 \pressure_S\ \text{is convex, positively homogeneous of degree one, and}\
 |\pressure_S(p)-\pressure_S(p')|\le\log3\sum_{v\in S}|p_v-p'_v| .
\end{equation}
In particular $\pressure_S$ and $\ptsur_S$ are continuous functions of the
prices, \emph{also at points where prices tie}. Second, the layer-cake formula:
if $D_{\ge h}$ is the vector of differences of the splits with price $\ge h$,
then by the chain rule
\begin{equation}\label{eq:pt-cuts}
 \sum_{v\in S}p_v\,H(D_v\mid D_{>v})=\int_0^\infty H(D_{\ge h})\,\dd h ,
\end{equation}
because $p_v=\int_0^\infty\1_{p_v\ge h}\,\dd h$ and, for fixed $h$, the splits of
price at least $h$ form a final segment of the order, over which the chain rule
adds the conditional entropies up to $H(D_{\ge h})$. Relabeling the children at
a vertex $v$ replaces $D_v$ by $-D_v$ and the difference at the parent of $v$
by its sum with $\pm D_v$ (or leaves it unchanged); since $D_v$ comes later than
its ancestors in the order, every conditional entropy is unchanged. So
\emph{$\pressure_S$ does not depend on the orientation of the tree}.

\paragraph{Preliminaries on finite optimal trees.}
We use the following facts about finite optimal trees; their derivation from the
statements of Sections~\ref{sec:equal-sums}--\ref{sec:cf-balanced} is given right after the list.
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=2.6em]
\item\label{it:pt-dual} \emph{Dual form of the exchange theorem.} Let
 $C_k=1/\beta_k-1$. If a tree with $k$ leaves, edge ratios at least $\cone$ and
 prices $p$ satisfies $\ptsur_S(p)\ge1$ for every nonempty set $S$ of splits
 rooted at the root, then $\sum_vp_v\ge C_k$; and $C_k$ is attained by a tree
 with this property (Theorem~\ref{thm:exchange} and the characterization proved
 in Section~\ref{sec:sharp}).
\item\label{it:pt-order} \emph{Order of $C_k$.} With $\alpha=1/\zeta=1+1/\dexp$,
 $k^{\alpha}-1\le C_k\le100\,(k-1)^{\alpha}$ for $k\ge2$
 (Proposition~\ref{prop:limit}, which gives $\beta_k\le k^{-1/\zeta}$, and
 Theorem~\ref{thm:bridge} together with $s_k\ge(k-1)^{-1/\zeta}$, which gives
 $\beta_k\ge(k-1)^{-1/\zeta}/100$).
\item\label{it:pt-balanced} \emph{Balanced minimizers.} For each $k\ge2$ there is
 a minimizing tree with $k$ leaves, $\sum_vp_v=C_k$, whose root price is
 $1/\gamma$, where $\gamma=\log3-1$, and whose edge ratios lie in $[2.66,4.6]$
 (Lemma~\ref{lem:ratios}). For every split $v$ and every nonempty set $A$ of
 splits rooted at $v$ one has the \emph{rooted surplus bound}
 $\ptsur_A(p)\ge\gamma p_v$. If $n_v$ is the number of leaves below $v$, then
 $p_v\asymp(k/n_v)^{\alpha-1}$, and both children of $v$ have at least $n_v/C$
 leaves below them, with $C$ absolute, a leaf child occurring only when
 $n_v\le3$ (Proposition~\ref{prop:balanced}).
\end{enumerate}
Constants such as $5/2$ and $5$ below are chosen with room to spare around the
interval $[2.66,4.6]$ of \ref{it:pt-balanced}; nothing depends on their precise
values except in Section~\ref{sec:pt-onestate}.

\paragraph{Sources of \ref{it:pt-dual}--\ref{it:pt-balanced}.}
\emph{On \ref{it:pt-dual}.} A set of splits rooted at the root is a nonempty
ancestral set in the sense of Section~\ref{sec:sh-dual}, and $\ptsur_S$ is the
surplus $F_S$ of that section. Let $p$ be as in \ref{it:pt-dual}. Its edge ratios
are at least $\cone=7/5>1$, so the prices are positive and increase along paths,
and Proposition~\ref{prop:sh-dual}(b) gives a chronology $\tau$ of the tree with
$C_\tau\le\sum_vp_v$. By Theorem~\ref{thm:exchange}, $C_k=1/\beta_k-1$ is the minimum
of $C_\tau$ over all trees with $k$ leaves and all their chronologies, so
$C_k\le C_\tau\le\sum_vp_v$. Conversely let $(\mathcal T,\tau)$ attain this
minimum. By Proposition~\ref{prop:sh-dual}(a) its successive prices satisfy
$\ptsur_S\ge1$ for every nonempty ancestral set $S$; their edge ratios are at least
$2.67\ldots>\cone$ by Corollary~\ref{cor:sh-ratios}; and their sum is
$C_\tau=C_k$. So $C_k$ is attained by a tree with the property.

\emph{On \ref{it:pt-order}.} Both inequalities follow directly from Proposition~\ref{prop:limit} and Theorem~\ref{thm:bridge}, as cited above.

\emph{On \ref{it:pt-balanced}.} Let $\tau$ minimize $C_\tau$ among all trees
with $k$ leaves and take the tree with its successive prices. The first successive
price solves $\gamma p=1$, so the root price is $1/\gamma$, and all edge ratios lie
in $[2.66,4.6]$ by Lemma~\ref{lem:ratios}(b). The rooted surplus bound
$\ptsur_A(p)\ge\gamma p_v$ for every split $v$ and every nonempty set $A$ of splits
rooted at $v$ is proved in~\eqref{eq:cf-rooted-surplus} (Step~5 of
Proposition~\ref{prop:balanced}) for minimizing chronologies; Lemma~\ref{lem:pt-local}(b)
below records the sharper $(2/5)^{|A|}$ version valid for the successive prices of
\emph{every} chronology. The statements about $p_v$ and about the
numbers of leaves below the two children are parts~(b) and~(c) of
Proposition~\ref{prop:balanced} (where $z=1$ is fixed throughout Paper~I; a minimizing tree
there is a minimizing chronology).

\begin{definition}[The space of price trees]\label{def:price-space}
Let $\{0,1\}^*$ be the set of finite words, the vertex set of the infinite
complete ordered binary tree. Let $\ptX$ be the set of price assignments
$x=(p_w)_{w\in\{0,1\}^*}$ with $p_\varnothing=1$ such that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item every edge ratio $p_{wi}/p_w$ lies in $[5/2,5]$, and
\item for every vertex $v$ and every finite nonempty set $A$ of vertices rooted
 at $v$ one has $\ptsur_A(p)\ge\gamma p_v$.
\end{enumerate}
We give $\ptX$ the topology of coordinatewise convergence. For $i\in\{0,1\}$ the
\emph{shift} $T_i\colon\ptX\to\ptX$ takes the subtree below the child $i$ and
renormalizes its root price to one, $(T_ix)_w=p_{iw}/p_i$, and we write
$r_i(x)=p_i\in[5/2,5]$ for the first ratios.
\end{definition}

For a vertex $w$ we write $T_wx$ for the iterated shift, so that
$p_w(x)=\prod r_{w_j}(T_{w_1\cdots w_{j-1}}x)$ is the price of $w$ in $x$. By
homogeneity of $\ptsur_A$, condition (b) at $iw$ in $x$ is condition (b) at $w$
in $T_ix$; this is why the shifts map $\ptX$ into itself. The condition at the
root, $A=\{\varnothing\}$ alone, says $\log3\cdot1-1\ge\gamma$, which is an
equality, so (b) is sharp at every vertex for the one-split set.

\begin{lemma}\label{lem:pt-compact}
$\ptX$ is a compact metrizable space; $T_0,T_1$ and $r_0,r_1$ are continuous;
$T_i(\ptX)\subset\ptX$; and $\ptX$ is invariant under the action of the group of
rooted automorphisms of the binary tree (change of orientation). Moreover
$\ptX\neq\varnothing$.
\end{lemma}

\begin{proof}
The price $p_w$ of a word $w$ lies in $[(5/2)^{|w|},5^{|w|}]$, so the set of all
assignments is a countable product of compact intervals, compact and metrizable.
Condition (a) is closed. Each instance of (b) involves finitely many prices and
is closed by the continuity of $\ptsur_A$ in~\eqref{eq:pt-lip}. Hence $\ptX$ is
closed. The coordinates of $T_ix$ and the first ratios are quotients of
coordinates of $x$ by $p_i>0$, so they are continuous. Invariance under shifts
was noted above, and invariance under reorientation holds because the sets in
(b) are mapped to such sets and $\pressure_A$ does not depend on the
orientation.

For nonemptiness take, for each $k\ge2$, a tree $t_k$ as in
\ref{it:pt-balanced}, normalized to root price one, and extended in any way by
ratios in $[5/2,5]$ below its leaves. Fix a word $w$. By \ref{it:pt-balanced} a
vertex $v$ at depth $m$ has $n_v\ge k/C^{m}$ leaves below it, so for
$k>4C^{m}$ every vertex at depth $\le m$ is a split of $t_k$. For such $k$ the
prices at depth $\le m$ do not depend on the extension, their edge ratios lie in
$[2.66,4.6]\subset[5/2,5]$, and (b) holds for all finite sets $A$ contained in
the first $m$ levels: $\ptsur_A(p)$ is computed from the prices of $A$ alone,
\ref{it:pt-balanced} gives $\ptsur_A\ge\gamma p_v$, and the bound is
unchanged by the normalization of the root price to one, by homogeneity. By a diagonal
argument we find a subsequence along which all coordinates converge, and the
limit lies in $\ptX$.
\end{proof}

The finite trees $t_k$ also pass to the limit with their \emph{masses}. For a
split $v$ of $t_k$ put $m_v=n_v/k$, the fraction of the leaves below $v$. Then
$m_\varnothing=1$, $m_v=m_{v0}+m_{v1}$, and \ref{it:pt-balanced}, together with
$\alpha-1=1/\dexp$, gives
\begin{equation}\label{eq:pt-flow}
 m_v\ \asymp\ p_v^{-\dexp}\qquad\text{with constants independent of $k$ and
 $v$,}
\end{equation}
where $p_v$ is now the price normalized to root price one (the normalization
only changes the constants). After a further subsequence the masses of all fixed
words converge as well, so we obtain a limit tree $x\in\ptX$ together with a
\emph{flow} $(m_w)_{w\in\{0,1\}^*}$ with $m_\varnothing=1$, $m_w=m_{w0}+m_{w1}$
and $m_w\asymp p_w^{-\dexp}$. This is the way the finite problem enters
Section~\ref{sec:pt-var}.

\subsection{Pinning: how little a subtree remembers}
\label{sec:pt-pinning}

A vertex of a price tree interacts with the rest of the tree only through the
bit of its representative leaf. This section turns that remark into a
quantitative statement, which is needed twice in this section (in the packing
theorem of Section~\ref{sec:pt-antichain} and in the finite-memory discussion
of Section~\ref{sec:pt-memory}) and may also be useful in Paper~III~\cite{Paper3}.

\begin{lemma}[Advantage of a free piece]\label{lem:pt-advantage}
Process the differences of a finite set $S$ of splits by the reverse construction
of Lemma~\ref{lem:reverse}. Suppose that at the step for the split $w$ both
children of $w$ are free pieces, and let $\mathcal A\ge0$ be the advantage of
Lemma~\ref{lem:reverse} for the history so far, so that $D_w=0$ with probability
$q=e^{\mathcal A/p_w}/(2+e^{\mathcal A/p_w})$. If no strict ancestor of $w$
belongs to $S$ then $\mathcal A=0$. Otherwise
\[
   0\le\mathcal A\le\lam\,p_{\ptpar(w)},
\]
where $\ptpar(w)$ is the parent of $w$ in the tree.
\end{lemma}

The bound in Lemma~\ref{lem:reverse} is $\mathcal A\le\lam p_w$. The point of the
refinement is that the merged piece influences the remaining differences only
through its \emph{ancestors}, whose prices are at most $p_{\ptpar(w)}$, which is
smaller than $p_w$ by the factor of the edge ratio.

\begin{proof}
All entropies below are conditional on the history, which we suppress. After the
step at $w$ the remaining differences are those of the splits that precede $w$
in the order. The merged piece below $w$ has one representative leaf, whose bit
$\beta$ enters a remaining difference $D_y$ only if $\ptrho(y0)$ or $\ptrho(y1)$
is this leaf, and then $y$ is a strict ancestor of $w$. If $S$ has no strict
ancestor of $w$, no remaining difference involves $\beta$, free and fixed
continuations have the same value, and $\mathcal A=0$. In general all
differences involving $\beta$ belong to strict ancestors $y$ of $w$ in $S$, with
$p_y\le p_{\ptpar(w)}$.

Let $\mu$ be a law attaining $V_{\rm free}$, the continuation value with the
merged piece free, so that $\beta$ is a random bit. Write $D^\mu_y$ for the
remaining differences under $\mu$ and $D^0_y$ for the differences obtained by
replacing $\beta$ by $0$ in the bit assignment; thus $D^\mu_y=D^0_y\pm\beta$ if
$y$ is a strict ancestor of $w$ whose difference involves $\beta$, and
$D^\mu_y=D^0_y$ otherwise. For a cut $h>p_{\ptpar(w)}$ no strict ancestor of
$w$ has price $\ge h$, so $D^\mu_{\ge h}=D^0_{\ge h}$. For every cut,
$D^\mu_{\ge h}$ is a function of $(D^0_{\ge h},\beta)$, so
$H(D^\mu_{\ge h})\le H(D^0_{\ge h})+H(\beta)\le H(D^0_{\ge h})+\lam$. By the
layer-cake formula \eqref{eq:pt-cuts},
\[
   V_{\rm free}=\int_0^\infty H(D^\mu_{\ge h})\,\dd h\le
   \int_0^\infty H(D^0_{\ge h})\,\dd h+\lam\,p_{\ptpar(w)} .
\]
The bit assignments with $\beta$ replaced by $0$ form a law for the continuation
in which the merged piece is \emph{fixed} (to the bit $0$) and all other free
pieces keep their law. By Lemma~\ref{lem:reverse} the continuation value of a
fixed piece does not depend on the value of its bits (translation by a constant
preserves all conditional entropies), so the integral on the right is at most
$V_{\rm fixed}$. Hence $\mathcal A=V_{\rm free}-V_{\rm fixed}\le\lam p_{\ptpar(w)}$.
\end{proof}

We now state the pinning estimate. Let $R$ be a nonempty finite set of splits
rooted at the root of the tree, let $\ell$ be a leaf of its current tree with
parent $u\in R$, and let $A$ be a nonempty set of splits rooted at $\ell$ (so
the root of $A$ is the vertex $\ell$ itself, a child of $u$). Then $R\cup A$ is
again rooted at the root. We assume that all edge ratios are at least $5/2$, as
in $\ptX$. Write $\pressure_R^0$ for the pressure of $R$ computed over those
laws for which the bit at the leaf $\ell$ is the constant $0$; by translation
the same value is obtained with the constant $1$.

\begin{lemma}[Pinning estimate]\label{lem:pt-pinning}
In this situation:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\pressure_R-\lam p_u\le\pressure^0_R\le\pressure_R$.
\item $\pressure_{R\cup A}\ge\pressure_A+\pressure^0_R$.
\item For every law $\mu$ of bit assignments on $R\cup A$, let $x=\mu(D_v=0\
 \text{for all}\ v\in A)$. The part of the ordered weighted entropy contributed
 by the splits of $A$ is at most $\pressure_A$, and the part $L_R(\mu)$
 contributed by the splits of $R$ satisfies
 $L_R(\mu)\le\pressure^0_R+\lam p_u\,x$.
\item For the law $\mu^*$ attaining $\pressure_{R\cup A}$ one has
 $x\le(2/5)^{|A|}$.
\end{enumerate}
Consequently
\begin{equation}\label{eq:pt-pin}
 0\ \le\ \pressure_{R\cup A}-\pressure_A-\pressure^0_R\ \le\ \lam\,p_u\,(2/5)^{|A|}.
\end{equation}
\end{lemma}

\paragraph{Why direct product comparison fails.}
One expects $\pressure_{R\cup A}\approx\pressure_A+\pressure_R$ when $A$ is large,
because the leaf $\ell$ then has a determined bit. A direct attempt is to
compare the optimal law on $R\cup A$ with the product of optimal laws on $R$ and
on $A$. The obstacle is that the optimal law on $R\cup A$ is not a product: its
differences are interleaved with those of $R$ in the price order, and the bit
of $\ell$ shifts several differences of $R$ at once. The observation is that
the bit $\beta$ of $\ell$ shifts only differences of \emph{ancestors} of $\ell$,
and these have price at most $p_u$, hence come before every difference of $A$.
So $\beta$ costs at most $\lam p_u$ in entropy, and only when it is not already
determined by the differences of $A$, that is, only when all of them vanish. The
reverse construction shows that this has probability at most $(2/5)^{|A|}$,
because at every split of $A$ the zero letter has probability below $2/5$.

\begin{proof}
\emph{(i).} The second inequality is clear. For the first let $\mu$ attain
$\pressure_R$, let $\beta$ be the bit at $\ell$, and let $D^0$ be the
differences with $\beta$ replaced by $0$; they are the differences of a law
with the bit at $\ell$ equal to $0$. Only differences of ancestors of $\ell$,
which have price at most $p_u$, depend on $\beta$. As in the proof of
Lemma~\ref{lem:pt-advantage}, for $h>p_u$ the cut entropies coincide, and for
all $h$ they differ by at most $H(\beta)\le\lam$. Integrating with
\eqref{eq:pt-cuts} gives $\pressure_R\le\pressure^0_R+\lam p_u$.

\emph{(ii).} Take independent laws $\mu_A$ attaining $\pressure_A$ on the bits of
the leaves of $A$ and $\mu_R$ attaining $\pressure_R^0$ on the bits of the
leaves of $R$, with $x_\ell=0$ under $\mu_R$. Build a bit assignment on
$R\cup A$ by using the $A$-bits $x^A$ on the leaves of $A$ and the $R$-bits on
the remaining leaves of $R$. Let $b=x^A_{\ptrho(\ell)}$ be the bit of the
representative of $\ell$ under $\mu_A$. In the combined assignment the
differences of splits of $R$ that are not ancestors of $\ell$ are as under
$\mu_R$, and the differences $D'_y$ of ancestors $y$ of $\ell$ are
$D_y\pm b$ or $D_y$, where $D_y$ is the corresponding difference under $\mu_R$.
All ancestors of $\ell$ have price at most $p_u<p_v$ for every $v\in A$, so they
precede every split of $A$, and the later differences of a split of $A$ are
differences of $A$ and differences of splits of $R$ that are not ancestors of
$\ell$; the latter are independent of $A$. Hence for $v\in A$
\[
   H(D_v\mid D_{>v})=H(D_v\mid D^A_{>v}),
\]
and the $A$-part of the weighted entropy is exactly $\pressure_A$. For
$v\in R$ the conditioning variables are the differences $D'_{>v}$ of later
splits of $R$ (translated by $b$ if they belong to ancestors of $\ell$) and some
differences $D^A_{>v}$ of later splits of $A$. The pair $(b,D^A_{>v})$ is a
function of the $A$-bits and is therefore independent of the $\mu_R$-part.
Adding $b$ to the conditioning can only lower the entropy, and given $b$ the
translation is a bijection, so (with $D^R$ the differences under $\mu_R$)
\[
 H(D'_v\mid D'_{>v},D^A_{>v})\ \ge\ H(D'_v\mid D'_{>v},b,D^A_{>v})
 = H(D^R_v\mid D^R_{>v})  .
\]
Summing, the $R$-part is $\pressure^0_R$, so the combined law gives
$\pressure_{R\cup A}\ge\pressure_A+\pressure^0_R$.

\emph{(iii).} Let $\mu$ be any law on $R\cup A$. Dropping from the conditioning
all differences of $R$ can only raise the entropy of a split of $A$, so the
$A$-part is at most the ordered weighted entropy of the law of $D_A$, hence at
most $\pressure_A$. Now consider the $R$-part. Write $G$ for the vector of
differences of splits of $R$ with price $>p_u$ and $D_J$ for those of price in
$[h,p_u]$, for a cut $h\le p_u$. None of the splits of $G$ is an ancestor of
$\ell$, so $G$ does not depend on the bit $\beta$ of $\ell$. By the chain rule
over the splits of $R$ with price $\ge h$ in the price order, with their full
conditioning sets, the sum of the conditional entropies at the cut is at most
\[
  H(G)+H(D_J\mid G,D_A)
\]
(for the splits of $G$ we drop the conditioning on $A$; for the splits in $J$ all
of $G$ and all of $D_A$ come later). Write $D^0_J$ for $D_J$ with $\beta$
replaced by $0$; then $D_J$ is a function of $(D^0_J,\beta)$ and $D^0_J$ is a
function of $(D_J,\beta)$. Therefore
\[
 H(D_J\mid G,D_A)\le H(\beta\mid D_A)+H(D_J\mid G,D_A,\beta)
 \le H(\beta\mid D_A)+H(D^0_J\mid G),
\]
and the sum at the cut is at most $H(G,D^0_J)+H(\beta\mid D_A)$. For $h>p_u$ the
sum at the cut is at most $H(D^0_{\ge h})$ with no correction. Integrating over
$h$ with \eqref{eq:pt-cuts}, the exterior part is at most the ordered weighted
entropy of the law of the bit assignments of $R$ with $\beta$ replaced by $0$,
which is at most $\pressure^0_R$, plus $p_u\,H(\beta\mid D_A)$. Finally,
$\beta$ is a function of $D_A$ unless $D_A=0$: if $D_A\ne0$ then the bits of the
leaves of $A$ are not all equal, the differences determine them up to adding a
constant, and the constant is fixed because the bits take values in $\{0,1\}$.
Therefore $H(\beta\mid D_A)=\mu(D_A=0)\,H(\beta\mid D_A=0)\le\lam x$.

\emph{(iv).} Generate $\mu^*$ by the reverse construction of
Lemma~\ref{lem:reverse} for the tree $R\cup A$, in decreasing order of the
price order. List the splits of $A$ in the order in which they are processed,
$w_1,\dots,w_m$, with $m=|A|$; the children of each $w_j$ are processed earlier
or are leaves. On the event $E_{j-1}$ that $D_{w_1}=\dots=D_{w_{j-1}}=0$ both
children of $w_j$ are free pieces (a leaf is a free piece, and a subtree of $A$
on which all differences vanish is free). Conditioned on any history in
$E_{j-1}$, Lemma~\ref{lem:reverse} gives
$\Pr(D_{w_j}=0)=e^{\mathcal A/p_{w_j}}/(2+e^{\mathcal A/p_{w_j}})$ with the
advantage $\mathcal A$ of that history. The tree $R\cup A$ has a strict
ancestor of $w_j$ (namely $u$), and all edge ratios are at least $5/2$, so
Lemma~\ref{lem:pt-advantage} gives
$\mathcal A/p_{w_j}\le\lam p_{\ptpar(w_j)}/p_{w_j}\le\tfrac25\lam$ and
\[
  \Pr(D_{w_j}=0\mid\text{history})\le q_*:=\frac{2^{2/5}}{2+2^{2/5}}<\frac25 ,
\]
the last inequality being equivalent to $2^{2/5}<4/3$, that is to
$4<(4/3)^5=1024/243$. Averaging over the histories in $E_{j-1}$ gives
$\Pr(E_j\mid E_{j-1})\le q_*$, so $x=\Pr(E_m)\le q_*^m<(2/5)^m$.

\emph{Conclusion.} By (ii) and (iii) applied to $\mu^*$,
$\pressure_A+\pressure_R^0\le\pressure_{R\cup A}=L_{R\cup A}(\mu^*)\le\pressure_A+\pressure_R^0+\lam p_ux$,
and $x\le(2/5)^{|A|}$ by (iv).
\end{proof}

The proof of (iii) did not use any property of $\mu$ beyond its being a law on
$R\cup A$, so the same bound controls the exterior contribution of any near-optimal
law; we plan to use it this way in Paper~III~\cite{Paper3}. The estimate
\eqref{eq:pt-pin} also shows that the edge ratio $5/2$ is what makes the pinned
event rare: the constant $2/5$ is the reciprocal of the smallest edge ratio.

\paragraph{Successive prices pass the local tests.}
The prices of the optimal trees of Sections~\ref{sec:exact-programs}--\ref{sec:cf-balanced} are the \emph{successive prices}
of a chronology (Definition~\ref{def:ep-successive}): they are defined by the
requirement that every prefix of the chronology has surplus one. Surplus one is a
statement about sets of splits rooted at the root. The space $\ptX$ asks more, namely a
surplus bound at \emph{every} vertex. The pinning estimate gives it, with an
elementary form of it that is available when the exterior is a single path.

\begin{lemma}[Successive prices pass the local tests]\label{lem:pt-local}
Let $\tau$ be a chronology of a full binary tree and $p=p^\tau$ its successive
prices. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item the ratio of every price to the price of its parent lies in
 $[\chi_-,\chi_+]\subset[5/2,5]$, with $\chi_-=2.67\ldots$ and $\chi_+=4.56\ldots$;
\item for every split $v$ and every nonempty set $A$ of splits rooted at $v$,
 $\ptsur_A(p)\ge\gamma\,p_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Corollary~\ref{cor:sh-ratios}. For (b), if $|A|=1$ then $\ptsur_A(p)=p_v\log3-p_v=\gamma p_v$.
If $v$ is the root, $A$ is a nonempty ancestral set, so $\ptsur_A(p)\ge1=\gamma p_v$ by
Proposition~\ref{prop:sh-dual}(a) (the root price is $1/\gamma$). Let $v$ be
different from the root and $|A|\ge2$; let $R$ be the set of strict ancestors of $v$ and
$u=\ptpar(v)\in R$. Then $R$ is a nonempty set rooted at the root, $v$ is a leaf of its current
tree with parent $u$, and $A$ is rooted at $v$, so that the notation of Lemma~\ref{lem:pt-pinning}
applies with $\ell=v$: $\pressure^0_R$ is the pinned pressure and
\[
  c:=\pressure_R-\pressure^0_R\in[0,\lam p_u]
\]
by Lemma~\ref{lem:pt-pinning}(i). By (a), $p_w\le p_u<p_v\le p_a$ for $w\in R$ and
$a\in A$, so in the order of increasing prices every split of $R$ precedes every split of
$A$.

\ptstep{Step 1: $\ptsur_{R\cup A}(p)\ge\ptsur_{R\cup\{v\}}(p)$.}
List $A\setminus\{v\}$ as $a_1,\dots,a_r$ in the order of $\tau$, and put
$S_0=R\cup\{v\}$ and $S_i=S_{i-1}\cup\{a_i\}$. Each $S_i$ is ancestral, since the
parent of $a_i$ lies in $A$ and precedes $a_i$ in $\tau$, and $a_i$ is a leaf of $S_{i-1}$.
Let $Q$ be the set of splits that precede $a_i$ in $\tau$. It is the prefix of $\tau$
before $a_i$, and contains $S_{i-1}$: the elements of $R\cup\{v\}$ are ancestors
of $a_i$ and $a_1,\dots,a_{i-1}$ precede $a_i$. Since $a_i$ is not the root, $Q\ne\varnothing$
and the definition of successive prices gives $\ptsur_{Q+a_i}(p)=\ptsur_Q(p)=1$, that is, the
marginal surplus $M(a_i\mid Q)=0$. Add the elements of $Q\setminus S_{i-1}$ to $S_{i-1}$
one at a time in the order of $\tau$. Every intermediate set is ancestral, contains
the parent of $a_i$ but not $a_i$, and the element added is a leaf of it different from $a_i$.
By the diminishing returns \eqref{eq:sh-dr} (the prices increase strictly along paths by
(a)) the marginal surplus of $a_i$ does not increase at any of these additions. Hence
$M(a_i\mid S_{i-1})\ge M(a_i\mid Q)=0$, so $\ptsur_{S_i}\ge\ptsur_{S_{i-1}}$ for every $i$, and
$\ptsur_{R\cup A}=\ptsur_{S_r}\ge\ptsur_{S_0}$.

\ptstep{Step 2: $\pressure_{R\cup A}\le\pressure_A+\pressure_R^0+c\,(2/5)^{|A|}$.}
Let $\mu^*$ be the law attaining $\pressure_{R\cup A}$ that is generated by the
reverse construction (Lemma~\ref{lem:reverse}), and let $x=\mu^*(D_a=0\ \text{for all}\ a\in A)$.
By Lemma~\ref{lem:pt-pinning}(iv), $x\le(2/5)^{|A|}$. Split the weighted entropy of $\mu^*$ in
the price order into the part of the splits of $A$ and the part of the splits of $R$. For
$a\in A$ the later differences are differences of $A$ only, so the $A$-part is the weighted
entropy of the marginal law on the leaves of $A$, at most $\pressure_A$. For $w\in R$ the
conditioning contains the later differences $D^R_{>w}$ of $R$ and the vector $D_A$ of all
differences of $A$. Therefore the $R$-part is
\[
  \sum_{d}\mu^*(D_A=d)\sum_{w\in R}p_wH_{\mu^*(\cdot\mid D_A=d)}\big(D_w\mid D^R_{>w}\big).
\]
The differences $D_w$, $w\in R$, are those of the bit assignment of the current tree of $R$,
in which the leaf $v$ carries the bit $\beta$ of the representative of $v$, a leaf of $A$.
If $d\ne0$, the bits of the leaves of $A$ are not all equal, the differences determine them up to
adding a constant, and the constant is fixed since the bits take the values $0,1$; so $\beta$ is
constant under $\mu^*(\cdot\mid D_A=d)$, and the inner sum is the weighted entropy of a law of
bit assignments of $R$ with the bit at $v$ constant, at most $\pressure_R^0$ (complementing
all bits changes no entropy, so the constants $0$ and $1$ give the same value). If $d=0$ we use the
bound $\pressure_R$. Hence the $R$-part is at most $x\pressure_R+(1-x)\pressure_R^0=\pressure_R^0+cx$,
and $\pressure_{R\cup A}\le\pressure_A+\pressure^0_R+c\,x$.

\ptstep{Step 3: $\pressure_{R\cup\{v\}}\ge p_v\log3+\pressure_R^0+c/3$.}
The tree of $R\cup\{v\}$ is the current tree of $R$ with two leaves $v0,v1$ below $v$; the
representative of $v$ is $v0$, so $D_v=x_{v1}-x_{v0}$ and $\beta=x_{v0}$. Let $\mu_1$ be a
law of bit assignments of $R$ attaining $\pressure_R$, $\mu_0$ one attaining $\pressure_R^0$ (the
bit at $v$ equal to $0$), and $\mu_0'$ the complementary law (that bit equal to $1$). Let $J$ be uniform on
$\{0,+1,-1\}$. Given $J=0$ draw the bits of $R$ from $\mu_1$ and put $x_{v0}=x_{v1}=\beta$;
given $J=+1$ draw from $\mu_0$ and put $x_{v1}=1$ (so $x_{v0}=0$); given $J=-1$ draw from $\mu_0'$
and put $x_{v1}=0$ (so $x_{v0}=1$). Then $D_v=J$, and since $v$ has the largest price, $D_v$ is
the last difference and contributes $p_v\log3$. For $w\in R$ the conditioning contains $D_v=J$, so
the $R$-part is $\frac13\big(\pressure_R+\pressure_R^0+\pressure_R^0\big)=\pressure_R^0+c/3$.

\ptstep{Step 4.}
By Step 2, then Step 1 and Step 3,
\begin{align*}
 \ptsur_A(p)&=\pressure_A-\sum_{a\in A}p_a
   \ge\pressure_{R\cup A}-\pressure_R^0-c\,(2/5)^{|A|}-\sum_{a\in A}p_a\\
 &=\ptsur_{R\cup A}+\sum_{w\in R}p_w-\pressure_R^0-c\,(2/5)^{|A|}
  \ \ge\ \ptsur_{R\cup\{v\}}+\sum_{w\in R}p_w-\pressure_R^0-c\,(2/5)^{|A|}\\
 &=\pressure_{R\cup\{v\}}-p_v-\pressure_R^0-c\,(2/5)^{|A|}
  \ \ge\ \gamma p_v+c\Big(\frac13-\Big(\frac25\Big)^{|A|}\Big)\ \ge\ \gamma p_v ,
\end{align*}
because $c\ge0$ and $(2/5)^{|A|}\le4/25<1/3$ for $|A|\ge2$.
\end{proof}

Lemma~\ref{lem:pt-local} is the form in which the tests of $\ptX$ are met by the
optimal trees: the trees of Sections~\ref{sec:exact-programs}--\ref{sec:cf-balanced} are successive for a chronology, and (a) and (b)
are exactly the conditions (a) and (b) of Definition~\ref{def:price-space}, now for the finite tree.

\subsection{Stationary pairs and the variational principle}
\label{sec:pt-var}

A typical vertex of a large minimizing tree is described by the pair
(subtree below it, next branching bit), and moving to a child is the shift
$T_i$. This is a Markov chain on $\ptX$ with a state-dependent branching
probability, and it is natural to ask which chains are possible and what they
cost.

\begin{definition}[Stationary pairs]\label{def:pt-stationary}
A \emph{stationary pair} $(\nu,q)$ consists of a Borel probability measure $\nu$
on $\ptX$ and Borel functions $q_0,q_1\colon\ptX\to[0,1]$ with $q_0+q_1=1$ such
that
\[
 \nu=\sum_{i\in\{0,1\}}(T_i)_*(q_i\,\nu),\qquad\text{that is,}\qquad
 \int g\,\dd\nu=\sum_i\int q_i\,(g\circ T_i)\,\dd\nu\quad(g\in C(\ptX)).
\]
Its \emph{entropy} and \emph{cost} are
\[
 h=h(\nu,q)=\int-\sum_iq_i\log q_i\,\dd\nu\in[0,\lam],\qquad
 l=l(\nu,q)=\int\sum_iq_i\log r_i\,\dd\nu\in[\log\tfrac52,\log5],
\]
with $0\log0=0$. For $s\in\R$ the \emph{transfer operator} acts on $C(\ptX)$ by
\[
 (\ptL_sf)(x)=\sum_{i\in\{0,1\}}r_i(x)^{-s}\,f(T_ix),\qquad
 (\ptL_s^j\one)(x)=\sum_{|w|=j}p_w(x)^{-s}.
\]
\end{definition}

The second formula for $\ptL_s^j\one$ follows by induction from
$p_{iw}(x)=r_i(x)\,p_w(T_ix)$. Since $l>0$, the ratio $h/l$ of a stationary pair
is defined; it is the entropy per unit of $\log$-price along the random path of
the chain. A pair with $h/l=\dexp$ will be called \emph{maximizing}, by the
theorem below.

\begin{theorem}[The variational principle]\label{thm:variational}
Let $\dexp=\zeta/(1-\zeta)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Among all stationary pairs, $h/l\le\dexp$, and equality is attained. Thus
 $\displaystyle\dexp=\max_{(\nu,q)}\frac hl$ and $\zeta=\dexp/(1+\dexp)$.
\item For every real $s$ the limit
 $\kappa(s)=\lim_{j\to\infty}\|\ptL_s^j\one\|_\infty^{1/j}$ exists and
 \[
   \kappa(s)=\inf_{f\in C(\ptX),\,f>0}\ \max_{x\in\ptX}\frac{(\ptL_sf)(x)}{f(x)} .
 \]
 The function $\kappa$ is strictly decreasing, and $\dexp$ is the unique real $s$
 with $\kappa(s)=1$.
\end{enumerate}
\end{theorem}

Part~(b) singles out $\dexp$ as the critical parameter of the transfer operator,
the analogue of the zero of the pressure in thermodynamic formalism: the formula
$\ptL^j_s\one(x)=\sum_{|w|=j}p_w^{-s}$ says that $\kappa(s)$ is the exponential
growth rate in $j$ of the Dirichlet series of the prices at depth $j$, and the
critical value is the exponent for which prices at depth $j$ neither grow
nor decay on average. Part~(a) says that this exponent is also the largest
entropy per unit cost that a random root-to-infinity path can have, and that
this value is attained by a stationary chain. A \emph{realization} statement,
which connects a maximizer with the finite minimizing trees themselves, is
Proposition~\ref{prop:pt-realization} below. Uniqueness of the maximizing pair is
\emph{not} asserted; Section~\ref{sec:pt-test} discusses what is known.

We prove the theorem in four steps: a counting estimate, the critical
parameter, the inequality $h\le\dexp\,l$, and the construction of a maximizer.

\paragraph{Averaging across levels.}
To produce a maximizer one wants to take the law of a random vertex of the
minimizing tree $t_k$, with its shifted subtree and its next bit, and let
$k\to\infty$. Two things can go wrong: the limit need not be stationary, since
the tree has a root and a boundary, and entropy can drop in the limit, since
conditional entropy is only semicontinuous. Averaging over levels $0,\dots,j-1$
repairs the first point, because the shifts telescope. For the second point the
flow \eqref{eq:pt-flow} shows that the entropy of the level-$j$ distribution is
$\dexp$ times the mean $\log$-price up to $O(1)$, and the semicontinuity goes
in the useful direction: the limit entropy can only be larger than the limsup of
the entropies, which is all we need to meet the upper bound
$h\le\dexp\,l$ proved independently.

\begin{lemma}[Counting]\label{lem:pt-count}
Let $\tau$ be a finite or infinite price tree with root price $1$, all edge
ratios at least $\cone=7/5$, and $\ptsur_S(p)\ge\gamma$ for every nonempty finite
set $S$ of splits rooted at the root. Then for every $R\ge1$ the number $M$ of
vertices of price at most $R$ satisfies $M\le(R/\gamma)^{\dexp}$. In particular
this holds for every $x\in\ptX$, and with $K=(5/\gamma)^{\dexp}<9$,
\begin{equation}\label{eq:pt-cumulative}
  \sum_{j=0}^N\ptL_{\dexp}^j\one(x)=\sum_{|w|\le N}p_w(x)^{-\dexp}\le K\,(N+1)
  \qquad(N\ge0,\ x\in\ptX).
\end{equation}
\end{lemma}

\begin{proof}
The vertices of price $\le R$ form a finite set $A$ (prices grow at least like
$(7/5)^{\mathrm{depth}}$) that contains the parent of each of its elements, since
prices increase along paths; so $A$ is rooted at the root and makes a tree with
$M+1$ leaves. The prices $p/\gamma$ satisfy $\ptsur_S(p/\gamma)\ge1$ for every
nonempty $S\subset A$ rooted at the root, by homogeneity, and the edge ratios
are at least $\cone$. By \ref{it:pt-dual}, $\sum_{v\in A}p_v/\gamma\ge C_{M+1}$,
while $\sum_{v\in A}p_v\le MR$. By \ref{it:pt-order},
$C_{M+1}\ge(M+1)^\alpha-1\ge M^\alpha$, the last step because $(a+1)^\alpha\ge
a^\alpha+1$ for $\alpha\ge1$. Hence $M^\alpha\le MR/\gamma$, that is
$M^{\alpha-1}\le R/\gamma$ and $M\le(R/\gamma)^{1/(\alpha-1)}=(R/\gamma)^{\dexp}$.
A tree $x\in\ptX$ satisfies the hypotheses by Definition~\ref{def:price-space}(b)
at the root.

For \eqref{eq:pt-cumulative}, a vertex of depth $\le N$ has price in
$[1,5^N]$, so it lies in some shell $[5^m,5^{m+1}]$ with $0\le m\le N$. The
shell contains at most $(5^{m+1}/\gamma)^{\dexp}$ vertices, each contributing
at most $5^{-m\dexp}$ to the sum, so the shell contributes at most
$(5/\gamma)^{\dexp}=K$. Overlaps of consecutive shells only enlarge the sum.
Numerically $K=(5/\gamma)^{\dexp}\approx8.7$.
\end{proof}

\begin{lemma}[The critical parameter]\label{lem:pt-critical}
For every real $s$ the limit $\kappa(s)$ of Theorem~\ref{thm:variational}(b)
exists and equals the infimum there. For real $s<t$,
$5^{-(t-s)}\kappa(s)\le\kappa(t)\le(5/2)^{-(t-s)}\kappa(s)$. Moreover
$\kappa(\dexp)=1$, and in fact $c\le\|\ptL_{\dexp}^j\one\|_\infty\le K(j+1)$ for
all $j$, with $c>0$ independent of $j$.
\end{lemma}

\begin{proof}
Write $a_j(s)=\|\ptL_s^j\one\|_\infty$. From
$\ptL_s^{i+j}\one(x)=\sum_{|u|=i}p_u^{-s}\,\ptL_s^j\one(T_ux)\le a_j(s)\,
\ptL_s^i\one(x)$ we get $a_{i+j}\le a_ia_j$, so by Fekete's lemma the limit
$\kappa(s)=\lim a_j^{1/j}=\inf_ja_j^{1/j}$ exists; it is positive since $a_j(s)\ge
2^j5^{-|s|j}$. For $s<t$ the bounds $5/2\le r_i\le5$ give
$5^{-(t-s)}\le r_i^{-(t-s)}\le(5/2)^{-(t-s)}$, hence
$5^{-j(t-s)}a_j(s)\le a_j(t)\le(5/2)^{-j(t-s)}a_j(s)$, which is the stated
comparison.

\emph{The dual formula.} If $f>0$ is continuous and $\ptL_sf\le bf$, then
$\ptL_s^j\one\le\ptL_s^jf/\min f\le b^jf/\min f$, so $\kappa(s)\le b$; hence
$\kappa(s)\le\inf_f\max\ptL_sf/f$. Conversely let $b>\kappa(s)$. Then
$a_j(s)\le C_b\,b'^{\,j}$ for some $b'<b$ and all $j$, so
$g=\sum_{j\ge0}b^{-j}\ptL_s^j\one$ converges uniformly; $g$ is continuous and
$g\ge1$, and $\ptL_sg=\sum_{j\ge0}b^{-j}\ptL_s^{j+1}\one=b(g-\one)\le bg$.
Hence $\inf_f\max\ptL_sf/f\le b$, and letting $b\downarrow\kappa(s)$ finishes.

\emph{The value at $\dexp$.} The upper bound $a_j(\dexp)\le K(j+1)$ is
\eqref{eq:pt-cumulative}. For the lower bound use the flow \eqref{eq:pt-flow}:
for the limit tree $x_0$ of Section~\ref{sec:pt-space} there is $C_0$ with
$p_w(x_0)^{-\dexp}\ge m_w/C_0$ for all $w$, so
$\ptL_{\dexp}^j\one(x_0)\ge C_0^{-1}\sum_{|w|=j}m_w=C_0^{-1}$. Thus
$c=C_0^{-1}\le a_j(\dexp)\le K(j+1)$ and $\kappa(\dexp)=1$.
\end{proof}

\begin{lemma}[Upper bound]\label{lem:pt-upper}
Every stationary pair satisfies $h\le\dexp\,l$.
\end{lemma}

\begin{proof}
Let $f>0$ be continuous with $\ptL_{\dexp}f\le bf$; such $f$ exist for every
$b>1=\kappa(\dexp)$ by Lemma~\ref{lem:pt-critical}. Put
$g_i(x)=r_i(x)^{-\dexp}f(T_ix)/(bf(x))$, so $g_0+g_1\le1$. By concavity of the
logarithm, for any probability vector $(q_i)$ and any $g_i>0$ with
$\sum g_i\le1$ one has $\sum_iq_i\log(g_i/q_i)\le\log\sum g_i\le0$, that is
$-\sum_iq_i\log q_i\le-\sum_iq_i\log g_i$. Hence
\[
 -\sum_iq_i\log q_i\le\dexp\sum_iq_i\log r_i-\sum_iq_i\log f(T_ix)+\log f(x)+\log b.
\]
Integrate against $\nu$. Since $\log f$ is bounded and continuous, stationarity
gives $\int\sum_iq_i\log f(T_ix)\,\dd\nu=\int\log f\,\dd\nu$, so
$h\le\dexp\,l+\log b$. Let $b\downarrow1$.
\end{proof}

\begin{proposition}[Realization of a maximizer by the minimizing trees]\label{prop:pt-realization}
Let $x_0\in\ptX$ and the flow $(m_w)$ be as in \eqref{eq:pt-flow}, obtained as a
limit of balanced minimizing trees. Define probability measures $\eta_j$ on
$\ptX\times\{0,1\}$ by
\[
 \int g\,\dd\eta_j=\frac1j\sum_{n=0}^{j-1}\sum_{|w|=n}\sum_{i\in\{0,1\}}
 m_{wi}\,g(T_wx_0,i).
\]
Then every weak limit $\eta$ of a subsequence has the form $\eta(\dd x,i)=\nu(\dd x)\,q_i(x)$
with $(\nu,q)$ a stationary pair, and $h(\nu,q)/l(\nu,q)=\dexp$.
\end{proposition}

Thus $\eta_j$ is the joint law of ``a vertex at a uniformly chosen level along a
random path, seen from that vertex, and the next step of the path'', where the
path follows the flow: it passes from $w$ to $wi$ with probability $m_{wi}/m_w$.

\begin{proof}
By compactness of $\ptX\times\{0,1\}$ a subsequence $\eta_{j_s}$ converges
weakly to some $\eta$. Let $\nu$ be the first marginal of $\eta$ and disintegrate
$\eta(\dd x,i)=\nu(\dd x)q_i(x)$ with Borel $q_0+q_1=1$.

\emph{Stationarity.} For $g\in C(\ptX)$ the function $(x,i)\mapsto g(T_ix)\1_{\{i\}}$
is continuous on $\ptX\times\{0,1\}$. Since $T_{wi}x_0=T_i(T_wx_0)$ and $m_w=m_{w0}+m_{w1}$,
\[
 \sum_i\int g(T_ix)\1_{\{i\}}(\mathrm{bit})\,\dd\eta_j
 =\frac1j\sum_{n=0}^{j-1}\sum_{|w|=n}\sum_im_{wi}\,g(T_{wi}x_0)
 =\frac1j\sum_{n=1}^{j}\sum_{|v|=n}m_v\,g(T_vx_0),
\]
while $\int g\,\dd\nu_j=\frac1j\sum_{n=0}^{j-1}\sum_{|v|=n}m_vg(T_vx_0)$ for the first
marginal $\nu_j$ of $\eta_j$. The difference is $\frac1j\big(\sum_{|v|=j}m_vg(T_vx_0)-g(x_0)\big)=O(1/j)$.
Passing to the limit along $j_s$ gives $\sum_i\int q_i\,(g\circ T_i)\,\dd\nu=\int g\,\dd\nu$.

\emph{Cost.} Put $\Lambda_n=\sum_{|w|=n}m_w\log p_w(x_0)$. Since
$\log r_i(T_wx_0)=\log p_{wi}-\log p_w$,
\[
 \int\log r_{\rm bit}(x)\,\dd\eta_j=\frac1j\sum_{n=0}^{j-1}(\Lambda_{n+1}-\Lambda_n)
 =\Lambda_j/j,
\]
using $\sum_im_{wi}=m_w$ and $\Lambda_0=\log p_\varnothing=0$. The integrand is
continuous, so $l(\nu,q)=\lim_s\Lambda_{j_s}/j_s$.

\emph{Entropy.} The conditional entropy $H_\eta(\mathrm{bit}\mid x)$ equals
$h(\nu,q)$. We claim that $\eta\mapsto H_\eta(\mathrm{bit}\mid x)$ is upper
semicontinuous on laws on $\ptX\times\{0,1\}$. Indeed for continuous
$g_0,g_1$ on $\ptX$, Gibbs' inequality gives
\[
 \int\Big[\log\big(e^{g_0}+e^{g_1}\big)-g_{\rm bit}\Big]\dd\eta
 =\int\sum_iq_i\log\frac{q_i}{e^{g_i}/(e^{g_0}+e^{g_1})}\dd\nu+h(\nu,q)\ \ge\ h(\nu,q),
\]
and the infimum over $g$ is $h(\nu,q)$. To see this, fix $\delta\in(0,1)$ and put
$u_i=\log(q_i\vee\delta)$, a bounded Borel function. Choose continuous $g_i$ with
$\int\sum_i|g_i-u_i|\,\dd\nu<\delta$ (continuous functions are dense in
$L^1(\nu)$). Since $\log(e^{a_0}+e^{a_1})$ is $1$-Lipschitz in the sup norm, the
integrand $\Psi(g)=\log(e^{g_0}+e^{g_1})-g_{\rm bit}$ satisfies
$|\Psi(g)-\Psi(u)|\le2\sum_k|g_k-u_k|$, so $\int|\Psi(g)-\Psi(u)|\,\dd\eta<2\delta$,
because the first marginal of $\eta$ is $\nu$. And $\log(e^{u_0}+e^{u_1})
=\log(q_0\vee\delta+q_1\vee\delta)\le2\delta$, while
$-\sum_iq_iu_i\le-\sum_iq_i\log q_i$, so $\int\Psi(u)\,\dd\eta\le h(\nu,q)+2\delta$.
Hence the infimum is at most $h+4\delta$ for every $\delta$. An infimum of functionals continuous
in $\eta$ is upper semicontinuous.

Now $x=T_wx_0$ is a function of the vertex $w$, so conditioning on the vertex
can only lower the conditional entropy: under $\eta_j$,
$H_{\eta_j}(\mathrm{bit}\mid x)\ge H_{\eta_j}(\mathrm{bit}\mid w,n)$, and the
latter is $\frac1j\sum_{n<j}\sum_{|w|=n}m_w\,H\big(\tfrac{m_{w0}}{m_w},\tfrac{m_{w1}}{m_w}\big)$.
With $E_n=-\sum_{|w|=n}m_w\log m_w$ the inner sum equals $E_{n+1}-E_n$, so
$H_{\eta_j}(\mathrm{bit}\mid x)\ge E_j/j$. By \eqref{eq:pt-flow}, $\log m_w=-\dexp\log p_w+O(1)$, so
$E_j=\dexp\,\Lambda_j+O(1)$ (recall $\sum_{|w|=j}m_w=1$). Hence by upper
semicontinuity
\[
 h(\nu,q)\ge\limsup_sH_{\eta_{j_s}}(\mathrm{bit}\mid x)\ge\lim_s
 \frac{E_{j_s}}{j_s}=\dexp\,l(\nu,q).
\]
Together with Lemma~\ref{lem:pt-upper}, $h=\dexp\,l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:variational}]
Part (b) is Lemma~\ref{lem:pt-critical}: strict monotonicity and the
uniqueness of the zero of $\kappa-1$ follow from $\kappa(\dexp)=1$ and
$\kappa(t)\le(5/2)^{-(t-s)}\kappa(s)$, which gives $\kappa(s)\ge(5/2)^{\dexp-s}>1$
for $s<\dexp$ and $\kappa(s)\le(5/2)^{-(s-\dexp)}<1$ for $s>\dexp$. In (a), the
inequality is Lemma~\ref{lem:pt-upper} and attainment is
Proposition~\ref{prop:pt-realization}. Finally $\dexp=\zeta/(1-\zeta)$ gives
$\zeta=\dexp/(1+\dexp)$.
\end{proof}

The theorem is uniform in the only sense that applies here: it has no parameters
beyond the fixed numbers $5/2$, $5$ and $\gamma$ of Definition~\ref{def:price-space},
and the constants $K$ and $c$ of Lemmas~\ref{lem:pt-count} and~\ref{lem:pt-critical}
are absolute. Section~\ref{sec:pt-recovery} uses $K$ to recover the
branching probabilities; Section~\ref{sec:pt-antichain} sharpens the counting
estimate to a bound for arbitrary antichains.

\subsection{Recovering the branching probabilities}
\label{sec:pt-recovery}

The variational principle says that a maximizer exists, but a maximizing pair
$(\nu,q)$ is defined only through the abstract problem, and its branching
probabilities $q_i$ are Borel functions that are determined only up to
$\nu$-null sets. We now show that $q$ is determined by the geometry of the trees
alone, by an explicit formula that involves no measure. Put $\ptL=\ptL_{\dexp}$.
For $0<\varepsilon<1$ and $z=1-\varepsilon$ define
\[
 f_\varepsilon=\varepsilon\sum_{j\ge0}z^{\,j}\,\ptL^j\one,\qquad
 Q_{\varepsilon,i}(x)=\frac{r_i(x)^{-\dexp}\,f_\varepsilon(T_ix)}{(\ptL f_\varepsilon)(x)}
 \quad(i=0,1).
\]
The function $f_\varepsilon$ is an \emph{Abel mean} of the sums of prices to the
power $-\dexp$ over levels; $Q_{\varepsilon}$ is the branching law of the
chain that moves to a child with probability proportional to
$r_i^{-\dexp}f_\varepsilon$ evaluated at the child, and $f_\varepsilon\to f$
in a sense made precise below plays the role of a ground state of $\ptL$.

\begin{theorem}[Recovery and stability]\label{thm:pt-recovery}
Let $K=(5/\gamma)^{\dexp}$ be the constant of Lemma~\ref{lem:pt-count}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $f_\varepsilon$ is continuous, $\varepsilon\le f_\varepsilon\le K$,
 $\ptL f_\varepsilon=(f_\varepsilon-\varepsilon)/(1-\varepsilon)$, and
 $Q_{\varepsilon,0}+Q_{\varepsilon,1}=1$ with $Q_{\varepsilon,i}$ continuous.
\item For every stationary pair $(\nu,q)$ with loss $\delta=\dexp\,l-h\ge0$,
 \[
   \int\sum_i|q_i-Q_{\varepsilon,i}|\,\dd\nu\le\sqrt{2\big(\delta-\log(1-\varepsilon)\big)} .
 \]
\item For every maximizing pair, $\int f_\varepsilon^{-1}\,\dd\nu\le1$, and
 $Q_{2^{-j},i}\to q_i$ both in $L^1(\nu)$ and $\nu$-almost everywhere as
 $j\to\infty$.
\item The Borel function $f=\limsup_{j\to\infty}f_{2^{-j}}\colon\ptX\to[0,K]$ does
 not depend on any measure, and for every maximizing pair: $f>0$ $\nu$-almost
 everywhere, $\int f^{-1}\,\dd\nu\le1$, $\log f\in L^1(\nu)$ with
 $\int\log f\,\dd\nu\ge0$, and
 \[
   q_i(x)\,f(x)=r_i(x)^{-\dexp}f(T_ix)\qquad(i=0,1),\quad\nu\text{-almost everywhere}.
 \]
 The exceptional null set may depend on the pair.
\item Conversely, if a stationary pair $(\nu,q)$ satisfies $f>0$ $\nu$-almost
 everywhere and $q_if=r_i^{-\dexp}f\circ T_i$ $\nu$-almost everywhere on the set
 $\{q_i>0\}$ for $i=0,1$, then it is maximizing.
\end{enumerate}
\end{theorem}

Part (d) is the statement that matters for later sections: the branching
probabilities of every maximizer are given, almost everywhere, by the
\emph{same} formula $q_i=r_i^{-\dexp}f(T_ix)/f(x)$, with a fixed
function $f$ built from the transfer operator; and (e) says that this formula
characterizes the maximizers among stationary pairs.

\paragraph{Abel means as approximate eigenfunctions.}
If the transfer operator had a continuous positive eigenfunction $\varphi$,
$\ptL\varphi=\varphi$, then $Q_i=r_i^{-\dexp}\varphi(T_ix)/\varphi(x)$ would be
a probability vector and one would ask that $q=Q$. Here an eigenfunction in
$C(\ptX)$ with positive infimum is not available: $\ptL^j\one$ grows like $j$ at
worst and need not converge, since $\kappa(\dexp)=1$ is a critical value and the
orbit closure of one tree need not carry a bounded eigenfunction. The
Abel means $f_\varepsilon$ are the approximate eigenfunctions that exist for
every $\varepsilon$, with defect $\ptL f_\varepsilon-f_\varepsilon=O(\varepsilon)$,
and the defect is exactly what the relative entropy of $q$ against $Q_\varepsilon$
measures. The observation is that for a stationary pair the relative entropy
$\int D(q\|Q_\varepsilon)\,\dd\nu$ equals the loss $\delta$ plus the average
defect, so that a maximizer ($\delta=0$) is forced to follow $Q_\varepsilon$ up to
an error that is summable along $\varepsilon=2^{-j}$.

\begin{proof}
\emph{(a).} Write $a_j=\ptL^j\one$ and $S_n=\sum_{j\le n}a_j\le K(n+1)$ by
\eqref{eq:pt-cumulative}. By Abel summation,
$\sum_jz^ja_j=(1-z)\sum_nz^nS_n\le K(1-z)\sum_n(n+1)z^n=K/\varepsilon$, so
$f_\varepsilon\le K$; also $f_\varepsilon\ge\varepsilon a_0=\varepsilon$, and in
fact $f_\varepsilon>\varepsilon$ because $a_1>0$. The series converges uniformly
since $a_j\le K(j+1)$, so $f_\varepsilon$ is continuous and may be differentiated
termwise under $\ptL$:
\[
 \ptL f_\varepsilon=\varepsilon\sum_{j\ge0}z^j\,a_{j+1}=\frac{\varepsilon}{z}
 \Big(\sum_{j\ge0}z^ja_j-1\Big)=\frac{f_\varepsilon-\varepsilon}{z}>0 .
\]
The vector $(Q_{\varepsilon,i})$ sums to one by the definition of $\ptL$, and is
continuous because the denominator is positive.

\emph{(b).} Let $(\nu,q)$ be a stationary pair. By the definition of
$Q_\varepsilon$, $\log Q_{\varepsilon,i}=-\dexp\log r_i+\log f_\varepsilon\circ T_i-\log\ptL f_\varepsilon$.
Since $\log f_\varepsilon$ is bounded and continuous, stationarity gives
$\int\sum_iq_i\log f_\varepsilon(T_ix)\,\dd\nu=\int\log f_\varepsilon\,\dd\nu$, hence
\begin{equation}\label{eq:pt-defect}
 \int D(q\,\|\,Q_\varepsilon)\,\dd\nu=\int\sum_iq_i\log\frac{q_i}{Q_{\varepsilon,i}}\,\dd\nu
 =\delta+\int\log\frac{\ptL f_\varepsilon}{f_\varepsilon}\,\dd\nu ,
\end{equation}
where $D$ is the relative entropy. By (a), $\ptL f_\varepsilon/f_\varepsilon=(1-\varepsilon/f_\varepsilon)/z\le1/z$,
so the right side is at most $\delta-\log(1-\varepsilon)$. By Pinsker's inequality,
$\sum_i|q_i-Q_{\varepsilon,i}|\le\sqrt{2D(q\|Q_\varepsilon)}$ pointwise, and by
Jensen $\int\sqrt{2D}\,\dd\nu\le\sqrt{2\int D\,\dd\nu}$.

\emph{(c).} Let $\delta=0$. The left side of \eqref{eq:pt-defect} is
nonnegative, so $\int\log(\ptL f_\varepsilon/f_\varepsilon)\,\dd\nu\ge0$. Put
$t=\varepsilon/f_\varepsilon\in(0,1)$. The function
$\varphi(t)=z\log(1-t)-z\log z-\varepsilon+t$ has $\varphi(\varepsilon)=0$ and
$\varphi'(t)=(\varepsilon-t)/(1-t)$, so $\varphi\le0$, that is
$z\log(\ptL f_\varepsilon/f_\varepsilon)\le\varepsilon(1-1/f_\varepsilon)$.
Integrating, $0\le\varepsilon\big(1-\int f_\varepsilon^{-1}\,\dd\nu\big)$. Next,
for $\varepsilon\le1/2$ we have $-\log(1-\varepsilon)\le2\varepsilon$, so by
Pinsker, $\int\|q-Q_\varepsilon\|_1^2\,\dd\nu\le2\int D\,\dd\nu\le4\varepsilon$. With
$\varepsilon_j=2^{-j}$ the sum $\sum_j\int\|q-Q_{\varepsilon_j}\|_1^2\,\dd\nu$ is
finite, hence $\sum_j\|q-Q_{\varepsilon_j}\|_1^2<\infty$ almost everywhere and
$Q_{\varepsilon_j}\to q$ almost everywhere. Convergence in $L^1$ is (b).

\emph{(d).} The function $f$ is a limsup of continuous functions, hence Borel,
and $0\le f\le K$. Let a maximizing pair be given and put
$A=\liminf_j1/f_{\varepsilon_j}$, so that $A\ge1/K$ and $f=1/A$ with the
convention $1/\infty=0$. By Fatou's lemma and (c), $\int A\,\dd\nu\le1$. So $A<\infty$
almost everywhere, that is $f>0$ almost everywhere and $\int f^{-1}\,\dd\nu\le1$.
From $1-1/f\le\log f\le\log K$ we get $\log f\in L^1(\nu)$ and
$\int\log f\,\dd\nu\ge1-\int f^{-1}\,\dd\nu\ge0$. For the branching identity fix
$i$ and a point $x$ at which $Q_{\varepsilon_j,i}(x)\to q_i(x)$. By (a) and the
definition of $Q$,
\[
 Q_{\varepsilon_j,i}(x)\,\frac{f_{\varepsilon_j}(x)-\varepsilon_j}{1-\varepsilon_j}
 =r_i(x)^{-\dexp}f_{\varepsilon_j}(T_ix).
\]
Take $\limsup_j$. On the right it is $r_i(x)^{-\dexp}f(T_ix)$ by the definition of
$f$ at the point $T_ix$. On the left, the factor $Q_{\varepsilon_j,i}(x)$ converges to
$q_i(x)\ge0$ and the other factor is bounded, so the $\limsup$ equals $q_i(x)\,f(x)$
(if $q_i(x)=0$ both are $0$). By (c) this applies to $\nu$-almost every $x$.

\emph{(e).} Let $u=\log f$ and let $G$ be the set of $x$ with $f(x)>0$ and, for each
$i$ with $q_i(x)>0$, $q_if(x)=r_i^{-\dexp}f(T_ix)$; $\nu(G)=1$. For $x\in G$ and $q_i(x)>0$
the identity forces $f(T_ix)\in(0,\infty)$, and taking logarithms
$q_i(u(x)-u(T_ix))=-q_i\log q_i-\dexp\,q_i\log r_i=:B_i(x)$, which is a bounded
function; put $B_i=0$ if $q_i(x)=0$, where $q_i(u(x)-u(T_ix))$ is read as $0$.
Let $u_n$ be $u$ truncated to $[-n,n]$. Stationarity of the pair extends from
continuous to bounded Borel functions (both sides are finite measures), so
$\sum_i\int q_i\big(u_n(x)-u_n(T_ix)\big)\dd\nu=0$. The integrands converge
$\nu$-almost everywhere to $B_i$, and are bounded by $|B_i|$ because truncation
does not increase distances. By dominated convergence $\sum_i\int B_i\,\dd\nu=0$,
that is $h-\dexp\,l=0$. By Theorem~\ref{thm:variational}(a) the pair is
maximizing.
\end{proof}

Parts (a)--(c) are uniform: they involve no constant besides $K$, which is
absolute, and they do not require any property of the maximizer except
$\delta=0$. The potential $f$ in (d) specifies the branching law of a maximizer, and
Section~\ref{sec:pt-antichain} shows that on the closure of the supports of the
maximizers it is bounded above and below, so that both branches are used almost
surely.

\begin{remark}
Three things are \emph{not} claimed. The function $f$ need not be positive at
every point of $\ptX$, and the exceptional null set in (d) depends on the pair.
Nothing is asserted about uniqueness of the maximizer. And the converse (e) tests
only the edges that carry positive probability, whereas the identity in (d) holds
on all edges, including those with $q_i=0$, where it says that $f(T_ix)=0$ for
almost every such $x$; a stationary pair is not required to satisfy this on the
unused edges in order to be maximizing.
\end{remark}

\subsection{Antichains, the dual kernel and the Gibbs formula}
\label{sec:pt-antichain}

The counting lemma bounds the number of vertices below a price cutoff. For the
stationary chains we need more: a bound for sums over \emph{arbitrary}
antichains, because the first $n$ steps of a path form a level, but the stopping
times considered here need not. For $x\in\ptX$ put
\[
 \ptH(x)=\sup_{\mathcal A}\sum_{v\in\mathcal A}p_v(x)^{-\dexp},
\]
the supremum over all finite antichains $\mathcal A$ of words, the singleton
$\{\varnothing\}$ included; we call $\ptH(x)$ the \emph{capacity} of $x$. Let
\[
 \ptC=\Big(\frac{\lam}{(5/2)\gamma}\Big)^{\dexp}\approx1.769 .
\]

\begin{theorem}[Packing of antichains]\label{thm:antichain}
For every $x\in\ptX$ and every finite antichain $\mathcal A$ of words not
containing the empty word,
\begin{equation}\label{eq:pt-packing}
 \sum_{v\in\mathcal A}\Big(\frac{\lam\,p_{\ptpar(v)}(x)}{\gamma}\Big)^{-\dexp}\le1 .
\end{equation}
Consequently $1\le\ptH\le\ptC$ on $\ptX$. Moreover $\ptH$ is lower semicontinuous,
$\ptH=\max(1,\ptL\ptH)$ with $\ptL=\ptL_{\dexp}$, and $\ptH$ is the smallest function
$g\ge1$ with $\ptL g\le g$; it is the increasing limit of the continuous functions
$\ptH_0=\one$, $\ptH_{n+1}=\max(1,\ptL\ptH_n)$.
\end{theorem}

\paragraph{Grafting an antichain.}
For a level $\{|w|=n\}$ the sum of $p_w^{-\dexp}$ is $\ptL^n\one$, which the
counting lemma bounds by $K(n+1)$; for a general antichain the counting lemma
gives only a bound that grows with the depth of the antichain. The observation
is that an antichain can be \emph{copied}. If we keep the strict ancestors of an
antichain and graft a rescaled copy of the same block at each of its designated
leaves, with the scale chosen so large that the surplus of the copy pays for the
pinning loss of Lemma~\ref{lem:pt-pinning}, then the surplus tests survive; the
copy roots of generation $n$ contribute $W^n$ to the sum of $p^{-\dexp}$, where
$W$ is the left side of \eqref{eq:pt-packing}, whereas the counting lemma allows
only linear growth in $n$. Hence $W\le1$.

\begin{proof}
Let $\mathcal A\not\ni\varnothing$ be a nonempty finite antichain in $x$ and let
$B$ be the set of strict ancestors of its elements. It is finite and rooted at
the root, and each $v\in\mathcal A$ is a child of an element of $B$ that is not
itself in $B$ (it is not a strict ancestor of another element of $\mathcal A$), so
the elements of $\mathcal A$ are leaves of the current tree of $B$. Put
$s_v=\lam p_{\ptpar(v)}/\gamma$ for $v\in\mathcal A$.

\emph{Grafting.} Let $\tau_0$ be the price tree on $B$ with the prices of $x$.
Given $\tau_n$, each of its generation-$n$ copies $c$ (with prices $\sigma_cp_w$,
$w\in B$, so that its root price is $\sigma_c$) has designated leaves $v'$,
one for each $v\in\mathcal A$. Replace each by a new copy of $B$ with scale
$\sigma_cs_v$, which is $\lam/\gamma$ times the price of the parent of $v'$.
This gives $\tau_{n+1}$. All the prices of $\tau_n$ increase along paths, the
edge ratios inside copies are those of $x$ (at least $5/2$), and the connecting
ratios are $\lam/\gamma>7$. The tree $\tau_n$ is finite and is allowed to
violate the upper bound $5$ on ratios.

\emph{Claim 1: $\ptsur_S(p)\ge\gamma$ for every nonempty set $S$ of splits of
$\tau_n$ rooted at the root.} We argue by induction on the number $N$ of copies
of generation $\ge1$ that $S$ meets. If $N=0$ then $S\subset B$ and the claim is
condition (b) of Definition~\ref{def:price-space} at the root of $x$. If $N\ge1$,
choose a copy $c$ met by $S$ of maximal generation, with root $v'$ and parent
$u$, and put $A=S\cap c$, $R=S\setminus A$. Since $S$ is rooted, $A$ is rooted
at $v'$ and $R$ is rooted at the root with $u\in R$ and $v'$ a leaf of its
current tree. All prices of $A$ exceed $p_u$, so Lemma~\ref{lem:pt-pinning}(i),(ii)
apply and give $\pressure_{R\cup A}\ge\pressure_A+\pressure_R-\lam p_u$, that is
\[
 \ptsur_S\ \ge\ \ptsur_A+\ptsur_R-\lam p_u .
\]
Now $A$ is a rooted subset of a rescaled copy of $B\subset x$, so by condition
(b) for $x$ and homogeneity $\ptsur_A\ge\gamma\,\sigma_cs_v=\lam p_u$. Therefore
$\ptsur_S\ge\ptsur_R$, and $R$ meets fewer copies, so $\ptsur_R\ge\gamma$ by induction.

\emph{Claim 2: growth.} Let $m_0=\max_{w\in B}p_w$. Prices of generation-$g$
copies are at most $m_0^{g+1}(\lam/\gamma)^g$, so the largest price in $\tau_n$ is
at most $e^{c_1(n+1)}$ with $c_1$ depending on $(x,\mathcal A)$ only. By Claim~1
and Lemma~\ref{lem:pt-count}, at most $(R/\gamma)^{\dexp}$ vertices of $\tau_n$
have price $\le R$. Splitting the vertices of $\tau_n$ into shells
$[e^m,e^{m+1}]$, each shell contributes at most $(e/\gamma)^{\dexp}$ to
$\sum_vp_v^{-\dexp}$, so
\[
 \sum_{v\in\tau_n}p_v^{-\dexp}\le c_2\,(n+1).
\]

\emph{Claim 3: lower bound and conclusion.} The roots of the generation-$n$
copies are vertices of $\tau_n$ and their prices are the products
$s_{v_1}\cdots s_{v_n}$, $(v_1,\dots,v_n)\in\mathcal A^n$, so their contribution is
$W^n$ with $W=\sum_{v\in\mathcal A}s_v^{-\dexp}$. Hence $W^n\le c_2(n+1)$ for all
$n$, so $W\le1$. This is \eqref{eq:pt-packing}. Since $p_v\ge(5/2)p_{\ptpar(v)}$,
\[
 \sum_{v\in\mathcal A}p_v^{-\dexp}\le\Big(\frac52\Big)^{-\dexp}
 \Big(\frac\lam\gamma\Big)^{\dexp}\sum_{v\in\mathcal A}s_v^{-\dexp}\le\ptC,
\]
and the singleton $\{\varnothing\}$ gives $1\le\ptC$. So $1\le\ptH\le\ptC$.

\emph{The recursion.} A nonempty antichain not containing the root is a disjoint
union $i\mathcal A_i$ of antichains of the two subtrees (one possibly empty), and
$p_{iv}(x)=r_i(x)\,p_v(T_ix)$; taking suprema over the two parts independently,
$\sup_{\mathcal A\not\ni\varnothing}\sum_{v\in\mathcal A}p_v^{-\dexp}=\ptL\ptH(x)$
(the supremum is unchanged if the empty antichain is excluded, because
$\ptH\ge1$ in both subtrees and adding elements only increases the sum). Hence
$\ptH=\max(1,\ptL\ptH)$. Each sum $\sum_{v\in\mathcal A}p_v^{-\dexp}$ is
continuous in $x$, so $\ptH$, a supremum of continuous functions, is lower
semicontinuous. Let $\ptH_n$ be the supremum over antichains of depth at most
$n$; then $\ptH_0=\one$, $\ptH_{n+1}=\max(1,\ptL\ptH_n)$, each $\ptH_n$ is
continuous, and $\ptH_n\uparrow\ptH$ because every finite antichain has finite
depth. If $g\ge1$ and $\ptL g\le g$, then $g\ge\ptH_n$ implies
$g\ge\max(1,\ptL g)\ge\max(1,\ptL\ptH_n)=\ptH_{n+1}$ since $\ptL$ is monotone; so
$g\ge\ptH$. \end{proof}

The uniformity obtained is complete: the bound $\ptC$ is absolute and holds on
all of $\ptX$, not only on the support of a maximizer. It is used in the next
theorem to turn the capacity into a Gibbs formula.

\begin{remark}[What the proof uses]\label{rem:pt-packing-finite}
Of the tree $x$ the proof used only that its edge ratios are at least $5/2$ (the upper
bound $5$ never entered, and the connecting ratios $\lam/\gamma$ of the grafted trees
exceed it anyway) and that $\ptsur_S\ge\gamma$ for every nonempty finite set $S$ of
splits rooted at the root, which has price one. The counting lemma was applied to the
grafted trees, which are finite price trees with ratios at least $5/2\ge\cone$. So
\eqref{eq:pt-packing}, and with it $\sum_{v\in\mathcal A}p_v^{-\dexp}\le\ptC$, hold in
the same way for every finite or infinite price tree with root price one, all ratios at
least $5/2$ and these root tests, and for every finite antichain $\mathcal A$ of its
vertices that does not contain the root; in particular for antichains of the splits of
a finite price competitor, whose ratios may exceed five.
\end{remark}

\paragraph{The dual kernel.}
Since $1\le\ptH\le\ptC$, the quantities
\[
 \ptQ_i(x)=\frac{r_i(x)^{-\dexp}\,\ptH(T_ix)}{(\ptL\ptH)(x)}\quad(i=0,1),\qquad
 e(x)=\log\frac{\ptH(x)}{(\ptL\ptH)(x)}\ \ge0,
\]
are Borel functions, with $\ptQ_0+\ptQ_1=1$ and $\ptQ_i>0$; $e\ge0$ because
$\ptH\ge\ptL\ptH$. The kernel $\ptQ$ is a pointwise limit of continuous kernels
(use $\ptH_n$), but is not claimed to be continuous. Write $\KL(q\|\ptQ)=\sum_iq_i\log(q_i/\ptQ_i)$.

\begin{theorem}[Identity, maximizers and the Gibbs formula]\label{thm:pt-gibbs}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every stationary pair satisfies
 \[
   \dexp\,l-h=\int\Big(e(x)+\KL\big(q(x)\,\|\,\ptQ(x)\big)\Big)\dd\nu(x).
 \]
\item Hence the maximizing pairs are exactly the pairs $(\nu,\ptQ)$ with $\nu$ an
 invariant probability of the kernel $\ptQ$ (that is, $\nu=\sum_i(T_i)_*(\ptQ_i\nu)$)
 and $\nu(\{\ptL\ptH=\ptH\})=1$.
\item For every maximizing pair and $\nu$-almost every $x$, simultaneously for all
 finite words $w$, the probability of the path $w$ from $x$ under the chain,
 $\mathbb P_x[w]=\prod_jq_{w_j}(T_{w_1\cdots w_{j-1}}x)$, is
 \[
   \mathbb P_x[w]=p_w(x)^{-\dexp}\,\frac{\ptH(T_wx)}{\ptH(x)} ,
 \]
 so that $\ptC^{-1}\le\mathbb P_x[w]\,p_w(x)^{\dexp}\le\ptC$. In particular
 $q_i\ge5^{-\dexp}/\ptC>0.23$ almost surely: both branches are used.
\item Let $Y$ be the closure of the union of the supports of all maximizing
 laws. Then $Y$ is compact, $T_0Y\cup T_1Y\subset Y$, and
 $\ptC^{-1}\le\ptL^j\one\le\ptC$ on $Y$ for all $j\ge0$; the upper bound holds on all of
 $\ptX$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $(\nu,q)$ be stationary. The function $\log\ptH$ is Borel and takes values
in $[0,\log\ptC]$; stationarity extends from continuous to bounded Borel functions,
so $\int\sum_iq_i\log\ptH(T_ix)\,\dd\nu=\int\log\ptH\,\dd\nu$. Expanding
$\KL$ with $\log\ptQ_i=-\dexp\log r_i+\log\ptH\circ T_i-\log\ptL\ptH$ gives
\[
 \int\KL(q\|\ptQ)\,\dd\nu=-h+\dexp\,l-\int\log\ptH\,\dd\nu+\int\log\ptL\ptH\,\dd\nu
 =\dexp\,l-h-\int e\,\dd\nu .
\]
(b) Both terms in (a) are nonnegative, so $\dexp\,l-h=0$ forces $e=0$ and
$q=\ptQ$ $\nu$-almost everywhere, which gives the description of the maximizers;
conversely such a pair has $\dexp\,l-h=0$.

(c) Since $\ptQ_i\ge5^{-\dexp}/\ptC$ on $\{e=0\}$ (there $\ptL\ptH=\ptH\le\ptC$ and
$\ptH\circ T_i\ge1$), the stationarity relation gives
$(T_i)_*\nu\le\ptC5^{\dexp}(T_i)_*(q_i\nu)\le\ptC5^{\dexp}\nu$, so the image of a
$\nu$-null set under preimage by $T_i$ is null. Let $N$ be the null set where
$e\ne0$ or $q\neq\ptQ$. Then $\bigcup_{u}T_u^{-1}N$, over all finite words $u$, is
null, and for $x$ outside it every point $T_ux$ lies in $\{e=0,\,q=\ptQ\}$. For such
$x$,
\[
 \mathbb P_x[w]=\prod_{j}\frac{r_{w_j}^{-\dexp}\,\ptH(T_{w_1\cdots w_j}x)}{\ptL\ptH(T_{w_1\cdots w_{j-1}}x)}
 =p_w(x)^{-\dexp}\frac{\ptH(T_wx)}{\ptH(x)},
\]
because $\ptL\ptH=\ptH$ at the intermediate points and the product of the ratios
$r_{w_j}$ is $p_w(x)$. The comparison constants follow from
$1\le\ptH\le\ptC$ (Theorem~\ref{thm:antichain}).

(d) Summing (c) over $|w|=j$ gives $1\le\ptC\,\ptL^j\one(x)$ and
$1\ge\ptC^{-1}\ptL^j\one(x)$ for $\nu$-almost every $x$. As $\ptL^j\one$ is continuous,
these bounds hold on the support of $\nu$, hence on $Y$. The upper bound holds on
$\ptX$ because $\{|w|=j\}$ is an antichain, so $\ptL^j\one\le\ptH\le\ptC$. By (c),
$(T_i)_*(q_i\nu)\le\nu$ with $q_i\ge c>0$ almost surely, so if $x\in\operatorname{supp}\nu$ and
$V$ is an open neighbourhood of $T_ix$, then $\nu(T_i^{-1}V)>0$ and
$\nu(V)\ge c\,\nu(T_i^{-1}V)>0$; thus $T_i(\operatorname{supp}\nu)\subset
\operatorname{supp}\nu$, and by continuity of $T_i$ the same holds for $Y$.
\end{proof}

The theorem identifies the flow of Section~\ref{sec:pt-space} with an object on
$\ptX$: a maximizer assigns to the cylinder $w$ the probability
$p_w^{-\dexp}\,\ptH(T_wx)/\ptH(x)$, which is comparable to $p_w^{-\dexp}$ with
constant $\ptC$. For two vertices on the same branch, this gives the
bound $\ptC^{-1}\le(m_w/m_v)(p_w/p_v)^{\dexp}\le\ptC$ for descendants $w$ of $v$.

\begin{proposition}[A harmonic version on $Y$]\label{prop:pt-harmonic}
Put $\ptG=\lim_{j\to\infty}\ptL^j\ptH$ (a decreasing limit). Then $\ptG$ is Borel,
$\ptL\ptG=\ptG$, $\ptG=\ptH$ $\nu$-almost surely for every maximizer, and
$\ptC^{-1}\le\ptG\le\ptC$ on $Y$. Consequently
$r_i^{-\dexp}\ptG(T_ix)/\ptG(x)$ is a probability kernel on $Y$, and every
invariant probability of this kernel on $Y$ is the first marginal of a maximizing
pair.
\end{proposition}

\begin{proof}
Since $\ptL\ptH\le\ptH$ and $\ptL$ is monotone, $\ptL^{j+1}\ptH\le\ptL^j\ptH\le\ptH\le\ptC$,
so the limit $\ptG$ exists, is Borel (a limit of lower semicontinuous functions), and
$\ptL\ptG=\lim\ptL^{j+1}\ptH=\ptG$ because $\ptL$ is a sum of two terms. On
$\ptX$, $\ptL^j\ptH\ge\ptL^j\one$, so $\ptG\ge\limsup_j\ptL^j\one\ge\ptC^{-1}$ on
$Y$ by Theorem~\ref{thm:pt-gibbs}(d). For a maximizer, let $N$ be the null set
of the proof of Theorem~\ref{thm:pt-gibbs}(c); for $x$ outside $\bigcup_uT_u^{-1}N$ one
shows by induction on $j$ that $\ptL^j\ptH(x)=\ptH(x)$, since
$\ptL^{j+1}\ptH(x)=\sum_ir_i^{-\dexp}\ptL^j\ptH(T_ix)=\sum_ir_i^{-\dexp}\ptH(T_ix)=\ptL\ptH(x)=\ptH(x)$.
Hence $\ptG=\ptH$ almost surely. The kernel $R_i=r_i^{-\dexp}\ptG(T_ix)/\ptG(x)$ is
positive and sums to $\ptL\ptG/\ptG=1$ on $Y$. If $\nu$ is an invariant
probability of $R$ with $\nu(Y)=1$, then, as in part (a) of
Theorem~\ref{thm:pt-gibbs} with $\log\ptG$ bounded Borel,
$h=-\int\sum_iR_i\log R_i\,\dd\nu=\dexp\,l-\int\sum_iR_i\log\ptG(T_ix)\,\dd\nu+\int\log\ptG\,\dd\nu=\dexp\,l$.
\end{proof}

\begin{corollary}[Undiscounted recovery]\label{cor:pt-cesaro}
For every maximizing pair, the Ces\`aro and Abel means
\[
 \lim_{n\to\infty}\frac1n\sum_{j<n}\ptL^j\one(x)\qquad\text{and}\qquad
 \lim_{\varepsilon\downarrow0}\varepsilon\sum_{j\ge0}(1-\varepsilon)^j\ptL^j\one(x)
\]
exist for $\nu$-almost every $x$ and in $L^p(\nu)$ for every $p<\infty$, and are
equal. If the pair is ergodic the common limit is $\ptH(x)\int\ptH^{-1}\dd\nu$. Every
Borel function $F$ with $\ptC^{-1}\le F\le\ptC$ on $Y$ and $\ptL F=F$ on $Y$ is
$\nu$-almost surely proportional to $\ptH$, for each ergodic maximizing pair.
\end{corollary}

\begin{proof}
Let $(X_j)$ be the stationary Markov chain on $\ptX$ with law $\nu$ at time $0$ and
transitions $x\mapsto T_ix$ with probability $q_i(x)=\ptQ_i(x)$. By
Theorem~\ref{thm:pt-gibbs}(c), for $\nu$-almost every $x$,
\[
 \ptL^j\one(x)=\sum_{|w|=j}p_w^{-\dexp}=\ptH(x)\sum_{|w|=j}\mathbb P_x[w]\,\ptH(T_wx)^{-1}
 =\ptH(x)\,\mathbb E\big[\ptH(X_j)^{-1}\mid X_0=x\big].
\]
The variables $\ptH(X_j)^{-1}\in[\ptC^{-1},1]$ are bounded and stationary, so by the
ergodic theorem their Ces\`aro means converge almost surely and in every $L^p$ to
a shift-invariant limit $\Phi$; by conditional dominated convergence the conditional
expectations given $X_0=x$ converge for almost every $x$ and in every $L^p(\nu)$.
This is the Ces\`aro statement. Abel convergence to the same limit follows from
the Ces\`aro statement by summation by parts. In the ergodic case $\Phi$ is the
constant $\int\ptH^{-1}\dd\nu$.

For the last assertion let $F$ be as stated. Then $\varphi=F/\ptH$ is bounded and
\[
 \sum_i\ptQ_i\,\varphi(T_ix)=\frac{\sum_ir_i^{-\dexp}F(T_ix)}{\ptH(x)}=\varphi(x)
\]
almost surely, so $\varphi(X_j)$ is a bounded martingale in the stationary chain.
Then $\mathbb E[(\varphi(X_1)-\varphi(X_0))^2]=\mathbb E\varphi(X_1)^2-\mathbb E\varphi(X_0)^2=0$
by stationarity, so $\varphi$ is invariant under the chain, hence $\nu$-almost surely
constant if the pair is ergodic.
\end{proof}

The Ces\`aro and Abel limits here are the \emph{undiscounted} versions of the
means $f_\varepsilon$ of Theorem~\ref{thm:pt-recovery}; they show that no
discounting is needed to recover the branch laws along the stationary chain, and
that $\ptH$, $\ptG$ and the potential $f$ of Theorem~\ref{thm:pt-recovery} agree up
to a constant factor almost surely on each ergodic component: by
Theorem~\ref{thm:pt-recovery}(d) and $q=\ptQ$ one has
$f(T_ix)/\ptH(T_ix)=f(x)/\ptH(x)$ almost surely, so $f/\ptH$ is invariant under the
chain. The assertion about harmonic functions concerns Borel functions, which is all
that the argument uses.

\subsection{Finite profiles of near-minimizers}
\label{sec:pt-finite}

The stationary laws describe infinite trees. A finite tree with $k$ leaves and
cost near $C_k$ is seen from a typical vertex at a bounded depth as a piece of
an infinite tree, and the question is which stationary laws occur as limits of
such views. We first show that finite trees can be completed to elements of
$\ptX$ in a standard way, then derive an exact identity for the defect of a
finite tree, and finally identify the set of limits.

\begin{lemma}[Gain of an insertion]\label{lem:pt-insert}
Let $A'$ be a nonempty set of splits rooted at some vertex, let $y\notin A'$ be a
vertex whose parent $z$ lies in $A'$, and put $A=A'\cup\{y\}$, $u=p_y\ge p=p_z$.
Then
\[
 \pressure_A-\pressure_{A'}\ \ge\ u\log\!\big(1+2e^{-\lam p/u}\big),
\]
so that $\ptsur_A-\ptsur_{A'}\ge u\big[\log(1+2e^{-\lam p/u})-1\big]$.
\end{lemma}

\begin{proof}
Let $\mu'$ attain $\pressure_{A'}$ and let $\eta$ denote the vector of differences
of the splits of $A'$ of price greater than $u$; it is a function of the bits and
does not involve the leaf $y$ of the current tree of $A'$. Write the weighted
entropy as the part from splits of price greater than $u$ plus, for each value
$\eta$, the value of the continuation over the splits of price at most $u$,
conditioned on $\eta$; the optimal law for $A'$ uses an optimal continuation for
$\mu'$-almost every $\eta$, with value $V_{\rm free}(\eta)$, in which the bit of the
leaf $y$ is a free piece. In $A$ keep the law of $\eta$ and use the optimal
continuation for $A$. By the reverse construction (Lemma~\ref{lem:reverse}), at the
step for $y$ both children of $y$ are free leaves, the continuation after the step
has value $V_{\rm free}(\eta)$ if $D_y=0$ and $V_{\rm fixed}(\eta)$ otherwise, and
the best value of the step is
\[
 \max_q\big[u\,H(q,\tfrac{1-q}2,\tfrac{1-q}2)+q\,V_{\rm free}+(1-q)V_{\rm fixed}\big]
 =V_{\rm fixed}+u\log\big(2+e^{\mathcal A/u}\big),
\]
with $\mathcal A=V_{\rm free}-V_{\rm fixed}$. The gain over $A'$ is therefore
$u\log(2+e^{\mathcal A/u})-\mathcal A=u\log(1+2e^{-\mathcal A/u})$. By
Lemma~\ref{lem:pt-advantage} (the bit of the leaf $y$ enters the remaining
differences only through ancestors of $y$, which have price at most $p$),
$0\le\mathcal A\le\lam p$, and the gain is at least $u\log(1+2e^{-\lam p/u})$.
Averaging over $\eta$ gives the claim.
\end{proof}

Since $\log(1+2\cdot2^{-1/5})=1.0084\ldots>1$, inserting a split whose price is five
times that of its parent increases the surplus.

\begin{lemma}[Standard extension]\label{lem:pt-extension}
Let $t$ be a finite price tree whose edge ratios lie in $[5/2,5]$, with root price
one, and such that $\ptsur_A(p)\ge\gamma p_v$ for every split $v$ of $t$ and every
nonempty set $A$ of splits of $t$ rooted at $v$. Let $x$ be the tree obtained by
making each leaf of $t$ a split and continuing below it, to infinity, with
edge ratio exactly $5$. Then $x\in\ptX$, and $\ptH(T_yx)=1$ for every leaf $y$ of
$t$.
\end{lemma}

\begin{proof}
Condition (a) holds. For (b), let $v$ be a vertex of $x$ and $A$ a finite set rooted
at $v$; we induct on $|A|$. If $A=\{v\}$ then $\ptsur_A=p_v\log3-p_v=\gamma p_v$.
Let $|A|\ge2$. If every element of $A$ is a split of $t$, the claim is the
hypothesis. Otherwise let $y$ be an element of $A$ that is not a split of $t$ and
has maximal depth among such elements. All descendants of a vertex that is not a
split of $t$ are again not splits of $t$, so $y$ has no child in $A$, and
$y\ne v$ (if $y=v$, all of $A$ would consist of descendants of $v$ and the deepest
element would be a deeper non-split). Let $z$ be the parent of $y$, in $A$. Every
vertex of $x$ that is not a split of $t$ has price exactly five times that of its
parent, so $p_y=5p_z$, and Lemma~\ref{lem:pt-insert} gives, with $A'=A\setminus\{y\}$
(rooted at $v$),
\[
 \ptsur_A-\ptsur_{A'}\ge p_y\big[\log(1+2e^{-\lam/5})-1\big]>0,
\]
so $\ptsur_A\ge\ptsur_{A'}\ge\gamma p_v$ by induction. Hence $x\in\ptX$. Finally,
for a leaf $y$ of $t$ the tree $T_yx$ has all edge ratios equal to $5$; a finite
antichain $\mathcal A$ in it satisfies $\sum_{v\in\mathcal A}5^{-\dexp|v|}\le
\sum_{v\in\mathcal A}2^{-|v|}\le1$, because $5^{\dexp}>2$ (equivalently
$\dexp>\log2/\log5\approx0.431$) and the lengths of an antichain satisfy Kraft's
inequality. So $\ptH(T_yx)=1$.
\end{proof}

\paragraph{Price competitors and their defect.}
A \emph{price competitor} is a finite price tree $t$ with $k\ge2$ leaves satisfying
the hypotheses of Lemma~\ref{lem:pt-extension}; its \emph{standard extension} is the
tree $x=x(t)\in\ptX$ of that lemma. The trees of \ref{it:pt-balanced} (normalized to
root price one) and all finite truncations of elements of $\ptX$ are price
competitors. If the root price is rescaled to $1/\gamma$, let
$C'=\sum_vp_v$ be the cost of $t$ over its $k-1$ splits. Attach to the leaves $y$
of $t$ positive masses $m_y$ with $\sum_ym_y=1$, let $m_v=\sum_{y\ \text{below}\ v}m_y$
and let $b_v=(m_{v0}/m_v,m_{v1}/m_v)$ for a split $v$. Define the \emph{defect}
\[
 \mathcal D=\sum_{v\ \mathrm{split}}m_v\Big(e(T_vx)+\KL\big(b_v\,\|\,\ptQ(T_vx)\big)\Big)\ \ge0 .
\]

\begin{proposition}[The defect identity]\label{prop:pt-defect}
With prices $p_w$ in the root normalization one and $p_y$ the price in $x$ of a leaf
$y$ of $t$ (so $p_y=5p_{\ptpar(y)}$),
\begin{equation}\label{eq:pt-finite}
 \mathcal D=\sum_ym_y\log m_y+\dexp\sum_ym_y\log p_y+\log\ptH(x).
\end{equation}
For uniform masses $m_y=1/k$ put $J=\log\big(k^{-1}\sum_yp_y\big)-k^{-1}\sum_y\log p_y\ge0$ and
$B=\sum_yp_{\ptpar(y)}\big/\sum_{v}p_v$, so $8/5\le B\le2$. Then
\begin{equation}\label{eq:pt-prefactor}
 \dexp\log\frac{C'}{k^{\alpha}}=\mathcal D+\dexp\,J-\log\ptH(x)-\dexp\log(5\gamma B).
\end{equation}
\end{proposition}

\begin{proof}
Using $\log\ptQ_i=-\dexp\log r_i+\log\ptH\circ T_i-\log\ptL\ptH$ and $b_{v}$, at a split
$v$ with $x_v=T_vx$,
\begin{align*}
 m_v\big(e(x_v)+\KL(b_v\|\ptQ(x_v))\big)&=m_v\log\ptH(x_v)+\sum_im_{vi}\log\frac{m_{vi}}{m_v}\\
 &\quad+\dexp\sum_im_{vi}\log r_i(x_v)-\sum_im_{vi}\log\ptH(T_ix_v),
\end{align*}
the terms $\pm m_v\log\ptL\ptH(x_v)$ cancelling. Sum over the splits. Because
$m_v=m_{v0}+m_{v1}$ and $T_ix_v=x_{vi}$, each of the three families telescopes along the
tree: $\sum_vm_v\log\ptH(x_v)-\sum_{u\ne\text{root}}m_u\log\ptH(x_u)=\log\ptH(x)-
\sum_ym_y\log\ptH(T_yx)=\log\ptH(x)$ by Lemma~\ref{lem:pt-extension};
$\sum_v\sum_im_{vi}\log(m_{vi}/m_v)=\sum_ym_y\log m_y$ (since $m_{\rm root}=1$); and
$\sum_v\sum_im_{vi}\log r_i(x_v)=\sum_{u\ne\rm root}m_u\log p_u-\sum_vm_v\log p_v=\sum_ym_y\log p_y$
(since $p_{\rm root}=1$). This is \eqref{eq:pt-finite}.

For uniform masses the first term is $-\log k$ and, with
$\sum_yp_y=:S$, the second is $\dexp\log(S/k)-\dexp J$. Each split has two child
slots; a leaf occupies one slot at its parent, and each non-root split occupies one
slot at its parent, so $\sum_yp_{\ptpar(y)}=2\sum_vp_v-\sum_{v\ne{\rm root}}p_{\ptpar(v)}$ and
the last sum is between $0$ and $\tfrac25\sum_vp_v$ because ratios are at least $5/2$.
Thus $B\in[8/5,2]$. Since $p_y=5p_{\ptpar(y)}$ we get $S=5B\sum_vp_v=5\gamma BC'$ (the
cost after rescaling the root to $1/\gamma$ is $\sum_vp_v/\gamma$). Substituting,
$\mathcal D=-\log k+\dexp\log(5\gamma BC'/k)-\dexp J+\log\ptH(x)$, and
$-\log k-\dexp\log k=-\dexp\alpha\log k$ because $\dexp\alpha=1+\dexp$, which is
\eqref{eq:pt-prefactor}.
\end{proof}

By \eqref{eq:pt-prefactor}, since $0\le\log\ptH\le\log\ptC$ and $B$ is bounded, a
bounded cost ratio $C'/C_k$ (that is, $C'\ll k^\alpha$ by \ref{it:pt-order}) is
\emph{equivalent} to the boundedness of $\mathcal D+\dexp J$, and both terms are
nonnegative. The prefactor of a minimizing tree is therefore not governed by the
defect alone: the endpoint dispersion $J$ and the boundary terms enter too.

\begin{lemma}[Defect with unequal masses]\label{lem:pt-weighted}
Let $t$ be a price competitor with $k$ leaves and cost $C'$, with leaf masses $m_y$
satisfying $m_y\le\mu/k$ for all $y$, for some $\mu\ge1$. Then
\[
 \mathcal D\ \le\ \dexp\log\frac{C'}{k^{\alpha}}+(1+\dexp)\log\mu+\dexp\log(10\gamma)+\log\ptC .
\]
\end{lemma}

\begin{proof}
Start from \eqref{eq:pt-finite}, which holds for arbitrary masses, and use
$\log\ptH(x)\le\log\ptC$. First, $\sum_ym_y\log m_y\le\log\max_ym_y\le\log(\mu/k)$. Second, the
price $p_y$ of a leaf in $x$ is $5p_{\ptpar(y)}$ and a split is the parent of at most two leaves, so
$\sum_yp_y\le10\sum_vp_v=10\gamma C'$ (the root price being one, the cost $C'$ is
$\sum_vp_v/\gamma$). By Jensen's inequality for the concave function $\log$,
\[
 \sum_ym_y\log p_y\le\log\Big(\sum_ym_yp_y\Big)\le\log\Big(\frac{\mu}{k}\,10\gamma C'\Big).
\]
Adding, $\mathcal D\le\log(\mu/k)+\dexp\log(10\gamma\mu C'/k)+\log\ptC$, and
$-(1+\dexp)\log k+\dexp\log C'=\dexp\log(C'/k^{\alpha})$ because $\dexp\alpha=1+\dexp$.
\end{proof}

\paragraph{Occupation measures.}
Let $t$ be a competitor with positive leaf masses $m=(m_y)$, $\sum_ym_y=1$, and
$m_v=\sum_{y\ \mathrm{below}\ v}m_y$; for uniform masses $m_y=1/k$. Sample a leaf $y$ with
probability $m_y$, follow its path from the root, and record at each of the first $j$ steps
(or until the path reaches a leaf, whichever comes first) the pair (current subtree of the
standard extension $x_v=T_vx$, chosen bit). Let $\Pi_j(t;m)$ be the expectation of the
Ces\`aro average of these records, the measure on $\ptX\times\{0,1\}$
\[
 \Pi_j(t;m)=\frac1j\sum_{v\ \mathrm{split},\ |v|<j}\ \sum_{i\in\{0,1\}}m_{vi}\,\delta_{(x_v,i)} .
\]
Its mass is at least $1-\varepsilon_j$, where $\varepsilon_j$ is the total mass of the
leaves of depth less than $j$; for uniform masses $\varepsilon_j\le2^j/k$, since at most $2^j$
leaves have depth less than $j$. We write $\Pi_j(t)$ for uniform masses. When $t$ is random
(chosen independently of the uniform leaf) we average. Let $\mathcal M$ denote the set
of joint laws $\nu(\dd x)\,q_i(x)$ of maximizing pairs. For a finite measure $\Pi$ on
$\ptX\times\{0,1\}$ with first marginal $\nu$ and disintegration $\Pi(\dd x,i)=\nu(\dd x)q_i(x)$ we
write $l(\Pi)=\int\log r_{\mathrm{bit}}\,\dd\Pi=\int\sum_iq_i\log r_i\,\dd\nu$ and
$h(\Pi)=\int-\sum_iq_i\log q_i\,\dd\nu$ (the mass times the conditional entropy of the bit given the state).

\begin{proposition}[Occupation measures and the defect]\label{prop:pt-occupation}
Let $t$ be a price competitor with leaf masses $m$, defect $\mathcal D$, standard extension $x$,
and let $j\ge1$. Write $\Pi_j=\Pi_j(t;m)$ with first marginal $\nu_j$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item (\emph{Almost stationarity.}) For $g\in C(\ptX)$,
 $\big|\sum_i\int g(T_iy)\1_{\{i\}}(\mathrm{bit})\,\dd\Pi_j-\int g\,\dd\nu_j\big|\le3\|g\|_\infty/j$.
\item (\emph{Partial defect.}) $\dexp\,l(\Pi_j)-h(\Pi_j)\le(\mathcal D+\log\ptC)/j$.
\item (\emph{Limit points.}) Let $t_n$ be price competitors with leaf masses $m^{(n)}$, defects
 $\mathcal D_n$, and let $j_n\to\infty$ be integers such that $\varepsilon_{j_n}\to0$ and
 $\mathcal D_n/j_n\to0$. Then every weak limit point of $\Pi_{j_n}(t_n;m^{(n)})$ belongs to $\mathcal M$.
\end{enumerate}
\end{proposition}

The proof is the computation of Theorem~\ref{thm:pt-gibbs}(a) done on a finite
tree, where the boundary terms of the telescoping sums are bounded, together with the
upper semicontinuity of the conditional entropy used in the proof of
Proposition~\ref{prop:pt-realization}.

\begin{proof}
Write $x_u=T_ux$ for a vertex $u$ of $t$, $b_v=(m_{v0}/m_v,m_{v1}/m_v)$ and $H(b)=-\sum_ib_i\log b_i$.
By Lemma~\ref{lem:pt-extension}, $x\in\ptX$ and $\ptH(x_y)=1$ for every leaf $y$ of $t$.

(i) Both sums are finite sums over the vertices of $t$. Since $x_{vi}=T_ix_v$ and $m_v=m_{v0}+m_{v1}$,
\[
 \sum_i\int g(T_iy)\1_{\{i\}}\,\dd\Pi_j=\frac1j\sum_{|v|<j}\sum_im_{vi}g(x_{vi})=\frac1j\sum_{1\le|u|\le j}m_ug(x_u),
\]
the last sum over all vertices $u$ of $t$ (splits and leaves) with $1\le|u|\le j$, while
$\int g\,\dd\nu_j=\frac1j\sum_{|v|<j,\ v\ \mathrm{split}}m_vg(x_v)$. The difference is
$\frac1j\big(\sum_{|u|=j}m_ug(x_u)+\sum_{1\le|u|<j,\ u\ \mathrm{leaf}}m_ug(x_u)-g(x)\big)$, where the first sum is over
all vertices of depth $j$; its absolute value is at most $(1+\varepsilon_j+1)\|g\|_\infty/j\le3\|g\|_\infty/j$.

(ii) For a split $v$ put $e_v=e(x_v)$. Expanding $\log\ptQ_i=-\dexp\log r_i+\log\ptH\circ T_i-\log\ptL\ptH$ exactly as in
the proof of Proposition~\ref{prop:pt-defect}, the terms $\pm m_v\log\ptL\ptH(x_v)$ cancel and
\[
 m_v\big(e(x_v)+\KL(b_v\|\ptQ(x_v))\big)=m_v\log\ptH(x_v)-m_vH(b_v)+\dexp\sum_im_{vi}\log r_i(x_v)-\sum_im_{vi}\log\ptH(x_{vi}).
\]
Sum over the splits $v$ with $|v|<j$. The left sides are nonnegative and add up to at most $\mathcal D$ (the
sum over all splits). On the right, the terms $\log\ptH$ telescope: because $\ptH(x_y)=1$ at leaves,
\[
 \sum_{|v|<j}\Big(m_v\log\ptH(x_v)-\sum_im_{vi}\log\ptH(x_{vi})\Big)=\log\ptH(x)-\sum_{|u|=j,\ u\ \mathrm{split}}m_u\log\ptH(x_u)\ \ge\ -\log\ptC,
\]
since $0\le\log\ptH\le\log\ptC$ and $\sum_um_u\le1$. Hence
\[
 \dexp\sum_{|v|<j}\sum_im_{vi}\log r_i(x_v)-\sum_{|v|<j}m_vH(b_v)\ \le\ \mathcal D+\log\ptC .
\]
The first sum is $\dexp\,j\,l(\Pi_j)$. For the second, group the atoms of $\Pi_j$ by the state: several splits $v$ may have the same
$x_v=y$, and the conditional probability of the bit $i$ at $y$ is the weighted average of the $b_{v,i}$ with weights $m_v$.
By the concavity of $H$ this average has entropy at least the average of the entropies, so
$j\,h(\Pi_j)\ge\sum_{|v|<j}m_vH(b_v)$. This gives (ii).

(iii) The mass $M_n$ of $\Pi_{j_n}(t_n;m^{(n)})$ lies in $[1-\varepsilon_{j_n},1]$, so tends to $1$. By
compactness of $\ptX\times\{0,1\}$ every subsequence has a further subsequence along which
$\Pi_{j_n}$ converges weakly to a probability measure $\eta$. Let $\nu$ be its first marginal and
$\eta(\dd x,i)=\nu(\dd x)q_i(x)$ its disintegration. For $g\in C(\ptX)$ the function $(y,i)\mapsto g(T_iy)$ is continuous
on $\ptX\times\{0,1\}$, and so is $(y,i)\mapsto\log r_i(y)$. By (i), along the subsequence, $\int g\,\dd\nu=\sum_i\int q_i\,g\circ T_i\,\dd\nu$,
so $(\nu,q)$ is a stationary pair, and $l(\eta)=\lim l(\Pi_{j_n})$. The functional
$\eta\mapsto H_\eta(\mathrm{bit}\mid x)$ is upper semicontinuous on laws on $\ptX\times\{0,1\}$ (this was shown in the proof of
Proposition~\ref{prop:pt-realization}); applied to the normalized measures $\Pi_{j_n}/M_n$, and using $M_n\to1$,
$h(\nu,q)\ge\limsup h(\Pi_{j_n})$. By (ii) and the hypothesis,
\[
 h(\nu,q)\ \ge\ \limsup\big(\dexp\,l(\Pi_{j_n})-(\mathcal D_n+\log\ptC)/j_n\big)=\dexp\,l(\nu,q).
\]
By Theorem~\ref{thm:variational}(a), $h\le\dexp\,l$ for every stationary pair, so $h=\dexp\,l$ and the pair is maximizing. Thus $\eta\in\mathcal M$.
\end{proof}

\begin{theorem}[Limits of finite profiles]\label{thm:pt-finite-laws}
Fix $0<c<1/(\dexp\log5)$ and put $j=\lfloor c\log k\rfloor$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $t_k$ are price competitors with $k$ leaves and cost $C'_k=k^{\alpha+o(1)}$
 (in particular if $C'_k/C_k$ is bounded, or if $t_k$ is a minimizing tree as in
 \ref{it:pt-balanced}), then every weak limit point of $\Pi_j(t_k)$, with $j=\lfloor c\log k\rfloor$ and $k\to\infty$, belongs to $\mathcal M$.
\item Conversely every element of $\mathcal M$ is a limit of $\Pi_j(t_k)$ for price
 competitors $t_k$, possibly chosen at random independently of the uniform leaf,
 with $C'_k/C_k$ bounded; for an ergodic element a deterministic sequence $t_k$
 suffices.
\end{enumerate}
Thus the set of limits of occupation measures on competitors of bounded cost ratio is
exactly $\mathcal M$.
\end{theorem}

\paragraph{Controlling depth-$j$ defects from bounded cost.}
One would like to say that a near-minimizing tree, seen from a typical vertex, is
described by a maximizing stationary law because it nearly maximizes entropy per
unit cost. The obstacle is that near-optimality is a statement about a sum over
the whole tree, while the occupation measure looks at depths $\le j\approx c\log
k$ only, and that the stationary variational problem is blind to boundary terms. The
observation is the exact identity \eqref{eq:pt-finite}: the total defect of the
whole tree equals, up to the bounded terms $\log\ptH$ and $\dexp J$, the logarithm
of the cost ratio. A bounded (even $o(\log k)$-growing) defect then forces the
occupation measure at depth $j\sim c\log k$ to have defect $O(1/j)\to0$ per step.

\begin{proof}
(a) By \eqref{eq:pt-prefactor}, $\mathcal D\le\mathcal D+\dexp J=\dexp\log(C'_k/k^\alpha)+\log\ptH(x)+\dexp\log(5\gamma B)=o(\log k)$,
because $C'_k=k^{\alpha+o(1)}$, $\log\ptH\le\log\ptC$ and $B\le2$. Put $j=\lfloor c\log k\rfloor$; then
$j\to\infty$, $\mathcal D/j\to0$, and for uniform masses $\varepsilon_j\le2^j/k\le k^{c\lam-1}\to0$ since
$c\lam<\lam/(\dexp\log5)<1$ (recall $5^{\dexp}>2$). Proposition~\ref{prop:pt-occupation}(iii) gives the claim.

(b) Let $(\nu,\ptQ)$ be a maximizing pair and first suppose it ergodic. Fix a point
$x$ in a full-measure set on which Theorem~\ref{thm:pt-gibbs}(c) and the conclusions of
the ergodic theorem below hold. Put $\varpi_v=\mathbb P_x[v]$ for $|v|=j$; by
Theorem~\ref{thm:pt-gibbs}(c), $\varpi_v\ge\ptC^{-1}5^{-\dexp j}$ and, as
$c\dexp\log5<1$, $k\varpi_v\ge\ptC^{-1}k^{1-c\dexp\log5}\to\infty$ uniformly in $v$. Round
the numbers $k\varpi_v$ to positive integers $k_v$ with $\sum_vk_v=k$ and
$|k_v-k\varpi_v|\le1$, so $k_v\le2k\varpi_v$ for large $k$. Inside the tree
$T_vx\in\ptX$ take the $k_v-1$ cheapest splits (ties broken arbitrarily); because prices
increase along paths they form a rooted set, hence a finite truncation $t^{(v)}$ of
$T_vx$ with $k_v$ leaves, a price competitor. Let $P_v$ be the largest price used
(local normalization). Just after the insertion of that split the frontier consists of
$k_v$ vertices of price at least $P_v$ whose cylinder probabilities sum to one, each
at most $\ptC P_v^{-\dexp}$ by Theorem~\ref{thm:pt-gibbs}(c) applied to $T_vx$; so
$1\le k_v\ptC P_v^{-\dexp}$ and $P_v\le(\ptC k_v)^{1/\dexp}$. The local cost is at most
$k_vP_v\le\ptC^{1/\dexp}k_v^{\alpha}$. Let $t_k$ be the tree made of the complete binary
tree of depth $j$ with the $t^{(v)}$ attached at its leaves $v$ (with prices multiplied
by $p_v(x)$). By Theorem~\ref{thm:pt-gibbs}(c), $p_v^{\dexp}\le\ptC/\varpi_v$, so
$p_vk_v^\alpha\le\ptC^{1/\dexp}\varpi_v^{-1/\dexp}(2k\varpi_v)^\alpha\ll k^\alpha\varpi_v$,
using $\alpha-1/\dexp=1$, and summing over $v$ the attached parts cost $O(k^\alpha)$. The
prices on the top tree are controlled by those at level $j$: a vertex $u$ of depth
$n<j$ has $2^{j-n}$ descendants at level $j$ with prices at least $(5/2)^{j-n}p_u$,
so $\sum_{|u|<j}p_u\ll\sum_{|v|=j}p_v\le\sum_vp_vk_v^\alpha\ll k^\alpha$. Hence
$C'_k\ll k^\alpha$ and $C'_k/C_k$ is bounded by \ref{it:pt-order}. The tree $t_k$ is a
price competitor: its ratios lie in $[5/2,5]$ and its rooted surplus tests are those
of the infinite tree $x$ (all its subtrees are truncations of $x$ or of $T_vx$).

For the occupation measure, the uniform leaf of $t_k$ lies below $v$ with probability
$k_v/k$, which differs from $\varpi_v$ by at most $1/k$, so the law of its first $j$ steps
differs in total variation from the law of the stationary chain started at $x$ by at
most $2^j/k\to0$. A continuous test function $g(x,i)$ depending only on the first $b$
levels of the tree sees, at a step $n<j-b$, the same data in $t_k$ and in $x$, since
the first $j$ levels of $t_k$ coincide with those of $x$ and the standard extension
agrees with $x$ on those levels. Such functions are uniformly dense in $C(\ptX\times\{0,1\})$
(Stone--Weierstrass). It remains to see that
$\frac1j\sum_{n<j}\mathbb E_x[g(X_n,i_n)]\to\int g\,\dd\eta$ for $\nu$-almost every
$x$, where $\eta=\nu\otimes q$; this is the ergodic theorem for the stationary
chain, applied to a countable dense family of $g$ followed by conditional bounded
convergence given $X_0=x$. So $\Pi_j(t_k)\to\eta$ for the single typical $x$, with a
deterministic sequence.

For a general element of $\mathcal M$, decompose the invariant law $\nu$ of the kernel
$\ptQ$ into ergodic components; each ergodic component is again an invariant law of $\ptQ$
carried on $\{e=0\}$, hence maximizing by Theorem~\ref{thm:pt-gibbs}(b), and choose the
component, and then the typical $x$ in it, at random with the weights of the
decomposition. The constants above depend only on $\ptC$, so the cost ratio is bounded
uniformly in the realization, and the expectation of $\Pi_j$ over the choice
converges to $\eta$.
\end{proof}

The proof of (a) uses nothing about the competitor and its masses except that the
defect is $o(\log k)$ (Lemma~\ref{lem:pt-weighted} for unequal masses); it applies in particular to the
minimizing trees of \ref{it:pt-balanced}, which are the trees in the application. The
converse (b) uses arbitrary admissible prices on a truncation and does not claim
realization by exact minimizers. The uniformity obtained is that of the constants
$\ptC$ and $5/2$; they are absolute. Theorem~\ref{thm:pt-test} below uses the
identification of the limits with $\mathcal M$ to translate the uniqueness question
about maximizing laws into a question about finite trees.

\paragraph{Skeletons with attached bottom splits.}
The weak separation problem involves trees of a different kind, and
the upper inclusion of Theorem~\ref{thm:pt-finite-laws}(a) holds for them as well. A
\emph{skeleton} is a full binary tree $I$ with $k\ge2$ leaves whose prices are the successive prices
$p=p^\tau$ of a chronology $\tau$ of $I$ (Definition~\ref{def:ep-successive}); a \emph{bottom split} of $I$ is a split
both of whose children are leaves of $I$. Let $B$ be a set of leaves of $I$ containing at least one child of
every bottom split. Make every $b\in B$ a split with two new leaves (an \emph{attached bottom
split}) and \emph{tie} its price to its parent's, $p_b=p_{\ptpar(b)}$. The enlarged tree $I\cup B$ has
$n=k+|B|$ leaves, so $k\le n\le2k$, and its prices are positive and nondecreasing along paths. The
\emph{final deficit} is
\[
  \ptW=\ptW(I,\tau,B)=1-\ptsur_{I\cup B}(p),
\]
where $\ptsur_{I\cup B}$ is the surplus of the enlarged tree at the tied prices. We call $(I,\tau,B)$ a
\emph{tied successive skeleton with $n$ leaves}, and \emph{optimal} if $\ptW$ is least among all tied
successive skeletons with $n$ leaves (there are finitely many). Give each leaf $y$ of $I$ the mass
$m_y=n^{-1}\cdot\#\{\text{leaves of }I\cup B\text{ below }y\}\in\{1/n,2/n\}$: this is the uniform law on the
leaves of the enlarged tree, projected to the skeleton. A uniform leaf of $I\cup B$ follows the
skeleton until it reaches a leaf of $I$, so the first records of its path are those
of $\Pi_j(I;m)$.

\begin{lemma}[Cost of a tied successive skeleton]\label{lem:pt-skeleton-cost}
Let $(I,\tau,B)$ be a tied successive skeleton with $n$ leaves and final deficit $\ptW$, $p=p^\tau$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\sum_{v\in I}p_v\le13\,\ptW$.
\item If $n\ge3$ there is a tied successive skeleton with $n$ leaves and $\ptW\le301\,n^{\alpha}$. Hence an optimal one has
 $\sum_{v\in I}p_v\le13\cdot301\,n^{\alpha}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\delta=1-\log(7/3)=0.1527\ldots$. Add the attachments to $I$ one at a time; each time the current
set $S$ is ancestral, the attachment $b$ is a leaf of $S$ with parent $v=\ptpar(b)\in I$, and $p_b=p_v$.
By Lemma~\ref{lem:sh-insertion} with $u=p_v$, using $\log(1+2e^{-\log(3/2)})=\log\frac73$,
\[
  \pressure_{S+b}-\pressure_S\le p_v\log\tfrac73,\qquad\text{so}\qquad \ptsur_{S+b}-\ptsur_S\le-\delta\,p_v .
\]
Since $I$ is the last prefix of $\tau$, $\ptsur_I(p)=1$, and therefore
\[
  \ptW=1-\ptsur_{I\cup B}(p)\ \ge\ \delta\sum_{b\in B}p_{\ptpar(b)}\ \ge\ \delta\sum_{v\ \mathrm{bottom\ in}\ I}p_v ,
\]
because every bottom split of $I$ is the parent of at least one attachment and distinct bottom splits
have distinct attachments. On the other hand let $g$ be the supporting row of Lemma~\ref{lem:sh-row} for $S=I$ at the
prices $p$: $\ptsur_I(p)=\sum_vg_vp_v$, where $g_v=H(D_v\mid D_{>v})-1\le\log3-1=\gamma$ for every $v$
(a difference takes at most three values) and $g_v<-0.104$ if $v$ is not a bottom split. Hence
\[
  1=\ptsur_I(p)\le\gamma\sum_{v\ \mathrm{bottom}}p_v-0.104\sum_{v\ \mathrm{not\ bottom}}p_v ,
\]
so $\sum_{\mathrm{not\ bottom}}p_v\le(\gamma/0.104)\sum_{\mathrm{bottom}}p_v$, and
\[
  \sum_{v\in I}p_v\le\Big(1+\frac\gamma{0.104}\Big)\sum_{v\ \mathrm{bottom}}p_v\le\frac{1+\gamma/0.104}{\delta}\,\ptW<13\,\ptW .
\]

(b) Let $k_0=\lceil n/2\rceil\ge2$ and let $\tau$ be a chronology of a tree $I$ with $k_0$ leaves minimizing
$C_\tau$, so that $C_\tau=C_{k_0}\le100\,(k_0-1)^{\alpha}\le100\,(n/2)^{\alpha}$ by \ref{it:pt-order}. A tree
with $k_0$ leaves has at most $k_0/2$ bottom splits, since the pairs of leaves below distinct bottom splits are
disjoint. Put $|B|=n-k_0=\lfloor n/2\rfloor$; this number is at least the number of bottom splits and at most $k_0$, so we can choose
$B$ among the leaves of $I$ with at least one child of every bottom split. Since $\pressure\ge0$ and each split of $I$ is the parent
of at most two attachments,
\[
  \ptW=1-\pressure_{I\cup B}+\sum_{I\cup B}p\le1+\sum_{v\in I}p_v+\sum_{b\in B}p_{\ptpar(b)}\le1+3C_\tau
  \le1+300\,(n/2)^{\alpha}\le301\,n^{\alpha}.
\]
The last assertion follows from (a).
\end{proof}

\begin{theorem}[Limits of finite profiles on skeletons]\label{thm:pt-skeleton-laws}
Fix $0<c<1/(\dexp\log5)$. For $n\ge3$ let $(I_n,\tau_n,B_n)$ be tied successive skeletons with $n$ leaves and final deficits
$\ptW_n\le n^{\alpha+o(1)}$; by Lemma~\ref{lem:pt-skeleton-cost}(b) this holds for optimal ones. Let $t_n$ be the skeleton $I_n$
with its prices normalized to root price one, with the projected masses $m^{(n)}$. Then $t_n$ is a price competitor and, with $j=\lfloor c\log n\rfloor$,
every weak limit point of $\Pi_j(t_n;m^{(n)})$ belongs to $\mathcal M$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:pt-local}, the successive prices of $I_n$ have edge ratios in $[5/2,5]$ and pass all
local tests; both properties are unchanged by the normalization of the root price, so $t_n$ is a price competitor. It has
$k_n$ leaves with $n/2\le k_n\le n$, and its cost (root price $1/\gamma$) is $C'_n=\sum_{v\in I_n}p_v\le13\,\ptW_n\le n^{\alpha+o(1)}$ by
Lemma~\ref{lem:pt-skeleton-cost}(a). Every mass satisfies $m^{(n)}_y\le2/n\le2/k_n$, so Lemma~\ref{lem:pt-weighted} with $\mu=2$ gives
\[
  \mathcal D_n\le\dexp\log\frac{C'_n}{k_n^{\alpha}}+O(1)\le\dexp\log\frac{2^{\alpha}\,n^{\alpha+o(1)}}{n^{\alpha}}+O(1)=o(\log n),
\]
and $\mathcal D_n=O(1)$ for optimal skeletons. With $j_n=\lfloor c\log n\rfloor\to\infty$ we get $\mathcal D_n/j_n\to0$. The
leaves of $t_n$ of depth less than $j_n$ carry mass at most $2^{j_n}\cdot2/n\le2n^{c\lam-1}\to0$, because $c\lam<1$ (as in the proof of
Theorem~\ref{thm:pt-finite-laws}(a)). Proposition~\ref{prop:pt-occupation}(iii) gives the claim.
\end{proof}

\subsection{Forgetting the names of the children: a test for uniqueness}
\label{sec:pt-test}

The maximizing pair of Theorem~\ref{thm:variational} is not known to be unique,
and a uniqueness statement cannot be true on $\ptX$ itself, for a trivial reason:
the two children of a vertex carry no intrinsic names. Let $\Gamma$ be the group of
rooted automorphisms of the binary tree $\{0,1\}^*$ (at each vertex the children
may be exchanged). It is compact in the topology of agreement on finite levels, acts
continuously on prices, preserves $\ptX$ (Lemma~\ref{lem:pt-compact}), and acts on the
\emph{marked space} $\ptX\times\{0,1\}$ of a tree and a next bit by moving the bit
along with the tree. The functions $\ptH$ and $\ptG$ are $\Gamma$-invariant,
$\ptQ$ is equivariant, and so $\Gamma$ permutes the set $\mathcal M$ of maximizing
joint laws. The question that can have a positive answer is: is the image of
$\mathcal M$ in the compact metric quotient $(\ptX\times\{0,1\})/\Gamma$ a single
point? By Theorem~\ref{thm:pt-gibbs} a maximizing pair is determined by its tree
marginal (since $q=\ptQ$), so this is the same as asking whether the quotient of the
tree marginal is unique. We call this \emph{uniqueness up to orientation}.

For a continuous $\phi$ on the marked space write
$S_n\phi(x,w)=\sum_{j=1}^n\phi(T_{w_1\cdots w_{j-1}}x,w_j)$ for its sum along a path
$w$ of length $n$ (with the empty word for $j=1$), and put
\[
 \Lambda_\phi(t)=\lim_{n\to\infty}\frac1n\log\sup_{x\in\ptX}\sum_{|w|=n}p_w(x)^{-\dexp}\,
 e^{tS_n\phi(x,w)} .
\]
The limit exists: write $Z_n(t)$ for the supremum; since
$S_{m+n}\phi(x,uv)=S_m\phi(x,u)+S_n\phi(T_ux,v)$ and $p_{uv}(x)=p_u(x)p_v(T_ux)$, one has
$Z_{m+n}\le Z_mZ_n$, and Fekete's lemma applies.

\begin{theorem}[A differentiability test]\label{thm:pt-test}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The maximizing laws are unique up to orientation.
\item $\Lambda_\phi$ is differentiable at $t=0$ for every continuous
 $\Gamma$-invariant $\phi$ on the marked space.
\item For every continuous $\Gamma$-invariant $\phi$ there is a number $m_\phi$ such
 that for every $\varepsilon>0$ there is $c_\varepsilon>0$ with
 \[
  \sup_{x\in\ptX}\ \sum_{\substack{|w|=n\\|S_n\phi/n-m_\phi|>\varepsilon}}p_w(x)^{-\dexp}\le e^{-c_\varepsilon n}
  \qquad(n\ \text{large}).
 \]
\item All sequences of price competitors of bounded cost ratio have the same limit of
 the projected occupation measures (the setting of Theorem~\ref{thm:pt-finite-laws}).
\end{enumerate}
Moreover $\Lambda_\phi(t)=\max_{(\nu,q)}\{h-\dexp\,l+t\int\phi\,\dd(\nu\otimes q)\}$ over all
stationary pairs, $\Lambda_\phi(0)=0$, and the right and left derivatives of
$\Lambda_\phi$ at $0$ are $\max_{\mathcal M}\int\phi$ and $\min_{\mathcal M}\int\phi$.
\end{theorem}

\paragraph{Differentiability without a spectral gap.}
The thermodynamic formalism suggests that uniqueness of the equilibrium state
corresponds to differentiability of the pressure in all directions, here
$\Lambda_\phi$; but the usual proofs use a Ruelle--Perron--Frobenius theorem,
which would require the transfer operator to have a spectral gap on a space of
regular functions, and no such structure is available on $\ptX$ (the trees are
only continuous in the product topology and the operator is critical). The
observation is that the formula $\Lambda_\phi(t)=\max\{h-\dexp\,l+t\int\phi\}$ needs
only the log-sum inequality and upper semicontinuity of entropy, which have been
proved above; differentiability can then be read off the maximizing set, and
Theorem~\ref{thm:pt-gibbs} converts concentration of the Birkhoff sums under the weights
$p_w^{-\dexp}$ into a statement about every maximizer.

\begin{proof}
\emph{The formula for $\Lambda_\phi$.} ($\ge$) Let $(\nu,q)$ be stationary and
$\eta=\nu\otimes q$. For $x$ fixed, the path law $\mathbb P_x$ of $n$ steps of the chain
satisfies the log-sum inequality
$\log\sum_wa_w\ge\sum_w\mathbb P_x[w](\log a_w-\log\mathbb P_x[w])$ with
$a_w=p_w^{-\dexp}e^{tS_n\phi}$. By the chain rule, stationarity and
$\log p_w(x)=\sum_j\log r_{w_j}(T_{w_1\cdots w_{j-1}}x)$, integrating over $\nu$ gives
$\int\log\sum_wa_w\,\dd\nu\ge n\big(h-\dexp\,l+t\int\phi\,\dd\eta\big)$, hence
$\Lambda_\phi(t)\ge h-\dexp\,l+t\int\phi\,\dd\eta$.

($\le$) For each $n$ pick $x_n$ attaining the supremum (continuity and compactness) and
let $\pi_n(w)\propto p_w(x_n)^{-\dexp}e^{tS_n\phi(x_n,w)}$ with normalizer $Z$. Then
$\log Z=H(\pi_n)+\mathbb E_{\pi_n}[-\dexp\log p_w+tS_n\phi]$. Let $\eta_n$ be the average
over $j<n$ of the law under $\pi_n$ of (tree seen at step $j$, bit at step $j$). By the
chain rule $H(\pi_n)=\sum_jH(w_j\mid w_{<j})\le\sum_jH(w_j\mid T_{w_{<j}}x_n)\le
nH_{\eta_n}(\mathrm{bit}\mid x)$, the last step by concavity of conditional entropy. Hence
$\frac1n\log Z\le H_{\eta_n}(\mathrm{bit}\mid x)-\dexp\int\log r\,\dd\eta_n+t\int\phi\,\dd\eta_n$.
By telescoping, as in Proposition~\ref{prop:pt-realization}, every limit point of
$(\eta_n)$ is the joint law of a stationary pair, the cost and $\phi$ terms are
continuous, and entropy is upper semicontinuous; so $\limsup\frac1n\log Z$ is at most
the maximum of $h-\dexp\,l+t\int\phi$ over stationary pairs.

\emph{Derivatives.} For $t=0$ the maximum is $0$ (Theorem~\ref{thm:variational}), so
$\Lambda_\phi(0)=0$, and $\Lambda_\phi$ is convex as a maximum of affine functions of $t$.
For maximizing $\eta\in\mathcal M$ we have $\Lambda_\phi(t)\ge t\int\phi\,\dd\eta$, so the
right derivative is at least $\max_{\mathcal M}\int\phi$ (the maximum exists since
$\mathcal M$ is compact by upper semicontinuity of $h$). Conversely let $\eta_t$ attain the
maximum at $t>0$. Then $h-\dexp\,l\ge\Lambda_\phi(t)-t\int\phi\,\dd\eta_t\ge-t\|\phi\|_\infty$
since $\Lambda_\phi(t)\ge0$, so every limit point of $\eta_t$ as $t\downarrow0$ lies in
$\mathcal M$, and $\Lambda_\phi(t)/t\le\int\phi\,\dd\eta_t$ (because $h-\dexp\,l\le0$) is at
most $\max_{\mathcal M}\int\phi+o(1)$. The left derivative is the same argument with
$t<0$. In particular $\Lambda_\phi$ is differentiable at $0$ iff $\int\phi\,\dd\eta$ is constant
on $\mathcal M$.

(i)$\Leftrightarrow$(ii): continuous $\Gamma$-invariant functions separate points of the
compact metric quotient, hence separate measures on it, so the images of all $\eta\in\mathcal M$
coincide iff $\int\phi\,\dd\eta$ is the same for all $\eta\in\mathcal M$ and all such $\phi$.

(ii)$\Rightarrow$(iii): let $m_\phi=\Lambda_\phi'(0)$. For $t>0$ and $\varepsilon>0$,
Markov's inequality gives
\[
 \sup_x\sum_{S_n\phi/n>m_\phi+\varepsilon}p_w^{-\dexp}\le e^{-nt(m_\phi+\varepsilon)}Z_n(t)
 =e^{-n[t(m_\phi+\varepsilon)-\Lambda_\phi(t)+o(1)]},
\]
and differentiability at $0$ with $\Lambda_\phi(0)=0$ gives $\Lambda_\phi(t)<t(m_\phi+\varepsilon)$ for small $t>0$;
the lower tail is the same with $t<0$.

(iii)$\Rightarrow$(i): let $\eta=\nu\otimes\ptQ$ in $\mathcal M$. By Theorem~\ref{thm:pt-gibbs}(c),
$\mathbb P_x[w]\le\ptC p_w^{-\dexp}$, so (iii) gives $\mathbb P_x[|S_n\phi/n-m_\phi|>\varepsilon]\le\ptC e^{-c_\varepsilon n}$
for almost every $x$. Since $\phi$ is bounded, $\frac1n\mathbb E_\nu[S_n\phi]\to m_\phi$; but
by stationarity $\frac1n\mathbb E_\nu[S_n\phi]=\int\phi\,\dd\eta$ for every $n$. Hence
$\int\phi\,\dd\eta=m_\phi$ for all $\eta\in\mathcal M$.

(i)$\Leftrightarrow$(iv) is Theorem~\ref{thm:pt-finite-laws}: the set of limits of occupation
measures is $\mathcal M$.
\end{proof}

The theorem converts uniqueness into a large-deviation property of the weights
$p_w^{-\dexp}$ for \emph{all} trees $x\in\ptX$ at once; no such property is proved here,
and uniqueness up to orientation remains open. What can be proved is that
uniqueness \emph{before} identification is false, and that a single recurrent
type is impossible.

\begin{lemma}[No spherically symmetric tree]\label{lem:pt-sphere}
No $x\in Y$ is spherically symmetric, that is, no $x\in Y$ has prices that are constant
at each fixed depth.
\end{lemma}

\paragraph{Refuting spherical symmetry.}
A spherically symmetric tree has $2^n$ vertices of price $P_n$ at depth $n$, and
membership in $Y$ gives $2^nP_n^{-\dexp}\asymp1$, so $P_n\approx2^{n/\dexp}$ and the
mean edge ratio would be $2^{1/\dexp}\approx3.5135$. The obvious attempt is to show that such
prices violate the surplus tests; but the margin is small: the contradiction comes
from the comparison $\log2/\log(2R)<\zeta$ at $R=3.515$, where $\log2/\log(2R)=0.35542\ldots$ and
$\zeta=0.35553\ldots$. The observation is that the bottom two levels of a
truncation can be bounded exactly, by a one-parameter formula, and the levels above
them contribute only a few percent, so that the surplus test forces $P_n$ to grow
faster than $3.515^n$.

\begin{proof}
Let $x\in Y$ have prices $P_n$ at depth $n$ ($P_0=1$) and put $R_n=P_n/P_{n-1}\in[5/2,5]$. Fix
$n\ge4$ and let $S$ be the set of all splits of depth $\le n$; it is rooted at the root,
so $\ptsur_S\ge\gamma>0$ by Definition~\ref{def:price-space}. Let $\mu^*$ attain
$\pressure_S$ and write $H_v=H(D_v\mid D_{>v})$ under $\mu^*$, so that
$\ptsur_S=\sum_vp_v(H_v-1)$.

\emph{The bottom block.} Take a split $v$ at depth $n-1$ with children $v0,v1$ at
depth $n$. The two children have equal price $P_n$. Dropping from the conditioning
all differences outside the block can only raise entropies, so the contribution of
the block to $\sum_vp_vH_v$ is at most
$P_nH(D_{v0},D_{v1})+P_{n-1}H(D_v\mid D_{v0},D_{v1})$. Given the pair of child
differences, $D_v$ can take $N=3$ values if both vanish (both child pieces are free:
the bits $a,b$ of their blocks are arbitrary and $D_v=b-a$), $N=2$ values if exactly
one vanishes, and $N=1$ value otherwise. There is $1$ pair of the first kind, $4$
of the second and $4$ of the third. With $\Pi$ the law of the pair, the contribution is
at most $P_{n-1}\big[R_nH(\Pi)+\mathbb E_\Pi\log N\big]$, and by the Gibbs variational
formula $\max_\Pi[H(\Pi)+\mathbb E_\Pi g]=\log\sum e^{g}$ with $g=R_n^{-1}\log N$,
\[
 \text{block contribution}-\text{block cost}\le P_{n-1}\,f(R_n),\qquad
 f(R)=R\log\!\big(3^{1/R}+4\cdot2^{1/R}+4\big)-1-2R .
\]
The function $R\log(\sum_dN(d)^{1/R})$ is the maximum over $\Pi$ of affine functions of
$R$, hence convex, so $f$ is convex. Numerically $f(5/2)=-0.04423<-0.044$ and
$f(5)=0.43254<0.433$, and the line $0.191R-0.520$ takes the values $-0.0425$ and
$0.435$ at $5/2$ and $5$, above these; by convexity
$f(R)\le0.191R-0.520$ on $[5/2,5]$. There are $2^{n-1}$ blocks.

\emph{The levels above.} A split $v$ at depth $m\le n-2$ has $H_v\le\lam\,\mathbb E[\#\text{free
children}]$: given the later differences, which include all differences below $v$, each
child piece is fixed or free, $D_v$ is determined if both are fixed, takes two values if
one is free, and three, with $\log3\le2\lam$, if both are. A child piece at depth
$m+1$ contains the splits of the complete tree of depth $n-m-1$ below it, at least
$3$ splits if $m=n-2$ and at least $7$ if $m\le n-3$; by
Lemma~\ref{lem:pt-pinning}(iv) applied to the tree $S$ with that piece as $A$, the
piece is free with probability at most $(2/5)^3$, respectively $(2/5)^7$. Hence
$H_v\le2\lam(2/5)^3<0.089$ at depth $n-2$ and $H_v\le2\lam(2/5)^7<0.003$ at depths
$\le n-3$.

\emph{The inequality.} Keeping the levels $n-2,n-3,n-4$ above the blocks (the other
levels contribute a nonpositive amount, since $H_v-1<0$) and dividing by $2^{n-1}$,
\[
 0<\frac{\gamma}{2^{n-1}}\le P_{n-1}f(R_n)-\tfrac{0.911}{2}P_{n-2}-\tfrac{0.997}{4}P_{n-3}-\tfrac{0.997}{8}P_{n-4},
\]
and with $P_{n-1}f(R_n)\le0.191P_n-0.520P_{n-1}$,
\begin{equation}\label{eq:pt-sphere-rec}
 0.191\,P_n>0.520\,P_{n-1}+\tfrac{0.911}{2}P_{n-2}+\tfrac{0.997}{4}P_{n-3}+\tfrac{0.997}{8}P_{n-4}
 \qquad(n\ge4).
\end{equation}

\emph{Growth.} Put $R=3.515$. A direct computation gives
$0.191R^4=29.156\ldots<29.211\ldots=0.520R^3+\tfrac{0.911}2R^2+\tfrac{0.997}4R+\tfrac{0.997}8$.
Let $c=\min_{0\le j\le3}P_j/R^j>0$ and suppose $P_j\ge cR^j$ for all $j<n$, $n\ge4$. Then
\eqref{eq:pt-sphere-rec} gives
$0.191P_n>cR^{n-4}\big(0.520R^3+\ldots\big)>0.191\,c\,R^n$. By induction $P_n\ge cR^n$ for all $n$.

\emph{Contradiction.} On $Y$, $\ptL^n\one=2^nP_n^{-\dexp}\ge\ptC^{-1}$ by
Theorem~\ref{thm:pt-gibbs}(d), so $P_n\le(\ptC2^n)^{1/\dexp}$. Comparing with
$P_n\ge cR^n$ and letting $n\to\infty$ gives $R\le2^{1/\dexp}$, that is
$\dexp\le\lam/\log R$ and $\zeta=\dexp/(1+\dexp)\le\lam/\log(2R)=0.35542\ldots<0.3555<\zeta$,
the last inequality by Theorem~\ref{thm:zeta-numeric}. This is a contradiction.
\end{proof}

The constants $0.191$, $0.520$, $0.911$, $0.997$ and $3.515$ are a convenient
certificate rather than a natural quantity, and the margin is thin: in the
inequality $0.191R^4<0.520R^3+\cdots$ at $R=3.515$ the two sides differ by
$3.6\cdot10^{-4}$ in units of $R^4$. All the numbers in this proof were evaluated with
high-precision arithmetic.

\begin{corollary}[Branches are not equivalent]\label{cor:pt-continuum}
Let $(\nu,q)$ be a maximizing pair. With positive $\nu$-probability the two child
branches (each including the incoming edge ratio) of $x$ are not $\Gamma$-equivalent.
Consequently the quotient of every maximizing law has continuum many
distinct ordered lifts, all maximizing; in particular \emph{uniqueness holds at best up
to orientation}.
\end{corollary}

\begin{proof}
Suppose that $\nu$-almost every $x$ has equivalent branches: $r_0(x)=r_1(x)$ and $T_1x=gT_0x$ with
$g\in\Gamma$. By Theorem~\ref{thm:pt-gibbs}(c), $(T_u)_*\nu\ll\nu$ for every word $u$, so
almost every $x$ has equivalent branches at all its vertices. We show by induction on $n$ that
for almost every $x$ all vertices of depth $n$ have the same price. For $n=1$ this is
$r_0=r_1$. If it holds for $n$ (for almost every tree, in particular for $T_0x$ and
$T_1x$), the depth-$n$ price of $T_ix$ is a constant $P_n(T_ix)$, and
$P_n(T_1x)=P_n(T_0x)$ because $T_1x=gT_0x$; so depth-$(n+1)$ prices
$r_iP_n(T_ix)$ are all equal. Thus almost every $x$ is spherically symmetric, and lies in
$\operatorname{supp}\nu\subset Y$, contradicting Lemma~\ref{lem:pt-sphere}.

For the lifts, fix a Borel linear order on the compact metric space of branch classes
$(r,[y])$, $[y]\in\ptX/\Gamma$ (for instance lexicographic comparison of the distances
to a countable dense set). For $t\in[0,1]$ and $x\in\ptX$ define a random automorphism
$g=g^{(t)}(x)\in\Gamma$ by independent coins at the vertices of $x$: at a vertex whose
two branches have different classes, exchange the children with probability $1-t$
if the smaller class is already first and with probability $t$ otherwise, so that
the smaller class comes first with probability exactly $t$; if the two
classes are equal, exchange with probability $1/2$. By induction on the depth of
restrictions, the law of $g^{(t)}(x)$ depends on $x$ only through its class. Let
$\nu_t$ be the law of $g^{(t)}(x)$ for $x\sim\nu$; its image in the quotient is that of
$\nu$. By equivariance $\ptQ(gx)_{g(j)}=\ptQ(x)_j$, so choosing a child of $y=g(x)$ with the
probabilities $\ptQ(y)$ amounts to choosing a child $j$ of $x$ with probabilities $\ptQ(x)$
and passing to $T_{g(j)}y$, which is $g'(T_jx)$ with $g'$ the restriction of $g$ below $j$;
the coins below $j$ are independent of the coins at the root and follow the same rule, so
$g'$ has the law of $g^{(t)}(T_jx)$. Hence the law of the next state is
$\sum_j\int\nu(\dd x)\ptQ_j(x)\,\mathrm{Law}[g^{(t)}(T_jx)]=\mathrm{Law}[g^{(t)}(x')]$ with
$x'\sim\sum_j(T_j)_*(\ptQ_j\nu)=\nu$, that is $\nu_t$: the measure $\nu_t$ is invariant
for $\ptQ$, and $e=0$ is preserved because $e$ is $\Gamma$-invariant. So $(\nu_t,\ptQ)$ is
maximizing by Theorem~\ref{thm:pt-gibbs}(b). Finally the $\nu_t$-probability that the two root branches are
inequivalent and the smaller one is first equals $t\,\nu(E)$, where $E$ is the
(positive-probability, $\Gamma$-invariant) event of inequivalent root branches, so the
measures $\nu_t$ are pairwise distinct.
\end{proof}

The orientation freedom is thus the only source of non-uniqueness that the argument
produces; it does not decide uniqueness on the quotient. In the opposite
direction, a finite set of classes can be tested by linear algebra.

\begin{proposition}[Finite type criterion]\label{prop:pt-finite-type}
Let $\mathcal S$ be a finite set of $\Gamma$-classes of trees in $\ptX$, closed under both
child maps and strongly connected by them, and put
$M_{\bar x\bar y}(s)=\sum_{i:\,[T_ix]=\bar y}r_i(x)^{-s}$ (independent of the choice of $x\in\bar x$). Then $\mathcal S$ supports a
maximizing quotient law if and only if the spectral radius of $M(\dexp)$ is one; the
law is then unique on $\mathcal S$ and charges every class. Every maximizing law with
finite quotient support is a mixture of laws of this form.
\end{proposition}

\begin{proof}
If $\nu$ is a maximizer carried by finitely many classes, then on its support
$\ptH$ is a positive function of the class with $\ptL\ptH=\ptH$, and both branches
occur with probability $\ge5^{-\dexp}/\ptC$ (Theorem~\ref{thm:pt-gibbs}); thus the support
is a union of strongly connected closed sets, and on each $\ptH$ is a positive vector with
$M(\dexp)\ptH=\ptH$. A nonnegative matrix with a positive eigenvector for the eigenvalue $1$
has spectral radius $1$. Conversely let $M(\dexp)v=v$ with $v>0$ (Perron--Frobenius for the
irreducible matrix when $\rho=1$). The numbers $r_i^{-\dexp}v_{[T_ix]}/v_{[x]}$ are positive
and sum to $1$, the induced chain on $\mathcal S$ is irreducible with a unique invariant law
charging all classes, and the cancellation of $\log v$, as in
Proposition~\ref{prop:pt-harmonic}, gives $h=\dexp\,l$; the lift to ordered trees is
as in the proof of Corollary~\ref{cor:pt-continuum}.
\end{proof}

\subsection{Excluding a single unordered type}
\label{sec:pt-onestate}

The simplest candidate for a maximizing law is a \emph{one-type} law: at every
vertex of every tree in its support the two child ratios form one and the same
unordered pair $\{a,b\}$, $a\le b$, the two edges being named in one order or the
other. For such a tree $\ptL^j\one(x)=(a^{-\dexp}+b^{-\dexp})^j$, so by
Theorem~\ref{thm:pt-gibbs}(d) the spectral equation $a^{-\dexp}+b^{-\dexp}=1$ must
hold, and this leaves a whole curve of candidates. We show that no point of the
curve, and in fact no point of the larger region $a^{-\dexp_0}+b^{-\dexp_0}\ge1$,
with $\dexp_0=0.5516<\dexp$, is the pair of ratios of a tree of $\ptX$, even when
the one-type structure is imposed only on the first five levels. The proof is a
finite computation, prepared by two structural lemmas.

\begin{theorem}[One unordered type is impossible]\label{thm:pt-one-state}
Let $\dexp_0=0.5516$. There is no tree in $\ptX$ for which, at every vertex of depth
$0,1,2,3$ or $4$, the unordered pair of the two child ratios is one and the same pair
$\{a,b\}$ with $a^{-\dexp_0}+b^{-\dexp_0}\ge1$. Consequently there is no maximizing
pair $(\nu,q)$ for which, for $\nu$-almost every $x$, the unordered pair of child ratios
is one and the same pair at all vertices of $x$.
\end{theorem}

\paragraph{Monotonicity and doubling.}
For fixed $(a,b)$ the surplus tests on the first levels of the tree are explicit
pressure computations, so one would simply evaluate them along the curve and find
that one of them fails. There are two obstacles. First, the pair $(a,b)$ ranges over
a continuum, so a finite check needs a monotonicity: some way to dominate all pairs
in a small cell by a single corner. Second, the tests are not individually
violated by a comfortable margin; what is violated is a combination of
them, after a recursion that amplifies a small deficit. The observation for the
first obstacle is that \emph{enlarging} an edge ratio preserves the surplus tests
(Lemma~\ref{lem:pt-enlarge}), so a pair with $a\le a'$, $b\le b'$ can be replaced
by the corner $(a',b')$. For the second, a block made of two copies of a smaller
block below a new root obeys $F_{j+1}\le RF_j-1+c$ with $R=a+b\ge7$
(Lemma~\ref{lem:pt-double}); the map $F\mapsto RF-1+c$ expands distances to its fixed point
$(1-c)/(R-1)$ by the large factor $R$, so a block whose surplus lies below the fixed
point has, after two doublings, a surplus below the threshold $\gamma$ imposed by
the tests.

Call a complete binary price tree \emph{tested} if all its edge ratios are at least
$5/2$ and $\ptsur_A\ge\gamma p_v$ for every vertex $v$ and every finite set $A$ of
splits rooted at $v$. Thus $\ptX$ is the set of tested trees with root price one and
all ratios at most five. Lemma~\ref{lem:pt-pinning} requires only the lower bound
$5/2$ on the ratios, and so does everything below.

\begin{lemma}[Enlarging an edge preserves the tests]\label{lem:pt-enlarge}
Let $T$ be a tested tree, $e$ an edge from a vertex $v$ to its child $w$, and
$t\ge1$. Let $T'$ be the price tree obtained by multiplying the prices of $w$ and of
all its descendants by $t$: the ratio of $e$ is multiplied by $t$ and no other ratio
changes. Then $T'$ is tested.
\end{lemma}

\begin{proof}
All ratios of $T'$ are at least $5/2$. Let $u$ be a vertex and $A$ a finite set of
splits rooted at $u$; we write $p'$ for prices in $T'$ and $F'$ for surpluses there.
If $A$ contains no descendant of $w$ (including $w$), nothing changes and
$F'_A=F_A\ge\gamma p_u=\gamma p'_u$. If $u$ is $w$ or a descendant of $w$, then all
prices of $A$ are multiplied by $t$, and by homogeneity
$F'_A=tF_A\ge\gamma tp_u=\gamma p'_u$. Otherwise $u$ is not a descendant of $w$ and
$S=A\cap\{w\text{ and its descendants}\}$ is nonempty. Since $A$ is rooted at $u$, it
contains $w$ and its parent $v$, the set $S$ is rooted at $w$, and
$R=A\setminus S$ is rooted at $u$, contains $v$, and has $w$ as a leaf of its current
tree. So $(R,S)$ is the configuration of Lemma~\ref{lem:pt-pinning}, with $\ell=w$
and $u$ there equal to $v$ here.

\emph{A lower bound for $\pressure'_A$ from the old law.} Let $\mu$ attain
$\pressure_A$ for the prices of $T$ and let $H_y=H_\mu(D_y\mid D_{>y})$ be the
conditional entropies for the old order. Put $I_S=\sum_{y\in S}p_yH_y$ and
$C_S=\sum_{y\in S}p_y$. We claim that
\begin{equation}\label{eq:pt-enlarge}
 \pressure'_A\ \ge\ \pressure_A+(t-1)I_S .
\end{equation}
Indeed the right side is the value $\sum_{y\in A}p'_yH_y$ of the \emph{old} law and
the \emph{old} order for the new prices. The prices $p'$ may no longer be sorted in
the old order (a vertex of $S$ may now be more expensive than a vertex of $A\setminus S$
that follows it), but sorting only increases the sum, as recalled in
Section~\ref{sec:pt-space}: for completeness, for any enumeration
$v_1,\dots,v_n$ of the splits, with $G_k=H(D_{v_k},\dots,D_{v_n})$, $G_{n+1}=0$ and
$p_{v_0}=0$, Abel summation gives
$\sum_kp_{v_k}(G_k-G_{k+1})=\int_0^\infty\sum_kG_k(\1_{p_{v_{k-1}}<h\le p_{v_k}}-\1_{p_{v_k}<h\le p_{v_{k-1}}})\,\dd h$.
For fixed $h$ the indices $k$ with $p_{v_k}\ge h$ form runs $[k_i,j_i)$, the first
term being the start of a run and the second the end of one, and the integrand
is $\sum_i(G_{k_i}-G_{j_i})=\sum_iH(D_{B_i}\mid D_{v_{j_i}},\dots,D_{v_n})$ with
$B_i=\{v_k:k_i\le k<j_i\}$. These blocks partition $\{v:p_v\ge h\}$, and conditioning
on all later differences is at most conditioning on the later blocks, so the integrand
is at most $H(D_{\ge h})$ by the chain rule. Hence the sum is at most
$\int_0^\infty H(D_{\ge h})\,\dd h$, the value for the sorted order.
Finally $\sum_{y\in A}p'_yH_y=\sum_{y\in A}p_yH_y+(t-1)I_S=\pressure_A+(t-1)I_S$.

\emph{The surplus.} Since the cost increases by $(t-1)C_S$, \eqref{eq:pt-enlarge}
gives $F'_A\ge F_A+(t-1)(I_S-C_S)$, and it remains to show $I_S\ge C_S$. If $|S|=1$,
$S=\{w\}$ is a split with no child split in $A$, and by Lemma~\ref{lem:erase},
$H_w\ge\tfrac32\lam$, so $I_S-C_S\ge(\tfrac32\lam-1)p_w>0$. If $|S|\ge2$, Lemma~\ref{lem:pt-pinning}
(ii), (iii) and (iv) give, for the optimal law $\mu$ of $R\cup S=A$,
\[
 I_S=\pressure_A-L_R(\mu)\ \ge\ \pressure_A-\pressure^0_R-\lam p_v(2/5)^{|S|}
 \ \ge\ \pressure_S-\lam p_v(2/5)^{|S|},
\]
that is $I_S-C_S\ge\ptsur_S-\lam p_v(2/5)^{|S|}$. Now $\ptsur_S\ge\gamma p_w$ because $T$
is tested, $p_v\le\tfrac25p_w$, and $|S|\ge2$, so
$I_S-C_S\ge\big(\gamma-\lam(2/5)^3\big)p_w=0.0542\ldots\,p_w>0$. In both cases
$F'_A\ge F_A\ge\gamma p_u=\gamma p'_u$.
\end{proof}

\begin{lemma}[Doubling a block]\label{lem:pt-double}
Let $a,b\ge5/2$ and $R=a+b$. Let $B$ be a finite set of splits rooted at the root of a price tree
with root price one and all edge ratios at least $5/2$. Let $J(B)$ be the set of
splits of the price tree consisting of a new root $r$ of price one with two children of prices
$a$ and $b$, below which sit a copy of $B$ and of its tree with all prices multiplied
by $a$, and a copy with all prices multiplied by $b$. Then
\[
 \ptsur_{J(B)}\ \le\ R\,\ptsur_B-1+2\lam\,(2/5)^{|B|}.
\]
\end{lemma}

\begin{proof}
The root $r$ has the least price, so it comes first in the order. Let $\mu^*$ attain
$\pressure_{J(B)}$. For a split $y$ in one of the copies, conditioning on fewer
differences does not decrease an entropy, so we may drop from $D_{>y}$ the
differences of the other copy; what remains is the sorted order of that copy. By
homogeneity the sum over the splits of the copy scaled by $a$ is at most
$a\pressure_B$, and similarly for $b$. Hence
\[
 \pressure_{J(B)}\le H_{\mu^*}(D_r\mid D_{>r})+(a+b)\pressure_B,
\]
while the cost of $J(B)$ is $1+(a+b)\sum_{y\in B}p_y$. So
$\ptsur_{J(B)}\le H_{\mu^*}(D_r\mid D_{>r})-1+R\,\ptsur_B$. By the reverse construction
(Lemma~\ref{lem:reverse}), the step at $r$ is the last one, and the two children are
completed pieces: if both are fixed $D_r$ is determined; if exactly one is free
$D_r$ has entropy $\lam$; if both are free its entropy is at most $\log3\le2\lam$.
Thus $H_{\mu^*}(D_r\mid D_{>r})\le\lam(x_0+x_1)$, where $x_0$ and $x_1$ are the
$\mu^*$-probabilities that all differences in the copy at the first, respectively the second,
child vanish. Apply Lemma~\ref{lem:pt-pinning}(iv) with
$\{r\}\cup(\text{second copy})$ in the role of $R$ and the first copy in the role of $A$
(so that $u=r$): $x_0\le(2/5)^{|B|}$; the same for $x_1$. This proves the claim.
\end{proof}

\paragraph{The finite computation.}
Fix $m\in\{4,7,8\}$, ratios $5/2\le a\le b$, and let $S_m$ be the set of splits with
heap labels $1,\dots,m$, where the children of $i$ are $2i$ and $2i+1$, the child $2i$
having ratio $a$ and the child $2i+1$ having ratio $b$ (the cheaper ratio first), and the
root has price one: $p_1=1$, $p_{2i}=ap_i$, $p_{2i+1}=bp_i$. Write $F=\ptsur_{S_m}$,
$R=a+b$ and $c_m=2\lam(2/5)^m$; thus
$c_4=0.0355\ldots$, $c_7=0.00227\ldots$, $c_8=0.00091\ldots$. For the cells below
the prices increase with the label except for the tie $p_5=p_6=ab$, so the labels
list $S_m$ by nondecreasing price with parents before children, and the surplus
is computed exactly by the recursion of Lemma~\ref{lem:ep-recursion}: starting with
$c_1=0$ and $F=0$, for $i=1,\dots,m$ put $t=p_i$, $c_{2i}=c_{2i+1}=t\lam$,
$A=0$, $B=2t\lam$, then for $w$ running along the path from $i$ to $1$ set
$A\leftarrow A+c_w$, $U=t\log(2+e^{A/t})$, $c_w\leftarrow U-B$, $B\leftarrow U$, and
add $B-A-t$ to $F$ after each path. (A direct dynamic program over the $2^{m+1}$ bit
assignments, which does not use this recursion, gives the same numbers.)

\begin{proposition}[Finite certificate]\label{prop:pt-grid}
Divide the three ranges of the following table into cells $[u,u+h]$ of the stated width.
For each cell put $a'=u+h$ and $b'=(1-u^{-\dexp_0})^{-1/\dexp_0}$, except that $b'=a'+10^{-4}$
if this $b'$ is less than $a'$. Then, for each cell, $5/2<a'\le b'$, $a'+b'>7$, the
prices $p_i$ of $S_m$ increase with $i$ (with the tie $p_5=p_6$), and with
$a=a'$, $b=b'$ the quantity $\Theta=(R-1)F+c_m-1$ is smaller than the bound in the table.
\[
\begin{array}{c|c|c|r|r}
 \text{range of }a&h&m&\text{cells}&\text{bound on }\Theta\\ \hline
 {[2.5,3.1]}&0.0005&4&1200&-0.038\\
 {[3.1,3.132]}&0.0001&8&320&-0.019\\
 {[3.132,3.514]}&0.0001&7&3820&-0.021
\end{array}
\]
\end{proposition}

The proposition is a finite computation with $5340$ cells. It was carried out in
interval arithmetic with $144$-bit balls, every comparison being strict. The largest
value of $\Theta$ in the three rows is $-0.0385884642\ldots$, $-0.0199469223\ldots$
and $-0.0212107650\ldots$ respectively, so the margins to the bounds in the table are
at least $2\cdot10^{-4}$, whereas the radii of the balls at these maxima are below
$10^{-37}$. The calculation was reproduced by an independent program in double
precision that used the dynamic program described above and gave the same three
maxima to twelve digits.

\begin{proof}[Proof of Theorem~\ref{thm:pt-one-state}]
Suppose $x\in\ptX$ has the same unordered pair $\{a,b\}$, $a\le b$, at every vertex of
depths $0$ to $4$, with $a^{-\dexp_0}+b^{-\dexp_0}\ge1$. Then $2a^{-\dexp_0}\ge1$, so
$a\le2^{1/\dexp_0}=3.51349\ldots<3.514$, and $a\ge5/2$ because $x\in\ptX$. Let
$[u,u+h]$ be the cell of Proposition~\ref{prop:pt-grid} that contains $a$, and
$a',b'$ its corner values. Since $a^{-\dexp_0}+b^{-\dexp_0}\ge1$ means
$b\le(1-a^{-\dexp_0})^{-1/\dexp_0}$, a decreasing function of $a$, and $a\ge u$, we
have $b\le(1-u^{-\dexp_0})^{-1/\dexp_0}$. Hence $a\le a'$ and $b\le b'$: if $b'$ is the
displayed value this is what we just showed, and if instead $b'=a'+10^{-4}$ was used,
then $b\le(1-u^{-\dexp_0})^{-1/\dexp_0}<a'<b'$.

Enlarge, one edge at a time, each edge leaving a vertex of depth at most $4$: in the
case of the cheaper edge by the factor $a'/a$, and of the other by $b'/b$ (if $a=b$ the
two edges are treated alike, one with each factor). Each enlargement
multiplies the whole subtree below the edge, which leaves all other ratios unchanged,
so after the $62$ steps we have a tree $x'$ with the pair $\{a',b'\}$ at every vertex
of depths $0$ to $4$ and the original ratios below. By Lemma~\ref{lem:pt-enlarge}
applied $62$ times, $x'$ is tested; its root price is one.

Inside $x'$ take $S_m$ rooted at the root, the cheaper child first at each of its
vertices; it uses splits of depth at most $3$. Let $B_0=S_m$ and, for $j=0,1$, let
$B_{j+1}$ be the set of splits of $x'$ consisting of the root and, below its cheaper and
its dearer child, the copies of $B_j$ placed in the same way. Since the pair of child
ratios is $\{a',b'\}$ at every vertex of depth at most $4$, and the splits of $B_2$ have
depth at most $5$, so that their prices are products of ratios of edges leaving vertices of
depth at most $4$, the price tree $B_{j+1}$ is, up to the naming of children, exactly the
set $J(B_j)$ of Lemma~\ref{lem:pt-double} with $a=a'$ and $b=b'$; surpluses do not
depend on the naming of children (Section~\ref{sec:pt-space}). Since $x'$ is tested, $\ptsur_{B_2}\ge\gamma$, because
$B_2$ is rooted at the root of price one. Put $F_j=\ptsur_{B_j}$, so $F_0=F$ of the
proposition. By Lemma~\ref{lem:pt-double}, since $|B_j|\ge m$,
$F_{j+1}\le RF_j-1+c_m$, and with $F_\star=(1-c_m)/(R-1)$, which satisfies
$F_\star=RF_\star-1+c_m$,
\[
 F_2-F_\star\le R^2(F_0-F_\star)=\frac{R^2\,\Theta}{R-1},\qquad
 \Theta=(R-1)F_0+c_m-1 .
\]
By Proposition~\ref{prop:pt-grid}, $\Theta<-0.01$ and $R>7$, so
\[
 F_2\le\frac{1-c_m-0.01R^2}{R-1}\le\frac{1-0.01R^2}{R-1}\le\frac{1-0.49}{6}=0.085<\gamma=0.0986\ldots ,
\]
because $(1-0.01R^2)/(R-1)$ is decreasing in $R$ (its derivative has the sign of
$-0.01R^2+0.02R-1<0$). This contradicts $F_2\ge\gamma$.

For the last assertion, suppose $(\nu,q)$ is a maximizing pair and that
$\nu$-almost every $x$ has one and the same unordered pair $\{a,b\}$ of child ratios at all
its vertices (the pair may depend on $x$). Almost every such $x$ lies in $\operatorname{supp}\nu\subset Y$,
and $\ptL^j\one(x)=(a^{-\dexp}+b^{-\dexp})^j$; since $\ptC^{-1}\le\ptL^j\one\le\ptC$ for all $j$
(Theorem~\ref{thm:pt-gibbs}(d)), $a^{-\dexp}+b^{-\dexp}=1$. As $\dexp>0.551683>\dexp_0$ by
Theorem~\ref{thm:zeta-numeric} and $s\mapsto a^{-s}+b^{-s}$ is decreasing,
$a^{-\dexp_0}+b^{-\dexp_0}>1$, which the first part excludes.
\end{proof}

The theorem uses the hypothesis of one type at five levels only, and for the
second assertion that is all that is needed. The test it gives is robust, and the next
corollary says so: a maximizing law, or a law that is nearly maximizing, cannot be
close to a one-type law.

For $x\in\ptX$ let $R(x)=(\min(r_0,r_1),\max(r_0,r_1))$ be the increasingly sorted
pair of its first edge ratios, a continuous function of $x$, and write
$\|\cdot\|_\infty$ for the maximum norm on $\mathbb R^2$.

\begin{corollary}[Variation seen from a typical vertex]\label{cor:pt-variation}
There are constants $\epsilon,\delta>0$ such that every stationary pair $(\nu,q)$ with
$\dexp\,l-h<\delta$ satisfies
\[
 \int\sum_{i=0}^1q_i(x)\,\big\|R(x)-R(T_ix)\big\|_\infty\,\dd\nu(x)>\epsilon .
\]
In particular $\epsilon$ is a lower bound for every maximizing pair, and, by
Theorem~\ref{thm:pt-finite-laws}(a), for the limits of the occupation measures of
price competitors of bounded cost ratio.
\end{corollary}

\begin{proof}
Write $g(x,i)=\|R(x)-R(T_ix)\|_\infty$ and $W(\eta)=\int g\,\dd\eta$ for the joint law
$\eta=\nu\otimes q$ on $\ptX\times\{0,1\}$; $g$ is continuous, so $W$ is continuous for
the weak topology. Suppose the corollary fails. Then there are stationary joint laws
$\eta_n$ with $\dexp\,l(\eta_n)-h(\eta_n)<1/n$ and $W(\eta_n)\le1/n$. The set of stationary
joint laws is weakly compact (stationarity is the condition
$\int f(T_ix)\,\dd\eta(x,i)=\int f\,\dd\nu$ for $f\in C(\ptX)$, preserved under weak
limits), so a subsequence converges to a stationary $\eta$. The cost $l$ is continuous
and $h$ is upper semicontinuous (proof of Proposition~\ref{prop:pt-realization}), so
$\dexp\,l(\eta)-h(\eta)\le0$; by Theorem~\ref{thm:variational}(a) it is zero, so $\eta$ is
maximizing, and $W(\eta)=0$. By Theorem~\ref{thm:pt-gibbs}(c), $q_i\ge0.23$ almost surely,
so $R(T_0x)=R(x)=R(T_1x)$ for $\nu$-almost every $x$. As in the proof of
Theorem~\ref{thm:pt-gibbs}(c), the exceptional null set $N$ has $\bigcup_uT_u^{-1}N$
null, and for $x$ outside it $R(T_ux)=R(x)$ for every word $u$: the unordered pair of
child ratios is the same at all vertices of $x$. This contradicts the second assertion of
Theorem~\ref{thm:pt-one-state}. For the last sentence, the limit points of
the occupation measures of competitors lie in $\mathcal M$ by
Theorem~\ref{thm:pt-finite-laws}(a), and $W$ is continuous.
\end{proof}

\paragraph{What is, and is not, excluded.}
The theorem excludes the case that a maximizing law lives on one unordered type; it
does not exclude a finite collection of two or more unordered types, which
Proposition~\ref{prop:pt-finite-type} reduces to a spectral condition on a finite
matrix. The only source of non-uniqueness that has been found is the orientation
symmetry of Corollary~\ref{cor:pt-continuum}. The finite-profile formula of
Section~\ref{sec:pt-finite} identifies the possible limits of finite near-minimizers
with $\mathcal M$ but does not by itself imply the convergence of the normalized
coefficients of $C_k$, nor the uniqueness of the exact chronology for all sizes; these
questions are left open here.

\subsection{Finite memory and consequences for limiting profiles}
\label{sec:pt-memory}

The pinning estimate of Lemma~\ref{lem:pt-pinning} is the exterior-forgetting estimate
on which the finite-memory approximation of $\zeta$ in Section~\ref{sec:exact-programs}
rests: a state of that finite table remembers only the earliest insertions of a subtree,
and the influence of what lies outside decays geometrically in the number of splits
that were inserted later. That approximation is a statement about finite trees and
the exponent $\zeta$ only; it is proved in Section~\ref{sec:exact-programs}
and is not repeated here. What the present section adds to it is the description of
the trees themselves, as seen from a typical vertex, in the limit of large size.

\paragraph{Estimates for the planned study of limiting profiles}
For Paper~III~\cite{Paper3} we plan to use the following estimates from this
section, each with a bound that does not depend on the tree or the law.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{The variational principle.} A maximizing stationary pair exists and the
 supremum of $h/l$ is $\dexp$ (Theorem~\ref{thm:variational}); a stationary pair
 maximizes if and only if $\dexp\,l=h$.
\item \emph{The flow bound.} For every maximizing pair, almost every $x$ and every
 vertex $v$ with descendant $w$ (words $v\preceq w$),
 $\ptC^{-1}\le(m_w/m_v)(p_w/p_v)^{\dexp}\le\ptC$, where $m_u=\mathbb P_x[u]$ is the
 cylinder mass; and both branches have probability at least $5^{-\dexp}/\ptC>0.23$
 (Theorem~\ref{thm:pt-gibbs}(c)). The constant is
 $\ptC=(\lam/(\tfrac52\gamma))^{\dexp}=1.7688\ldots$.
\item \emph{Packing.} $\sum_{v\in\mathcal A}p_v^{-\dexp}\le\ptC$ for every finite antichain of
 a tree with root price one, ratios at least $5/2$ and the root tests, with no
 upper bound on the ratios (Theorem~\ref{thm:antichain} and
 Remark~\ref{rem:pt-packing-finite}); in the sharper form \eqref{eq:pt-packing}, with the
 prices of the parents multiplied by $\lam/\gamma$.
\item \emph{Pinning.} For $R$ and $A$ as in Lemma~\ref{lem:pt-pinning}, and with
 edge ratios at least $5/2$, \eqref{eq:pt-pin}:
 $0\le\pressure_{R\cup A}-\pressure_A-\pressure^0_R\le\lam p_u(2/5)^{|A|}$, together with
 the refinement $\mathcal A\le\lam p_{\ptpar(w)}$ for the advantage of a free piece
 (Lemma~\ref{lem:pt-advantage}).
\item \emph{The potential.} For every maximizing pair, the Borel function
 $f=\limsup f_{2^{-j}}$ of Theorem~\ref{thm:pt-recovery}, which does not depend on the
 pair, satisfies $q_if=r_i^{-\dexp}f\circ T_i$ almost everywhere; and, by
 Theorem~\ref{thm:pt-recovery}(e), this characterizes the maximizing pairs among the
 stationary pairs with $f>0$.
\end{enumerate}

\paragraph{What stays open.}
Three questions about the maximizing laws are left open by this section. \emph{Uniqueness up to
orientation:} Theorem~\ref{thm:pt-test} reduces it to a large-deviation statement for the weights
$p_w^{-\dexp}$ valid for all trees at once; Corollary~\ref{cor:pt-continuum} shows that
nothing stronger can hold. \emph{Finite supports:} a maximizing quotient law on finitely many
unordered types is characterized by Proposition~\ref{prop:pt-finite-type}, and
Theorem~\ref{thm:pt-one-state} excludes one type; nothing is known for two or more.
\emph{Continuity of the kernel:} the kernel $\ptQ$ is a pointwise limit of continuous
kernels but is not shown to be continuous, and the capacity $\ptH$ is only
lower semicontinuous, which is why every formula above holds almost everywhere and the
exceptional sets depend on the law. In Paper~III~\cite{Paper3} we plan to investigate whether a larger class of
antichains yields a replacement potential that avoids this dependence.

\appendix
\section{Formal verification concordance}
\label{app:status}

The table below maps formally verified results of Paper~I to their
declarations in the namespace \texttt{Rigidity}, checked in Lean~4.34.1
against Mathlib revision~\texttt{d13f23b7} using only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
NanoDa independently checked the exported declarations. We also replayed
the synthesis and summary modules with \texttt{leanchecker}.
Results not listed here---notably the improved constant~$41$
(Corollary~\ref{cor:fortyone} and Lemma~\ref{lem:ratios}), the numerical table
for $k\le16$ (Theorem~\ref{thm:orders}), the upper bound $\zeta\le0.3555417$
(Theorem~\ref{thm:zeta-numeric}, supported by
Propositions~\ref{prop:ep-separation-estimate}--\ref{prop:ep-test} and the
bundled C++ verifier \path{supplementary/verify_tree.cpp} with
\path{supplementary/price-table.txt.xz}), Section~\ref{sec:cf-balanced}
(Proposition~\ref{prop:balanced}), the structural theorems of
Section~\ref{sec:price-trees} outside Theorems~\ref{thm:variational}
and~\ref{thm:pt-recovery}, and elementary lemmas
(Lemmas~\ref{lem:elementary}, \ref{lem:restriction},
\ref{lem:partition-pressure}, \ref{lem:reverse}, \ref{lem:erase})---are proved
in the text without Lean formalization.

\begingroup\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.22}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{6.0cm}>{\raggedright\arraybackslash}p{5.3cm}@{}}
\toprule
Result & Claim & Lean declaration\\
\midrule
\endfirsthead
\toprule
Result & Claim & Lean declaration\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Main theorems (\S\ref{sec:intro})}}\\*
\addlinespace[2pt]
Thm~\ref{thm:A} & $\beta_k\le s_k\le100\beta_k$ & \texttt{separation\_\allowbreak bounds}\\
Thm~\ref{thm:A} & strict partition-flag characterization and finite program & \texttt{beta\_\allowbreak max\_\allowbreak tree}, \texttt{strict\_\allowbreak split\_\allowbreak range}\\
Thm~\ref{thm:A} & exponent bounds and existence of limit defining $\zeta$ & \texttt{exponent\_\allowbreak limits}, \texttt{rate\_\allowbreak theorem}\\
Thm~\ref{thm:A} & sharp constant $\sharpconst$, equality iff $k=3$ & \texttt{sharpSeparation\_\allowbreak proof}, \texttt{sharpThree\_\allowbreak attained}\\
Thm~\ref{thm:A} & computability of $\beta_k$ and $\zeta$ & \texttt{grid\_\allowbreak endpoint}\\
Thm~\ref{thm:A} & depth-6 enclosure $0.355538565283383794719449<\zeta\le0.359429856288303485668645$ & \texttt{unconditional\_\allowbreak depth6\_\allowbreak interval}, \texttt{lawCutEntropy\_\allowbreak proof}\\
Thm~\ref{thm:ep-lean-interval} & memory-2 enclosure $0.355538522968107721958409<\zeta\le0.359429856288303485668645$ & \texttt{unconditional\_\allowbreak interval}\\
Thm~\ref{thm:B} & $\eta<0.354<27/76\le\zeta$; $\zeta^+=\zeta^-$ & \texttt{fgk\_\allowbreak gap}, \texttt{eta\_\allowbreak lt\_\allowbreak 354}, \texttt{not\_\allowbreak conjectureOne}\\
Thm~\ref{thm:C}(ii)--(iii) & stationary variational principle; finite-memory approximation & \texttt{stationaryVariational\_\allowbreak proof}, \texttt{finiteMemory\_\allowbreak proof}\\
\addlinespace[5pt]
\multicolumn{3}{@{}l}{\emph{Equal sums and separation (\S\ref{sec:equal-sums})}}\\*
\addlinespace[2pt]
Lem~\ref{lem:product} & product rule for $\beta_k$ & \texttt{beta\_\allowbreak regular}\\
Thm~\ref{thm:beta-le-s} & $\beta_k\le s_k$ & \texttt{beta\_\allowbreak le\_\allowbreak threshold}\\
Lem~\ref{lem:separated} & separated event at one scale & \texttt{separatedDecay}\\
Prop~\ref{prop:limit} & limit and exponent bounds & \texttt{exponent\_\allowbreak limits}, \texttt{rate\_\allowbreak le\_\allowbreak lower}\\
\addlinespace[5pt]
\multicolumn{3}{@{}l}{\emph{Comparing separation and positive endpoints (\S\ref{sec:bridge})}}\\*
\addlinespace[2pt]
Thm~\ref{thm:bridge} & weak flag separating at $a$ gives $\beta_k\ge a/100$ & \texttt{threshold\_\allowbreak le\_\allowbreak beta\_\allowbreak of\_\allowbreak pressure}, \texttt{pressureUpper\_\allowbreak proof}, \texttt{pressure\_\allowbreak recovery}, \texttt{price\_\allowbreak delay}\\
Lem~\ref{lem:realization} & strict partition flag gives $K$ equal sums in $(D^b,D]$ & \texttt{tree\_\allowbreak transfer}\\
Prop~\ref{prop:cone} & pressure inequality on cone $p_w\ge\frac75 p_v$ & \texttt{pressureUpper\_\allowbreak proof}\\
Lem~\ref{lem:insert}, Lem~\ref{lem:margin} & insertion bound; positive margin at $b=a/100$ & \texttt{price\_\allowbreak delay}\\
\S\ref{sec:delays}--\S\ref{sec:ties} & barrier multipliers, delays, reflections & \texttt{pressure\_\allowbreak recovery}\\
Thm~\ref{thm:exact} & $\beta_k$ as supremum of strict partition-flag endpoints & \texttt{fixed\_\allowbreak multiplicity}, \texttt{beta\_\allowbreak max\_\allowbreak tree}, \texttt{strict\_\allowbreak split\_\allowbreak range}, \texttt{price\_\allowbreak range}\\
\addlinespace[5pt]
\multicolumn{3}{@{}l}{\emph{Exact optimization and finite programs (\S\ref{sec:exact-programs})}}\\*
\addlinespace[2pt]
Thm~\ref{thm:finite-program} & $\beta_k=\max_\tau M_\tau/(1+M_\tau)$ over chronologies & \texttt{beta\_\allowbreak max\_\allowbreak tree}\\
Thm~\ref{thm:exchange} & formula $\beta_k=1/(1+\min_\tau C_\tau)$ and unique prices & \texttt{sharpBetaMinimum}, \texttt{SharpSeries.unique}\\
Prop~\ref{prop:ep-submodular} & weak diminishing returns of pressure & \texttt{lowerSubmod\_\allowbreak proof}\\
Thm~\ref{thm:effective} & computability of $\beta_k$ and $\zeta$ & \texttt{grid\_\allowbreak endpoint}\\
Prop~\ref{prop:ep-law-transfer}, Prop~\ref{prop:ep-depth6} & transfer from depth-6 certificate to $\zeta$ & \texttt{LawFour.crossing}, \texttt{lawCutEntropy\_\allowbreak proof}, \texttt{unconditional\_\allowbreak depth6\_\allowbreak interval}\\
Thm~\ref{thm:ep-finite-memory}, Lem~\ref{lem:ep-perturbed} & $b_n/(1+42(2/5)^n)\le\zeta\le b_n$ & \texttt{finite\_\allowbreak memory\_\allowbreak round}, \texttt{finiteMemory\_\allowbreak proof}\\
Thm~\ref{thm:ep-twenty-seven} & $\eta<0.354<27/76\le\zeta$ & \texttt{fgk\_\allowbreak gap}, \texttt{eta\_\allowbreak lt\_\allowbreak 354}\\
\pagebreak[4]
\multicolumn{3}{@{}l}{\emph{Sharp separation constant (\S\ref{sec:sharp})}}\\*
\addlinespace[2pt]
Thm~\ref{thm:sharp} & $s_k\le\sharpconst\beta_k$, equality iff $k=3$ & \texttt{sharpSeparation\_\allowbreak proof}, \texttt{sharpThree\_\allowbreak attained}\\
Prop~\ref{prop:sh-comparison} & uniform gap $s_k/\beta_k\le24.66$ for $k\ge4$ & \texttt{sharp\_\allowbreak uniform\_\allowbreak gap}\\
Prop~\ref{prop:sh-three} & equality at $k=3$ & \texttt{sharpThree\_\allowbreak attained}\\
\addlinespace[5pt]
\multicolumn{3}{@{}l}{\emph{Price trees and stationary variational principle (\S\ref{sec:price-trees})}}\\*
\addlinespace[2pt]
Thm~\ref{thm:variational} & stationary variational principle; critical parameter & \texttt{stationaryVariational\_\allowbreak proof}, \texttt{price\_\allowbreak variational}, \texttt{price\_\allowbreak critical}\\
Thm~\ref{thm:pt-recovery} & recovery and stability of transition laws & \texttt{price\_\allowbreak abel}, \texttt{price\_\allowbreak borel}, \texttt{price\_\allowbreak optimizer}\\
\end{longtable}
\endgroup

\noindent
In particular, \path{formal/Rigidity/SixEntropy.lean} proves
\texttt{lawCutEntropy\_\allowbreak proof} (discharging \texttt{lawCutEntropy})
and \texttt{unconditional\_\allowbreak depth6\_\allowbreak interval}.
\section{Notation}
\label{app:notation}

The table fixes the primary meaning of each recurring symbol in Paper~I,
names the section where it is introduced, and flags notable local reuses
across sections.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{8.0cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
symbol & meaning & where; other names / clashes\\
\midrule
\endhead
\multicolumn{3}{@{}l}{\emph{Random set and thresholds}}\\*
$\calA$ & logarithmic random set, $\PP(j\in\calA)=1/j$ independently & \S\ref{sec:equal-sums}; $\mathbf A$ in \cite{FGK}\\
$\beta_k$ & equal-sum threshold for $k$ equal subset sums & \S\ref{sec:equal-sums}\\
$s_k$ & separation threshold (zero endpoint) & \S\ref{sec:equal-sums}\\
$\zeta$ & $\sup_k\log k/\log(1/\beta_k)=\lim_k\log k/\log(1/\beta_k)$ & \S\ref{sec:intro}; $\zeta^{\pm}$ of \cite{FGK}\\
$\eta$ & constant $0.35332277\ldots$ of \cite{FGK} & \S\ref{sec:intro}; also clock-law root in \S\ref{sec:exact-programs}\\
$\sharpconst$ & sharp separation constant $24.6837906480\ldots$, $s_k\le\sharpconst\beta_k$ & \S\ref{sec:sharp}; $K$, $K_1$\\
$\dexp$ & price exponent $\zeta/(1-\zeta)$, so $\zeta=\dexp/(1+\dexp)$ & \S\ref{sec:price-trees}; $\dexp_0$ in \S\ref{sec:pt-onestate}\\
$\alpha$ & $1/\zeta=1+1/\dexp$ (balanced-tree exponent) & \S\S\ref{sec:cf-balanced}--\ref{sec:price-trees}; local exponent in \S\ref{sec:bridge}, $0.3555417$ in \S\ref{sec:ep-prices}\\
$C_\tau$, $C_*$, $C_k$ & cost of chronology $\tau$; $C_k=C_*=\min_\tau C_\tau=1/\beta_k-1$ & \S\ref{sec:exact-programs}, \S\ref{sec:cf-balanced}; distinct from $\ptC$\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Constants}}\\*
$\lam$ & $\log2$ & throughout\\
$d$ & $2\log2-1=0.3862\ldots$ (reserved) & \S\ref{sec:intro}, \S\ref{sec:price-trees}; local depth/penalty elsewhere\\
$c$ & $1-\log2=0.3068\ldots$ (reserved) & \S\ref{sec:intro}; cut/decay constant elsewhere\\
$\gamma$ & $\log3-1=0.0986\ldots$ & \S\ref{sec:bridge}, \S\ref{sec:cf-balanced}; local scalars in \S\ref{sec:exact-programs}\\
$\varrho$ & $(\log3-1)/(1-\log(7/3))=0.6457\ldots$ & \S\ref{sec:equal-sums}; local probability in \S\ref{sec:ep-prices}, representative map in \S\ref{sec:price-trees}\\
$\kappa$ & $\log2-\tfrac12\log3$, the erasure gain & \S\ref{sec:erase}; growth rate $\kappa(s)$ in \S\ref{sec:price-trees}\\
$\cone$ & cone ratio $7/5$ for prices, $p_w\ge\cone\,p_v$ & \S\ref{sec:cone}\\
$\delta_0,\sigma_0$ & credit constants $0.028$, $0.28$ & \S\ref{sec:cone}\\
$\shxi$, $\shlo$, $\shhi$ & $\log(2/(e-1))=0.15182\ldots$; ratio bounds $2.67065$, $4.56551$ & \S\ref{sec:sharp}; written $\epq,t,U$ in \S\ref{sec:exact-programs}, $q_1,t,U$ in \S\ref{sec:cf-balanced}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Flags, prices, and pressure}}\\*
$V_t,X_t,W_t$ & flag spaces, laws, test spaces & \S\ref{sec:equal-sums}\\
$\surplus(W)$ & surplus of a subflag & \S\ref{sec:bridge}\\
$D_v$, $h_v$ & difference form of a split $v$; its conditional entropy & \S\ref{sec:bridge}\\
$\pressure_t(p)$ & pressure of prices $p$ at time $t$ & \S\ref{sec:pressure}\\
$\phi,r,\psi$ & $\log(2+e^{z})$, $\phi'$, $2\lam-\phi$ & \S\ref{sec:cone}\\
$\Lambda(x)$ & $\log(1+2(2/3)^{1/x})$, insertion bound & \S\ref{sec:cone}; $\Lambda_n,\Lambda_\phi$ in \S\ref{sec:price-trees}\\
$P_v,\nu_v,X_v,x_v$ & subtree value with reward, its maximizer, zero mass & \S\ref{sec:tree-surplus}\\
$\calL_v,J_v,R_v$ & subtree part, information term, credit & \S\ref{sec:tree-surplus}\\
$g_v$ & barrier gradient $\int_b^{T_v}h_v-T_v$ & \S\ref{sec:margin}\\
$\calB_r(U)$ & charged surplus of a price group & \S\ref{sec:delays}\\
$\Gamma(x)$ & $\log(1+2e^{-x})$ in \S\ref{sec:sharp}; automorphism group in \S\ref{sec:price-trees} & \S\ref{sec:sharp}, \S\ref{sec:price-trees}\\
$\shsav_m$, $H_3$ & saving at split $m$; ternary entropy & \S\ref{sec:sharp}\\
$E_v,n_v,A_v,T_v$ & subtree cost, leaf count, subtree splits, activation time & \S\ref{sec:cf-balanced}\\
$\cfSur_S(p)$ & surplus $\pressure_S(p)-\sum_{v\in S}p_v$ of an ancestral set & \S\ref{sec:cf-balanced}; $F_S$ in \S\ref{sec:exact-programs}, \S\ref{sec:sharp}, \S\ref{sec:price-trees}\\
$\ptX$, $\ptL$, $\ptQ$ & compact space of price trees; transfer operator ($\ptL_s$, $\ptL=\ptL_{\dexp}$); dual kernel & \S\ref{sec:price-trees}\\
$\ptC$, $\ptH$ & packing constant $(\lam/(5\gamma/2))^{\dexp}=1.7688\ldots$; capacity & \S\ref{sec:pt-antichain}; distinct from $C_*$\\
$\mathcal D$, $\mathcal M$, $R(x)$ & finite defect; maximizing stationary pairs; sorted child-ratio pair & \S\ref{sec:price-trees}\\
\bottomrule
\end{longtable}
\endgroup



\begin{thebibliography}{99}
\itemsep2pt
\bibitem{dlBT} R.~de~la~Bret\`eche and G.~Tenenbaum,
\emph{Two upper bounds for the Erd\H os--Hooley Delta-function},
Sci.\ China Math.\ 66 (2023), no.~12, 2683--2692; \arxiv{2210.13897}.
\bibitem{dlBT25} R.~de~la~Bret\`eche and G.~Tenenbaum,
\emph{Note on the mean value of the Erd\H os--Hooley $\Delta$-function},
Acta Arith.\ 219 (2025), no.~4, 379--394; \arxiv{2309.03958}.
\bibitem{Erdos48} P.~Erd\H os, \emph{On the density of some sequences of integers},
Bull.\ Amer.\ Math.\ Soc.\ 54 (1948), 685--692.
\bibitem{FGK} K.~Ford, B.~Green and D.~Koukoulopoulos,
\emph{Equal sums in random sets and the concentration of divisors},
Invent.\ Math.\ 232 (2023), 1027--1160; \arxiv{1908.00378}.
\bibitem{FKT} K.~Ford, D.~Koukoulopoulos and T.~Tao,
\emph{A lower bound on the mean value of the Erd\H os--Hooley Delta function},
Proc.\ London Math.\ Soc.\ (3) 129 (2024), no.~1, e12618, 18~pp.;
doi:10.1112/plms.12618; \arxiv{2308.11987}.
\bibitem{HT} R.~R.~Hall and G.~Tenenbaum, \emph{Divisors},
Cambridge Tracts in Mathematics 90, Cambridge University Press, Cambridge, 1988.
\bibitem{Hooley} C.~Hooley, \emph{On a new technique and its applications to the theory of numbers},
Proc.\ London Math.\ Soc.\ (3) 38 (1979), 115--151.
\bibitem{HZ} J.~Hou and H.~Zhao, \emph{Equal subset sums and close divisors},
\arxiv{2609.26014}.
\bibitem{KT} D.~Koukoulopoulos and T.~Tao,
\emph{An upper bound on the mean value of the Erd\H os--Hooley Delta function},
Proc.\ London Math.\ Soc.\ (3) 127 (2023), 1865--1885; \arxiv{2306.08615}.
\bibitem{MT84} H.~Maier and G.~Tenenbaum, \emph{On the set of divisors of an integer},
Invent.\ Math.\ 76 (1984), 121--128.
\bibitem{MT09} H.~Maier and G.~Tenenbaum, \emph{On the normal concentration of divisors, II},
Math.\ Proc.\ Cambridge Philos.\ Soc.\ 147 (2009), no.~3, 513--540.
\bibitem{MS} Y.~Mao and Y.~Song,
\emph{Close divisors of typical integers: the Ford--Green--Koukoulopoulos conjecture},
\arxiv{2609.22296}.
\bibitem{Paper2} H.~Yoon,
\emph{The concentration of divisors II: sharp orders of the Erd\H os--Hooley $\Delta$-function in integers, permutations, and polynomials},
companion paper~II, 2026.
\bibitem{Paper3} H.~Yoon,
\emph{The concentration of divisors III: layered means and almost periodic limiting profiles},
companion paper~III, in preparation, 2026.
\end{thebibliography}
\end{document}